\documentclass[11pt]{amsart}
\usepackage{fullpage}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{algorithm}
\usepackage[noend]{algpseudocode}
\PassOptionsToPackage{hyphens}{url}
\usepackage{xcolor,booktabs}
\definecolor{CiteRose}{RGB}{158,55,76}
\definecolor{figblue}{RGB}{0,68,136}
\definecolor{figochre}{RGB}{205,150,30}
\definecolor{figrose}{RGB}{187,85,102}
\definecolor{figcharcoal}{RGB}{40,40,40}
\usepackage[colorlinks=true,citecolor=CiteRose,linkcolor=figblue,urlcolor=figblue,bookmarksnumbered]{hyperref}
\usepackage[figure]{hypcap}
\hypersetup{pdftitle={The approximation complexity of the Tutte polynomial}}
\makeatletter
\renewcommand{\theHALG@line}{\arabic{algorithm}.\arabic{ALG@line}}
\makeatother
\usepackage{tikz}
\usetikzlibrary{patterns}

\IfFormatAtLeastTF{2026-06-01}{}{\usepackage{aliascnt}}
\newcommand*{\newsharedtheorem}[2]{%
  \IfFormatAtLeastTF{2026-06-01}%
    {\newtheorem{#1}[theorem]{#2}}%
    {\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}}

\newtheorem{theorem}{Theorem}[section]
\newsharedtheorem{lemma}{Lemma}
\newsharedtheorem{proposition}{Proposition}
\newsharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newsharedtheorem{definition}{Definition}
\theoremstyle{remark}
\newsharedtheorem{remark}{Remark}

\usepackage[nameinlink,noabbrev]{cleveref}

\crefname{equation}{}{}
\Crefname{equation}{Equation}{Equations}
\crefname{theorem}{Theorem}{Theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{algorithm}{Algorithm}{Algorithms}
\Crefname{algorithm}{Algorithm}{Algorithms}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{section}{Section}{Sections}
\Crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\Crefname{subsection}{Section}{Sections}
\crefname{enumi}{}{}
\Crefname{enumi}{}{}

\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb{E}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\cL}{\mathcal{L}}
\DeclareMathOperator{\dtv}{d_{\mathrm{TV}}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\cl}{cl}

\newcommand{\runin}[1]{\textit{#1}}
\allowdisplaybreaks

\newcommand{\defeq}{\coloneqq}
\numberwithin{equation}{section}
\newcommand{\Trop}{\operatorname{Trop}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\tr}{\operatorname{tr}}

\title[Approximating the Tutte polynomial]{The approximation complexity of the Tutte polynomial}
\date{}
\begin{document}
\begin{abstract}
We give a fully polynomial randomised approximation scheme (FPRAS) for the Tutte polynomial of a graph at every fixed rational point $(x,y)$ with $x,y\ge0$ and $q\le2$, where $q=(x-1)(y-1)$. For $q>2$ in this quadrant, approximation is $\#\mathrm{BIS}$-hard. When $\min\{x,y\}\le1$ in the nonnegative quadrant, the FPRAS works for every matroid given by a rank oracle. Inside $(-1,1)^2$ we determine the sign in polynomial time on the closed Jackson--Sokal diamond and two exceptional segments, and give planar hardness results outside these sets, with separate treatments of $q=1$ and $q=2$. For $0<s\le1$ and $t\ge1$ we give an FPRAS for $T_G(-s,t)$ and a relative approximation algorithm for $T_G(t,-s)$ with running time $\exp(O(\sqrt m))$ times a polynomial, where $m$ is the number of edges.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\begin{center}\small
\hyperref[fig:plane]{Tutte plane, p.~\pageref*{fig:plane}}
\quad$\cdot$\quad
\hyperref[tab:plane]{Classification table, p.~\pageref*{tab:plane}}
\quad$\cdot$\quad
\hyperref[fig:transition]{Exceptional segments, p.~\pageref*{fig:transition}}
\end{center}
\clearpage

\section{Introduction}\label{sec:intro}

Let $G=(V,E)$ be a finite graph with $n\defeq |V|$ vertices and $m\defeq |E|$ edges. We allow loops and parallel edges.
For $A\subseteq E$, let $k(A)$ be the number of components of $(V,A)$, including isolated vertices, and set $r(A)\defeq n-k(A)$.
The Tutte polynomial of $G$ is
\begin{equation}\label{eq:tutte}
 T_G(x,y)\defeq\sum_{A\subseteq E}(x-1)^{r(E)-r(A)}(y-1)^{|A|-r(A)}.
\end{equation}
We use $0^0=1$. The same formula with the rank function of a matroid $M$ defines $T_M$.
Let $q\defeq(x-1)(y-1)$, and let $H_q$ denote the curve on which this product is constant.
For $v\defeq y-1\ne0$, the random-cluster partition function satisfies
\begin{equation}\label{eq:rc-tutte}
 Z_G(q,v)\defeq\sum_{A\subseteq E}q^{k(A)}v^{|A|}
 =q^{k(E)}v^{r(E)}T_G(1+q/v,1+v).
\end{equation}
When $q=0$ we work directly with \eqref{eq:tutte}.

We fix a rational point $(x,y)$ unless stated otherwise.
A fully polynomial randomised approximation scheme (FPRAS) runs in time polynomial in the input length and $\eps^{-1}$ and, for $0<\eps<1$, returns an estimate $\widehat T$ satisfying
\begin{align*}
 \Pr\bigl[\,|\widehat T-T|\le\eps |T|\,\bigr]\ge3/4.
\end{align*}
A successful estimate determines the sign and detects zeros.
For instance, two parallel edges have Tutte polynomial $x+y$.
On the line $y=-x$ the algorithm must therefore return zero with probability at least $3/4$.
We also study the sign and the approximation of $|T|$ separately.

\begin{theorem}\label{thm:quadrant}
For $x,y\ge0$ there is an FPRAS for $T_G(x,y)$ if $q\le2$.
If $q>2$, approximating $T_G(x,y)$ is $\#\mathrm{BIS}$-hard under approximation-preserving reductions.
\end{theorem}

Here $\#\mathrm{BIS}$ counts independent sets in a bipartite graph.
The hardness result of Goldberg and Jerrum~\cite{GJ12} implies that an FPRAS above the threshold would give one for $\#\mathrm{BIS}$.
Whether such a scheme exists remains open.
For these points \Cref{prop:bis-upper} gives a relative approximation in time $\exp(O(n^{1/3}\log^{5/3}(n+2)))\operatorname{poly}(n+m,\eps^{-1})$, even for multigraphs.

\subsection{How the positive results fit together}

When $x,y>1$, all summands in \eqref{eq:rc-tutte} are positive.
For $0<q<1$ we use the log-concavity theorem of Anari, Liu, Oveis Gharan, and Vinzant~\cite{ALOV24}.
At $q=1$ the sum factors over the edges.
For $1<q\le2$ a variance induction bounds the relaxation time of the random-cluster dynamics (\Cref{thm:rc}).
At $q=2$ this gives another proof of the ferromagnetic Ising approximation theorem of Jerrum and Sinclair~\cite{JS93} in zero external field.

On the unit square $[0,1]^2$, the terms in \eqref{eq:tutte} can have opposite signs even though $T_M(x,y)\ge0$.
In Part~\ref{part:square} we use the intersection formula of Berget, Eur, Spink, and Tseng~\cite{BEST23} to express the value, up to a known factor, as a single degree on a Bergman fan.
We estimate this degree by a random walk, drawing on the mixed-volume methods of Shenfeld and van Handel~\cite{SvH19} and Chen and Liu~\cite{CLM26}.

For $x\ge1$ and $0\le y\le1$, \Cref{cor:strips} reduces the problem to evaluating $T_M(1,y)$ on truncations. Duality gives the transposed strip.
The endpoints have short direct proofs using the algorithms of Guo and Mousa~\cite{GM26} for no-broken-circuit bases and Chen and Liu~\cite{CL26} for common bases (\Cref{subsec:boundaries}).
\Cref{rem:quadrant-real} extends the FPRAS to fixed polynomial-time computable real points with $x,y\ge0$ and $q\le2$.

\Cref{fig:plane} shows the full plane. \Cref{tab:plane} specifies which result applies at each point.

\begin{figure}[p]
\centering
\begin{tikzpicture}[x=1.78cm,y=1.78cm,font=\small,
    every node/.style={inner sep=2pt,text=figcharcoal},
    hard/.style={fill=figrose!22},
    scheme/.style={fill=figblue!15},
    sign/.style={fill=figochre!32},
    bis/.style={fill=figcharcoal!20},
    slow/.style={preaction={fill=figblue!6},pattern=north east lines,pattern color=figblue!43},
    lower/.style={preaction={fill=figrose!5},pattern=north west lines,pattern color=figrose!60},
    exact/.style={draw=figcharcoal,line width=.95pt,dash pattern=on 4pt off 2pt,
      preaction={draw=white,solid,line width=2.1pt}},
    easycurve/.style={draw=figblue,line width=1.55pt,
      preaction={draw=white,line width=2.6pt}},
    signcurve/.style={draw=figochre!83!black,line width=1.25pt,
      preaction={draw=white,line width=2pt}},
    ising/.style={draw=CiteRose,dash pattern=on .12pt off 2.4pt,line cap=round,line width=1.25pt,
      preaction={draw=white,solid,line width=2.3pt}},
    dot/.style={fill=figcharcoal,draw=white,line width=.5pt},
    region/.style={font=\small\bfseries,align=center},
    key/.style={anchor=west,font=\small,inner sep=0pt}]
\path[hard] (-4,-4) rectangle (4,4);
\foreach \a/\b in {1/0,0/1}{
  \begin{scope}[cm={\a,\b,\b,\a,(0,0)}]
    \path[lower] (-4,0) -- (-1,0) -- plot[domain=-1:-4,samples=65] (\x,{1+2/(\x-1)}) -- cycle;
  \end{scope}
}
\path[scheme] (-1,1) rectangle (0,4);
\path[slow] (1,-1) rectangle (4,0);
\def\diamondedge{plot[domain=-1:-1/3,samples=42] (\x,{\x*\x})
  -- plot[domain=-1/3:1/9,samples=42] (\x,{1-32/(27*(1-\x))})
  -- plot[domain=-1/3:-1,samples=42] ({\x*\x},\x)}
\path[sign] \diamondedge -- (1,0) -- (0,0) -- (0,1) -- cycle;
\path[scheme] (0,0) rectangle (4,4);
\def\positiveising{plot[domain=5/3:4,samples=105] (\x,{1+2/(\x-1)})}
\path[bis] \positiveising -- (4,4) -- cycle;
\foreach \c in {-3,-2,2,3}{
  \draw[figcharcoal!14,very thin] (\c,-4) -- (\c,4) (-4,\c) -- (4,\c);
}
\foreach \c in {-1,1}{
  \draw[figcharcoal!40,thin] (\c,-4) -- (\c,4) (-4,\c) -- (4,\c);
}
\draw[figcharcoal,semithick] (-4,0) -- (4,0) (0,-4) -- (0,4);
\draw[figblue,line width=.85pt] (-1,4) -- (-1,1) -- (0,1) (0,4) -- (0,0) -- (4,0);
\draw[figblue,dashed,line width=.85pt] (1,0) -- (1,-1) -- (4,-1);
\draw[figochre!80!black,line width=.75pt] \diamondedge;
\foreach \a/\b in {1/0,0/1}{
  \begin{scope}[cm={\a,\b,\b,\a,(0,0)}]
    \draw[signcurve] (-1,.5) -- (-1,1);
    \draw[signcurve] (-.72449196,.44898392) -- (-1,1);
    \fill[figochre!83!black] (-.72449196,.44898392) circle[radius=1.1pt];
  \end{scope}
}
\draw[easycurve] \positiveising;
\draw[easycurve] plot[domain=-4:-1,samples=80] ({1+2/(\x-1)},\x);
\draw[ising] plot[domain=-1:0,samples=60] (\x,{1+2/(\x-1)});
\draw[CiteRose,line width=.85pt] plot[domain=-4:-1,samples=80] (\x,{1+2/(\x-1)});
\draw[exact] plot[domain=4/3:4,samples=115] (\x,{1+1/(\x-1)});
\draw[exact] plot[domain=-4:0,samples=100] (\x,{1+1/(\x-1)})
  -- plot[domain=0:-4,samples=100] ({1+1/(\x-1)},\x);
\foreach \p in {(-1,-1),(-1,0),(0,-1),(1,1),(-1,.5),(.5,-1),(0,0)}
   \path[dot] \p circle[radius=2pt];
\fill[figblue] (-1,1) circle[radius=1.5pt];
\draw[figblue,fill=white,line width=1pt] (1,-1) circle[radius=1.5pt];
\node[region,text=figblue] at (.51,1.53) {FPRAS};
\node[region,text=figblue] at (-.50,2.50) {FPRAS};
\node[region,fill=figblue!6,text=figblue] at (2.5,-.50) {Subexponential};
\node[region] at (3.17,3.18) {$\#\mathrm{BIS}$-hard};
\foreach \u/\v in {-2.5/2.5,-2.5/-2.5,2.5/-2.5}
  \node[region,text=CiteRose] at (\u,\v) {Planar hardness};
\node[region,font=\scriptsize\bfseries] at (-.35,.70) {Sign\\in FP};
\node[region,font=\scriptsize\bfseries] at (.675,-.335) {Sign\\in FP};
\node[font=\footnotesize,fill=figrose!5] at (-3,.225) {No FPRAS};
\node[font=\footnotesize,fill=figrose!5,rotate=90] at (.24,-3) {No FPRAS};
\node at (1.68,1.82) {$H_1$};
\node[text=figblue] at (2.68,2.45) {$H_2$};
\node at (-2.50,.87) {$H_1$};
\node at (.865,-2.50) {$H_1$};
\node[text=CiteRose] at (-1.37,.36) {$H_2$};
\node[text=figblue] at (.36,-1.37) {$H_2$};
\node[text=CiteRose] at (-.68,-.68) {$H_2$};
\node[font=\scriptsize,inner sep=0pt] (qcrit) at (-.374,-.144) {$q\!=\!\frac{32}{27}$};
\draw[figcharcoal,thin] (qcrit.east) -- (-.088,{1-32/(27*1.088)});
\draw[figcharcoal,semithick] (-4,-4) rectangle (4,4);
\foreach \p in {-4,...,4}{
  \draw[figcharcoal] (\p,-4) -- ++(0,-.075) node[below] {$\p$};
  \draw[figcharcoal] (-4,\p) -- ++(-.075,0) node[left] {$\p$};
}
\node[font=\normalsize] at (4.20,0) {$x$};
\node[font=\normalsize] at (0,4.20) {$y$};

\begin{scope}[shift={(-4,-4.64)},x=1cm,y=1cm]
  \path[scheme] (0,-.105) rectangle (.55,.105);
  \draw[figblue,thick] (0,0)--(.55,0);
  \node[key] at (.72,0) {FPRAS};
  \path[slow] (0,-.505) rectangle (.55,-.295);
  \node[key] at (.72,-.4) {Sign in FP, subexponential time};
  \path[sign] (0,-.905) rectangle (.55,-.695);
  \draw[figochre!83!black,thick] (0,-.8)--(.55,-.8);
  \node[key] at (.72,-.8) {Sign in FP, approximation open};
  \draw[exact] (0,-1.2)--(.55,-1.2);
  \path[dot] (.275,-1.2) circle[radius=2.25pt];
  \node[key] at (.72,-1.2) {Exact evaluation};
  \begin{scope}[shift={(7.70,0)}]
    \path[bis] (0,-.105) rectangle (.55,.105);
    \node[key] at (.72,0) {$\#\mathrm{BIS}$-hard};
    \path[lower] (0,-.505) rectangle (.55,-.295);
    \node[key] at (.72,-.4) {No FPRAS unless $\mathrm{RP}=\mathrm{NP}$};
    \path[hard] (0,-.905) rectangle (.55,-.695);
    \node[key] at (.72,-.8) {$\#\mathrm P$-hard even on planar graphs};
    \draw[ising] (0,-1.2)--(.55,-1.2);
    \node[key] at (.72,-1.2) {$\#\mathrm P$-hard on general graphs};
  \end{scope}
\end{scope}
\end{tikzpicture}
\caption{Approximation of $T_G(x,y)$ at fixed rational points in $[-4,4]^2$.
Both axes have the same linear scale. Points take precedence over curves, and curves over regions.
\Cref{tab:plane} gives the classification for the entire plane.
The filled blue point $(-1,1)$ admits an FPRAS and the hollow point $(1,-1)$ a subexponential algorithm.
The solid rose arc of $H_2$ belongs to the hatched region.
The $\#\mathrm P$-hardness results apply both to the sign and to approximation of the absolute value within any fixed factor $K>1$.
\Cref{fig:transition} shows the exceptional segments in detail.}
\label{fig:plane}
\end{figure}
\clearpage

\begin{table}[t]
\caption{Results for a fixed rational point on general graphs. Read down to the first applicable row, where $\ell=\min\{x,y\}$ and $u=\max\{x,y\}$. Every sign algorithm detects zeros.}\label{tab:plane}
\centering\small
\renewcommand{\arraystretch}{1.19}
\begin{tabular}{@{}p{.44\linewidth}p{.275\linewidth}l@{}}
\toprule
Point or region & Result & Reference\\
\midrule
$H_1$, $(1,1)$, $(-1,-1)$, $(-1,0)$, $(0,-1)$ & Exact & \cite{JVW90}\\
$\ell\ge0$, $q\le2$ & FPRAS & \Cref{thm:quadrant}\\
$\ell\ge0$, $q>2$ & $\#\mathrm{BIS}$-hard & \cite{GJ12}\\
$y<-1$, $q=2$ & FPRAS & \Cref{sec:outside}\\
$\ell<-1$, $0\le u<1$, $q\ge2$ & No FPRAS$^{*}$ & \Cref{sec:outside}\\
$\ell<-1$ & Planar hardness & \Cref{sec:outside,sec:forest}\\
$-1\le x<0$, $y\ge1$ & FPRAS & \Cref{thm:outer}\\
$-1\le y<0$, $x\ge1$ & Sign in FP, subexp. & \Cref{thm:outer}\\
$\ell=-1$, $1/2<u<1$ & Sign in FP & \Cref{thm:sign-boundary}\\
$\ell=-1$ & Planar hardness & \Cref{sec:outside,sec:hardness}\\
$-1<\ell<0$, $u<1$, $q=2$ & Hardness & \Cref{sec:outside}\\
Closed diamond & Sign in FP & \Cref{thm:diamond-sign}\\
Exceptional segments & Sign in FP & \Cref{thm:lines}\\
All remaining points & Planar hardness & \Cref{thm:planar-hardness}\\
\bottomrule
\end{tabular}
\par\smallskip
\begin{minipage}{.99\linewidth}\footnotesize
$^{*}$Unless $\mathrm{RP}=\mathrm{NP}$.
The entries \emph{Hardness} and \emph{Planar hardness} mean $\#\mathrm P$-hardness both for the sign and for approximating the absolute value within any fixed factor $K>1$.
The subexponential bound is $\exp(O(\sqrt m))\operatorname{poly}(n+m,\eps^{-1})$ for relative approximation.
\end{minipage}
\end{table}

\subsection{Negative coordinates}\label{subsec:map}

For $0<q\le32/27$, let $R\in[1/3,1)$ be the unique solution of
\begin{align*}
 (1+R)(1-R^2)=q.
\end{align*}
The left-hand side decreases from $32/27$ to zero on this interval.
The \emph{closed diamond} consists of the points of $H_q$ with both coordinates in $[-R,R^2]$, as $q$ ranges over $(0,32/27]$.
Let $s_0=0.72449\ldots$ be the positive root of $s+s^4=1$.
The \emph{exceptional segments} consist of $(-s,2s-1)$ and $(2s-1,-s)$ for $s_0\le s<1$.
In the rows of \Cref{tab:plane} giving only a sign algorithm, relative approximation remains open.

We explain the last four rows of the table.
If $-1<x,y<0$ and $q\le32/27$, then $(1-x)(1-y)\le32/27$ forces $x,y>-5/27$, so the point is in the diamond.
Above $32/27$, planar hardness follows from \Cref{thm:planar-hardness}\ref{item:hard-high} except at $q=2$, where hardness holds on general graphs (\Cref{sec:outside}).

For the mixed case write the point as $(-s,t)$ or $(t,-s)$ with $0<s<1$ and $0\le t<1$.
Then $q=(1+s)(1-t)$.
For $q\le32/27$ we have $s\le R$ if and only if $t\le R^2$, since $t=1-q/(1+s)$.
Thus the point belongs to the diamond precisely when
\begin{align*}
 t\ge
 \begin{cases}
  1-32/(27(1+s)) &\text{if }0<s\le1/3,\\
  s^2 &\text{if }1/3\le s<1.
 \end{cases}
\end{align*}
Indeed, $s\le1/3$ implies $s\le R$ whenever $R$ exists.
For $s\ge1/3$, monotonicity gives $s\le R$ precisely when $q\le(1+s)(1-s^2)$, or $t\ge s^2$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=9.6cm,y=6.1cm,font=\small,draw=figcharcoal,
    every node/.style={inner sep=2pt,text=figcharcoal}]
\fill[figochre!32] (0,0) rectangle (1,1);
\def\transitionedge{plot[domain=5/27:1/3,samples=35] (\x,{1-32/(27*(1+\x))})
    -- plot[domain=1/3:1,samples=50] (\x,{\x*\x})}
\fill[figrose!22] \transitionedge -- (1,0) -- cycle;
\draw[figochre!83!black,thick] \transitionedge;
\draw[figcharcoal,thick,dash pattern=on 4pt off 2pt]
   plot[domain=0:1,samples=60] (\x,{\x/(1+\x)});
\draw[figochre!83!black,line width=1.6pt] (.72449196,.44898392) -- (1,1);
\fill[figochre!83!black] (.72449196,.44898392) circle[radius=1.8pt];
\draw[thin] (0,0) -- (0,1) -- (1,1);
\draw[figochre!83!black,very thick] (0,0) -- (5/27,0) (1,.5) -- (1,1);
\draw[CiteRose,very thick] (5/27,0) -- (1,0) -- (1,.5);
\fill[figochre!83!black] (5/27,0) circle[radius=1.5pt];
\foreach \y in {0,.5} \fill[figcharcoal] (1,\y) circle[radius=2.1pt];
\draw[thin,densely dotted] (1/3,0) -- (1/3,1/9);
\draw[thin] (5/27,0) -- +(0,-.017) node[below] {$\frac5{27}$};
\draw[thin] (1/3,0) -- +(0,-.017) node[below] {$\frac13$};
\node[below left] at (0,0) {$0$};
\node[below] at (1,0) {$1$};
\node[left] at (0,1) {$1$};
\node[right] at (1,.5) {$\frac12$};
\node[left] at (0,.5) {$t$};
\node[below] at (.6,-.02) {$s$};
\node[font=\small\bfseries] at (.26,.78) {Sign in FP};
\node[font=\small\bfseries,text=CiteRose] at (.735,.13) {Planar hardness};
\node at (.53,.62) {$t=s^2$};
\draw[thin] (.59,.60) -- (.70,.49);
\node at (.21,.34) {$q=1$};
\draw[thin] (.25,.307) -- (.29,.225);
\node[font=\footnotesize] at (.441,.074) {$q=\frac{32}{27}$};
\draw[thin] (.375,.074) -- (.297,{1-32/(27*1.297)});
\node[anchor=west,align=left,font=\footnotesize] at (1.045,.77) {Exceptional segment\\$t=2s-1$, $s\ge s_0$};
\draw[thin] (1.04,.77) -- (1.02,.77) -- (.875,.75);
\end{tikzpicture}
\caption{The points $(-s,t)$ and $(t,-s)$ for $0<s\le1$ and $0\le t<1$.
The ochre region includes the curved boundary of the diamond.
The sign is computable in polynomial time there and on the ochre segments.
The dashed curve and the two black points admit exact evaluation.
At all remaining points both the sign and any fixed-factor approximation of the absolute value are $\#\mathrm P$-hard even on planar graphs.}
\label{fig:transition}
\end{figure}

Outside the diamond, set aside $H_1$, where evaluation is exact.
Parts~\ref{item:hard-high} and~\ref{item:hard-exterior} of \Cref{thm:planar-hardness} cover all remaining mixed points in the open square except those with $q<1$ and $t=2s-1$.
On this line $q=2(1-s^2)$, so $q<1$ means $s>1/\sqrt2$.
Part~\ref{item:hard-line} gives planar hardness for $1/\sqrt2<s<s_0$, and \Cref{thm:lines} gives the sign algorithm for $s_0\le s<1$.

For $s=1$, evaluation is exact at $t=0$ and $t=1/2$, with planar hardness for $0<t<1/2$.
For each fixed $1/2<t<1$, only finitely many simple connected graphic or cographic matroids, up to isomorphism, can have $T_M(t,-1)\le0$ (\Cref{thm:kernel}).
For $t>(\sqrt5-1)/2$ even these exceptions disappear (\Cref{cor:golden}).
Part~\ref{part:boundary} turns this finiteness statement into a sign algorithm.

The two hatched rose regions of \Cref{fig:plane} have a common lower bound for approximation.
Their sign problems depend on the orientation and on $q$.
For instance, on the flow side $y<-1$, $0\le x<1$, \Cref{prop:flow} relates hardness at nonintegral $q>2$ to the existence of a graph with negative flow polynomial at $q$.

Hardness of the sign or of constant-factor approximation of the absolute value rules out an FPRAS unless $\mathrm{RP}=\mathrm{NP}$.
Indeed, amplification allows us to simulate every oracle call of the reduction with inverse polynomial failure probability.
This puts satisfiability in $\mathrm{BPP}$.
Fixing variables in turn and verifying the final assignment gives an $\mathrm{RP}$ algorithm.

\subsection{Proofs and dependencies}

For the sign in the diamond, fixing the ends of an edge to distinct colours gives a strictly positive normalised partition function.
If a block has the wrong sign or vanishes, successive reductions give a growing lower bound on the ratio of its absolute value to this positive quantity.
A uniform bound on the ratio forces bounded treewidth (\Cref{thm:diamond-sign}), so we can evaluate the block exactly.
For the exceptional segments we first eliminate series and parallel pairs and then decompose the graph.
\Cref{prop:lines-inputs} states the estimates on $3$-connected graphs that we use from the unpublished proofs in~\cite{Lines26}.

In the two outer strips, duality exchanges graphic and cographic matroids.
The numerical problem reduces in both cases to evaluating $T_M(1,-1)$ on minors, without increasing the number of elements (\Cref{sec:outer}).
We give the two endpoint arguments and identify their inputs from~\cite{Endpoint26}.
The cographic argument decomposes along small cuts and uses a spectral gap inequality for products of measures.
The graphic argument reveals decisions on induced stars.
This yields different running times on general graphs, but both orientations admit an FPRAS on graphs of bounded genus (\Cref{cor:outer-real}).

\part{Approximation and sign in the Tutte plane}\label{part:plane}

\section{Preliminaries}\label{sec:prelim}

\subsection{Matroids}\label{subsec:matroids}

We follow Oxley~\cite{Oxl11} for matroid terminology.
Let $N$ be a matroid on a finite ground set $E(N)$ with rank function $r_N$, and let $r(N)=r_N(E(N))$.
We drop the subscript $N$ when the matroid is clear from context.
A set $I\subseteq E(N)$ is \emph{independent} if $r_N(I)=|I|$.
Given an independence oracle for $N$, the rank $r_N(A)$ of any set $A\subseteq E(N)$ is computed by the greedy algorithm with $|A|\le |E(N)|$ oracle calls, and conversely one rank query tests independence.
The closure of $A\subseteq E(N)$ is $\cl(A)=\{e\in E(N):r(A\cup\{e\})=r(A)\}$, which is computed from $r(A)$ with at most $|E(N)|$ rank queries, and a \emph{flat} is a set $F\subseteq E(N)$ with $\cl(F)=F$.
Ordered by inclusion, the flats form a geometric lattice $\cL(N)$.
An element $e\in E(N)$ is a \emph{loop} if $r(\{e\})=0$ and a \emph{coloop} if $r(E(N)\setminus\{e\})=r(N)-1$.
If $N$ is \emph{loopless}, then $\varnothing$ is the least flat in $\cL(N)$.

For $A\subseteq E(N)$, let $N|A$ denote the restriction of $N$ to $A$ (with rank function $B\mapsto r_N(B)$) and let $N/A$ denote the contraction of $A$ (with rank function $B\mapsto r_N(B\cup A)-r_N(A)$).
For $e\in E(N)$, let $N\setminus e=N|(E(N)\setminus\{e\})$ and $N/e=N/\{e\}$.
The \emph{dual} matroid $N^*$ on $E(N)$ has rank function
\begin{align*}
 r_{N^*}(A)=|A|+r_N(E(N)\setminus A)-r(N).
\end{align*}
Loops of $N^*$ are coloops of $N$ and vice versa, and $(N\setminus e)^*=N^*/e$.
A matroid is \emph{connected} if every pair of distinct elements lies in a common circuit.
Every matroid is the direct sum of its connected components, and every loop and every coloop forms a singleton component.

The \emph{cycle matroid} $M(G)$ of a graph $G=(V,E)$ has ground set $E$ and rank function $r(A)=|V|-k(A)$, where $k(A)$ is the number of connected components of $(V,A)$.
Loops of $M(G)$ are self-loops of $G$, and coloops of $M(G)$ are bridges of $G$.
For every edge $e\in E$, we have $M(G)\setminus e=M(G-e)$ and $M(G)/e=M(G/e)$, where $G-e$ deletes $e$ and $G/e$ contracts $e$ while retaining multiple edges and self-loops.
Consequently, every minor of a cycle matroid is the cycle matroid of a graph obtained by edge deletions and contractions.

\subsection{The Tutte polynomial}\label{subsec:tutte}

The Tutte polynomial defined in \Cref{sec:intro} satisfies $T_G=T_{M(G)}$ for every graph $G$.
We use the following standard properties~\cite{BO92,Wel93}.
\begin{enumerate}[label=(T\arabic*)]
\item\label{T:dc} If $e\in E(N)$ is neither a loop nor a coloop, then $T_N=T_{N\setminus e}+T_{N/e}$.
If $e$ is a coloop, then $T_N=x\,T_{N/e}$, and if $e$ is a loop, then $T_N=y\,T_{N\setminus e}$.
\item\label{T:sum} For a direct sum $N_1\oplus N_2$, we have $T_{N_1\oplus N_2}=T_{N_1}T_{N_2}$, and $T_N=1$ when $E(N)=\varnothing$.
\item\label{T:dual} $T_{N^*}(x,y)=T_N(y,x)$.
\item\label{T:pos} $T_N(x,y)=\sum_{i,j}t_{ij}x^iy^j$ for integers $t_{ij}\ge0$, with $t_{ij}=0$ unless $0\le i\le r(N)$ and $0\le j\le |E(N)|-r(N)$.
If $N$ is loopless, then $t_{r(N),0}=1$.
\end{enumerate}
Tutte's basis activity expansion gives the nonnegativity in~\ref{T:pos}~\cite{Tut54,Cra69}.
To see the last assertion, apply~\ref{T:dc} inductively. For a loopless matroid $N$ and $e\in E(N)$, if $e$ is a coloop then $T_N=x\,T_{N/e}$ with $N/e$ loopless of rank $r(N)-1$, whereas otherwise $T_N=T_{N\setminus e}+T_{N/e}$ with $N\setminus e$ loopless of rank $r(N)$ and $T_{N/e}$ of $x$-degree at most $r(N)-1$.
In particular, if $N$ has a loop then $T_N(x,0)=0$ by~\ref{T:dc}, and if $N$ has a coloop then $T_N(0,y)=0$.
If $N$ is loopless, then $T_N(x,0)\ge x^{r(N)}>0$ for every $x>0$ by~\ref{T:pos}.
Finally, if $E(N)\ne\varnothing$, then $t_{00}=0$ by~\ref{T:dc} and induction on $|E(N)|$, and therefore $T_N(0,0)=0$.

\subsection{Approximate counting}\label{subsec:algorithms}

Algorithms take as input a matroid given by a rank oracle (or a graph) together with rational numbers presented as quotients of binary integers.
Running time is measured in bit operations and oracle queries, with unit-cost access to independent fair coin flips.
An approximation-preserving reduction uses a relative approximation oracle with polynomially bounded inverse accuracy and converts an FPRAS for the oracle problem into one for the original problem.
For $Z\ge0$ the relative error condition reads $(1-\eps)Z\le\widehat Z\le(1+\eps)Z$.
By the median trick, the success probability $3/4$ of an FPRAS can be amplified to $1-\delta$ for any $\delta\in(0,1)$ at the cost of $O(\log(1/\delta))$ independent runs.
For probability measures $\mu$ and $\nu$ on the same measurable space, their \emph{total variation distance} is $\dtv(\mu,\nu)=\sup_S|\mu(S)-\nu(S)|$, where the supremum ranges over measurable sets $S$.

\section{Reduction to the unit square and the random-cluster model}\label{sec:positive}

We first work with a matroid $M$ on $m$ elements, of rank $r$.
Duality~\ref{T:dual} costs one rank query per query to the dual after we have computed $r$.
In particular we may interchange $x$ and $y$ in an algorithm valid for all matroids.
A cycle matroid need not have a graphic dual, so this argument requires the full matroid statement.

\subsection{Truncation}

We use the following result from Part~\ref{part:square}.
\begin{theorem}\label{thm:square-matroid}
There is an FPRAS for $T_M(x,y)$ for a matroid given by a rank oracle and rational $x,y\in[0,1]$.
The running time is polynomial also in the bit lengths of the coordinates.
The algorithm recognises zeros exactly.
\end{theorem}

To extend this result beyond the square we only need the segment $T_M(1,y)$.
Let $M_k$ be the truncation of $M$ to rank $k$, with rank function $r_{M_k}(A)\defeq\min\{r_M(A),k\}$.
The next identity is due to Britz, in the form recorded by Jurrius and Pellikaan~\cite[Theorem~10]{JP12}.

\begin{lemma}\label{lem:truncate}
For every $x,y$ and $a\defeq x-1$,
\begin{equation}\label{eq:truncate}
 T_M(x,y)=a^r y^m+(1-q)\sum_{k=1}^{r} a^{r-k}T_{M_k}(1,y).
\end{equation}
\end{lemma}
\begin{proof}
For $1\le k\le r$, compare the expansions of $T_{M_k}(x,y)$ and $aT_{M_{k-1}}(x,y)$.
A set of rank less than $k$ contributes equally to both.
For a set of rank at least $k$ the second contribution is $a(y-1)=q$ times the first, and the sum of the first contributions of these sets is $T_{M_k}(1,y)$.
Thus
\begin{equation*}
 T_{M_k}(x,y)=aT_{M_{k-1}}(x,y)+(1-q)T_{M_k}(1,y).
\end{equation*}
Iterate and use $T_{M_0}(x,y)=y^m$.
\end{proof}

\begin{corollary}\label{cor:strips}
There is an FPRAS for $T_M(x,y)$ when $x,y\ge0$ and $\min\{x,y\}\le1$, uniformly in the rational coordinates.
\end{corollary}
\begin{proof}
By duality and \Cref{thm:square-matroid} it suffices to consider $x\ge1$ and $0\le y\le1$.
Then $a\ge0$ and $1-q\ge1$.
The basis activity expansion~\cite{Tut54,Cra69} gives $T_{M_k}(1,y)\ge0$ for every $k$. Thus \Cref{lem:truncate} expresses the required value as a nonnegative linear combination of these values and $y^m$.
For $r>0$ use \Cref{thm:square-matroid} with relative error $\eps$ and failure probability at most $1/(4r)$ for each of the $r$ truncations.
A union bound gives the same relative error for the sum with probability at least $3/4$.
The powers in \eqref{eq:truncate} have polynomial bit length, and a rank query to a truncation needs one rank query to $M$.
For $r=0$ the first term alone is exact.
\end{proof}

\subsection{Two direct boundary algorithms}\label{subsec:boundaries}

There is a shorter way to obtain the two endpoints of the segment used in \Cref{cor:strips}.
Fix an order on $E$.
A broken circuit is obtained by removing the least element from a circuit.
A basis containing no broken circuit is called an NBC basis.
At $x=1$ each basis contributes $y^j$, where $j$ is its external activity.
An element outside the basis is externally active precisely when it is the least element of its fundamental circuit.
Thus $T_M(1,0)$ counts NBC bases, and $T_M(1,1)$ counts all bases.
Consequently, for $a\ge0$ and $m>0$, \eqref{eq:truncate} gives
\begin{align*}
 T_M(1+a,0)&=(1+a)\sum_{k=1}^r a^{r-k}\,|\mathrm{NBC}(M_k)|,\\
 T_M(1+a,1)&=\sum_{k=0}^r a^{r-k}\,|\mathcal B(M_k)|.
\end{align*}
Here $\mathcal B$ denotes the family of bases.
A loop gives an empty broken circuit, so in that case the first sum vanishes.
The empty matroid has value one everywhere.

Guo and Mousa~\cite[Theorem~1.2]{GM26} give an FPRAS for each NBC count.
For the second sum one can use the bases algorithm of Anari, Liu, Oveis Gharan, and Vinzant~\cite{ALOV24}, or the common bases algorithm of Chen and Liu~\cite[Theorem~1.2]{CL26} applied to $M_k$ and the uniform matroid $U_{k,m}$.
Indeed, every basis of $M_k$ has size $k$ and is therefore a basis of $U_{k,m}$.
The coefficient of each count is known and nonnegative, so the error analysis of \Cref{cor:strips} applies to both sums.
Duality gives the transposed half-lines.
For a connected loopless graph, the specialisations $T_G(2,0)$ and $T_G(0,2)$ count acyclic and strong orientations, respectively~\cite{BO92}.
For the latter, Chen and Liu~\cite[Corollary~C.5 and Lemma~C.6]{CL26} also give a direct reduction to common bases which allows weights on the two directions of each edge.

\subsection{The region above one in both coordinates}

\begin{proof}[Proof of \Cref{thm:quadrant}]
By \Cref{cor:strips} we may assume $x,y>1$.
Let $v\defeq y-1$.
If $0<q<1$, then
\begin{equation*}
 T_M(x,y)=\left(\frac{q}{v}\right)^r
 \sum_{k=0}^m v^k \sum_{\substack{A\subseteq E\\ |A|=k}} q^{-r_M(A)} .
\end{equation*}
Anari, Liu, Oveis Gharan, and Vinzant~\cite[Section~1.2]{ALOV24} give an FPRAS for each inner sum by strong log-concavity.
Estimate the $m+1$ sums to relative error $\eps$, each with failure probability at most $1/(4(m+1))$.
Since the coefficients are positive, a union bound gives relative error $\eps$ for the whole expression with probability at least $3/4$.
For $q=1$ the inner sums are $\binom mk$, giving $T_M(x,y)=v^{-r}(1+v)^m$.
For $1<q\le2$ and $M=M(G)$, apply \Cref{thm:rc} and divide by the positive factor in \eqref{eq:rc-tutte}.
For $q>2$, Goldberg and Jerrum~\cite[Theorem~1]{GJ12} give an approximation-preserving reduction from $\#\mathrm{BIS}$ to $Z_G(q,v)$.
The same factor transfers this reduction to $T_G(x,y)$.
\end{proof}

\begin{remark}\label{rem:quadrant-real}
The FPRAS also applies to any fixed polynomial-time computable real point of the nonnegative quadrant with $q\le2$.
Keep zero and unit coordinates exact, and approximate the positive coordinates by rationals to logarithmic error $\eps/(8(m+1))$.
Choose the approximations from below and in the same intervals relative to one.
For $x,y>1$ this keeps $q\le2$.
For a fixed point these approximations require only polynomial time, since the positive coordinates and their nonzero distances from one are fixed.
By~\ref{T:pos} every nonzero monomial changes by a factor between $e^{-\eps/8}$ and $e^{\eps/8}$, so relative error $\eps/2$ at the rational point suffices.
\end{remark}

\subsection{A subexponential bound above the threshold}\label{subsec:subexp}

The log-supermodular counting algorithm of Liu and Yin~\cite[Theorem~1.2 and Appendix~A]{LY26} applies to $Z_G(q,v)$ for $q\ge1$, since $k(A)=n-r(A)$ is supermodular.
Its exponent depends on the number of edges.
The following reduction gives a bound in terms of the number of vertices even for multigraphs.

\begin{proposition}\label{prop:bis-upper}
For fixed rational $x,y>1$ with $q>2$, there is a randomised relative approximation algorithm with success probability at least $3/4$ and running time
\begin{equation*}
 \exp\!\bigl(O(n^{1/3}\log^{5/3}(n+2))\bigr)
 \operatorname{poly}(n+m,\eps^{-1}).
\end{equation*}
\end{proposition}
\begin{proof}
We contract highly connected pieces and estimate the change in the partition function.
A second moment bound lets us choose the pieces independently of the accuracy.

Let $p\defeq v/(v+q^2)$, where $v=y-1$.
Choose $L\defeq 4\lceil\log_2(4(n+1))\rceil$ and $k\defeq\lceil L/p\rceil$.
Starting with $V$, repeatedly split an induced subgraph along a cut of size less than $k$ until no such nontrivial cut remains.
This takes polynomial time by minimum cuts and leaves at most $(n-1)k$ edges between the parts for $n\ge1$.
The empty graph is immediate.

Let $k'(A)$ be the number of components after identifying all vertices within each part.
Let $W'(A)\defeq q^{k'(A)}v^{|A|}$ and $R(A)\defeq q^{k(A)-k'(A)}\ge1$.
Let $Z'$ be the sum of $W'$ and $\E'$ be expectation under its normalisation.
Then $Z_G=Z'\E'[R]$.
We claim $\E'[R^2]\le2$.

Under the law proportional to $W'R^2$, each edge is present conditionally on all others with probability at least $p$.
Indeed, adding it reduces $2k(A)-k'(A)$ by at most two.
Sequential exposure therefore couples this law above independent percolation of density $p$.
This percolation in turn dominates the union of $L$ independent rounds of density $1/k$, since $L/k\le p$.
Within each part, a current component that is not the whole part has at least $k$ outgoing internal edges.
Its probability of receiving no new connection in a round is at most $(1-1/k)^k\le e^{-1}$.
If there are $a>1$ components, the expected number after the round is at most $a(1+e^{-1})/2$, since each merged group contains at least two old components.
Hence the expected excess over one falls by a factor at most $3/4$.
After $L$ rounds the expected total excess is at most $n(3/4)^L<1/2$.
With probability at least $1/2$ all parts are connected internally, in which case $R=1$.
Thus $\frac12\sum_A W'(A)R(A)^2\le\sum_{A:R(A)=1} W'(A)\le Z'$, proving the claim.

Under $W'$ the internal edges are independent with probability $v/(1+v)$ and contribute a known factor $(1+v)$ each.
Apply Liu and Yin to the remaining $d=O(n\log(n+2))$ edges.
Factor out $q$ for each isolated vertex of the contracted graph.
The remaining graph has at most $2d$ vertices and the weight of any configuration can be evaluated exactly in polynomial time with $O(d+1)$ bits.
For $d<2$ simply enumerate the configurations.
Their counting and sampling time is $\exp(O(d^{1/3}\log^{4/3}(d+2)))$ times a polynomial in the input length and inverse accuracy.
Estimate $Z'$ to relative error $\eps/4$ with failure probability $1/16$.
Average $R$ over $N\defeq\lceil512/\eps^2\rceil$ independent samples, each within total variation $1/(16N)$ of the required law, including the internal edges.
For these independent edges, use half the error budget per sample to round each marginal to within $1/(32N(m+1))$ on a dyadic grid.
Coupling loses at most $1/16$ in success probability.
For exact samples Chebyshev's inequality gives error at most $\eps/4$ except with probability $1/16$, since $\E'[R^2]\le2$.
This is also a relative bound since $\E'[R]\ge1$.
Multiplying the estimates and using \eqref{eq:rc-tutte} proves the result.
\end{proof}

\section{The random-cluster model up to cluster weight two}\label{sec:rc}

We prove a polynomial bound on the relaxation time of the single-edge heat-bath dynamics.
The main step is to control the variance explained by revealing one edge.
We root the graph at one of its endpoints and colour the components.
A third moment of the colours bounds the change in the conditional expectation of a function of the edges.

\begin{theorem}\label{thm:rc}
Let $q,v$ be positive rationals with $1\le q\le 2$.
There is an FPRAS for
\begin{align*}
 Z_G(q,v)\defeq\sum_{A\subseteq E}q^{k(A)}v^{|A|}.
\end{align*}
The running time is also polynomial in the bit lengths of $q$ and $v$.
\end{theorem}

Let $n\defeq |V|$ and $m\defeq |E|$.
For $q=1$ we have $Z_G(1,v)=(1+v)^m$, so assume $1<q\le 2$.
Draw $A$ with probability $\pi(A)\defeq q^{k(A)}v^{|A|}/Z_G(q,v)$.
For $e\in E$, let $I_e\defeq\ind\{e\in A\}$ and $A_{-e}\defeq A\setminus\{e\}$.
Let $p\defeq v/(1+v)$.
Conditionally on $A_{-e}$, the probability that $I_e=1$ is $p$ if the endpoints of $e$ are connected in $(V,A_{-e})$, and $v/(q+v)$ otherwise.
For $f\colon 2^E\to\RR$, let
\begin{align*}
 \mathcal D_e(f)\defeq \E[\Var(f\mid A_{-e})]
 \quad\text{and}\quad
 \mathcal D(f)\defeq\sum_{e\in E}\mathcal D_e(f).
\end{align*}
Here and below $f$ in an expectation stands for $f(A)$.
For $m>0$, one step of the heat-bath dynamics chooses an edge uniformly and resamples its indicator from the conditional law above.
Its Dirichlet form is $\mathcal D(f)/m$.

\subsection{Revealing an edge at the root}

Fix a vertex $o$ and use the component colouring of Chayes and Machta~\cite{CM98}, conditioned on the component of $o$ being red.
Given $A$, the component of $o$ is red, and each other component is red independently with probability $a\defeq1/q$.
Let $X_u$ indicate that vertex $u$ is red.
The joint weight of $A$ and a colouring constant on its components with $X_o=1$ is proportional to $v^{|A|}(q-1)^b$, where $b$ counts the components that are not red.
Thus, for an edge $e=ow$, letting $W\defeq X_w$ and $I\defeq I_e$, we have
\begin{align}
 \Pr[I=1\mid X,A_{-e}]=pW. \label{eq:rc-colour}
\end{align}
If $W=0$ the edge must be absent, whereas if $W=1$ changing $I$ leaves $b$ unchanged.

For $i\in\{0,1\}$, let the subscript $i$ denote conditioning on $I=i$.
By the joint weights, the conditional laws on the remaining edges and colours are the rooted laws on $G\setminus e$ and $G/e$, respectively.
In the contraction we identify $w$ with the root, and contracting a loop just deletes it.
By \eqref{eq:rc-colour}, the law of $(X,A_{-e})$ given $W=1$ is unchanged by conditioning further on either value of $I$.
In particular, the colour law given $I=1$ is the colour law given $I=0$ and $W=1$.

\begin{lemma}\label{lem:rc-colours}
For any two vertices $u$ and $w$, we have $\Cov(X_u,X_w)\ge0$.
\end{lemma}

\begin{proof}
We induct on the number of edges.
If there is no non-loop edge at $o$, all conditional expectations $\E[X_u\mid A]$ are constant.
Given $A$, each pair of colours is either identical or independent, which proves the claim in this case.

Otherwise reveal a non-loop edge at $o$.
Given either outcome, the covariance is nonnegative by induction.
Moreover, for any vertex $u$, the conditional expectation of $X_u$ can only increase when the revealed indicator changes from zero to one.
Indeed, this amounts to conditioning the colour at the other endpoint to be red in the deletion, where the induction hypothesis applies.
The law of total covariance now proves the claim.
\end{proof}

We next bound the covariance of a function of the edges with an affine function of the colours.
The coefficients in this affine function may have either sign.
The proof uses an auxiliary sum $Z$ of the colours.
Taking $Z$ to be the number of red vertices gives the covariance bound we need.
Taking $Z$ to be a single colour gives a comparison of two conditional variances within the induction.

\begin{lemma}\label{lem:rc-third}
Let $Z\defeq\sum_{u\in V}z_u X_u$, where $z_u\ge c\ge0$ for every $u$.
For every centred affine function $Y$ of $X$ and every $f\colon 2^E\to\RR$,
\begin{align}
 -\Cov(Y^2,Z)\ge c\bigl(2\E[Yf]-\mathcal D(f)\bigr). \label{eq:rc-third}
\end{align}
\end{lemma}

\begin{proof}
We induct on the number of edges.
Suppose first that there is no non-loop edge at $o$.
Then $\E[Y\mid A]=0$ and $\E[Z\mid A]$ is constant.
For a component $C$ that avoids $o$, let $y_C$ and $z_C$ be the sums of the coefficients of $Y$ and $Z$ on $C$.
Independence of the component colours gives
\begin{align*}
 \Cov(Y^2,Z\mid A)
 =a(1-a)(1-2a)\sum_{C:\,o\notin C}y_C^2 z_C\le0.
\end{align*}
Indeed, only the terms with all three factors from the same component survive after centring.
Here we use $q\le2$ to get $a\ge1/2$.
Since $\E[Yf]=0$, this proves \eqref{eq:rc-third}.

Otherwise let $e=ow$ be a non-loop edge at $o$ and use $I,W$ as in \eqref{eq:rc-colour}.
Let $s\defeq\Pr[I=1]$ and $\eta\defeq\E_0[W]$.
Both lie strictly between zero and one, since the empty edge set has positive probability and $a<1$.
Let
\begin{align*}
 R\defeq I-pW
 \quad\text{and}\quad
 d\defeq\E[R^2]=s(1-p).
\end{align*}
By \eqref{eq:rc-colour}, $R$ has conditional expectation zero given $(X,A_{-e})$.
To apply the induction hypothesis, we need an affine function centred in both conditional laws.
Let
\begin{align*}
 J\defeq\frac{\E_1[Y]}{1-p}
 \quad\text{and}\quad
 Y'\defeq Y-JR.
\end{align*}
Then $\E_1[Y']=0$ by construction, so $\E_0[Y']=0$ as well.
Thus $Y'$ is a centred affine function of the colours in each conditional law.

We claim that
\begin{align}
 -\Cov(Y^2,Z)\ge -\E[\Cov((Y')^2,Z\mid I)]+cJ^2d. \label{eq:rc-drop}
\end{align}
Let $\Delta\defeq\E_1[Z]-\E_0[Z]$.
Conditioning on $I=1$ has the same effect on the colours as conditioning on $W=1$ in the deletion.
By \Cref{lem:rc-colours}, every term in $Z$ contributes a nonnegative amount to $\Delta$, and the term at $w$ contributes $z_w(1-\eta)$.
Hence $\Delta\ge c(1-\eta)$.

To compare the two conditional variances of $Y'$, let $V_j\defeq\Var(Y\mid W=j)$ for $j\in\{0,1\}$.
We have $V_0\ge V_1$.
To see this, let $U\defeq Y-\E[Y\mid W]$.
Since $W$ is binary, $U$ is affine in $X$.
The conditional colour laws given $W$ are unchanged on deleting $e$, so $\E_0[U]=0$.
Applying the induction hypothesis in $G\setminus e$ with $U$ in place of $Y$, $Z=W$, and $c=0$ gives
\begin{align*}
 0\ge\Cov_0(U^2,W)=\eta(1-\eta)(V_1-V_0).
\end{align*}
When $I=1$ we have $W=1$ and $\E_1[(Y')^2]=V_1$.
When $I=0$, the conditional expectation of $Y'$ given $W=1$ is $\E_1[Y]+pJ=J$.
Since $\E_0[Y']=0$, the conditional expectation given $W=0$ is $-\eta J/(1-\eta)$.
Conditioning on $W$ now gives
\begin{align*}
 \E_0[(Y')^2]-\E_1[(Y')^2]
 &=(1-\eta)(V_0-V_1)+\frac{\eta}{1-\eta}J^2\\
 &\ge\frac{\eta}{1-\eta}J^2.
\end{align*}

Expanding $(Y')^2$ gives
\begin{align*}
 \Cov((Y')^2,Z)-\Cov(Y^2,Z)
 &=J^2\Cov(R^2,Z)\\
 &=J^2d(1-s)\Delta.
\end{align*}
The cross term vanishes since $\E[R\mid X]=0$.
For the second equality, $\E[R^2\mid X]=p(1-p)W$, and conditioning on $W=1$ gives expectation $\E_1[Z]$.
By the law of total covariance,
\begin{align*}
 &\E[\Cov((Y')^2,Z\mid I)]-\Cov(Y^2,Z)\\
 &\quad=J^2d(1-s)\Delta
       +s(1-s)\Delta\bigl(\E_0[(Y')^2]-\E_1[(Y')^2]\bigr)\\
 &\quad\ge cJ^2s(1-s)\bigl((1-p)(1-\eta)+\eta\bigr)\\
 &\quad=cJ^2d.
\end{align*}
The last equality uses $s=p\E[W]=p(s+(1-s)\eta)$.
This proves \eqref{eq:rc-drop}.

In either conditional law the coefficients of $Z$ are still at least $c$, since contraction adds the coefficients at the two endpoints.
The conditional Dirichlet forms summed over the remaining edges have expectation $\mathcal D(f)-\mathcal D_e(f)$, since conditioning on all edges except any one of them already fixes $I$.
Applying induction to \eqref{eq:rc-drop} yields
\begin{align*}
 -\Cov(Y^2,Z)
 &\ge c\bigl(2\E[Y'f]-\mathcal D(f)+\mathcal D_e(f)+J^2d\bigr).
\end{align*}
Finally, $\E[R\mid A_{-e}]=0$, so
\begin{align*}
 2J\E[Rf]
 &=2J\E[R(f-\E[f\mid A_{-e}])]\\
 &\le J^2d+\mathcal D_e(f).
\end{align*}
Substituting $Y=Y'+JR$ proves \eqref{eq:rc-third}.
\end{proof}

\subsection{The spectral gap}

We first apply \Cref{lem:rc-third} to a single colour, then pass from this colour to the indicator of an edge.
Revealing the edges one at a time will give the Poincar\'e inequality.

\begin{lemma}\label{lem:rc-gap}
For every $f\colon 2^E\to\RR$,
\begin{align*}
 \Var(f)\le m(n+1)\mathcal D(f).
\end{align*}
\end{lemma}

\begin{proof}
We induct on $m$, starting with the point mass when $m=0$.
For $m>0$, fix $e=ow$, possibly a loop, and root at $o$.
Let $W\defeq X_w$, $I\defeq I_e$, and $R\defeq I-pW$.
Take $Z\defeq\sum_{u\in V}X_u$ and $Y\defeq W-\E[W]$.
Since $0\le Z\le n$, we have $-\Cov(Y^2,Z)\le n\Var(W)$.
By \Cref{lem:rc-third} with $c=1$, replacing $Y$ by $tY$ for arbitrary real $t$ gives
\begin{align*}
 2t\Cov(W,f)\le t^2n\Var(W)+\mathcal D(f).
\end{align*}
Thus $\Cov(W,f)^2\le n\Var(W)\mathcal D(f)$.
Also $\E[R\mid X,A_{-e}]=0$, so $R$ is uncorrelated with $W$ and
\begin{align*}
 \Cov(R,f)^2
 &=\E[R(f-\E[f\mid A_{-e}])]^2\\
 &\le\Var(R)\mathcal D_e(f).
\end{align*}
Using $I=pW+R$ and the Cauchy-Schwarz inequality, we obtain
\begin{align*}
 \Cov(I,f)^2
 &\le \bigl(p^2\Var(W)+\Var(R)\bigr)
      \bigl(n\mathcal D(f)+\mathcal D_e(f)\bigr)\\
 &\le \Var(I)(n+1)\mathcal D(f).
\end{align*}

Since $I$ is binary, the variance of $\E[f\mid I]$ is $\Cov(I,f)^2/\Var(I)$.
The two minors have at most $n$ vertices, and their Dirichlet forms have expectation $\mathcal D(f)-\mathcal D_e(f)$.
Hence
\begin{align*}
 \Var(f)
 &=\E[\Var(f\mid I)]+\frac{\Cov(I,f)^2}{\Var(I)}\\
 &\le (m-1)(n+1)\bigl(\mathcal D(f)-\mathcal D_e(f)\bigr)
       +(n+1)\mathcal D(f)\\
 &\le m(n+1)\mathcal D(f). \qedhere
\end{align*}
\end{proof}

\subsection{Estimating the partition function}

Order the edges as $e_1,\ldots,e_m$ and let $G_i$ have vertex set $V$ and the first $i$ edges.
Let $\pi_i$ be its random-cluster law.
For $A\subseteq E(G_{i-1})$, let $g_i(A)$ be $1$ if the endpoints of $e_i$ are connected by $A$, and $(1+v/q)/(1+v)$ otherwise.
Adding $e_i$ reduces the number of components by one exactly in the latter case.
Summing first over the state of $e_i$ gives
\begin{align}
 \rho_i\defeq\frac{Z_{G_i}(q,v)}{(1+v)Z_{G_{i-1}}(q,v)}
 =\E_{\pi_{i-1}}[g_i]\in[1/2,1]. \label{eq:rc-ratio}
\end{align}

\begin{algorithm}
\caption{Estimating the random-cluster partition function}\label{alg:rc}
\begin{algorithmic}[1]
\Require $G=(V,E)$, $1<q\le2$, $v>0$, and $0<\eps<1$.
\If{$m=0$}
 \State \Return $q^n$
\EndIf
\State $L\gets m\lceil\log_2(1+v)\rceil+\lceil\log_2(32m/\eps)\rceil$
\State $t\gets m^2(n+1)L$, \quad $b\gets\lceil\log_2(64m^2t/\eps)\rceil$
\State $N\gets\lceil 256m^3/\eps^2\rceil$
\For{$i=1,\ldots,m$}
 \For{$j=1,\ldots,N$}
  \State Start at $A_j\gets\varnothing$ in $G_{i-1}$.
  \If{$i>1$}
   \State Run $t$ heat-bath steps on $A_j$ using $b$ fresh bits per step.
  \EndIf
 \EndFor
 \State $\widehat\rho_i\gets N^{-1}\sum_{j=1}^N g_i(A_j)$
\EndFor
\State \Return $q^n(1+v)^m\prod_{i=1}^m\widehat\rho_i$
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of \Cref{thm:rc}]
We analyse the independent samples in \Cref{alg:rc}.
On a prefix with at least one edge, the transition operator is an average of conditional expectation operators, hence self-adjoint and positive semidefinite in $L^2(\pi_{i-1})$.
By \Cref{lem:rc-gap} its spectral gap is at least $1/(m^2(n+1))$.
The initial density relative to $\pi_{i-1}$ has $L^2$ norm $\pi_{i-1}(\varnothing)^{-1/2}\le (1+v)^{m/2}$, since $k(A)\le n$.
The density minus one has expectation zero, so each exact step contracts its $L^2$ norm by a factor at most $1-1/(m^2(n+1))$.
It follows that the total variation distance after $t$ exact steps is at most
\begin{align*}
 (1+v)^{m/2}\exp\bigl(-t/(m^2(n+1))\bigr)\le \eps/(32m).
\end{align*}
Here we bounded total variation by the $L^2$ distance of the density from one.

Each step chooses among at most $2m$ pairs consisting of an edge and its new state.
Round each cumulative probability down to a multiple of $2^{-b}$ and use $b$ random bits to draw from the resulting distribution.
Rounding changes the one-step distribution in total variation by at most $2m\,2^{-b}$.
By coupling until the first disagreement, the additional error is at most $2mt\,2^{-b}\le\eps/(32m)$.
Thus every sample has total variation error at most $\eps/(16m)$, including the exact sample when $i=1$.

As $0\le g_i\le1$, the bias in $\widehat\rho_i$ is at most $\eps/(16m)$.
The samples are independent, so $\Var(\widehat\rho_i)\le1/(4N)$.
By Chebyshev's inequality,
\begin{align*}
 \Pr\bigl[|\widehat\rho_i-\rho_i|>\eps/(8m)\bigr]
 \le \frac{64m^2}{N\eps^2}\le\frac1{4m}.
\end{align*}
With probability at least $3/4$, all estimates have relative error at most $\eps/(4m)$ by \eqref{eq:rc-ratio}.
On this event the product has relative error at most $\eps$, since $(1-\eps/(4m))^m\ge1-\eps$ and $(1+\eps/(4m))^m\le e^{\eps/4}\le1+\eps$.
By \eqref{eq:rc-ratio} and $Z_{G_0}(q,v)=q^n$, the exact product satisfies
\begin{align*}
 q^n(1+v)^m\prod_{i=1}^m\rho_i=Z_G(q,v).
\end{align*}

All rounded logarithms can be computed by comparing rationals with powers of two.
The number of steps and the bit lengths of the transition probabilities and the output are polynomial in the input length and $\eps^{-1}$.
Each connectivity test takes polynomial time, which finishes the proof.
\end{proof}

\section{Exact points and the exterior of the square}\label{sec:outside}

The real points of polynomial-time exact evaluation in the classification of Jaeger, Vertigan, and Welsh~\cite{JVW90} are $H_1$, $(1,1)$, $(-1,-1)$, $(-1,0)$, and $(0,-1)$.
On $H_1$ we have $T_G(x,y)=(x-1)^{r(E)}y^m$.
At $(-1,0)$ the value is $(-1)^{r(E)}$ if $G$ is bipartite and zero otherwise.
At $(0,-1)$ it is $(-1)^{m-r(E)}$ if every vertex has even degree and zero otherwise.
These last two formulas count proper two-colourings and nowhere-zero two-flows, respectively, up to normalisation.

\paragraph{The three parts of $H_2$ with a negative coordinate.}
For $y<-1$, Goldberg and Jerrum~\cite[Lemma~7]{GJ08} proved that approximating the Tutte polynomial is equivalent under approximation-preserving reductions to counting perfect matchings in general graphs.
The latter admits an FPRAS by Liu and Meng~\cite[Theorem~1.1]{LM26}.
The sign here is $(-1)^{m-r(E)}$, as also follows from \eqref{eq:flow-sum} below.
In the other orientation, $x<-1$ and $0<y<1$, the antiferromagnetic Ising partition function is positive but hard to approximate~\cite{GJ08,GG17}.
Finally, for $-1<x,y<0$ the sign and every fixed-factor approximation to the absolute value are $\#\mathrm P$-hard on general graphs~\cite{GJ14,GG17}.
Indeed, the Ising interaction in \eqref{eq:rc-tutte} is $y\in(-1,0)$, so even an approximation to the argument within $\pi/3$ is hard.
For a nonzero real value the exact sign gives this argument.

\paragraph{Other points with a coordinate below $-1$.}
By Goldberg and Jerrum~\cite[Corollaries~4 and~5 and Lemma~6]{GJ08}, for $\min\{x,y\}<-1$ there is no FPRAS unless $\mathrm{RP}=\mathrm{NP}$, apart from $H_1$, the branch of $H_2$ with $y<-1$, and $x<-1$, $y=1$.
\Cref{thm:forest} settles the last half-line.
Several parts of this region admit stronger conclusions.
\begin{itemize}
\item If $x,y<0$ and $\min\{x,y\}\le-1$, except at $(-1,-1)$, or if $xy<0$ and $|x|,|y|>1$, both sign and fixed-factor approximation of the absolute value are $\#\mathrm P$-hard even on planar graphs~\cite[Theorem~60(1)--(2)]{GGH22}.
\item If $\min\{x,y\}<-1$, $0<\max\{x,y\}<1$, $q<2$ and $q\ne1$, the same planar hardness follows from \Cref{lem:planar-escape} with the one-edge network.
\item For $x<-1$, $0\le y<1$, and nonintegral $q$, the sign is $\#\mathrm P$-hard~\cite[Theorem~1]{GJ14}.
For integral $q$ the spin expansion of $Z_G$ sums $y$ raised to the number of monochromatic edges over all $q$-colourings.
Thus for $y>0$ the sign of $T_G$ is $(-1)^{r(E)}$.
For $y=0$ nonvanishing is the NP-complete $q$-colourability problem, since then $q\ge3$.
\end{itemize}

\paragraph{A colouring gadget.}
For nonintegral $q>1$ in the last case, both the sign and approximation of the absolute value within any fixed factor $K>1$ are $\#\mathrm P$-hard on general graphs.
We give the details because we also use this observation for flows.
For a network with two terminals, let $D$ and $C$ be the sums over edge sets separating and connecting the terminals, respectively, with one factor $q$ for each component disjoint from them.
The network contributes $D$ for distinct terminal colours and $D+C$ for equal colours.
If $D\ne0$, it therefore simulates an edge of weight $C/D$ and contributes a scalar factor $D$.
These identities hold for every $q$ by polynomial continuation from integer colour counts.

Two edges in series give weight $q/(x^2-1)>0$.
For the other weight let $k>2(q-1)$ be an integer and remove the edge between the terminals of $K_{k+2}$.
At edge weight $-1$, proper colouring gives
\begin{equation*}
 \frac{D+C}{D}
 =\frac{(q-1)(q-2)\cdots(q-k)}{(q-2)(q-3)\cdots(q-k-1)}
 =\frac{q-1}{q-1-k}\in(-1,0).
\end{equation*}
The denominator is nonzero by nonintegrality.
Replacing each remaining edge by $j$ parallel edges of weight $y-1$ gives weight $y^j-1$, which tends to $-1$.
Thus a fixed $j$ suffices to simulate a weight $C/D\in(-2,-1)$ with nonzero scalar.
The two-weight hardness theorem~\cite[Corollary~57]{GGH22} now applies.
The clique gadget need not be planar.

\subsection{The flow side}

The case $y<-1$, $0\le x<1$ illustrates why sign and approximation must be distinguished.
Let $d\defeq m-r(E)$ and let
\begin{equation*}
 \Phi_G(q)\defeq (-1)^m q^{-n}Z_G(q,-q)=(-1)^dT_G(0,1-q)
\end{equation*}
be the flow polynomial.
At positive integers $q$ this counts nowhere-zero flows over a group of order $q$.
For $q>0$ we have
\begin{equation}\label{eq:flow-sum}
 (-1)^d(1-x)^d T_G\left(x,1-\frac q{1-x}\right)
    =\sum_{A\subseteq E}x^{m-|A|}\Phi_{(V,A)}(q).
\end{equation}
Indeed, expand each flow polynomial and sum first over supersets $A$ of the selected set $B$.
The sum of $(-1)^{|A|}x^{m-|A|}$ is $(-1)^m(1-x)^{m-|B|}$, giving \eqref{eq:flow-sum} by \eqref{eq:rc-tutte}.

For integral $q$ and $x>0$, the empty subgraph already gives a positive contribution.
At $x=0$, nonvanishing is NP-complete for $q=3,4$ and is equivalent to the absence of bridges for $q\ge6$~\cite[Theorem~1]{GJ14}.
For $q=5$ the corresponding assertion for bridgeless graphs is Tutte's five-flow conjecture.

For nonintegral $2<q<4$, Goldberg and Jerrum~\cite[Lemma~23 and Corollaries~34--35]{GJ14} proved $\#\mathrm P$-hardness of computing the sign.
The following criterion explains the role of negative flow polynomials at larger values of $q$.

\begin{proposition}\label{prop:flow}
Fix a nonintegral rational $q>2$.
If every graph has $\Phi_G(q)\ge0$, then for each fixed rational $0\le x<1$ the sign on $H_q$ is computable in polynomial time.
If some graph has $\Phi_G(q)<0$, then determining the sign and approximating the absolute value within any fixed factor $K>1$ are both $\#\mathrm P$-hard for every such $x$.
\end{proposition}
\begin{proof}
In the first case use \eqref{eq:flow-sum}.
At $x=0$, a bridge forces zero.
Otherwise $\Phi_G$ is a monic integer polynomial, since only $E$ attains the maximum nullity in its subset expansion.
It cannot vanish at a nonintegral rational.

In the second case take a witness $G$ with fewest edges.
It has no bridge and no loop, since a loop has factor $q-1$.
For any edge $e$, deletion and contraction give
$\Phi_G=\Phi_{G/e}-\Phi_{G-e}$, so $\Phi_{G-e}(q)>0$.
Let $z\defeq\Phi_G(q)/\Phi_{G-e}(q)<0$.
Give each edge weight $-q$ and take the ends of $e$ as the terminals of $G-e$.
In terms of the sums $D,C$ defined above,
\begin{align*}
 Z_{G-e}&=q(qD+C),&
 Z_G&=q(1-q)C.
\end{align*}
The two graphs have the same number of vertices and their edge counts differ by one.
Consequently $z=-Z_G/Z_{G-e}=(q-1)C/(qD+C)$.
In particular, $qD+C\ne0$ and $D\ne0$, since $D=0$ would give $z=q-1>0$.
Solving for the weight implemented by $G-e$ gives
\begin{align*}
 w\defeq\frac CD=\frac{qz}{q-1-z}\in(-q,0),
\end{align*}
where the lower bound follows from $w+q=q(q-1)/(q-1-z)>0$.

For $x>0$ a path of length $j$ implements weight $q/(x^j-1)$, arbitrarily close to $-q$.
By continuity, substituting sufficiently long paths in $G-e$ still implements a weight in $(-q,0)$ with nonzero normaliser.
The implemented first coordinate is negative.
If the second is negative too, both hardness results follow from~\cite[Theorem~60(1) and (3)]{GGH22}, since $q>2$ is nonintegral.
Otherwise the first coordinate is less than $-1$ and the colouring gadget applies.
The network has fixed size, and the factors from substitution and \eqref{eq:rc-tutte} have known signs and magnitudes.
This proves both assertions.
\end{proof}

The proof combines the negative flow polynomial argument of~\cite{GJ14,Flow26} with the two-weight theorem and the converse from \eqref{eq:flow-sum}.
For $2<q<3$ take $K_4$, and for $3<q<4$ take the Petersen graph~\cite[Lemma~23]{GJ14}.
Their flow polynomials are $(q-1)(q-2)(q-3)$ and $(q-1)(q-2)(q-3)(q-4)(q^2-5q+10)$, respectively.
Above four, the computer-assisted proof in~\cite{Flow26} gives a negative value at $q=6.01$ and an interval of negative values for the generalised Petersen graph $G(16,6)$ containing $[4.026,4.233]$.
The criterion does not decide the existence of a negative witness for every nonintegral $q>4$.

\section{The forest line}\label{sec:forest}

At $y=1$ we lose the random-cluster normalisation.
We can still implement a comparison of two positive numbers.
The reason is that paths of even length give positive forest weights, whereas paths of odd length give a sequence of negative weights tending geometrically to zero.

\begin{theorem}\label{thm:forest}
For every fixed rational $x<-1$, determining the sign of $T_G(x,1)$ is $\#\mathrm P$-hard even on simple planar graphs.
The same is true of approximating $|T_G(x,1)|$ within any fixed factor $K>1$.
Both conclusions hold for $T_G(1,x)$ on planar multigraphs.
The reductions allow arbitrary answers at zeros.
\end{theorem}

Let $F_G(\boldsymbol w)\defeq\sum_{A\text{ acyclic}}\prod_{e\in A}w_e$, and use $F_G(w)$ for a common weight.
Since a forest $A$ has rank $|A|$, for $x\ne1$ we have
\begin{equation}\label{eq:forest}
 T_G(x,1)=(x-1)^{r(E)} F_G\bigl(1/(x-1)\bigr).
\end{equation}
Fix $x<-1$, and let $w\defeq1/(x-1)$ and $b\defeq1/(x^2-1)>0$.

\begin{lemma}\label{lem:forest-paths}
At weight $w$, a path of length two implements weight $b$.
For rational $u\ge1$ and $0<\eta<1$, a bundle of internally disjoint odd paths of lengths at least three implements a weight $-u'$ with $u-\eta<u'\le u$.
The bundle has $O(u+1+\log^2(1/\eta))$ edges.
All factors multiplying the forest polynomial are positive and computable in polynomial time in the input and output sizes.
\end{lemma}

\begin{proof}
A path of length $k$ contributes $w^k$ when it joins its terminals and
$D_k\defeq(1+w)^k-w^k>0$ otherwise, since $1+w>|w|$.
An outside forest can be extended by the whole path precisely when it can be extended by the replaced edge.
Factoring out $D_k$ therefore leaves weight $w^k/D_k=1/(x^k-1)$.
For parallel paths these weights add, since two full paths form a cycle.

The choice $k=2$ gives $b$.
For $k=2j+1$ write the weight as $-d_j$, where $d_j\defeq1/(|x|^{2j+1}+1)$.
Starting with remainder $u$, for $j=1,2,\ldots$ take as many copies of $d_j$ as possible without making the remainder negative.
Stop at the first $j$ with $d_j\le\eta$.
The remainder is then less than $\eta$.
The first step takes at most $u/d_1$ copies, and every later step takes fewer than $d_{j-1}/d_j< x^2$.
There are $O(1+\log(1/\eta))$ steps, and multiplying all the denominators uses a quadratic number of bits in the number of steps.
\end{proof}

\begin{proof}[Proof of \Cref{thm:forest}]
We recover $F_H(b)$ exactly on a plane graph $H$.
This is $\#\mathrm P$-hard by \eqref{eq:forest} and Vertigan's classification~\cite{Ver05} at $(x^2,1)$.
Discard loops and insert the remaining $m$ edges one at a time.
Let $J$ be the current graph including the new edge $e=uv$, and let
\begin{equation*}
 \theta\defeq\frac{F_{J-e}(b)}{F_{J/e}(b)}.
\end{equation*}
The denominator counts precisely the forests of $J-e$ separating $u$ and $v$.
From any other forest remove the first edge on its unique path from $u$ to $v$.
Recording the removed edge makes this map injective, and the old weight is $b$ times the new one.
Thus $1\le\theta\le1+mb$.

Give $e$ weight $-u'$ and all other edges weight $b$.
Separating the forests according to membership of $e$ gives the value
\begin{equation*}
 F_{J-e}(b)-u'F_{J/e}(b)=F_{J/e}(b)(\theta-u').
\end{equation*}
By \Cref{lem:forest-paths} and \eqref{eq:forest}, a query on a simple plane graph gives the sign or an estimate of the magnitude of this expression after removing known factors.
All internal vertices are fresh, even when several edges have the same endpoints.

We shrink a bracket $[\ell,h]$ for $\theta$ of width $L\defeq h-\ell>0$.
For a sign query, use $u=(\ell+h)/2$ with $\eta=\min\{L/4,1/2\}$.
Keep the closed subinterval cut off by $u'$ on the indicated side.
It contains $\theta$ even if $\theta=u'$, and has width at most $3L/4$.

For a magnitude query, choose three distinct implemented thresholds in each of
\begin{equation*}
 [\ell+L/16,\ell+3L/16]
 \quad\text{and}\quad
 [h-3L/16,h-L/16].
\end{equation*}
For example, subdivide each interval into thirds and approximate each right endpoint from below with error less than $\min\{L/48,1/2\}$.
Use a disjoint union of $j$ copies of each query graph, for a fixed integer $j$ with $K^2<3^j$.
Divide out the absolute values of the known factors raised to the power $j$, and compare the two medians.
If $\theta$ is in either outer quarter, its distance to every threshold on that side is at most $3L/16$, and on the opposite side at least $9L/16$.
Thus the smaller median identifies that side, even if one query at zero is arbitrary.
Retain the three quarters adjacent to the smaller median, breaking ties arbitrarily.
If $\theta$ lies in the middle half, either choice retains it.

Write $b=p/d$ in lowest terms.
The integer $B\defeq d^mF_{J-e}(b)$ is known from the preceding insertion, starting at $d^m$, and $B\le(p+d)^m$.
Once $L<1/(3(p+d)^m)$, we have
\begin{equation*}
 \left|\frac{B}{\ell}-d^mF_{J/e}(b)\right|
 =\frac{B(\theta-\ell)}{\ell\theta}<\frac13 .
\end{equation*}
Rounding recovers the integer $d^mF_{J/e}(b)$, and adding $b$ times this integer to $B$ gives $d^mF_J(b)$.
Each insertion needs $O(m+\log(m+1))$ queries of polynomial size.
Bracket endpoints also have polynomial bit length, since the implemented numbers are sums of the same $O(m+\log(m+1))$ rational path weights.
Finally, taking plane duals gives the transposed result.
\end{proof}

\section{Planar hardness by series and parallel composition}\label{sec:hardness}

We give reductions that preserve planarity and apply separately to the sign and the absolute value.
For a nonzero value $T$, the two tasks are to determine its sign and, for a fixed $K>1$, to find a rational number in $[|T|/K,K|T|]$.
We allow an arbitrary answer when $T=0$ in either task.

\begin{theorem}\label{thm:planar-hardness}
Fix a rational point $(x,y)$ satisfying one of the following conditions, possibly after interchanging $x$ and $y$.
\begin{enumerate}[label=(\alph*)]
\item\label{item:hard-high} $(x,y)\in(-1,1)^2$, $q>32/27$, and $q\ne2$.
\item\label{item:hard-boundary} $x=-1$ and $0<y<1/2$.
\item\label{item:hard-exterior} $(x,y)\in(-1,1)^2$, $0<q\le32/27$, $q\ne1$, and $x<-R$.
If $q<1$, assume also that $2x+y\ne-1$.
\item\label{item:hard-line} $(x,y)=(-s,2s-1)$ with $1/\sqrt{2}<s<s_0$.
\end{enumerate}
On planar graphs, both determining the sign of $T_G(x,y)$ and approximating $|T_G(x,y)|$ within any fixed factor $K>1$ are $\#\mathrm P$-hard.
\end{theorem}

Part~\ref{item:hard-high} is due to Galanis, Goldberg, and Herrera-Poyatos~\cite[Theorem~60(3)]{GGH22}.
Their Theorem~60(4)--(5) also gives part~\ref{item:hard-exterior} when $2x+y<-1$ or $x+2y<-1$.
Goldberg and Jerrum~\cite[Corollaries~33 and~36]{GJ14} proved hardness of the sign problem on general graphs at $(-1,y)$ and $(y,-1)$ for $0<y<11/27$.
We prove the remaining parts in order.
Plane duality gives the transposed statements since $T_{G^*}(x,y)=T_G(y,x)$ and a plane embedding can be found in polynomial time.

\subsection{Two effective weights}

In the rest of this section, $0<q<2$ and $q\ne1$.
We use the random-cluster partition function with edge weights $v_e$, replacing $v^{|A|}$ by $\prod_{e\in A}v_e$ in $Z_G(q,v)$.
A two-terminal network with all edges of weight $y-1$ \emph{implements} a weight $v\ne0$ if substituting it for an edge of weight $v$ multiplies the partition function by a fixed nonzero scalar.
We record the point $(1+q/v,1+v)$ on $H_q$.

Let $v_1,v_2$ be the weights of two edges.
Their parallel composition has effective weight $(1+v_1)(1+v_2)-1$ and scalar $1$.
Their series composition has effective weight $v_1v_2/(q+v_1+v_2)$ and scalar $q+v_1+v_2$.
Indeed, in parallel the nonempty subsets connect the terminals and have total weight $v_1+v_2+v_1v_2$.
In series both edges are required to connect the terminals, and the three other choices have total weight $q+v_1+v_2$ since the empty choice isolates the middle vertex.
Thus parallel composition multiplies the second coordinates, and series composition multiplies the first coordinates.
In either case we can use the operation provided the product differs from $1$.
In particular, for series composition,
\begin{align*}
  (1+q/v_1)(1+q/v_2)-1
  = \frac{q(q+v_1+v_2)}{v_1v_2}.
\end{align*}

\begin{lemma}\label{lem:planar-escape}
Suppose that $0<q<2$, $q\ne1$, and $\min\{|x|,|y|\}<1$.
If a series-parallel network implements a point with a coordinate less than $-1$, then both hardness conclusions of \Cref{thm:planar-hardness} hold at $(x,y)$.
\end{lemma}

\begin{proof}
Galanis, Goldberg, and Herrera-Poyatos~\cite[Corollary~57]{GGH22} prove both hardness results for the planar random-cluster partition function with two allowed weights $\gamma_1$ and $\gamma_2$ satisfying
\begin{align*}
  \gamma_1 &\in
  \begin{cases}
    (-1,0) & \text{if }0<q<1,\\
    (-2,-1) & \text{if }1<q<2,
  \end{cases}
  &\gamma_2 &\in (-\infty,-2)\cup(0,\infty).
\end{align*}
If $|x|<1$, a path of length $k$ gives the weight $q/(x^k-1)$, which tends to $-q$.
Thus a sufficiently long path supplies $\gamma_1$.
If only $|y|<1$, then $k$ parallel edges have first coordinate $1+q/(y^k-1)$, which tends to $1-q\in(-1,1)$.
We can therefore use a path of such bundles.

A second coordinate less than $-1$ supplies a weight less than $-2$.
If the first coordinate is less than $-1$, two copies in series give a first coordinate greater than $1$, hence a positive weight.
This supplies $\gamma_2$ in either case.
The networks have constant size since $(x,y)$ is fixed.
Both admit planar embeddings with their terminals on the outer face, so substituting them for edges preserves planarity.
The product of their scalars and the factor in \eqref{eq:rc-tutte} are nonzero rationals computable in polynomial time.
Their signs and absolute values transfer the two conclusions to $T_G(x,y)$.
\end{proof}

For the rest of this section let $c\defeq 1-q/2$.
If either coordinate lies in $(c,1)$, the other is less than $-1$.
A point with a coordinate equal to $-1$ offers another useful operation.
Multiplying a coordinate by $-1$ changes the opposite coordinate $z$ to
\begin{align}\label{eq:hard-flip}
  f(z) \defeq 1+\frac{q}{-2-q/(z-1)}
  = \frac{cz+1-2c}{z-c},
\end{align}
provided $z\ne c$.
We use this operation on the boundary and on the exceptional line.
The same observation rules out singularities in both arguments.
For a prime $p$, let $\nu_p$ be the $p$-adic valuation.
If $\nu_p(z)<\nu_p(c)<0$, then $cz$ and $z$ have uniquely smallest valuation in the numerator and denominator in \eqref{eq:hard-flip}, respectively.
In particular $z\ne c$ and
\begin{align}\label{eq:flip-valuation}
  \nu_p(f(z))=\nu_p(c).
\end{align}

\subsection{The boundary}

\begin{proof}[Proof of \Cref{thm:planar-hardness}\ref{item:hard-boundary}]
At $(-1,c)$ we have $0<c<1/2$ and $1<q<2$.
Starting with the second coordinate $z_0\defeq c$, put two copies in parallel and then add an original edge in series.
By \eqref{eq:hard-flip} this gives the recurrence
\begin{align*}
 z_{j+1}\defeq f(z_j^2)=\frac{cz_j^2+1-2c}{z_j^2-c}.
\end{align*}
No iterate satisfies $z_j^2=1$ or $z_j^2=c$.
Indeed, take a prime $p$ dividing the denominator of $c$ in lowest terms.
By induction, $\nu_p(z_j)=\nu_p(c)<0$ for every $j$, since $\nu_p(z_j^2)=2\nu_p(c)<\nu_p(c)$ and \eqref{eq:flip-valuation} applies.
Thus both compositions are valid.

The first iterate is $z_1=1+c-1/c<-1/2$.
While $z_j^2<c$ and $z_j<-1/2$, the sequence decreases by at least a fixed positive amount.
Indeed, writing $z=z_j$, we have
\begin{align*}
 (c-z^2)\bigl(z-f(z^2)\bigr)
 &= -z^3+cz^2+cz+1-2c\\
 &= -z(z-1)(z+1/2)+(1/2-c)(z+2)(1-z)\\
 &\ge 1/2-c ,
\end{align*}
since $-1<z<-1/2$.
As $0<c-z^2<1$, we eventually reach $z_j<-\sqrt c$.
Either $z_j<-1$, or two copies in parallel give $z_j^2\in(c,1)$.
Both cases yield the result by \Cref{lem:planar-escape}.
\end{proof}

\subsection{Outside the diamond interval}

\begin{proof}[Proof of \Cref{thm:planar-hardness}\ref{item:hard-exterior}]
We alternate series and parallel composition of two copies of the current network.
Each series step followed by a parallel step gives the diamond operation of Jackson and Sokal~\cite[Section~8]{JS09}.
Following one step at a time lets us handle equality at the boundary.

Let $t_0\defeq -x$, so $t_0>R$.
If the current coordinate is $-t_j$ with $t_j<1$, square it and read the opposite coordinate $-t_{j+1}$.
For $h(t)\defeq(1+t)(1-t^2)$, this gives
\begin{align*}
 t_{j+1}&\defeq \frac{q}{1-t_j^2}-1,\\
 t_{j+1}-t_j&=\frac{q-h(t_j)}{1-t_j^2}.
\end{align*}
Since $h(R)=q$ and $h$ decreases on $[1/3,1]$, every increment is at least $q-h(t_0)>0$.
Let $j$ be the first index with $t_j\ge1$.
If $t_j>1$, apply \Cref{lem:planar-escape}.
If $t_j=1$ and $q>1$, the network implements $(-1,c)$ or $(c,-1)$ with $0<c<1/2$, so part~\ref{item:hard-boundary} applies by substitution.

It remains to consider $t_j=1$ and $q<1$.
Let $s\defeq t_{j-1}$.
The recurrence gives $s=\sqrt c>1/\sqrt2$ and $q=2(1-s^2)$.
If $j=1$, then $x=-s$ and $y=2s-1$, contrary to the hypothesis.
Otherwise the recurrence gives $t_{j-2}^2=2s-1$, whence
\begin{align*}
  t_{j-2}^2-c^2 = 2s-1-s^4
  = (1-s)(s^3+s^2+s-1)>0 .
\end{align*}
The coordinates $-t_{j-2}$ and $-t_j=-1$ are both first coordinates or both second coordinates.
Multiplying them gives $t_{j-2}\in(c,1)$, so \Cref{lem:planar-escape} applies again.
\end{proof}

\subsection{The exceptional line}

\begin{proof}[Proof of \Cref{thm:planar-hardness}\ref{item:hard-line}]
At $(-s,2s-1)$ we have $q=2(1-s^2)<1$ and $c=s^2$.
Two edges in series give $(c,-1)$.
The preceding proof stops here because squaring $-1$ gives $1$.
Instead we use this pair of edges to change the sign of a second coordinate.

Start with a path of length four, with first coordinate $z_0\defeq s^4$.
Given a first coordinate $z<c$, put the corresponding network in parallel with the pair of edges and then add one original edge in series.
By \eqref{eq:hard-flip}, the new first coordinate is
\begin{align*}
 \Phi(z)\defeq -s f(z)=\frac{s(cz+1-2c)}{c-z}.
\end{align*}
The iterates $z_{j+1}\defeq\Phi(z_j)$ avoid both $c$ and $1$.
To see this, take a prime $p$ with $\nu_p(s)=-h<0$.
We have $\nu_p(c)=-2h$ and $\nu_p(z_0)=-4h$.
Whenever $\nu_p(z)<-2h$, \eqref{eq:flip-valuation} gives $\nu_p(\Phi(z))=\nu_p(s)+\nu_p(c)=-3h$.
Thus $\nu_p(z_j)=-3h$ for every $j\ge1$, so both compositions are valid.

For $s^4\le z<c$ we have
\begin{align*}
 (c-z)\bigl(\Phi(z)-z\bigr)
 &=z^2-c(1-s)z-s(2c-1)\\
 &\ge s^8-c(1-s)s^4-s(2c-1)\\
 &=s(1-s)(1+s)^2(1-s-s^4)>0 .
\end{align*}
The quadratic is increasing there since $2s^4>c(1-s)$, and $s<s_0$ gives the last inequality.
As $c-z<1$, this gives a fixed positive lower bound on each increment.
At the first index with $z_j>c$, either $z_j\in(c,1)$ or $z_j>1$.
In the latter case the preceding parallel composition gave $f(z_{j-1})=-z_j/s<-1$.
In both cases \Cref{lem:planar-escape} finishes the proof.
\end{proof}

\section{The sign in the closed diamond}\label{sec:diamond}

A pair of parallel edges has Tutte polynomial $x+y$, which vanishes at $(1/2,-1/2)$ in the interior of the diamond.
We show that cancellation of this kind is confined to blocks of bounded treewidth.
The key is to fix two terminal colours before summing over the other vertices.
This gives a strictly positive quantity, after a change of sign, against which we can measure cancellation.

Recall that $0<q\le 32/27$ and $(1+R)(1-R^2)=q$, where $1/3\le R<1$.
Let $I\defeq[-R,R^2]$.
In the edge weight $v=y-1$, this is the diamond interval $I-1$ of Jackson and Sokal~\cite[Section~8]{JS09}.
The involution
\begin{equation*}
    \psi(z)\defeq 1-\frac{q}{1-z}
\end{equation*}
interchanges the endpoints of $I$ and is decreasing there.
Thus on $H_q$, the conditions $x\in I$ and $y\in I$ are equivalent.

\begin{theorem}\label{thm:diamond-sign}
Fix a rational point $(x,y)\in H_q$ with $x,y\in I$ and $q\ne 1$.
The sign of $T_G(x,y)$ can be computed in polynomial time, including when the value is zero.
Moreover, there is a constant $W(q)$ such that every loopless $2$-connected graph $G$ of treewidth greater than $W(q)$ satisfies
\begin{equation*}
    (1-q)T_G(x,y)>0.
\end{equation*}
\end{theorem}

This includes both $(-s,t)$ and $(t,-s)$ for $0<s\le R$ and $t=\psi(-s)\ge 0$.
It also includes every point with both coordinates negative and $q\le32/27$.
Indeed, in the latter case $1-x$ and $1-y$ are both smaller than $q$, so $x,y>-5/27$.

\subsection{Fixing two terminal colours}

We allow a separate parameter $y_e\in I$ on each edge $e$ and use the weight $y_e-1$ in the subset expansion of $Z_G$.
For connected $G$, let
\begin{equation*}
    F(G)\defeq (-1)^{|V(G)|-1}Z_G/q.
\end{equation*}
When $y_e=y$ for every $e$, \eqref{eq:rc-tutte} gives $F(G)=(1-y)^{r(E)}T_G(x,y)$.

Let $N$ be a graph with distinct terminals $u,v$ such that adding an edge $uv$ gives a loopless $2$-connected graph.
Here a bundle of at least two parallel edges counts as a $2$-connected graph.
Let $D(N)$ and $A(N)$ be the sums with the terminal colours fixed to distinct colours and to the same colour, respectively.
In the subset expansion, each component disjoint from the terminals gives a factor $q$, and each component meeting a terminal gives a factor one.
For $D(N)$ omit every subset joining the terminals.
These definitions work for nonintegral $q$ as well.
Identities obtained by summing over colours for integers $q\ge 2$ hold as polynomial identities, after clearing any denominators.

\begin{lemma}\label{lem:diamond-network}
Let $H(N)\defeq (-1)^{|V(N)|-2}D(N)$.
For every such $N$, we have $H(N)>0$ and the ratio $Y(N)\defeq A(N)/D(N)$ belongs to $I$.
\end{lemma}

\begin{proof}
A single edge has $H=1$ and $Y=y_e$.
In general, replacing a network by an edge of parameter $Y$ takes out a factor $D$ from either sum, provided that no fixed terminal lies in its interior.
Indeed, conditional on the colours at the two ends, the network contributes either $D$ or $DY$.
The sign from the removed internal vertices changes the factor $D$ to $H$ in both $F$ and $H$.

For parallel composition, both $H$ and $Y$ multiply, and $I$ is closed under multiplication.
For series composition, summing over the shared vertex gives
\begin{align*}
    H &= H_1H_2(2-q-Y_1-Y_2),\\
    Y &= \frac{Y_1Y_2+q-1}{Y_1+Y_2+q-2}
       =\psi\bigl(\psi(Y_1)\psi(Y_2)\bigr).
\end{align*}
The factor $2-q-Y_1-Y_2$ is at least $2-q-2R^2=(1-R)^2(1+R)>0$.
Thus both operations preserve the assertions.

We induct on the number of edges of $N$.
Let $B$ be the graph obtained by adding the distinguished edge $uv$.
The parallel rule handles parallel edges in $N$ and edges parallel to the distinguished edge.
In the latter case, remove one such edge, apply induction to the remaining network, and restore it in parallel.
The case of two vertices follows directly from the parallel rule.
We may therefore take $B$ to be simple, and the series rule deals with a triangle.

If $a,b$ separate $B$, choose a component of $B-\{a,b\}$ containing neither terminal.
Such a component exists since the surviving terminals, if both survive, are adjacent.
Each component attaches to both $a$ and $b$, by $2$-connectivity.
Replace the chosen component and its incident edges by a single edge $ab$.
The removed network augmented by $ab$ and the graph with the replacement edge are both $2$-connected.
Indeed, after any vertex deletion, a path through the discarded side can be shortened using $ab$ or by removing an excursion returning to the same vertex.
Each side contains an $a,b$-path of length at least two before augmentation.
Thus induction applies first to the removed network and then to the smaller network with its replacement edge, proving the claim by substitution.

It remains to consider simple $3$-connected $B$.
For any edge $e$ of $N$, both $B-e$ and $B/e$ are loopless and $2$-connected, and neither operation identifies the terminals.
For deletion, removing any vertex from $B$ leaves a $2$-connected graph, which has no bridge.
For contraction, deleting the merged vertex amounts to deleting both ends of $e$ from $B$.
Deleting any other vertex commutes with contraction.
Consequently, deletion and contraction give
\begin{equation*}
    H(N)=H(N-e)+(1-y_e)H(N/e)>0.
\end{equation*}
The same identity holds for $HY$, so $Y(N)$ is a convex combination of the two smaller ratios.
\end{proof}

\subsection{Cancellation forces bounded treewidth}

Let $b\defeq 1-q$ and $\sigma\defeq\operatorname{sgn}(b)$.
For an edge $e$ of a loopless $2$-connected graph $B$, take the ends of $e$ as terminals in $B-e$, and write $H_e(B)\defeq H(B-e)$ and $Y_e(B)\defeq Y(B-e)$.
Summing over the terminal colours gives
\begin{equation}\label{eq:diamond-scale}
    F(B)=H_e(B)\bigl(b-y_eY_e(B)\bigr).
\end{equation}
In particular $|F(B)|/H_e(B)\le |b|+R^2$ for \emph{every} $e$.
We will keep one edge $f$ throughout a sequence of deletions and contractions.
If $\sigma F(B)\le 0$, each step can be chosen to increase $-\sigma F(B)/H_f(B)$ geometrically.

We first explain how to find an edge to delete or contract while keeping $f$.
Let $\operatorname{tw}(B)$ be the treewidth of $B$.
Split $B$ at separating pairs as in the proof of \Cref{lem:diamond-network}, now with no distinguished edge.
A parallel pair may also be split off if at least two other edges remain.
For the latter split, when there are more than two vertices, the remaining side contains a path between the poles by $2$-connectivity.
In each split the treewidth is the maximum of the two augmented treewidths.
Each augmented side is a minor, obtained using a path through the other side.
Conversely, join tree decompositions at bags containing the two ends of the added edges.

Whenever $\operatorname{tw}(B)>2$, repeatedly retaining a side of maximum treewidth therefore yields a simple $3$-connected graph $S$ of the original treewidth.
Each split reduces the number of edges, and bundles and triangles have treewidth at most two.
The original graph is obtained by substituting networks for the edges of $S$, as is seen by reversing the splits.
These networks have disjoint interiors and each becomes $2$-connected on adding an edge between its terminals.

Collapse all these networks except the one containing $f$, using \Cref{lem:diamond-network}.
This preserves $F(B)/H_f(B)$ since setting $y_f=0$ in \eqref{eq:diamond-scale} gives $bH_f(B)$, and both evaluations acquire the same positive factor.
Choose any edge $e$ of $S$ other than the one carrying $f$.
We may delete or contract $e$ in the partially collapsed graph.
Both results are loopless and $2$-connected by the $3$-connected case above and substitution of the retained network.
Indeed, the poles stay distinct by simplicity of $S$.
If a vertex inside the network is removed, every remaining component of the network contains a pole, and the other side joins the poles.
The same argument works with the sides interchanged.
If a pole is removed, the two remaining sides are connected and share the other pole.
Each result has treewidth at least $\operatorname{tw}(B)-1$.
Indeed, it has $S-e$ or $S/e$ as a minor, and deleting or contracting an edge lowers treewidth by at most one.
To undo deletion in a tree decomposition add one endpoint to every bag, and to undo contraction replace the merged vertex by both endpoints.

\begin{proof}[Proof of \Cref{thm:diamond-sign}]
Let
\begin{equation*}
    c\defeq |b|(1-R^2)
    \quad\text{and}\quad
    \lambda\defeq \min\{(1+R)/R,1/R^2\}.
\end{equation*}
Since $c>0$ and $\lambda>1$, we may choose an integer $\ell\ge1$ with $c\lambda^{\ell-1}>|b|+R^2$ and let $W(q)\defeq \ell+2$.
Let $P(B)\defeq-\sigma F(B)$ and suppose that a block $B$ of treewidth greater than $W(q)$ has $P(B)\ge0$.
Collapse all networks of a maximum-width piece $S$ as above, preserving the sign.
In this first piece choose $f$ minimising $H_f(S)$ and any other edge $e$.
For this step let $B=S$.
At each subsequent step take $B$ to be the partially collapsed graph retaining $f$ and choose $e$ as above.

Let $y\defeq y_e$ and suppress the argument $B$ in $H_e,Y_e$.
Summing over equal terminal colours gives $F(B/e)=H_eY_e$, and setting the parameter of $e$ to one gives $F(B-e)=H_e(b-Y_e)$.
By \eqref{eq:diamond-scale},
\begin{align*}
    |y|P(B/e)&=P(B)+|b|H_e &&\text{if } y<0,\\
    yP(B-e)&=P(B)+(1-y)|b|H_e &&\text{if }y>0.
\end{align*}
The case $y=0$ would give $P(B)=-|b|H_e<0$.
Choose the child $B'$ on the applicable line.
Since
\begin{equation*}
    H_f(B)=H_f(B-e)+(1-y)H_f(B/e),
\end{equation*}
the ratio $P(B')/H_f(B')$ is at least $P(B)/H_f(B)$ times $(1-y)/|y|$ for contraction and $1/y$ for deletion.
Both factors are at least $\lambda$.
On the first step the extra term on the right is at least $cH_e\ge cH_f(B)$, so the first ratio is at least $c$, even if $P(B)=0$.
The treewidth bound permits $\ell$ steps, contradicting \eqref{eq:diamond-scale} at $f$.
This proves the claimed strict sign.

It remains to recognise blocks of treewidth at most $W(q)$ and evaluate them exactly.
For completeness, let $W\defeq W(q)$.
For each component $C$ left after deleting at most $W+1$ vertices, let $U$ be its external neighbourhood.
Test whether the subgraph induced by $C\cup U$ has a width-$W$ decomposition with a bag containing $U$.
Try every bag $L$ of size at most $W+1$ containing $U$ and meeting $C$.
Require the test to succeed for every component of $C-L$, whose external neighbourhood lies in $L$.
These are smaller states, since they are components after deleting $L$.
The resulting decompositions can be joined at $L$.
Conversely, root a witnessing decomposition at a bag containing $U$.
The bags meeting $C$ form a connected subtree, and the first of them contains $U$ since each vertex of $U$ has a neighbour in $C$.
This bag is one of the trials.
There are polynomially many states and trials for fixed $W$.

On a successful decomposition, sum the subset expansion from the leaves to the root, recording the connectivity partition of each bag.
Introduce each vertex as a singleton and process each edge once at a bag containing both ends.
The edge is either absent or joins its endpoints with weight $y-1$, even if they are already connected.
At a join, take the transitive closure of the two partitions and multiply the weights.
Charge $q$ for a component when its last vertex leaves the bag, ending with an empty bag.
The number of partitions per bag is bounded in terms of $W$ and all partial sums have polynomial bit length for fixed rational parameters.
On failure of the width test use the strict sign just proved.
Finally, the Tutte polynomial multiplies over blocks, with factors $x$ for bridges and $y$ for loops.
This yields the sign on arbitrary graphs, including all zeros.
\end{proof}

\section{The sign on the two exceptional segments}\label{sec:lines}

The iteration in part~\ref{item:hard-line} of \Cref{thm:planar-hardness} stops giving a hardness proof at $s_0$, where $s_0+s_0^4=1$.
On the remaining segments we can determine the sign.
We use two estimates for $3$-connected graphs from the unpublished proofs in~\cite{Lines26}.
The same reduction then works in both orientations.
The point is to reduce all series and parallel pairs \emph{before} splitting at separating pairs.
This ensures that every leaf of the resulting decomposition is $3$-connected.

\begin{theorem}\label{thm:lines}
For each fixed rational $s_0\le s<1$, the signs of $T_G(-s,2s-1)$ and $T_G(2s-1,-s)$, including zeros, can be computed in polynomial time.
\end{theorem}

In this section let $b\defeq 2s-1$, so $q=2(1-s^2)$, and let
\begin{align*}
    a\defeq 1-q=2s^2-1\quad\text{and}\quad u\defeq\sqrt a.
\end{align*}
Then $0<u<b<1$ since $b^2-a=2(1-s)^2$.
For a matroid $M$ of rank $r$ with parameters $\theta_e$, let
\begin{align*}
    F_M(\boldsymbol\theta)
       \defeq (-1)^r\sum_{A\subseteq E}q^{r-r(A)}
                     \prod_{e\in A}(\theta_e-1).
\end{align*}
At $\theta_e=b$ for all $e$, this is $(1-b)^r T_M(-s,b)$.
Thus the first evaluation uses $M=M(G)$ and the second uses $M=M(G)^*$.
This switch requires no planarity assumption.

\subsection{The inputs for three-connected graphs}

For a distinguished element $p$ write the dependence on its parameter as
\begin{align}\label{eq:lines-affine}
    F_M(\theta_p)=aQ_p-\theta_p L_p.
\end{align}
These two coefficients are unique since $a>0$.
For the cycle matroid of a connected loopless graph, $Q_p$ and $L_p$ are the signed distinct- and equal-colour sums for the ends of $p$ in $G-p$, as in \eqref{eq:diamond-scale}.

We use the following consequences of the graphic estimates~\cite[9 November, U058.B and U059.A]{Lines26} and the cographic estimates~\cite[19 November, T020.B, T021.C, and U001]{Lines26}.

\begin{proposition}\label{prop:lines-inputs}
Let $G$ be a simple $3$-connected graph and $M$ either $M(G)$ or $M(G)^*$.
\begin{enumerate}[label=(\alph*)]
\item\label{item:lines-pointed}
For any $p$ and all $\theta_e\in[-1,b]$ with $e\ne p$, we have $Q_p>0$ and $|L_p|<uQ_p$.
\item\label{item:lines-closed}
There is a computable constant $N(s)$ such that if $|V(G)|>N(s)$ then $F_M>0$ throughout $[-1,b]^E$.
\end{enumerate}
\end{proposition}

For clarity, the graphic bound on $|L_p|/Q_p$ in U058.B is strictly smaller than the positive root of $z^2+2(1-s)^2z=a$, which is smaller than $u$.
The cographic bound in T020.B is strict with upper endpoint $a/\max\{c,u\}$, where
\begin{align*}
    c\defeq\frac{s^2+s-1}{s^2-s+1}.
\end{align*}
The normalisation in T021.C agrees with \eqref{eq:lines-affine}.
In part~\ref{item:lines-closed} one may use the bound of~\cite[7 November, Q004-B]{Lines26} for the graphic case and $4$ for the cographic case.
We need no quantitative estimate on the positive values.

\subsection{Eliminating series and parallel pairs}

We first give exact rules that keep all surviving parameters in $[-1,b]$.
A loop contributes $\theta_e$, and a coloop contributes $a-\theta_e$.
Remove a loop by deletion and a coloop by contraction.
For a parallel pair with parameters $x,y$, keep one element with parameter $xy$.
Indeed, the three nonempty choices have total weight $xy-1$.
If $xy=1$, delete the surviving element $e$ as well.
Writing $M'$ for the matroid immediately before this deletion, extract the factor
\begin{align*}
    (-q)^{r(M')-r(M'\setminus e)}.
\end{align*}
Only subsets avoiding $e$ contribute, so the rank correction is essential.

For a series pair with parameters $x,y$, contract one element, extract the factor $1+a-x-y$, and give the other element parameter
\begin{align}\label{eq:lines-series}
    \phi(x,y)\defeq\frac{a-xy}{1+a-x-y}.
\end{align}
To verify this, fix a subset of the other elements.
Adding either element alone increases its rank by one, since the pair is a cocircuit.
Thus the terms taking neither or just one give the coefficient $q+x+y-2$ after factoring out the power of $q$ for a single addition.
The rank of the matroid drops by one upon contraction, reversing the sign.
The remaining coefficient is correct since
$(1+a-x-y)(1-\phi(x,y))=(1-x)(1-y)$.
The extracted factor is at least $1+a-2b=2(1-s)^2>0$.

\begin{lemma}\label{lem:lines-range}
Starting from $\theta_e=b$, every parameter surviving the reductions lies in
\begin{align*}
    \{-1,-b,b\}\cup[-c,c].
\end{align*}
\end{lemma}

\begin{proof}
We have $b^2<c<b$.
Indeed,
\begin{align*}
    b-c&=\frac{2s(1-s)^2}{1-s(1-s)},\\
    c-b^2&=2(1-s)\left(b-\frac{s(1-s)}{1-s(1-s)}\right)>0,
\end{align*}
since $b>1/3$ and $s(1-s)\le1/4$.
Hence multiplication preserves the set apart from the deleted value one.

For a series pair, \eqref{eq:lines-series} gives $\phi(b,b)=-1$.
Otherwise, after interchanging the inputs if necessary, we have $(x,y)\in[-1,b]\times[-1,c]$.
The denominator is positive, so the extrema occur at corners of the rectangle by linear fractionality in each variable.
We have
\begin{align*}
    \phi(-1,-1)&=\phi(b,c)=-\frac{1-s^2}{1+s^2},\\
    \phi(b,-1)&=c.
\end{align*}
Also $\phi(-1,c)$ lies between these two values since $\phi(-1,y)$ is increasing in $y$.
Finally,
\begin{align*}
    c-\frac{1-s^2}{1+s^2}
      =\frac{2(s^4+s-1)}{(s^2-s+1)(1+s^2)}\ge0.\qedhere
\end{align*}
\end{proof}

\subsection{Joining the pieces}

We now use the smaller interval $(-u,u)$.
An entire branch of a decomposition can be replaced by one element with a parameter in this interval and a positive scalar.
The replacement is only used to prove the sign.

Let $M$ be a $2$-sum of $M_1,M_2$ along a distinguished element $p$, removed in the sum.
Let $Q_i,L_i$ be the coefficients in \eqref{eq:lines-affine} on side $i$.
Then
\begin{align}\label{eq:lines-join}
    F_M=aQ_1Q_2-L_1L_2.
\end{align}
Indeed, in each $M_i$ split the sum over subsets avoiding $p$ according to whether they span $p$.
At $\theta_p=1$ the two contributions, in the order \emph{not spanning} and \emph{spanning}, are $-qQ_i$ and $Q_i-L_i$.
This follows from \eqref{eq:lines-affine} since setting $\theta_p=0$ cancels the spanning contribution and multiplies the other by $1-1/q$.
In a $2$-sum the full rank drops by one from the sum of the ranks.
The rank of a pair of subsets drops by one exactly when both span $p$.
For cycle matroids this is the single extra cycle formed when both sides join the poles, and for the duals it follows from the dual rank formula.
Thus the product of the two contributions is multiplied by $-1$ if both span $p$, and by $-1/q$ otherwise.
Summing gives
\begin{align*}
    F_M&=-qQ_1Q_2+Q_1(Q_2-L_2)+Q_2(Q_1-L_1)\\
       &\qquad -(Q_1-L_1)(Q_2-L_2)\\
       &=aQ_1Q_2-L_1L_2,
\end{align*}
as claimed.
In particular, when $Q_1>0$ we can replace side one by parameter $L_1/Q_1$ on side two and take out the factor $Q_1$.

\begin{lemma}\label{lem:lines-reduced}
Let $G$ be a $2$-connected graph with a separating pair, and let $M$ be its cycle matroid or the dual.
If $M$ has no loops, coloops, series pairs, or parallel pairs, then $F_M>0$ for all $\theta_e\in[-1,b]$.
\end{lemma}

\begin{proof}
Split $G$ along separating pairs and parallel pairs as in \Cref{sec:diamond}, retaining both augmented sides.
Each split is a $2$-sum on the added edge, both for cycle matroids and for their duals.
Continue until every piece is simple and $3$-connected, a triangle, or three parallel edges.
The pieces form a tree, with the two copies of each added edge corresponding to a tree edge.
Neither a triangle nor a parallel triple can be a leaf.
Its two original elements would form a series or parallel pair in $M$.
Indeed, a circuit or cocircuit avoiding the joining element survives the $2$-sum.

Cut any tree edge and work towards it from the leaves of each subtree.
At each piece the edge towards the cut is the distinguished element.
For a simple $3$-connected piece, part~\ref{item:lines-pointed} of \Cref{prop:lines-inputs} gives a positive factor and a parameter in $(-u,u)$, since $u<b$.
This starts the induction at every leaf.
For a triangle or a parallel triple there is at least one child, so one of the other two parameters, say $z$, lies in $(-u,u)$.
Let the second be $x\in[-1,b]$.

For three parallel elements we have $F_M=a-\theta_p xz$, so the factor is one and the parameter is $xz$, of modulus less than $u$.
For a circuit of size three, applying the series rule to the pair $x,z$ leaves two parallel elements.
Hence the factor is $1+a-x-z>0$ and the parameter is $\phi(x,z)$.
In fact
\begin{align*}
    u(1+a-x-z)\pm(a-xz)\ \ge\ u(1+a-2b)>0.
\end{align*}
Both left sides are nonincreasing in $x$ since $|z|\le u$.
At $x=b$ they are minimised at $z=u$ for the plus sign and $z=-u$ for the minus sign.
Thus $|\phi(x,z)|<u$.
Duality simply interchanges the two types of three-element piece.

At the cut both sides now have positive factors $Q_i$ and $|L_i|<uQ_i$.
Since $u^2=a$, \eqref{eq:lines-join} gives $F_M>0$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:lines}]
Apply the exact reductions of \Cref{lem:lines-range} until none remains, recording all factors.
Split into connected matroid components, over which $F_M$ multiplies by rank additivity.
For any nonempty component the graph of the corresponding block is simple and has no edge cut of size one or two.
A separating pair gives strict positivity by \Cref{lem:lines-reduced}.
Otherwise the graph is $3$-connected.
Use part~\ref{item:lines-closed} of \Cref{prop:lines-inputs} for graphs of order greater than $N(s)$, and evaluate the bounded remaining graphs by the subset expansion.

Every reduction removes at least one element.
All tests take polynomial time.
One finds series and parallel pairs by checking pairs of edges for two-edge cuts and parallelism, interchanging the tests for a cographic matroid.
The required minors are maintained by interchanging graph deletion and contraction in the cographic case.
For the arithmetic, write each parameter as a reduced fraction and measure its length by the larger of its numerator and denominator lengths.
The numerator and denominator lengths after a series or parallel operation are at most the sum of the two input lengths plus a constant depending on $s$.
The two inputs combine disjoint sets of original elements, so these lengths stay linear in the original size.
Together with the signs of the final components, the recorded factors thus determine the answer in polynomial time.
\end{proof}

The same argument applies to fixed real algebraic $s$ in this interval, including $s_0$.
One keeps numerator and denominator separately in a fixed integral basis, with the same length bound up to a constant for field multiplication.
Signs in a fixed real number field can be determined exactly in polynomial time.

\section{The two outer strips}\label{sec:outer}

\begin{theorem}\label{thm:outer}
Let $0<s\le1$ and $t\ge1$ be rational.
There is an FPRAS for $T_G(-s,t)$.
For $T_G(t,-s)$ there is a randomised relative approximation algorithm with success probability at least $3/4$ and running time
\begin{equation*}
   \exp(O(\sqrt m))\operatorname{poly}(n+m,\eps^{-1})
\end{equation*}
for fixed $s,t$.
Both signs, including zeros, can be computed in deterministic polynomial time.
\end{theorem}

The sign result is due to Goldberg and Jerrum~\cite[Theorem~1]{GJ14}.
We give a proof that also prepares the reduction for approximation.
In both orientations the numerical problem reduces to evaluating $T_M(1,-1)$ on minors of a simple matroid.
For $T_G(-s,t)$ this matroid is cographic, and for $T_G(t,-s)$ it is graphic.

\subsection{Reduction to simple restrictions}

Let $M$ be a cycle matroid or its dual and put $r=r(M)$.
We allow $M$ to lose rank under deletions while keeping $r$ fixed.
For $b\ge0$ and $0\le w_i\le2$, define
\begin{align}\label{eq:weighted-outer}
 P_{M,r}(b;w)
  \defeq\sum_{A\subseteq E(M)}(-1)^{|A|-r_M(A)}
                 b^{r-r_M(A)}\prod_{i\in A}w_i.
\end{align}
For the original matroid, putting $b=(1+s)(t-1)$ and $w_i=1+s$ gives
\begin{align*}
 P_{M,r}(b;w)=(1+s)^r T_M(t,-s).
\end{align*}
A loop contributes $1-w_i$.
Extract these factors and replace each parallel class $C$ by a representative of weight $1-\prod_{i\in C}(1-w_i)$.
This is in $[0,2]$ and accounts for all nonempty choices in $C$.
Delete zero weights, leaving a simple restriction $B$.
A zero loop factor gives zero immediately.

For a simple restriction $J$ of rank $d$ put
\begin{align*}
 a_J&\defeq T_J(1,-1),&
 h_J(b)&\defeq 2^dT_J(1+b/2,-1),&
 H(J)&\defeq P_{J,r}(b;\mathbf 2)=b^{r-d}h_J(b).
\end{align*}
We have $a_J>0$.
Indeed, at $b=0$ only spanning sets contribute.
Deleting an element and contracting it with coefficient $2$ gives the two parts of \eqref{eq:weighted-outer}, decreasing the ambient dimension by one for the contraction.
A contraction creates no loops in a simple matroid, and pairs of parallel elements cancel.
Thus no branch is negative, by induction, and deleting down to a basis leaves a positive term.
Grouping by the closure of a set now gives
\begin{equation*}
 H(J)=\sum_{F\in\cL(J)} b^{r-r_J(F)}2^{r_J(F)}a_{J|F}.
\end{equation*}
Consequently $H(J)>0$ precisely when $b>0$ or $J$ spans the ambient space.

Retain each $i\in B$ independently with probability $p_i=w_i/2$ and denote the resulting restriction by $R$.
Multiaffinity gives
\begin{equation}\label{eq:thin}
 P_{B,r}(b;w)=\E H(R).
\end{equation}
Since $R=B$ has positive probability, the sign after taking out the loop factors is positive unless $b=0$ and $B$ fails to span, when the value is zero.

For relative approximation we first describe the two algorithms for $a_J$.
We then use a walk on flats to pass from $a_J$ to $h_J(b)$.
Finally we evaluate \eqref{eq:thin} by grouping restrictions by the number of deletions.
Sampling $R$ directly would give no relative variance bound.

\subsection{The cographic endpoint}\label{subsec:native}

The two evaluations at $(1,-1)$ and $(-1,1)$ have different input classes after duality.
We use the following result from the unpublished proof of the cographic case~\cite[5 December, CP012]{Endpoint26}.

\begin{proposition}\label{prop:native}
There is an FPRAS for $T_G(-1,1)$ on finite multigraphs.
Equivalently, there is an FPRAS for $T_M(1,-1)$ when $M$ is given as the dual of a cycle matroid.
\end{proposition}

We describe the argument, including the step where we use the spectral gap bound of Chen and Liu~\cite{CL26} for products of measures.
We use the geometric inequality, the change of order in deletion and contraction, and the graph decomposition from~\cite{Endpoint26} without reproducing their proofs.

\paragraph{A positive measure.}
Let $F(G)\defeq T_G(-1,1)$.
For a binary configuration $A$ in an ambient space of dimension $r$, let $a(A)$ be $T_{M(A)}(1,-1)$ if $A$ spans and zero otherwise.
Thus $F(G)=a(A)$ for a full-rank representation of $M(G)^*$.
Remove matroid loops with a factor of $-1$ each and replace every matroid parallel class by its size modulo two, keeping the ambient dimension fixed.
Indeed, a class of size $k$ has total nonempty weight $(-1)^k-1$ in the spanning-set expansion with edge weight $-2$.
A rank drop now gives zero.
For a simple spanning configuration and any $e\in A$,
\begin{align*}
 a(A)=a(A\setminus e)+a(A/e),
\end{align*}
where the contraction is in the quotient space and parallel classes are again reduced modulo two.
There are no loops immediately after contracting an element of a simple configuration.
Induction gives nonnegativity, and deleting down to a basis shows strict positivity.
Thus the sign and all zeros have already been determined.

A history records the successive elements chosen and the decisions to delete or contract them, ending with the empty configuration in dimension zero.
Give it weight $\prod_j |A_j|^{-1}$, where $A_j$ is the configuration just before decision $j$.
Its total weight, summed over histories, is $a(A)$ by the same recurrence.
One can instead prescribe the first element and omit the first factor without changing this total.
For cographic configurations, the proof in~\cite[3 December, 09:24, CP008 and CP010]{Endpoint26} couples these two measures with both conditional distributions implementable in polynomial expected time under their respective marginals.
It also allows a prescribed order on an independent flat.
Indeed, after processing some of its elements, no outside column can project to a remaining element of the flat.
Thus the decisions on the flat can be read jointly and in any order, followed by a history on the resulting minor.

Let $X_e$ be the indicator of a matroid deletion, or equivalently a graph contraction, in this joint distribution.
Then
\begin{align}\label{eq:native-cov}
 \operatorname{Cov}(X)\preceq\operatorname{diag}(\E X).
\end{align}
In fact, let $d_e\defeq a(A\setminus e)$ and let $C$ have zero diagonal and entries $C_{ef}\defeq a(A\setminus\{e,f\})$ for $e\ne f$.
The Hodge index inequality on a common variety in characteristic two gives $a(A)C\preceq dd^{\mathsf T}$~\cite[26 November, AD807 and AD1001]{Endpoint26}.
The first and distinct second moments on the flat are $d_e/a(A)$ and $C_{ef}/a(A)$, respectively, proving~\eqref{eq:native-cov}.
The same argument applies to the simple residual configuration after any feasible partial assignment.

\paragraph{Reducing the graph.}
After preprocessing, work on a connected graph with no cut of size one or two, discarding graph loops, which contribute $1$.
The structural argument in~\cite[4 December, CP020 and CP024, and 5 December, CP007--CP012]{Endpoint26} finds one of the following families of linear size in every sufficiently large such graph.
\begin{enumerate}[label=\textup{(\alph*)}]
\item An independent flat of the cographic matroid with $X_e=1$ almost surely for every member. Contract all the corresponding graph edges.
\item An independent flat of the cographic matroid on which every conditional probability of $X_e=0$ after a feasible partial assignment is either zero or at least an absolute constant $c>0$.
\item A family of pieces with disjoint interiors.
Each piece is a degree-three vertex, or a triangle with one edge leaving each vertex.
Its three neighbours outside the piece are distinct vertices of the remaining graph $K$.
The graph $K$ is connected with no cut of size one or two, and the effective resistance in $K$ between any two neighbours of a piece is at most $1/100$ with unit conductances.
\end{enumerate}

In the second case~\eqref{eq:native-cov} bounds the covariance matrix of the standardised, nonconstant decisions by $c^{-1}I$.
For any function of the history, the sum of the variances explained by the individual bits is therefore at most $c^{-1}$ times its variance.
This follows by taking the Gram matrix of the centred, standardised bits.
Holding half of the $t$ bits fixed, chosen uniformly at random, leaves on average at least
\begin{align*}
 \prod_{j=0}^{\lfloor t/2\rfloor-1}\left(1-\frac{1}{c(t-j)}\right)
\end{align*}
of the variance, by revealing them in random order and applying the bound conditionally at each step.
This is bounded below by a positive constant for sufficiently large $t$.
Hence applying one recursive transition on the remaining minor costs only a constant factor in the spectral gap.

\paragraph{Replacing the pieces.}
In the third case, label the three pairs of neighbours of each piece separately, even if the same pair occurs elsewhere.
Independently for each piece choose a subset of at most two of its pairs.
The probabilities of the empty subset, \emph{each} singleton, and \emph{each} doubleton are
\begin{align*}
 \frac{1}{27}(3,7,1) \quad\text{for a vertex}
 \qquad\text{and}\qquad
 \frac{1}{18}(3,4,1) \quad\text{for a triangle}.
\end{align*}
Let $D$ denote the union of the choices, let $\mu$ be its law, and let $H_D$ be $K$ with three parallel edges added for each chosen pair.
If there are $u$ triangles, then
\begin{align}\label{eq:native-mixture}
 F(G)=2^u\,\E_\mu[F(H_D)].
\end{align}
To see this, group the terms in the forest expansion of $F$ according to the partition induced on the three neighbours.
An internal forest with $j$ edges joining the neighbours into $3-h$ parts contributes $(-2)^{v+h-j}$, where $v$ is the number of interior vertices.
Indeed, this forest contributes $j-h$ edges beyond the $h$ identifications, while the interior adds $v$ to the rank.
When several pieces are present, choices for which the identifications create a cycle contribute zero.
Otherwise their remaining factor is the forest sum on $K$ with each part identified.
The coefficients for three singletons, each of the three possible joined pairs, and one part are $(1,1,1)$ for a vertex and $(2,2,3)$ for a triangle.
For instance, for the triangle the numbers of forests with three singleton parts and $j=0,1,2,3$ are $1,6,15,16$, respectively, giving $-8+24-30+16=2$.
For a specified joined pair there is one forest of size three and four of size four, and there are three trees connecting all three neighbours.
In the replacement, a given pair is selected with probability $1/3$ and has three copies.
Two selected pairs have nine ways to join all three neighbours.
The expected coefficients of the replacements are therefore $(1,1,1)$ and $(1,1,3/2)$, proving~\eqref{eq:native-mixture}.
Each piece reduces $m+4n$ by at least one, even if six edges are added.

\paragraph{Sampling without evaluating the smaller graphs.}
Let $\nu(D)\defeq F(H_D)>0$ on the support of $\mu$, and zero elsewhere.
Consider the continuous-time chain with stationary weights $\mu(D)\nu(D)$, birth rates $\mu(D+i)/\mu(D)$ and death rates $\nu(D-i)/\nu(D)$, writing $D\pm i$ for addition or removal of pair $i$.
The added edges form an independent flat of the cographic matroid since their complement $K$ is connected and bridgeless.
In a history with these edges first, let $X_i$ indicate that one copy of pair $i$ is contracted in the graph.
At most one can be contracted, so~\eqref{eq:native-cov} remains true for these grouped indicators by summing the corresponding rows and columns.
For $i\in D$, writing $N=H_{D-i}$ and $N/i$ for the graph identifying the two vertices of $i$, we get
\begin{align*}
 p_i\defeq \E[X_i\mid D]
    =\frac{3F(N/i)}{F(N)+3F(N/i)}
    \quad\text{and}\quad
 \frac{\nu(D-i)}{\nu(D)}=1-p_i.
\end{align*}
The electrical inequality of~\cite[3 December, 16:52, CP005, (M2)]{Endpoint26} gives
$F(N/i)/F(N)\le R_i/(1-2R_i)$, where $R_i$ is the effective resistance of the pair in $N$.
Since $R_i\le 1/100$ by Rayleigh monotonicity, $p_i\le\rho\defeq 3/101$.

We apply Chen and Liu~\cite[Definition~1.10 and Theorem~1.14]{CL26}.
For the upward moves let $u_i=\mu(D+i)/\mu(D)$ and let $U$ have zero diagonal and off-diagonal entries $\mu(D+i+j)/\mu(D)$ on the available indices.
The curvature condition with parameter $\alpha$ is $uu^{\mathsf T}-U\succeq\alpha\operatorname{diag}(u)$.
For downward moves use the analogous ratios for $\nu$ with deletions in place of additions.
The theorem bounds the gap below by the sum of the two curvature parameters.
Here both measures have the same support, which is connected by deletions.
The upward curvature of $\mu$ is nonnegative.
Indeed, for local weights $(a,b,d)$ from either table, the curvature matrix at the empty set has eigenvalues $d/a$ twice and $3b^2/a^2-2d/a$ once.
At a singleton it is a nonnegative multiple of the all-ones matrix on the two possible additions, and different pieces give separate blocks.
For the downward curvature of $\nu$, let $\kappa\defeq(1-2\rho)/(1-\rho)>0$.
Since $\nu(D-i-j)/\nu(D)=\Pr[X_i=X_j=0\mid D]$ for distinct $i,j\in D$, the downward $\kappa$-curvature matrix on $D$ is
\begin{align*}
 \operatorname{diag}(p)-\operatorname{Cov}(X\mid D)
   +\operatorname{diag}\bigl(1-2p_i-\kappa(1-p_i)\bigr)_{i\in D}\succeq0.
\end{align*}
Thus the projected chain has gap at least $\kappa$.

To implement the deaths without knowing $\nu$, retain the history with the added edges first.
A birth inserts three graph deletions and a death runs at rate one if $X_i=0$, removing those deletions.
These moves satisfy detailed balance since the remaining history is unchanged.
Within each fibre run one step of the recursive chain between the two changes of order.
The coupling with the original graph uses the five partitions in the proof of~\eqref{eq:native-mixture}.
After clearing denominators it matches the integer multiplicities separately for each partition~\cite[5 December, CP012.C, Section~5]{Endpoint26}.
For a vertex the replacement has $27$ copies of each partition.
For a triangle it has $18$ copies of the discrete partition and of each specified pair, and $27$ of the single-block partition, matching nine copies of the original coefficients $(2,2,3)$.
The auxiliary indices distinguishing copies are uniform conditionally on the configuration.
Resample those of a changed piece at each move and refresh them all at rate one.

The key point is that passing to this larger state space costs a constant factor.
Write a function as $g(D)+h$ with $\E[h\mid D]=0$, and let $\mathcal E_0$ and $\mathcal E_1$ denote the projected form and the form of the moves changing $D$, respectively.
Only death rates fluctuate within a fibre.
By~\eqref{eq:native-cov}, the conditional variance of the generator applied to $g$ is at most $\sum_{i\in D}p_i(g(D-i)-g(D))^2$.
Its expectation is at most $\rho\mathcal E_0(g,g)/(1-\rho)$ by the projected death rates.
Cauchy--Schwarz and Young's inequality therefore give
\begin{align*}
 \mathcal E_1(g+h,g+h)
 &\ge \mathcal E_0(g,g)-2\sqrt{\frac{\rho}{1-\rho}\,\E[h^2]\,\mathcal E_0(g,g)}\\
 &\ge \tfrac12\mathcal E_0(g,g)-\frac{2\rho}{1-\rho}\E[h^2].
\end{align*}
Suppose the recursive gap is at least $\gamma$, where $0<\gamma\le1$.
The within-fibre moves contribute at least $\gamma\E[h^2]$.
To absorb the negative term even when $\gamma$ is small, use only a fraction $\gamma$ of the nonnegative form $\mathcal E_1$.
For $f=g+h$ the full form then satisfies
\begin{align*}
 \mathcal E(f,f)
 &\ge \gamma\E[h^2]+\gamma\mathcal E_1(f,f)\\
 &\ge \frac{\gamma}{2}\mathcal E_0(g,g)
      +\gamma\frac{1-3\rho}{1-\rho}\E[h^2]\\
 &\ge \gamma\min\!\left\{\frac{\kappa}{2},\frac{1-3\rho}{1-\rho}\right\}\Var(f).
\end{align*}
The last step uses the projected gap and $\Var(f)=\Var(g)+\E[h^2]$.
Since $\rho=3/101$, the minimum is a positive absolute constant.

In both randomised cases let $J$ be the conditional expectation under the coupling and $P$ the discrete transition on the enlarged space.
If $P$ has gap at least $\beta\le1$, then for every centred function $z$,
\begin{align*}
 \langle z,J^*PJz\rangle\le(1-\beta)\|Jz\|^2\le(1-\beta)\|z\|^2.
\end{align*}
Thus changing order and reversing the change preserve this gap bound.
One transition follows a single recursive branch.
To see the running time, use $L=m+4n$ and uniformise at rate $R_G=C L$ for an absolute constant $C$.
In the case of $t$ pieces the child potential is at most $L-t$ and the additional rates sum to $O(t)$.
Thus the parent rate covers the full child rate, even if a holding step changes the record under the coupling.
In the independent-flat case the child rate is at most the parent rate as well.
Lazify \emph{after} pulling the transition back through the coupling.
The resulting factor of two in the continuous-time gap is paid only at the randomised levels, each of which decreases $L$ by a constant fraction.
Transport forced contractions directly without any lazification.
There are $O(\log L)$ randomised levels, so the continuous-time gap is at least $L^{-O(1)}$.
Dividing by $R_G$ still gives a polynomial inverse gap.
\paragraph{Initialisation and counting.}
The proof in~\cite[3 December, 09:24, CP010, and 5 December, CP012.C, Section~8]{Endpoint26} starts from a basis and inserts the other columns successively.
If the new column corresponds to a graph edge $e$ with an endpoint of degree $d$, the bound $F(G)/F(G/e)\le 2d-3$ gives a polynomially warm start.
Indeed, in the order starting with $e$, the event of graph contraction has probability $F(G/e)/F(G)$.
Conditioning on it gives exactly the preceding distribution followed by the change of order.
If a starting law is bounded by $B$ times stationarity, each subsequent law satisfies the same bound.
The expected work along the ideal trajectory is therefore at most $B$ times the stationary mean work for the same number of steps.
Cut off the run at this bound divided by the allowed failure probability and apply Markov's inequality to the ideal trajectory.
This gives a sampler polynomial in the inverse total variation error.
Finally, force a specified first element and choose the empirically more frequent decision.
With high probability its true probability is at least $1/3$, so it can be estimated to relative error $\eps/(4m)$ with polynomially many independent samples.
Recurse on the chosen minor.
The product of at most $m$ conditional probabilities is the reciprocal of the desired count, since the final empty configuration has weight one.

\subsection{The graphic endpoint}\label{subsec:graphic}

We now consider the cycle matroid itself.
On a dense graph, a single contraction can cancel many pairs of edges.
The algorithm of~\cite[11 December, 16:04, Part~12, CP079]{Endpoint26} chooses a random forest on which all the deletion and contraction decisions can be read together.
It fixes a positive fraction of those decisions and takes one recursive step on the resulting minor.

\begin{proposition}\label{prop:graphic}
For a simple graphic matroid given by a graph $G$ with $m$ edges and no isolated vertices, there is a randomised algorithm that estimates $T_G(1,-1)$ to relative error $\eps$ with failure probability at most $\delta$ in time
\begin{align*}
 \exp\bigl(O(\sqrt{m+1})\bigr)\operatorname{poly}(m+1,\eps^{-1},\log(1/\delta)).
\end{align*}
\end{proposition}

We give the proof using the intersection estimates of~\cite[26 November, Part~91, AD1333]{Endpoint26}.
We discard isolated vertices and work on each connected component separately.
For multigraphs we first remove loops with a factor of $-1$ each and reduce parallel multiplicities modulo two, returning zero if this lowers the rank.

\paragraph{A uniform sample space.}
Let $h(G)\defeq T_G(1,-1)$ for a connected simple graph, and assign value zero to a disconnected graph on the prescribed vertices.
Process the vertices in a fixed order, keeping a partition of those already processed.
When $v$ arrives, merge it with any subset of the blocks to which it has an odd number of edges.
A record consists of these choices and must end in a single block.
There are $h(G)$ records.
Indeed, in the connected spanning subgraph expansion at edge weight $-2$, remove the last vertex $v$.
For a resulting component with $j$ edges to $v$, the sum over nonempty sets of joining edges is $(-1)^j-1$.
Dividing by $-2$ for the increase in rank gives exactly the oddness condition.

We can move the ends of any edge $e$ to the front by a fixed sequence of adjacent swaps~\cite[26 November, Part~35, AD821]{Endpoint26}.
For two consecutive vertices that finish their steps in distinct blocks, keep their respective attachments.
If they finish together, each old block they absorb has odd contact with one or both of them.
Blocks with just one odd contact go to that vertex.
Of those with two odd contacts, give the first vertex the same subset before and after the swap.
The parity governing the final merge is unchanged, so the swap is invertible.
Joining the first two vertices now represents contraction of $e$, with parallel pairs cancelled, and keeping them separate represents deletion.
In either case the remaining choices give a record on the child.

An independent flat is a forest each of whose components is induced on its vertices.
Processing any subset of its edges preserves the other edges as distinct singleton parallel classes.
Hence we can encode a record by decisions on the flat and a record on the resulting minor.
For fixed decisions the minor is independent of their order, since parallel multiplicities add modulo two.
To change the order we keep these decisions and the final record and invert the encoding in the new order~\cite[26 November, Part~95, AD1355]{Endpoint26}.
Thus under the uniform law, the probability of any partial assignment is the number of records on its minor divided by $h(G)$.

\paragraph{The geometric estimate.}
Let $p_e$ be the probability of contracting $e$ when processed first, and $v_e\defeq p_e(1-p_e)$.
For any cut containing $e$ write $d_e$ for its size.
The surface construction of~\cite[AD1333, (1333.2)--(1333.5), and CP079, (2)]{Endpoint26} gives, simultaneously for all edges, effective divisors $E_e+J_e\sim H$ with
\begin{align*}
 H^2&=h(G) & HE_e&=p_e H^2,\\
 E_e^2&\ge(2-d_e)HE_e & J_e^2&\ge0.
\end{align*}
For distinct edges $e,f$, the four intersections of $E_e,J_e$ with $E_f,J_f$, divided by $H^2$, form a probability table with marginals $p_e,p_f$.
For an independent flat $\{e,f\}$ this is the joint law of the two decisions, with $E$ denoting contraction.
By the Hodge index inequality, on the edges with $v_e>0$,
\begin{align}\label{eq:graphic-gram}
 A_{ef}\defeq\frac{p_ep_f-E_eE_f/H^2}{\sqrt{v_ev_f}},
 \qquad A\succeq0,\qquad A_{ee}\le2d_e,\qquad |A_{ef}|\le1\quad(e\ne f).
\end{align}
Indeed, the two self-intersection bounds give $A_{ee}\le(p_e+d_e-2)/(1-p_e)$ and $A_{ee}\le(1-p_e)/p_e$.
Use the first for $p_e\le1/2$ and the second otherwise.
The last bound follows by Cauchy--Schwarz in the two-edge table.
Extend $A$ by zero rows and columns for deterministic decisions. The matrix includes even pairs we never process together.

\paragraph{Choosing the forest.}
Let $n$ be the number of vertices and $d(u)$ the degree of $u$.
At least half the vertices satisfy $\sum_{v\sim u}1/d(v)\le2$, since these sums add up to $n$.
For a bipartition $L,R$, offer every edge $e=uc$ from such a vertex $u\in L$ to $c\in R$ with weight $w_e\defeq1/d(u)$.
A random bipartition has expected total weight at least $n/8$, so conditional expectations give one of weight $W\ge n/8$.
Two choices conflict if they have the same leaf $u$, including a repeated choice, or if they have the same centre $c$ and adjacent leaves.
The total weight conflicting with each choice is at most $3$.
Compatible choices form a forest of induced stars.

Draw an ordered tuple of $k\defeq\lfloor W/100\rfloor$ compatible edges with probability proportional to the product of their weights.
For $k<8$ the number of vertices is bounded and we use exact enumeration.
A tuple position reports its edge and its decision in the encoding of an independent uniform record.
Use the original order of the tuple for the full encoding and the induced order on each subtuple.
After fixing any feasible subset of reports, the remaining edges still have their conditional product weights, since the probability of the fixed decisions depends only on the fixed edges.
Recompute $p_e,v_e,A$ on the remaining minor, keeping the original weights $w_e$.
Each available leaf is still a singleton and different centres remain in distinct blocks.
Thus even mutually conflicting available edges remain distinct in the child, and compatible pairs still form independent flats.
The cut at the leaf has size at most $d(u)$, so $w_e A_{ee}\le2$ in every such child.

\paragraph{How much variance is left?}
Let $\pi$ and $Q$ be the conditional laws of the edges in one and two distinct remaining positions, respectively.
Then
\begin{align*}
 \pi_e\le\frac{w_e}{W-3k}
 \quad\text{and}\quad
 d_{\mathrm{TV}}(Q_{e\cdot}/\pi_e,\pi)\le\frac8W\qquad(\pi_e>0).
\end{align*}
Indeed, each single-position update has available weight at least $W-3k$.
Changing one other position changes this conditional law by at most $c\defeq6/(W-3k)$ in total variation.
Couple random single-position updates under two different pins at the first position, using maximal coupling at the same position.
In a stationary coupling, the largest disagreement probability $s$ at any free position satisfies $s\le c(1+(k-2)s)$, by conditioning on its update.
Thus $s\le8/W$, and averaging over the second pin proves the claim.

A centred function of one report has the form $u_e+z_e(X_e-p_e)/\sqrt{v_e}$, where $X_e$ indicates contraction and for deterministic decisions we set $z_e=0$ and omit the second term.
The expected product of this function at two different positions is
\begin{align*}
 \sum_{e,f}Q_{ef}u_eu_f-\sum_{e,f}Q_{ef}A_{ef}z_ez_f .
\end{align*}
Replacing $Q$ by $\pi\pi^{\mathsf T}$ gives a nonpositive quantity by centring and~\eqref{eq:graphic-gram}.
The first sum and the off-diagonal part of the second incur a total error at most $(16/W)\sum_e\pi_e(u_e^2+z_e^2)$ by symmetry, the total variation bound, and $2|ab|\le a^2+b^2$.
Since $Q_{ee}=0$, the remaining error is at most $\max_e\pi_e A_{ee}\sum_e\pi_e z_e^2$, with $\pi_e A_{ee}\le2/(W-3k)$.
Hence the conditional expectation operator $K$ between two positions has largest eigenvalue at most $19/W$ on centred functions.

With $r$ positions left, the Gram matrix of their centred function spaces in the joint space has identity diagonal blocks and off-diagonal blocks $K$ by exchangeability.
It acts by $I+(r-1)K$ on the diagonal subspace and by $I-K$ on its orthogonal complement.
Since $\|K\|\le1$ and $(r-1)19/W<1$, both restrictions have norm at most two.
Taking the adjoint, the sum of the variances explained by the $r$ individual reports is at most twice the variance of any function of the full state.
Revealing $\ell\defeq\lfloor k/2\rfloor$ positions in uniform random order therefore leaves in expectation at least
\begin{align*}
 \prod_{r=k-\ell+1}^k(1-2/r)
 =\frac{(k-\ell)(k-\ell-1)}{k(k-1)}
 \ge\frac18
\end{align*}
of the original variance.

\paragraph{The recursive transition.}
Draw the tuple independently of the current record and hold the $\ell$ chosen reports fixed.
Move the held positions to the front, keeping the reports and the final record unchanged.
Undo the encoding on the remaining positions to recover a record on the minor specified by the held reports.
At stationarity, conditionally on the held reports, this record is uniform and independent of the remaining tuple, since every completion has the same number of records.
Redraw the completion and take one recursive step on the minor.
Encode the new decisions, restore tuple order and invert the full encoding.
This conditional transition is a product of an independent redraw and the child transition.
It is reversible and positive semidefinite by induction, and its Dirichlet form controls the conditional variance times the child gap.
Averaging and projecting back to the record, the gap is at least one eighth of the minimum child gap.

Every recursive call removes $\Omega(n)$ edges, and $n>\sqrt{2m}$ by simplicity.
Thus the depth is $O(\sqrt m)$ and the inverse gap is $\exp(O(\sqrt m))$.
One transition follows only one recursive path.
The tuple updates above contract expected Hamming distance by a factor at most $1-(1-(r-1)c)/r$ with $r$ free positions.
Starting greedily, we obtain total variation error at most $\eta$ in time polynomial in $m$ and $\log(1/\eta)$.
An initial record is obtained by deleting down to a tree and reversing the encoding, and there are at most $2^m$ records by deletion and contraction.
The spectral gap bound therefore gives a uniform sample to total variation error $\eta$ in $\exp(O(\sqrt m))\operatorname{poly}(m,\log(1/\eta))$ time.
Dividing the error budget among all tuple draws and finite-bit choices changes only the polynomial factor.

Finally, return one for the empty graph and otherwise use the original $m$ and a single error budget across all connected components.
At each step choose the empirically more frequent branch of a specified edge.
Take $O(m^2\eps^{-2}\log(2m/\delta))$ independent samples of total variation error at most $\eps/(100m)$ per step.
By a Chernoff bound and a union bound, with probability at least $1-\delta$ every chosen branch has true probability at least $1/3$ and is estimated to relative error $\eps/(4m)$.
The product of the true probabilities telescopes to $1/T_G(1,-1)$, proving \Cref{prop:graphic}.

We remark that if every simple minor has at most $D$ edges per vertex, for a given $D\ge1$, the depth is $O(D\log(m+1))$~\cite[11 December, 16:04, Part~12, CP080]{Endpoint26}.
This gives time $(m+2)^{O(D)}\operatorname{poly}(\eps^{-1},\log(1/\delta))$.
For Euler genus at most $g$, every simple minor satisfies $m'\le3n'+3g$.
The number of edges thus decreases geometrically until at most $6g$ remain, giving time $\exp(O(\sqrt{g+1}))\operatorname{poly}(m+1,\eps^{-1},\log(1/\delta))$.

\subsection{An inequality on the coatoms of a binary matroid}\label{subsec:binary}

We need a quadratic inequality relating the values of $T(1,-1)$ on three consecutive ranks of the lattice of flats.
We give the geometric argument of~\cite[26 November, AD807 and AD809, and 15 December, CP001.A]{Endpoint26}.
The first step realises $T(1,-1)$ as the degree of a rational map in characteristic two.
Replacing one or two output hyperplanes by constraints on the input then gives the sums over flats that we need.

Let $M$ be a simple binary matroid.
For a flat $J$ let $r_J\defeq r_M(J)$ and $a_J\defeq T_{M|J}(1,-1)$.
Recall that $a_J>0$ for a simple restriction.
Write $H\lessdot J$ if $H$ is a coatom of $M|J$, that is, a flat contained in $J$ of rank $r_J-1$.
For a flat $F\subseteq J$ of rank $r_J-2$, let $\mathcal H_F\defeq\{H:F\lessdot H\lessdot J\}$ and $t_F\defeq|\mathcal H_F|$.
Then $t_F\in\{2,3\}$, since the simplification of $(M|J)/F$ has rank two and is binary.
For a matrix $B$ indexed by $\mathcal H_F$ write $[B]_F$ for its extension by zero to all coatoms of $M|J$.

\begin{lemma}\label{lem:coatom}
For every nonempty flat $J$, let $a\defeq(a_H)_{H\lessdot J}$.
Then
\begin{align*}
 Z_J\defeq\frac{aa^{\mathsf T}}{a_J}
 +\sum_{\substack{F\subseteq J\ \mathrm{flat}\\ r_F=r_J-2}}
 a_F\left[I_{t_F}-\frac{\mathbf 1\mathbf 1^{\mathsf T}}{t_F-1}\right]_F
 \succeq0.
\end{align*}
\end{lemma}

\paragraph{Counting with multiplicity.}
We work over an algebraically closed field of characteristic two, enlarging it as necessary to accommodate independent generic parameters.
A generic fibre of a map between varieties of the same dimension is finite, possibly empty.
We count it with its scheme length, since the map need not be separable.

We recall the specialisation argument used twice below.
Take a complete discrete valuation ring $K[[u]]$ with $K$ algebraically closed, and consider solutions over an algebraic closure of $K((u))$.
A coordinate is bounded if its valuation is nonnegative.
Suppose we have $j$ equations in $j$ affine coordinates on an open set over $K[[u]]$, with finite special fibre.
Each special point gives a finite local algebra over $K[[u]]$ by henselianity~\cite[Tag~04GJ]{Sta26}.
In the regular local ring of the ambient space at this point the $j$ equations followed by $u$ form a system of parameters, hence a regular sequence~\cite[Tag~02JN]{Sta26}.
Thus the finite algebra is torsion-free and therefore free over $K[[u]]$.
Its rank is the local length of the special fibre.
Consequently we may sum these lengths once we have shown that every geometric generic solution specialises to a point in exactly one of the indicated charts.
The decomposition into finite local factors counts the full lengths even when several solutions have the same limit.

\paragraph{A map in characteristic two.}
Let $A$ be a spanning set of distinct nonzero vectors in $V=\mathbb F_2^d$.
We extend scalars in $V$ and its dual when working over $K$.
Let $\tau$ be a linear functional with $\tau(e)\ne0$ for all $e\in A$.
On the open set where $x(e)\ne0$ for every $e\in A$, consider
\begin{align*}
 \Phi_{A,\tau}(x)\defeq\sum_{e\in A}\frac{\tau(e)}{x(e)}e .
\end{align*}

\begin{lemma}\label{lem:binary-degree}
For every such $\tau$, the generic fibre of $\Phi_{A,\tau}$ has length $T_{M(A)}(1,-1)$.
\end{lemma}

\begin{proof}
We first locate all possible limits when $\tau$ varies.
We then let one numerator vanish and recover deletion and contraction in separate charts.

Let $\tau=\tau(u)$ be bounded with residue $\tau_0$, and solve $\Phi_{A,\tau}(x)=b$ for a fixed generic vector $b$ independent of the coefficients of the deformation.
The coordinates of $x$ are bounded for every such solution.
Otherwise divide $x$ by a coordinate of most negative valuation and take the nonzero residue $x'$.
All summands with $x'(e)\ne0$ tend to zero.
Projecting modulo the span of the other columns forces $b$ to lie in a proper binary subspace, which is impossible.

Let $x_0$ be the residue of $x$, $D\defeq\{e\in A:x_0(e)=0\}$, and $U\defeq\operatorname{span}D$.
The sum $b_D$ of the terms indexed by $D$ is bounded, since all other terms are regular.
Let $b_D^{[2]}$ denote coordinatewise squaring in a binary basis.
In characteristic two,
\begin{align*}
 x(b_D^{[2]})
 &=\sum_{e\in D}x(e)\left(\frac{\tau(e)}{x(e)}\right)^2\\
 &=\tau(b_D).
\end{align*}
As $x_0$ annihilates $U$, reduction modulo the maximal ideal gives $\tau_0(\overline b_D)=0$.

The equation modulo $U$ at the limit is a rational map from the annihilator of $U$ to $V/U$, given by the terms outside $D$ with parameter $\tau_0$.
The image of $b$ in $V/U$ is generic, since only finitely many binary subspaces $U$ can occur.
These spaces have the same dimension, so $x_0$ is algebraic over $\tau_0$ and this image whenever a solution exists.
In particular the limiting terms outside $D$ are algebraic over the same data.
The remaining coordinates of $b$ along $U$ are algebraically independent over these data.
Since $\overline b_D$ is $b$ minus the limiting terms outside $D$, we conclude that
\begin{align}\label{eq:binary-poles}
 \tau_0|_U=0.
\end{align}

We now induct on $|A|$, starting with the empty configuration in dimension zero.
Fix $e\in A$ and choose binary coordinates in which $e$ is the first coordinate vector.
Take $\tau_0$ generic subject to $\tau_0(e)=0$ and set $\tau(u)=\tau_0+u e_1^*$, where $e_1^*$ is the first coordinate functional.
This gives a generic $\tau$.
Since $A$ is simple, \eqref{eq:binary-poles} leaves only $D=\varnothing$ and $D=\{e\}$.

For $D=\varnothing$, setting $u=0$ removes the term indexed by $e$.
This gives the deletion contribution, zero if the deletion loses rank.
Otherwise the induction hypothesis applies to $\tau_0$ on $A\setminus e$.
The additional forbidden hyperplane $x(e)=0$ misses a generic fibre, since its image has dimension less than $d$.

For $D=\{e\}$, the last $d-1$ equations at $u=0$ give the map on $A/e$ in $V/\langle e\rangle$.
Equal projected columns cancel in pairs.
As in the deletion case, a loss of ambient rank gives zero, and any extra forbidden hyperplanes from cancelled columns miss the generic fibre.
The parameter induced by $\tau_0$ is nonzero on all projected columns.
Thus induction gives precisely the length for the contraction, with its parallel classes reduced modulo two.
In the first equation write $u/x(e)=b_1-h$, where $h$ is the sum of the regular contributions to that coordinate.
The residue of $b_1-h$ is a unit in every local algebra of the quotient fibre, since $b_1$ is independently generic.
Hence $x(e)=u z$ with $z$ a unit.
In this chart the first equation at $u=0$ eliminates $z$ by $z(b_1-h)=1$, preserving the whole length of the quotient fibre.

Both charts have $d$ equations in $d$ coordinates with only unit denominators at the special points.
The specialisation argument therefore adds the deletion and contraction lengths.
This is exactly the recurrence for $T_{M(A)}(1,-1)$ with the ambient rank convention, including when $e$ is a coloop.

Finally, for an arbitrary fixed $\tau_0$ nonzero on $A$, take $\tau(u)=\tau_0+u\tau'$ with $\tau'$ generic.
By~\eqref{eq:binary-poles} only the chart $D=\varnothing$ occurs.
The same argument preserves the generic length at $\tau_0$.
This proves the assertion for every such parameter, as required for the induction.
\end{proof}

\paragraph{Intersecting the graph.}
Fix $J$ and use $A$ for a representation of $M|J$ in $V=\mathbb F_2^d$, where $d=r_J$.
For a flat $F\subseteq J$ let $V_F$ be its binary span.
Fix $\tau$ as in \Cref{lem:binary-degree}.
Let $\Gamma$ be the projective closure of the graph
\begin{align*}
 x\longmapsto \bigl([1:x],[1:\Phi_{A,\tau}(x)],([1:x(p)])_{p\in V\setminus\{0\}}\bigr).
\end{align*}
It is irreducible of dimension $d$ because the first coordinate retains $x$.
Let $L$ be the pullback of a hyperplane in the second factor and $D_p$ the pullback of a point of the projective line indexed by $p$.
These are basepoint-free Cartier classes, hence nef, and $D_p^2=0$ since two different points on the same line have disjoint inverse images.

\begin{lemma}\label{lem:pencils}
For an independent set $I$ of $k\le2$ binary vectors and $W\defeq\operatorname{span} I$,
\begin{align*}
 \deg_\Gamma\left(L^{d-k}\prod_{p\in I}D_p\right)
 =\sum_{\substack{F\subseteq J\ \mathrm{flat}\\V_F\oplus W=V}}a_F .
\end{align*}
\end{lemma}

\begin{proof}
At a fixed graph point, each of the $d$ incidence conditions has codimension one in its own parameter space.
The boundary of the graph has dimension less than $d$, so a generic intersection avoids it and is finite.
On the original smooth open set, the local intersection multiplicities are the lengths of the resulting zero-dimensional complete intersections.
For $k=0$ this is \Cref{lem:binary-degree}.

For $k>0$, choose a generic affine $k$-plane $b_0+P$ in the target and a generic functional $c$ on $W$.
Over the valued field impose
\begin{align*}
 \Phi_{A,\tau}(x)\in b_0+P
 \quad\text{and}\quad
 x|_W=u^{-1}c.
\end{align*}
Scaling the independent entries of $c$ by $u^{-1}$ preserves genericity.
For a solution let $F$ consist of the elements with bounded $x(e)$.
It is a flat since boundedness is preserved by binary linear combinations.
Moreover $V_F\cap W=0$, since a nonzero binary vector in the intersection would have both bounded and unbounded evaluation.
Thus $\dim V_F\le d-k$.
Every term of $\Phi_{A,\tau}$ outside $F$ tends to zero.
As $P$ is generic, its projection modulo $V_F$ is injective, so boundedness of the projected output implies boundedness of the output itself.
Its residue belongs to $V_F\cap(b_0+P)$.
Genericity of $b_0$ now forces $\dim V_F=d-k$.
The intersection consists of one point $b_*$, generic in $V_F$ as the projection of $b_0$ along $P$.

Conversely, for each such complementary flat use $w=x|_{V_F}$ as coordinates.
Writing $e=h+p$ with $h\in V_F$ and $0\ne p\in W$ for each $e\notin F$, we have
\begin{align*}
 \frac{\tau(e)}{x(e)}=\frac{u\tau(e)}{c(p)+u w(h)}.
\end{align*}
The denominator on the right is a unit at $u=0$.
Projecting along $P$ onto $V_F$ shows that $\Phi_{F,\tau|_{V_F}}(w)$ tends to $b_*$.
No denominator from $F$ can vanish in the limit.
Indeed the boundary of the projective graph of this restricted map has dimension below $\dim V_F$, so its projection misses the generic point $b_*$.
At $u=0$ the $d-k$ projected equations thus give precisely the generic fibre on $F$, of length $a_F$ by \Cref{lem:binary-degree}.
Every solution has a unique flat of bounded evaluations, so specialisation and summation give the result.
\end{proof}

\begin{proof}[Proof of \Cref{lem:coatom}]
If $d=1$ then $Z_J=(1)$.
Suppose $d\ge2$.
For $p,p'\in V\setminus\{0\}$ let
\begin{align*}
 b_p\defeq\deg_\Gamma(L^{d-1}D_p)
 \quad\text{and}\quad
 C_{pp'}\defeq\deg_\Gamma(L^{d-2}D_pD_{p'}).
\end{align*}
By Br\"and\'en and Huh~\cite[Theorems~4.6 and~2.25]{BH20}, the volume polynomial of the nef classes $L,(D_p)_p$ is Lorentzian.
Differentiating $d-2$ times in the $L$ coordinate gives a quadratic whose Hessian, up to a positive factor, is
\begin{align*}
 \begin{pmatrix}a_J&b^{\mathsf T}\\ b&C\end{pmatrix}.
\end{align*}
It has at most one positive eigenvalue.
Since $a_J>0$, the Schur complement gives $bb^{\mathsf T}/a_J-C\succeq0$.

Index rows by \emph{all} binary hyperplanes $U$ of $V$ and columns by nonzero binary vectors $p$.
Let $B_{U,p}\defeq\mathbf1\{p\notin U\}$.
Counting vectors outside one or two hyperplanes gives $BB^{\mathsf T}=2^{d-2}(I+\mathbf1\mathbf1^{\mathsf T})$, so the square matrix $B$ is invertible over $\RR$.
Extend $a$ by zero to a vector $\widetilde a$ on these rows, identifying a coatom $H$ with $V_H$.
By \Cref{lem:pencils}, $b=B^{\mathsf T}\widetilde a$.

For each flat $F$ of rank $d-2$, let $Q_F$ be zero off the three hyperplanes containing $V_F$ and equal on that block to
$I_3-\mathbf1\mathbf1^{\mathsf T}/2$.
On these rows a column of $B$ is zero if $p\in V_F$ and otherwise has exactly two ones.
The three nonzero images in $V/V_F$ give the three different such columns.
Their pairings under $Q_F$ are zero for identical columns and $-1$ for different ones.
Thus $-(B^{\mathsf T}Q_FB)_{pp'}$ indicates that the images of $p,p'$ form a basis of $V/V_F$.
By \Cref{lem:pencils} and $D_p^2=0$,
\begin{align*}
 C=-B^{\mathsf T}\left(\sum_F a_F Q_F\right)B .
\end{align*}
Removing the invertible congruence by $B$ gives
\begin{align*}
 \frac{\widetilde a\widetilde a^{\mathsf T}}{a_J}+\sum_F a_F Q_F\succeq0.
\end{align*}

A hyperplane which is not spanned by a coatom occurs in at most one block, since two distinct codimension-two subspaces $V_F$ of the ambient space contained in that hyperplane would span it.
Discard any zero rows and corresponding columns.
A block with $t_F=3$ needs no change.
For $t_F=2$, the extra row occurs only in $a_F Q_F$ and has diagonal entry $a_F/2>0$.
Taking its Schur complement replaces this block by
\begin{align*}
 a_F\left(I_2-\tfrac12\mathbf1\mathbf1^{\mathsf T}\right)
 -\frac{a_F}{2}\mathbf1\mathbf1^{\mathsf T}
 =a_F\left(I_2-\mathbf1\mathbf1^{\mathsf T}\right).
\end{align*}
These Schur complements do not interact, as each block contains at most one extra row.
The remaining matrix is $Z_J$, proving the lemma.
\end{proof}

\subsection{A walk on flats}\label{subsec:flat}

We now reduce approximation along the ray $y=-1$, $x\ge1$, to approximation at its endpoint.
The walk of~\cite[AD208 and 15 December, CP001.A]{Endpoint26} moves between flats of consecutive ranks.
A flat can have exponentially many coatoms.
The main algorithmic step is to sample a coatom avoiding a given element using only values of the Tutte polynomial on minors.

\begin{proposition}\label{prop:flat}
Let $J$ be a simple graphic or cographic matroid given by its graph, and let $b\ge0$ be rational, given in binary.
There is an approximation-preserving reduction from
$h_J(b)=2^{r(J)}T_J(1+b/2,-1)$ to $a_K=T_K(1,-1)$ on simple minors $K$ of $J$.
In particular, there is an FPRAS for $h_J(b)$ in the cographic case.
\end{proposition}

Let $d\defeq r(J)$ and let $m$ be the number of elements of $J$.
We identify a flat $F$ with the restriction to $F$ when writing $a_F$ and $r_F$.
For $\theta>0$ let
\begin{align}\label{eq:flat-partition}
 Z(\theta)\defeq T_J(1+\theta,-1)
   =\sum_{F\text{ flat}}\theta^{d-r_F}a_F,
 \qquad
 \pi_\theta(F)\defeq\frac{\theta^{d-r_F}a_F}{Z(\theta)} .
\end{align}
The equality groups the subsets in the Tutte expansion by their closure.
Every $a_F$ is positive by simplicity.
For each cover $F\lessdot K$, give the move from $F$ to $K$ rate one and the reverse move rate $\theta a_F/a_K$.
This defines an irreducible continuous-time chain with generator $L$, reversible with respect to $\pi\defeq\pi_\theta$.

\begin{lemma}\label{lem:flat-gap}
For $d\ge1$ the spectral gap of $-L$ is at least one.
\end{lemma}

\begin{proof}
Let $f_K\defeq f(K)$ and let $\mathcal E(f,f)\defeq-\langle f,Lf\rangle_\pi$.
For each nonempty $K$ let $v^K\defeq(f_K-f_H)_{H\lessdot K}$.
For an interval $[F,K]$ of rank two write $u\defeq f_K-f_F$, let $t$ count the intermediate flats $H$, and let $s\defeq\sum_{F\lessdot H\lessdot K}v^K_H$.
We claim that
\begin{align}
 \|Lf\|_\pi^2
 &=\mathcal E(f,f)
 +\sum_{\substack{F\subset K\\r_K-r_F=2}}\pi(F)t(t-1)
     \left(u-\frac{s}{t-1}\right)^2 \notag\\
 &\quad+\theta^2\sum_{K\ne\varnothing}\frac{\pi(K)}{a_K}
         (v^K)^{\mathsf T} Z_K v^K ,\label{eq:flat-gap}
\end{align}
where $Z_K$ is the matrix of \Cref{lem:coatom}.

Indeed, the diagonal terms in the square of the upward sum give
$\sum_{F\lessdot H}\pi(F)(f_H-f_F)^2=\mathcal E(f,f)$.
Two distinct upper covers of $F$ have join of rank $r_F+2$ by submodularity.
Hence each upward cross term belongs to a unique interval of rank two, as does each mixed term between the upward and downward sums.
In one such interval, writing $v_H=v^K_H$ and dividing by $\pi(F)$, these terms sum to
\begin{align*}
 &\sum_{H\ne H'}(u-v_H)(u-v_{H'})-2\sum_H(u-v_H)v_H \\
 &\qquad=t(t-1)u^2-2tus+s^2+\sum_Hv_H^2\\
 &\qquad=t(t-1)\left(u-\frac{s}{t-1}\right)^2
       +\sum_Hv_H^2-\frac{s^2}{t-1}.
\end{align*}
The mixed terms use $\pi(H)\theta a_F/a_H=\pi(F)$.
Since $\pi(F)=\theta^2\pi(K)a_F/a_K$, the last two terms give the block indexed by $F$ in $Z_K$ with the prefactor in~\eqref{eq:flat-gap}.
The entire square of the downward sum at $K$ gives the remaining outer product in $Z_K$, proving the identity.
By \Cref{lem:coatom}, $\|Lf\|_\pi^2\ge\mathcal E(f,f)$.
Applying this to an eigenfunction of $-L$ with eigenvalue $\lambda>0$ gives $\lambda^2\ge\lambda$.
\end{proof}

\paragraph{Sampling a downward move.}
For a list $U$ of binary vectors in an ambient space $V$ of dimension $k$, let
\begin{align*}
 C_k(U)\defeq(-1)^k\sum_{\substack{S\subseteq U\\r(S)=k}}(-2)^{|S|}.
\end{align*}
Thus $C_k(U)$ vanishes if $U$ does not span and equals $2^k T_{M(U)}(1,-1)$ otherwise.
For a flat $K$ put $C_K\defeq 2^{r_K}a_K$.
Keep a distinguished nonzero vector $e$ separate from $U$.
Let $U/e$ denote the projection of $U$ to $V/\langle e\rangle$.
Summing over hyperplanes $W$ of $V$, we have
\begin{align}\label{eq:flat-avoid}
 B_e(U)\defeq\sum_{W:\ e\notin W}C_{k-1}(U\cap W)
   = C_k(U)+C_{k-1}(U/e).
\end{align}
The contributions of subsets of rank $k$ in $V$ cancel on the right.
The remaining subsets have rank $k-1$ and span a hyperplane avoiding $e$.

We start with $V$ the span of a nonempty flat $K$, $e\in K$, and $U=K\setminus\{e\}$.
In every recursive call discard any elements parallel to $e$ and reduce the multiplicities of the other parallel classes modulo two.
This preserves each summand on the left of~\eqref{eq:flat-avoid}.
The resulting list is simple and does not contain $e$, so $U/e$ has no loops.
After reducing its parallel classes modulo two, each term on the right of~\eqref{eq:flat-avoid} is either zero by a rank test or a positive multiple of an endpoint value on a simple minor.
Indeed, $e$ remains an element of the minor until we delete or contract it for the two queries.
For cographic inputs the corresponding graph operations simply exchange deletion and contraction.

For $B_e(U)>0$ we can sample $W$ with probabilities proportional to the summands on the left.
If $U$ is nonempty, choose any $f\in U$ and write $\bar e$ for the image of $e$ in $V/\langle f\rangle$.
Then
\begin{align}\label{eq:flat-recursion}
 B_e(U)=B_e(U\setminus\{f\})
       +2B_{\bar e}((U\setminus\{f\})/f).
\end{align}
For $W$ avoiding $f$ only the deletion term contributes.
For $W$ containing $f$, splitting the spanning subsets of $U\cap W$ according to membership of $f$ gives the deletion term and twice the weight of $W/\langle f\rangle$ in the quotient.
Thus choosing the two branches proportionally to their masses and lifting a quotient hyperplane by inverse image gives the required law.
When $U$ is empty, positivity forces $k=1$, and we return the zero subspace.
The recursion follows one branch of depth at most $m$.
Intersecting the returned hyperplane with the \emph{original} $K$ gives a coatom $H$ avoiding $e$ with probability $C_H/B_e(K\setminus\{e\})$.

\paragraph{A lazy transition.}
Order the $m$ elements once and set $D_\theta\defeq 2m(1+2\theta)$.
At $K$, give each element $e$ an upward proposal of probability $1/D_\theta$ and a downward proposal of probability $2\theta/D_\theta$.
Hold with the remaining probability $1/2$ and on all failed tests below.
\begin{itemize}
\item For an upward proposal require $e\notin K$, and move to the closure $K'$ of $K\cup\{e\}$ only if $e$ is least in $K'\setminus K$.
\item For a downward proposal require $e\in K$.
With $U=K\setminus\{e\}$, continue with probability $B_e(U)/C_K$.
Sample a coatom $H$ as above and move to it only if $e$ is least in $K\setminus H$.
\end{itemize}
The continuation probability lies in $[1/2,1]$ by~\eqref{eq:flat-avoid} and
$C_K=C_k(U)+2C_{k-1}(U/e)$ for $k=r_K$.
Exactly one label passes the least-element test for each cover.
The downward transition probability on $H\lessdot K$ is
\begin{align*}
 \frac{2\theta}{D_\theta}\frac{B_e(U)}{C_K}\frac{C_H}{B_e(U)}
 =\frac{\theta a_H}{D_\theta a_K}.
\end{align*}
Hence the ideal transition matrix is $I+L/D_\theta$.
By \Cref{lem:flat-gap} its gap is at least $1/D_\theta$.

\begin{proof}[Proof of \Cref{prop:flat}]
For $d=0$ return one, and for $b=0$ approximate $2^d a_J$ directly.
Otherwise let $\theta_*\defeq b/2$ and take $0<\eps\le1$.
For every $\theta>0$ we have
\begin{align}\label{eq:flat-start}
 1\le\frac{Z(\theta)}{\theta^d}
 \le\sum_{I\text{ independent}}\theta^{-|I|}
 \le(1+1/\theta)^m .
\end{align}
Indeed, $a_F\le T_F(1,1)$ by nonnegativity of the Tutte coefficients, and a basis of $F$ determines $F$ by closure.
Let $\Theta\defeq32m/\eps$.
If $\theta_*\ge\Theta$, then $b^d$ approximates $h_J(b)$ within a factor $\exp(\eps/32)$ by~\eqref{eq:flat-start}.

Otherwise take $\theta_0=\Theta$ and $\theta_{i+1}=\max\{\theta_*,(1-1/(2d))\theta_i\}$ until $\theta_\ell=\theta_*$.
There are $\ell=O(1+d\log(\Theta/\theta_*))$ stages.
By~\eqref{eq:flat-partition},
\begin{align*}
 \frac{Z(\theta_{i+1})}{Z(\theta_i)}
 =\E_{F\sim\pi_{\theta_i}}\left[
     (\theta_{i+1}/\theta_i)^{d-r_F}\right].
\end{align*}
The observable lies in $[1/2,1]$ by Bernoulli's inequality.
With independent exact samples, Hoeffding's inequality gives relative error at most $\eps/(32\ell)$ in all empirical means simultaneously with probability at least $7/8$, using $O((\ell/\eps)^2\log(8\ell))$ samples per stage.
Multiplying these estimates by $(2\Theta)^d$ gives logarithmic error at most $\eps/32+\eps/16$.

Let $N$ be the total number of samples.
For each sample start at the empty flat and run an independent lazy chain at the indicated $\theta_i$.
After $s$ steps the total variation distance to stationarity is at most
\begin{align*}
 \tfrac12\pi_{\theta_i}(\varnothing)^{-1/2}\exp(-s/D_{\theta_i})
 \le\tfrac12(1+1/\theta_*)^{m/2}\exp(-s/D_\Theta).
\end{align*}
The first bound follows by contracting the centred density in $L^2(\pi_{\theta_i})$, and the second by~\eqref{eq:flat-start}.
Choosing $s$ to make this at most $1/(32N)$ costs polynomial time even for exponentially small $\theta_*$, since only $\log(1+1/\theta_*)$ enters the bound.
The joint sampling error is at most $1/32$.

Finally let $Q$ be a deterministic polynomial upper bound on the total number of oracle calls and random choices in all runs.
Use relative error $\delta\defeq1/(256Q)$ on positive endpoint queries and amplify each to failure probability at most $\delta$.
Test all zeros exactly and abort on any nonpositive answer to a positive query.
The sums in~\eqref{eq:flat-avoid} and~\eqref{eq:flat-recursion} preserve relative error $\delta$, so each resulting probability changes by at most $4\delta$ after clipping to $[0,1]$.
Rounding each random choice to total variation error at most $\delta$ requires only polynomially many bits.
A union bound on oracle failures and a coupling of successive choices cost at most $6Q\delta$ in additional failure probability.
All schedule parameters, powers, and products have polynomial bit length.
The total failure probability is below $1/4$, proving the reduction.
The cographic conclusion follows from \Cref{prop:native}.
\end{proof}

\subsection{Thinning the ground set}\label{subsec:deletion}

We return to the expectation of $H(R)$ under independent thinning.
Even for a free matroid at $b=0$, only the event $R=E$ contributes, and its probability can be exponentially small.
Following~\cite[14 December, 06:03, CP002]{Endpoint26}, we group the terms by the number of deletions and sample within each group.

\paragraph{A deletion inequality.}
We use the following consequence of~\cite[26 November, AD071, (1)]{Endpoint26}.
For a simple binary configuration $J$ in ambient dimension $r$, let
\begin{align*}
 d_e\defeq H(J\setminus e),\qquad
 C_{ee}\defeq0,\qquad C_{ef}\defeq H(J\setminus\{e,f\})\quad(e\ne f).
\end{align*}
Keeping $r$ fixed, we have
\begin{align}\label{eq:deletion}
 H(J)C\preceq dd^{\mathsf T}.
\end{align}
In fact, for $b>0$ the cited result bounds $dd^{\mathsf T}-H(J)C$ below by
$\frac{b}{b+2}H(J)\operatorname{diag}(d)$.
Continuity gives~\eqref{eq:deletion} also at $b=0$.

We sketch the argument for~\eqref{eq:deletion}, for which pencils suffice as in \Cref{subsec:binary}.
The case $r\le1$ is immediate by simplicity.
By continuity we may take $b=2k/\ell$, where $k$ is a positive integer and $\ell$ a power of two.
Work in characteristic two with $J\subseteq V=\mathbb F_2^r$ and extend scalars as before.
For $x,\tau\in V^*$ put
\begin{align*}
 \rho_e=\frac{\tau(e)}{x(e)^\ell},\qquad
 y=Q(x)+\sum_{e\in J}\rho_e e,
\end{align*}
where the coordinates of $Q$ are generic polynomials of degree at most $k$.
Take the closure of the graph of $(x,\tau)\mapsto(y,(\rho_e)_e)$ in a product of projective spaces, using a separate projective line for each $\rho_e$.
Let $L,N,D_e$ be the hyperplane classes from $y,\tau,\rho_e$, respectively.
The graph has dimension $2r$, so $2r$ generic sections of the indicated classes avoid its boundary by dimension.

For $I\subseteq J$ with $|I|\le2$, the degree calculation of AD071 adapts to these pencils to give
\begin{align}\label{eq:deletion-degree}
 \deg\left(L^r N^{r-|I|}\prod_{e\in I}D_e\right)
 =\beta_r(J\setminus I),\qquad
 \beta_r(J)\defeq(\ell/2)^r H(J).
\end{align}
Here $H$ in $\beta_r$ uses ambient dimension $r$.
First fix $\tau$ nonzero on every column, independently of $Q$ and the generic target $y$.
Replace $\tau$ by $u^\ell\tau$.
This preserves the generic degree since we may equivalently scale $y$ and $Q$ by $u^{-\ell}$.
No solution escapes to infinity.
Indeed, let $x'$ be the nonzero residue obtained by dividing an unbounded $x$ by a coordinate of largest absolute value.
Let $U$ be the span of the columns annihilated by $x'$.
Projecting modulo $U$ and dividing by the $k$th power of that coordinate would force the leading form of $Q$ at $x'$ to belong to $U$.
But on the annihilator of $U$, the $r-\dim U$ projected leading forms are generic and have no common projective zero.
There are only finitely many possible $U$.

Let $F$ be the flat annihilated by the residue $x_0$ of $x$, and put $f=r_F$.
Modulo the span of $F$, the equations reduce to $Q(x_0)=y$ on its annihilator.
By genericity and B\'ezout's theorem these equations have $k^{r-f}$ simple roots, all avoiding the other hyperplanes.
Indeed, the leading forms exclude infinity and the independent linear coefficients exclude singular roots.
In the normal coordinates write $x|_{\operatorname{span}F}=u z$.
The remaining sum over $F$ is $\Phi_{F,\tau|_{\operatorname{span}F}}(z^{[\ell]})$, where the exponent denotes coordinatewise powers in a binary basis.
Its limiting target $y-Q(x_0)$ is generic in the span of $F$, since the coordinates of $y$ along this span are still independent.
Thus there is no limit at a pole or at infinity for $z$, as the boundary of the graph of this map has dimension less than $f$.
By \Cref{lem:binary-degree} and the finite flat power map, the normal fibre has length $\ell^f a_F$.
The specialisation argument in \Cref{subsec:binary} now gives total length
$\sum_F k^{r-f}\ell^f a_F=\beta_r(J)$ by grouping subsets by closure.
This proves~\eqref{eq:deletion-degree} for $I=\varnothing$, including nonspanning $J$.

For $1\le |I|\le2$, impose $\rho_e=u^\ell c_e$ for $e\in I$ with independent generic constants $c_e$.
Together with $r-|I|$ generic affine conditions on $\tau$, this gives
$\tau=\tau_0+u^\ell S(x)$, where $\tau_0$ is generic on the annihilator of $I$ and $\deg S\le\ell$, since $I$ is independent.
Set $J'=J\setminus I$.
The same argument at infinity applies, as the extra terms divided by $x(e)^\ell$ are bounded for $x'(e)\ne0$.
Every column of $J'$ annihilated by $x_0$ lies in the span of $I$.
Indeed, the proof of~\eqref{eq:binary-poles} applies with $x^{[\ell]}$ in place of $x$.
For the sum $h$ over these columns one has $x^{[\ell]}(h^{[2]})=\tau(h)$.
Projecting modulo their span still determines $x_0$ up to finitely many choices, since the projected rational map now includes the regular term $Q$ and the projected target is generic.
The remaining independent coordinates of $y$ force $\tau_0$ to vanish on that span.

If $J'\cap\operatorname{span}I=\varnothing$, setting $u=0$ gives length $\beta_r(J')$ by the first calculation.
Here the extra hyperplanes of $I$ miss the generic fibre by dimension.
In the remaining case, $I=\{e,f\}$ and the sole possible pole is $g=e+f\in J'$.
The regular solutions contribute $\beta_r(J'\setminus g)$.
At $x_0(g)=0$ the equations modulo $g$ give the same system on $J'/g$ in dimension $r-1$, with the projected polynomial still generic and parallel pairs cancelled.
The induced $\tau_0$ avoids the remaining columns since $g$ is the only member of $J'$ in the span of $I$.
The extra hyperplanes from cancelled columns and the hyperplane $x_0(e)=0$ miss this generic fibre by dimension.
Now
\begin{align*}
 \rho_g x(g)^\ell=u^\ell\bigl(c_e x(e)^\ell+c_f x(f)^\ell\bigr).
\end{align*}
The expression in parentheses is a unit since $x_0(e)=x_0(f)\ne0$.
The remaining target equation determines $\rho_g$ as a unit by independence of the last coordinate of $y$.
Thus $x(g)=u z$ with $z$ a unit, and at $u=0$ the monic equation for $z^\ell$ multiplies the quotient length by $\ell$.
Specialisation gives $\beta_r(J'\setminus g)+\ell\beta_{r-1}(J'/g)=\beta_r(J')$ by deletion and contraction, proving~\eqref{eq:deletion-degree}.

Finally $D_e^2=0$ since $D_e$ comes from a projective line.
As in the proof of \Cref{lem:coatom}, differentiating the volume polynomial $r$ times in $L$ and $r-2$ times in $N$ gives a quadratic with at most one positive eigenvalue.
By~\eqref{eq:deletion-degree} its Hessian on $N,(D_e)_e$ is a positive multiple of
$\left(\begin{smallmatrix}H(J)&d^{\mathsf T}\\d&C\end{smallmatrix}\right)$.
Since $H(J)>0$ for $b>0$, the Schur complement gives~\eqref{eq:deletion}.

\begin{proof}[Proof of \Cref{thm:outer}]
Let $M$ be the simple matroid after preprocessing, with all zero weights discarded.
If $b=0$ and $r(M)<r$, return zero.
For $U\defeq\{e:p_e<1\}$ set $z_e\defeq(1-p_e)/p_e$ on $U$, and write $z^D\defeq\prod_{e\in D}z_e$.
The thinning identity becomes
\begin{align}\label{eq:deletion-sum}
 P_{M,r}(b;w)
 =\left(\prod_{e\in E(M)}p_e\right)\sum_{k=0}^{|U|} Z_k,\qquad
 Z_k\defeq\sum_{\substack{D\subseteq U\\|D|=k}} z^D H(M\setminus D).
\end{align}
We estimate each positive $Z_k$ by sampling $D$ proportionally to its summand, also allowing arbitrary membership decisions to be fixed in advance.

At $b>0$ every $k$-subset is feasible.
At $b=0$ we require $M\setminus D$ to span, so $D$ must be independent in $M^*|U$.
In both cases the nonempty support is the set of bases of a matroid, by truncation.
After fixing some decisions the remaining choices are bases of a minor whenever feasible.
Thus rank tests and greedy extension detect empty supports and give a starting state.

Suppose we have required deletion of $A$ and retention of $B$, for disjoint $A,B\subseteq U$.
The generating polynomial on the remaining variables is
\begin{align*}
 f(X)=\sum_{\substack{D\subseteq U\setminus(A\cup B)\\ |D|=j}}
       H(M\setminus(A\cup D))z^D X^D,\qquad j\defeq k-|A|.
\end{align*}
For $j\ge2$, differentiate in any $j-2$ distinct variables indexed by $I$.
Let $J\defeq M\setminus(A\cup I)$, so that $J$ still contains $B$.
The resulting Hessian on the remaining variables has entries $z^I z_e z_f C_{ef}$ with $C$ as in~\eqref{eq:deletion} for $J$.
If $H(J)=0$, further deletions cannot restore the rank and this Hessian vanishes.
Otherwise $C$ is nonpositive on $d^\perp$ by~\eqref{eq:deletion}, so it has at most one positive eigenvalue.
Taking a principal submatrix and rescaling the coordinates preserves this property.
Repeated derivatives in one variable vanish.
Together with the matroid basis support, this proves strong log-concavity by Br\"and\'en and Huh~\cite[Theorems~2.25 and~2.30]{BH20}.
Degrees zero and one are immediate.

For $j>0$ remove a uniformly random element of $D$ and complete the remaining set to size $j$ proportionally to its new weight, allowing reinsertion of the removed element.
By Anari, Liu, Oveis Gharan, and Vinzant~\cite[Theorem~1.1]{ALOV24}, this walk mixes to total variation error $\tau$ in at most
$\lceil j\log(1/(\tau\pi(D_0)))\rceil$ steps from a feasible state $D_0$, where $\pi$ is the normalised law.
A polynomial upper bound on this time follows from the at most $2^m$ states, the polynomial bit lengths of $z^D$, and
\begin{align*}
 b^r\le H(J)\le 3^m\max\{1,b\}^r\qquad (b>0).
\end{align*}
The lower bound comes from the empty flat and the upper bound from the absolute subset sum.
For $b=0$ the positive values lie in $[1,3^m]$.

In each nonempty layer, decide membership one element at a time by taking the majority of independent samples conditional on the preceding decisions.
Let $\eta\defeq\eps/(100(m+1))$.
With exact samples, Hoeffding's inequality gives additive error at most $\eta$ for each estimated probability using $O(\eta^{-2}\log(2m+2))$ samples per decision.
Conditioning on the past and taking a union bound over at most $m(m+1)$ decisions bounds the total failure probability by $1/16$.
Each chosen probability is then at least $1/2-\eta$, so its relative error is at most $3\eta$.
The product of these probabilities equals the probability of the final set.
Dividing its weight, estimated to relative error $\eps/10$, by the estimated product gives $Z_k$ to logarithmic error at most $6m\eta+\eps/5<\eps/2$.

For at most $N$ samples take $\tau\defeq1/(32(N+1))$. Coupling costs at most $1/32$ in failure probability.
Let $Q\ge1$ be a polynomial upper bound on the number of random choices and evaluations of $H$ in these bounded walks and the final weight estimates.
For $H(J)=b^{r-r(J)}h_J(b)$ use \Cref{prop:flat} with relative error $\xi\defeq\min\{\eps/10,1/(128Q)\}$ and failure probability $\xi$ for each positive value, detecting zeros by rank.
The displayed bounds allow clipping and rounding to polynomially many bits within this tolerance, requesting half the error before rounding.
Normalising weights with relative error $\xi$ changes a transition by at most $2\xi$ in total variation.
Round the cumulative probabilities to a dyadic grid of mesh at most $\xi/(m+1)$, costing at most another $\xi$ per choice.
Coupling successive choices and summing the failure probabilities costs at most $4Q\xi$.

With probability at least $3/4$ all estimates have relative error at most $\eps$.
Summing in~\eqref{eq:deletion-sum}, restoring the loop factors, and dividing by $(1+s)^r$ preserve this bound.
The running times follow from \Cref{prop:native,prop:graphic}, since all endpoint calls use minors and polynomial inverse tolerances.
\end{proof}

\begin{corollary}\label{cor:outer-real}
The time bounds in \Cref{thm:outer} hold for fixed polynomial-time computable real $s,t$ in the stated ranges.
For $T_G(t,-s)$ on graphs of Euler genus at most $g$ the running time is
$\exp(O(\sqrt{g+1}))\operatorname{poly}(n+m,\eps^{-1})$.
In particular, both orientations admit an FPRAS on graphs of bounded genus.
\end{corollary}
\begin{proof}
The genus bound follows from \Cref{subsec:graphic}, since taking minors cannot increase Euler genus.
Keep $s=1$ and $t=1$ exact.
A parallel class of size $j$ has retention probability $p=(1-(-s)^j)/2$.
At $s=1$ this is zero or one. For $s<1$ both $p$ and $1-p$ are at least $(1-s)/2$ and $|p'|\le j/2$.
Thus either probability has logarithmic derivative of magnitude at most $j/(1-s)$.

Expand~\eqref{eq:thin} over retained sets and their flats.
Each nonzero magnitude, including the loop and normalisation factors, is a constant times a product of these probabilities and powers of $s$, $1+s$, and $b=(1+s)(t-1)$ with exponents of magnitude at most $m$.
Since the class sizes sum to at most $m$, the logarithmic derivatives in the coordinates being rounded are locally $O_{s,t}(m+1)$.
Rounding to accuracy $c_{s,t}\eps/(m+1)$ for a sufficiently small constant $c_{s,t}>0$ preserves the support and changes each nonzero magnitude by a factor in $[e^{-\eps/8},e^{\eps/8}]$.
Use relative error $\eps/2$ at the rounded point.
\end{proof}

\clearpage
\part{The unit square for matroids}\label{part:square}

\section{The unit-square algorithm and rescaling near the origin}\label{sec:proof-main}

The proof of \Cref{thm:square-matroid} has three steps. \Cref{alg:square} combines them.
\begin{enumerate}
\item If $x+y$ is small, move radially away from the origin until the sum reaches $\eps_0$.
The leading term of each nontrivial component is its beta invariant times $x+y$.
The unknown invariants cancel in the ratio (\Cref{cor:origin}).
\item Use duality to arrange $y'\ge x'$.
Two applications of the Cayley identity turn the intersection formula of Berget, Eur, Spink, and Tseng~\cite{BEST23} into the top degree of one support function (\Cref{lem:rooted-tutte-support}).
The lower bound on $y'$ keeps this function uniformly positive on the unit sphere.
\item Compare this degree with a reference degree of one along a smooth path (\Cref{thm:degree-ratio}).
A Poincar\'e inequality controls the mixing of a finite walk, which estimates the consecutive ratios along the path.
\end{enumerate}

\runin{Finding the components.}
Let $m\defeq |E(N)|$. We find all components, including loops and coloops, with at most $m^2$ rank queries.
The empty matroid has no components. Otherwise, first find a greedy basis $B$ using $m$ queries.
For $e\notin B$, the unique circuit in $B\cup\{e\}$ is the \emph{fundamental circuit} $C(e,B)$.
Join $e$ to each $f\in B$ satisfying
\begin{align*}
 r_N\bigl((B\setminus\{f\})\cup\{e\}\bigr)=|B|.
\end{align*}
These are precisely the elements of $C(e,B)\setminus\{e\}$.
This constructs a bipartite graph $G_B$ on $E(N)$ using $m+|B|(m-|B|)$ queries in total.
For $m=1$ this is one query, and for $m\ge2$ it is at most $m+m^2/4\le m^2$.

Let $D_1,\dots,D_k$ be the vertex sets of the components of $G_B$.
Each edge of $G_B$ lies within a component of $N$, since its ends lie on a common circuit.
Conversely, $B\cap D_i$ spans $D_i$, since $C(e,B)\subseteq D_i$ for each $e\in D_i\setminus B$.
It follows that
\begin{align*}
 \sum_{i=1}^k r_N(D_i)=\sum_{i=1}^k |B\cap D_i|=r(N).
\end{align*}
Indeed, any choice of a basis in each $D_i$ gives a spanning set of size $r(N)$ and hence a basis of $N$.
If a circuit met more than one $D_i$, its intersections with the $D_i$ would all be independent.
Extending each intersection to such a basis would put the circuit in a basis of $N$, a contradiction.
Thus the $D_i$ are exactly the components of $N$.
An isolated vertex of $G_B$ is a coloop if it belongs to $B$ and a loop otherwise.

\begin{algorithm}[t]
\caption{Approximating $T_N(x,y)$ on the unit square}\label{alg:square}
\begin{algorithmic}[1]
\Require Matroid $N$ given by a rank oracle, rational $x,y\in[0,1]$, rational $\eps\in(0,1)$
\State Let $k_\eps\gets\lceil\log_2(1/\eps)\rceil+1$ and $\eps_1\gets 2^{-k_\eps}$
\If{$E(N)=\varnothing$} \Return $1$ \EndIf
\If{$x=0$ and $y=0$} \Return $0$ \EndIf
\State Compute a greedy basis $B$, the graph $G_B$, and the connected components of $N$
\State Let $\ell_0$ and $c_0$ be the numbers of loops and coloops of $N$, and let $\Pi_0\gets y^{\ell_0}x^{c_0}$ (with $0^0=1$)
\If{$\Pi_0=0$} \Return $0$ \EndIf
\State Let $M$ be the restriction of $N$ to its nonloop, noncoloop elements
\If{$E(M)=\varnothing$} \Return $\Pi_0$ \EndIf
\State Let $n\gets |E(M)|$, let $\kappa$ be the number of connected components of $M$, and let $\eps_0\gets\eps_1/(8n)$
\If{$x+y<\eps_0$}
  \State $(x_1,y_1)\gets\frac{\eps_0}{x+y}(x,y)$, \quad $\alpha_0\gets\bigl(\frac{x+y}{\eps_0}\bigr)^\kappa$
\Else
  \State $(x_1,y_1)\gets(x,y)$, \quad $\alpha_0\gets 1$
\EndIf
\If{$x_1\le y_1$}
  \State $(M',x',y')\gets(M,x_1,y_1)$
\Else
  \State $(M',x',y')\gets(M^*,y_1,x_1)$, answering rank queries to $M^*$ via $r_{M^*}(A)=|A|+r_M(E(M)\setminus A)-r(M)$
\EndIf
\State Construct the lifted matroid $\widetilde M'=U_{n,n}\oplus(M')^*\oplus M'$ on $g=3n$ elements with root $e_0$, its rooted support $K_{\mathrm{root}}$ for $(M',x',y')$ (\Cref{lem:rooted-tutte-support}), and the reference support $\gamma$ (\Cref{lem:unit-reference})
\State Run the estimator of \Cref{thm:degree-ratio} on $(\widetilde M',\gamma,K_{\mathrm{root}})$ with $m=3n$, $R_0=3$, $\ell=\frac{y'}{36n^2}$, and $\eta=\frac{\eps_1}{16}$ to obtain $\widehat{\mathcal D}$
\State \Return $\Pi_0\,\alpha_0\,(y')^{-(n-2)}\,\widehat{\mathcal D}$
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of \Cref{thm:square-matroid}]
We check the exact early exits, the relative error bound on the success event, and the worst-case running time across all outcomes of the random bits.

\runin{Early exits.}
By choice of $k_\eps$, the internal accuracy parameter satisfies $\eps/4<\eps_1\le\eps/2$ and $\eps_1\le1/2$.
If $E(N)=\varnothing$ then $T_N(x,y)=1$, and if $E(N)\ne\varnothing$ and $x=y=0$ then $T_N(0,0)=0$, by \Cref{subsec:tutte}.
Because every loop and every coloop is a singleton component of $N$, properties~\ref{T:dc} and~\ref{T:sum} give
\begin{align*}
 T_N(x,y)=\Pi_0\,T_M(x,y),
\end{align*}
where $M$ is loopless and coloopless and its connected components are the nonsingleton components of $N$.
This justifies lines~2, 3, 6, and~8 of \Cref{alg:square}.
Whenever execution reaches line~9, we have $\Pi_0>0$, $x+y>0$, and $n=|E(M)|\ge2$, since the sole element of a one-element matroid is either a loop or a coloop.

\runin{Relative error.}
By \Cref{cor:origin} when $x+y<\eps_0$, and trivially when $x+y\ge\eps_0$, the point $(x_1,y_1)$ lies in $[0,1]^2$, satisfies $\max(x_1,y_1)\ge\eps_0/2=\eps_1/(16n)$, and obeys
\begin{align*}
 e^{-\eps_1/8}\,T_M(x,y)\le\alpha_0\,T_M(x_1,y_1)\le e^{\eps_1/8}\,T_M(x,y).
\end{align*}
By duality~\ref{T:dual}, lines~14--17 preserve the Tutte value, $T_{M'}(x',y')=T_M(x_1,y_1)$, while ordering the coordinates so that $0\le x'\le y'\le1$ and $y'\ge\eps_1/(16n)>0$.
Since $n\ge2$, the lifted matroid $\widetilde M'$ is loopless of rank $2n=D+1$ with $D=2n-1\ge3$, and the factor $(y')^{n-2}$ has nonnegative integer exponent $n-2$ and is strictly positive even when $x'\in\{0,1\}$.
By \Cref{lem:rooted-tutte-support}, the rooted support $K_{\mathrm{root}}$ has $3n$ rational linear forms of norm at most $3$, satisfies $\frac{y'}{36n^2}\|x\|\le K_{\mathrm{root}}(x)\le3\|x\|$ on $\RR^{3n-1}$, and has degree
\begin{align*}
 \deg_{\Sigma_{\widetilde M',e_0}}(K_{\mathrm{root}}^{2n-1})=(y')^{n-2}T_{M'}(x',y').
\end{align*}
By \Cref{lem:unit-reference}, the reference support $\gamma$ has $3n$ rational linear forms of norm at most $1$, satisfies $\gamma(x)\ge\frac{\|x\|}{(3n)^2}\ge\frac{y'}{36n^2}\|x\|$ (since $y'\le1$), and has degree $\deg_{\Sigma_{\widetilde M',e_0}}(\gamma^{2n-1})=1$.
Moreover $\eta=\eps_1/16\le 1/32\le 1/8$ and $0<\ell=\frac{y'}{36n^2}\le1$.
The call in line~19 therefore satisfies all hypotheses of \Cref{thm:degree-ratio}.
By~\eqref{gc:ratio-guarantee}, with probability at least $0.97$ it returns a positive rational $\widehat{\mathcal D}$ satisfying
\begin{align*}
 \bigl|\log\widehat{\mathcal D}-\log\bigl((y')^{n-2}T_{M'}(x',y')\bigr)\bigr|<\frac{\eta}{4}=\frac{\eps_1}{64}.
\end{align*}
On this event, multiplying by $\Pi_0\alpha_0(y')^{-(n-2)}>0$ gives an output $\widehat T$ satisfying
\begin{align*}
 e^{-9\eps_1/64}T_N(x,y)\le\widehat T\le e^{9\eps_1/64}T_N(x,y).
\end{align*}
Since $0<\eps_1\le1/2$ and $e^t\le1+t+t^2$ for $t\in[0,1]$, we have
\begin{align*}
 e^{9\eps_1/64}&\le1+\frac{9}{64}\eps_1+\Bigl(\frac{9}{64}\Bigr)^2\eps_1^2<1+\eps_1\le1+\eps,\\
 e^{-9\eps_1/64}&\ge1-\frac{9}{64}\eps_1>1-\eps_1\ge1-\eps,
\end{align*}
which establishes the required relative error $\eps$.

\runin{Running time.}
Computing $k_\eps$ by comparing $\eps$ with powers of two takes polynomially many bit operations, with $\eps_1^{-1}<4\eps^{-1}$.
Finding $B$, $G_B$, and the connected components of $N$ uses at most $|E(N)|^2$ rank queries and polynomially many bit operations.
The rationals $(x_1,y_1)$, $\alpha_0$, $(x',y')$, and $(y')^{n-2}$ have exponents at most $n\le |E(N)|$, so their bit lengths are polynomial in $|E(N)|$ and the input bit lengths.
Once $r(M)$ is stored, each rank query to $M'$ uses one rank query to $N$, and by~\eqref{eq:lifted-rank} each rank query to $\widetilde M'$ uses two rank queries to $M'$.
Finally, because $y'\ge\eps_1/(16n)$, the reciprocal coercivity parameter satisfies
\begin{align*}
 \ell^{-1}=\frac{36n^2}{y'}\le\frac{576n^3}{\eps_1}<\frac{2304n^3}{\eps}.
\end{align*}
By \Cref{thm:degree-ratio}, line~19 performs a number of rank queries and bit operations bounded on every outcome of its random bits by a polynomial in $n$, $\eps^{-1}$, and the input bit lengths, and returns a positive rational of polynomial bit length.
The final arithmetic in line~20 is exact and takes polynomial time.
\end{proof}

\subsection{Rescaling near the origin}\label{sec:origin}

We now bound $T_N(x,y)$ near $(0,0)$ in terms of Crapo's beta invariant so that points very close to the origin can be moved radially outward with controlled relative distortion.
For a matroid $N$, let
\begin{align*}
 \chi_N(q)=\sum_{A\subseteq E(N)}(-1)^{|A|}q^{r(N)-r_N(A)}
\end{align*}
be its characteristic polynomial.
Substituting $x=1-q$ and $y=0$ in the definition of $T_N$ gives $\chi_N(q)=(-1)^{r(N)}T_N(1-q,0)$.
The \emph{beta invariant} of $N$ is the linear coefficient $\beta(N)=[x]\,T_N(x,0)$.
When $E(N)\ne\varnothing$, we have $\sum_{A\subseteq E(N)}(-1)^{|A|}=0$, so differentiating $\chi_N(q)$ at $q=1$ yields Crapo's formula~\cite{Cra67}:
\begin{align}\label{eq:crapo}
 \beta(N)=(-1)^{r(N)-1}\chi_N'(1)=(-1)^{r(N)}\sum_{A\subseteq E(N)}(-1)^{|A|}r_N(A).
\end{align}
We record three classical properties due to Crapo~\cite{Cra67} together with their short proofs.

\begin{lemma}\label{lem:beta-facts}
Let $N$ be a matroid with $|E(N)|\ge2$.
\begin{enumerate}[label=(\alph*)]
\item\label{beta:dual} $\beta(N^*)=\beta(N)$, and $\beta(N)$ equals both $[x^1y^0]\,T_N(x,y)$ and $[x^0y^1]\,T_N(x,y)$.
\item\label{beta:dc} If $e\in E(N)$ is neither a loop nor a coloop, then $\beta(N)=\beta(N\setminus e)+\beta(N/e)$.
\item\label{beta:sign} $\beta(N)=0$ if $N$ is disconnected, and $\beta(N)\ge1$ if $N$ is connected.
\end{enumerate}
\end{lemma}

\begin{proof}
We establish~\ref{beta:dual} from~\eqref{eq:crapo} and deduce~\ref{beta:dc} and~\ref{beta:sign} from~\ref{T:dc}--\ref{T:pos}.
Let $m'=|E(N)|\ge2$.
For~\ref{beta:dual}, using $r_{N^*}(A)=|A|+r_N(E(N)\setminus A)-r(N)$ together with $\sum_A(-1)^{|A|}=0$ and $\sum_A(-1)^{|A|}|A|=0$ (valid for $m'\ge2$), the substitution $A\mapsto E(N)\setminus A$ gives
\begin{align*}
 \sum_{A\subseteq E(N)}(-1)^{|A|}r_{N^*}(A)=\sum_{A\subseteq E(N)}(-1)^{|A|}r_N(E(N)\setminus A)=(-1)^{m'}\sum_{A\subseteq E(N)}(-1)^{|A|}r_N(A).
\end{align*}
Since $r(N^*)=m'-r(N)$, \eqref{eq:crapo} gives $\beta(N^*)=(-1)^{m'-r(N)}(-1)^{m'}(-1)^{r(N)}\beta(N)=\beta(N)$.
By definition $\beta(N)=[x^1y^0]\,T_N(x,y)$, and by~\ref{T:dual} we have $[x^0y^1]\,T_N(x,y)=[x^1y^0]\,T_{N^*}(x,y)=\beta(N^*)=\beta(N)$.

Part~\ref{beta:dc} follows by extracting the coefficient of $x^1y^0$ in $T_N=T_{N\setminus e}+T_{N/e}$.
For~\ref{beta:sign}, $\beta(N)\ge0$ by~\ref{T:pos}.
If $N=N_1\oplus N_2$ with $E(N_1),E(N_2)\ne\varnothing$, then $T_N=T_{N_1}T_{N_2}$ by~\ref{T:sum} and $T_{N_1}(0,0)=T_{N_2}(0,0)=0$ by \Cref{subsec:tutte}, so $T_N(x,0)$ has no linear term and $\beta(N)=0$.
For connected $N$ we induct on $m'\ge2$.
When $m'=2$, the two elements share a circuit, so $N\cong U_{1,2}$ with $T_N(x,y)=x+y$ and $\beta(N)=1$.
When $m'\ge3$, no element $e\in E(N)$ is a loop or a coloop because loops and coloops are singleton components.
By Tutte's connectivity theorem~\cite[Theorem~4.3.1]{Oxl11}, at least one of $N\setminus e$ and $N/e$ is connected on $m'-1\ge2$ elements, so its beta invariant is at least $1$ by the induction hypothesis, while the other has nonnegative beta invariant. Hence $\beta(N)\ge1$ by~\ref{beta:dc}.
\end{proof}

For $x,y\ge0$, define $A_N(x,y)$ to be the product over the connected components $C$ of $N$ of $(x+y)\beta(C)$ when $|E(C)|\ge2$, of $y$ when $C$ is a loop, and of $x$ when $C$ is a coloop, with $A_N(x,y)=1$ when $E(N)=\varnothing$.

\begin{lemma}\label{lem:beta-product}
Let $N$ be a connected matroid with $|E(N)|\ge2$, let $e\in E(N)$, and let $N'$ be $N/e$ or $N\setminus e$.
For each connected component $C$ of $N'$, let $\beta'(C)=\beta(C)$ if $|E(C)|\ge2$ and $\beta'(C)=1$ otherwise.
Then
\begin{align*}
 \prod_C\beta'(C)\le\beta(N),
\end{align*}
where the product runs over the connected components $C$ of $N'$.
\end{lemma}

\begin{proof}
We reduce deletion to contraction by duality, factor $\beta(N)$ across the parallel pieces attached at $e$, and compare each factor with the corresponding component of $N/e$.
Since $(N\setminus e)^*=N^*/e$, the connected components of $N\setminus e$ are the duals of those of $N^*/e$, and \Cref{lem:beta-facts}\ref{beta:dual} preserves $\beta'$ on every component, so it suffices to treat $N'=N/e$.
Because $N$ is connected with $|E(N)|\ge2$, the element $e$ is not a loop.
Let $E_1,\dots,E_k$ be the ground sets of the connected components of $N/e$, and let $N_i=N|(E_i\cup\{e\})$, so that the component of $N/e$ on $E_i$ is $(N/e)|E_i=N_i/e$.

We first verify that each $N_i$ is connected.
For any $f\in E_i$, connectivity of $N$ provides a circuit $C_0$ of $N$ containing $e$ and $f$.
Since $e$ is not a loop, $C_0\setminus\{e\}$ is a circuit of $N/e$ containing $f$, and therefore $C_0\setminus\{e\}\subseteq E_i$.
Thus $C_0\subseteq E_i\cup\{e\}$ is a circuit of $N_i$ containing $e$ and $f$.
Because every element of $N_i$ lies in a circuit with $e$, the matroid $N_i$ is connected.

We next claim that $\beta(N)=\prod_{i=1}^k\beta(N_i)$, which is Brylawski's parallel-connection identity~\cite{Bry71}.
For $S\subseteq E(N)\setminus\{e\}$, let $S_i=S\cap E_i$.
Then $r_N(S\cup\{e\})-1=r_{N/e}(S)=\sum_{i=1}^k r_{N/e}(S_i)$ and $r(N)-1=\sum_{i=1}^k(r(N_i)-1)$.
Moreover $e\in\cl_N(S)$ if and only if $e\in\cl_{N_i}(S_i)$ for some $i$, since any circuit $C_0\subseteq S\cup\{e\}$ through $e$ yields a circuit $C_0\setminus\{e\}$ of $N/e$, which must lie in a single component $E_i$.
Pairing $S$ with $S\cup\{e\}$ in the subset expansion of $\chi_N(q)$, the two terms cancel whenever $e\in\cl_N(S)$, while for $e\notin\cl_N(S)$ (so $r_N(S\cup\{e\})=r_N(S)+1$) they sum to
\begin{align*}
 (-1)^{|S|}\bigl(q^{r(N)-r_N(S)}-q^{r(N)-r_N(S)-1}\bigr)=(-1)^{|S|}(q-1)\,q^{r(N)-1-\sum_{i=1}^k r_{N/e}(S_i)}.
\end{align*}
Because the condition $e\notin\cl_N(S)$ factors as the conjunction of $e\notin\cl_{N_i}(S_i)$ over $i=1,\dots,k$, and the same pairing applies inside each $N_i$, we obtain
\begin{align*}
 \frac{\chi_N(q)}{q-1}=\prod_{i=1}^k\frac{\chi_{N_i}(q)}{q-1}.
\end{align*}
Since $\chi_Q(1)=0$ for every nonempty matroid $Q$, evaluating at $q=1$ gives $\chi_N'(1)=\prod_{i=1}^k\chi_{N_i}'(1)$.
Applying~\eqref{eq:crapo} and $r(N)-1=\sum_{i=1}^k(r(N_i)-1)$ cancels all signs and proves $\beta(N)=\prod_{i=1}^k\beta(N_i)$.

Finally, if $|E_i|\ge2$, then $N_i$ is connected on at least three elements, so $e$ is neither a loop nor a coloop of $N_i$ and $\beta'(N_i/e)=\beta(N_i/e)\le\beta(N_i)$ by \Cref{lem:beta-facts}\ref{beta:dc} and~\ref{beta:sign}.
If $|E_i|=1$, then $N_i$ is connected on two elements, so $N_i\cong U_{1,2}$ and $\beta'(N_i/e)=1=\beta(N_i)$.
Multiplying over $i=1,\dots,k$ completes the proof.
\end{proof}

\begin{proposition}\label{prop:origin}
Let $N$ be a matroid and let $x,y\ge0$ satisfy $x+y\le1$.
Then
\begin{align*}
 A_N(x,y)\le T_N(x,y)\le A_N(x,y)\,(1+x+y)^{|E(N)|}.
\end{align*}
\end{proposition}

\begin{proof}
We reduce to connected matroids by multiplicativity and prove the upper bound by induction on $|E(N)|$.
Both $A_N(x,y)$ and $T_N(x,y)$ are multiplicative over connected components of $N$ by~\ref{T:sum}, and equality $T_N=A_N$ holds on the empty matroid, on a loop ($T_N=y$), and on a coloop ($T_N=x$).
Assume therefore that $N$ is connected on $m'=|E(N)|\ge2$ elements.
By~\ref{T:pos} and \Cref{lem:beta-facts}\ref{beta:dual}, keeping only the linear terms gives $T_N(x,y)\ge\beta(N)(x+y)=A_N(x,y)$.

For the upper bound, when $m'=2$ we have $N\cong U_{1,2}$ and $T_N(x,y)=x+y=A_N(x,y)$.
Now let $m'\ge3$ and fix $e\in E(N)$.
Since $N$ is connected on at least three elements, $e$ is neither a loop nor a coloop, so $T_N=T_{N\setminus e}+T_{N/e}$ by~\ref{T:dc}.
Applying the induction hypothesis to the components of $N\setminus e$ and $N/e$ yields $T_{N\setminus e}\le A_{N\setminus e}(1+x+y)^{m'-1}$ and $T_{N/e}\le A_{N/e}(1+x+y)^{m'-1}$, so it suffices to check that
\begin{align*}
 A_{N\setminus e}+A_{N/e}\le(1+x+y)\,(x+y)\,\beta(N).
\end{align*}
By Tutte's connectivity theorem~\cite[Theorem~4.3.1]{Oxl11}, at least one of $N\setminus e$ and $N/e$ is connected.
If both are connected, each has $m'-1\ge2$ elements, and \Cref{lem:beta-facts}\ref{beta:dc} gives
\begin{align*}
 A_{N\setminus e}+A_{N/e}=(x+y)\bigl(\beta(N\setminus e)+\beta(N/e)\bigr)=(x+y)\beta(N).
\end{align*}
Otherwise let $N_1$ be the connected minor among $\{N\setminus e,N/e\}$ and let $N_2$ be the disconnected one.
By \Cref{lem:beta-facts}\ref{beta:sign} and~\ref{beta:dc}, we have $\beta(N_2)=0$, $\beta(N_1)=\beta(N)$, and hence $A_{N_1}=(x+y)\beta(N)$.
Every component $C$ of $N_2$ contributes at most $(x+y)\beta'(C)$ to $A_{N_2}$ because $x,y\le x+y$.
Since $N_2$ has at least two components and $x+y\le1$, \Cref{lem:beta-product} gives
\begin{align*}
 A_{N_2}\le(x+y)^2\prod_C\beta'(C)\le(x+y)^2\beta(N).
\end{align*}
Adding the bounds for $A_{N_1}$ and $A_{N_2}$ yields the desired inequality.
\end{proof}

\begin{corollary}\label{cor:origin}
Let $N$ be a loopless, coloopless matroid on $n\ge2$ elements with $\kappa$ connected components, let $\eps_1\in(0,1)$ and $\eps_0=\eps_1/(8n)$, and let $x,y\ge0$ satisfy $0<x+y<\eps_0$.
Then $(x_1,y_1)=\frac{\eps_0}{x+y}(x,y)$ satisfies $x_1+y_1=\eps_0$, $\max(x_1,y_1)\ge\eps_0/2$, and
\begin{align*}
 e^{-\eps_1/8}\,T_N(x,y)\le\Bigl(\frac{x+y}{\eps_0}\Bigr)^\kappa T_N(x_1,y_1)\le e^{\eps_1/8}\,T_N(x,y).
\end{align*}
\end{corollary}

\begin{proof}
Because $N$ has no loops or coloops, every connected component $C$ of $N$ has $|E(C)|\ge2$.
Hence $A_N(x,y)=(x+y)^\kappa\prod_C\beta(C)$ and $A_N(x_1,y_1)=\eps_0^\kappa\prod_C\beta(C)$, so the unknown product $\prod_C\beta(C)$ cancels:
\begin{align*}
 \Bigl(\frac{x+y}{\eps_0}\Bigr)^\kappa A_N(x_1,y_1)=A_N(x,y).
\end{align*}
Since $x+y<\eps_0=x_1+y_1<1$, applying \Cref{prop:origin} at both $(x,y)$ and $(x_1,y_1)$ places both $T_N(x,y)$ and $((x+y)/\eps_0)^\kappa T_N(x_1,y_1)$ in the interval $[A_N(x,y),\,A_N(x,y)(1+\eps_0)^n]$, and $(1+\eps_0)^n\le e^{n\eps_0}=e^{\eps_1/8}$.
\end{proof}

\section{Simplicial fans, divisors, and the Cayley trick}\label{sec:fans}

The intersection formula for the Tutte polynomial~\cite{BEST23} involves many mixed degrees.
We recall how to compute degrees on fans and how they behave under changes of coordinates.
The Cayley identity in \Cref{lem:cayley} will allow us to combine the mixed degrees into a single top power.

\subsection{Chow rings and degrees}\label{subsec:degrees}

Let $W$ be a finite-dimensional real vector space equipped with a lattice $\Lambda$ of full rank.
A \emph{fan} $\Sigma$ in $W$ is a finite family of rational polyhedral cones closed under taking faces such that any two cones intersect in a common face. Let $|\Sigma|=\bigcup_{\sigma\in\Sigma}\sigma$ denote its support.
All fans considered in this subsection are \emph{simplicial}, meaning that every cone is generated by linearly independent rays.
For each ray $\rho$ of $\Sigma$, let $u_\rho\in\Lambda$ denote its primitive lattice generator.
For a cone $\sigma\in\Sigma$, let $\Lambda_\sigma=\Lambda\cap\spn(\sigma)$, and let $\mult(\sigma)$ be the index in $\Lambda_\sigma$ of the subgroup generated by $\{u_\rho:\rho\subseteq\sigma\}$.
A cone $\sigma$ is \emph{unimodular} if $\mult(\sigma)=1$.

A function $f\colon|\Sigma|\to\RR$ is \emph{piecewise linear} (PL) on $\Sigma$ if its restriction to every cone of $\Sigma$ is linear, and \emph{piecewise polynomial} if its restriction to every cone is a polynomial function.
For a ray $\rho$, its \emph{Courant function} $x_\rho$ is the unique PL function on $\Sigma$ satisfying $x_\rho(u_\rho)=1$ and $x_\rho(u_{\rho'})=0$ for all rays $\rho'\ne\rho$.
Every PL function $f$ on $\Sigma$ decomposes as $f=\sum_\rho f(u_\rho)x_\rho$, and a product of Courant functions vanishes identically unless their rays span a cone of $\Sigma$.
The \emph{Chow ring} $A^*(\Sigma)$ is the graded ring of piecewise polynomial functions on $\Sigma$ modulo the ideal generated by restrictions of linear functionals on $W$. It is generated as an $\RR$-algebra by the classes of the Courant functions~\cite{Bil89,Bri96}.

Suppose that $\Sigma$ is \emph{pure of dimension $e$}, so that every maximal cone has dimension $e$.
We say that $\Sigma$ is \emph{balanced with unit weights} if every cone $\tau\in\Sigma$ of dimension $e-1$ satisfies
\begin{align*}
 \sum_{\sigma\supset\tau}u_{\sigma/\tau}\in\spn(\tau),
\end{align*}
where the sum runs over maximal cones $\sigma\supset\tau$ and $u_{\sigma/\tau}\in\Lambda_\sigma$ is any lattice vector pointing into $\sigma$ whose coset generates $\Lambda_\sigma/\Lambda_\tau\cong\ZZ$.
For such a balanced fan there is a unique linear functional $\deg_\Sigma\colon A^e(\Sigma)\to\RR$ satisfying
\begin{align}\label{eq:degree}
 \deg_\Sigma(x_{\rho_1}\cdots x_{\rho_e})=\frac1{\mult(\sigma)}
\end{align}
whenever $\rho_1,\dots,\rho_e$ are the rays of a maximal cone $\sigma\in\Sigma$~\cite{FS97}, \cite[Section~3.1]{ADH23}.
For PL functions $f_1,\dots,f_e$ on $\Sigma$, we let $\deg_\Sigma(f_1\cdots f_e)$ be the degree of the product of their Chow classes. It is symmetric and multilinear, and vanishes whenever some $f_i$ extends to a linear functional on $W$.

Given two full-rank lattices $\Lambda_1,\Lambda_2$ in the same $e$-dimensional real subspace $U$, we define their \emph{covolume ratio} $[\covol(\Lambda_1):\covol(\Lambda_2)]$ to be $|\det M|$, where the columns of $M\in\RR^{e\times e}$ express a $\ZZ$-basis of $\Lambda_1$ in a $\ZZ$-basis of $\Lambda_2$.
This quantity is independent of the chosen $\ZZ$-bases and agrees with $\covol(\Lambda_1)/\covol(\Lambda_2)$ with respect to any Lebesgue measure on $U$.

\begin{lemma}\label{lem:fan-facts}
Let $\Sigma$ be a simplicial fan in $(W,\Lambda)$, pure of dimension $e$ and balanced with unit weights.
\begin{enumerate}[label=(\alph*)]
\item\label{fan:top} For every $k\ge0$, the group $A^k(\Sigma)$ is spanned by the squarefree products $x_{\rho_1}\cdots x_{\rho_k}$ over $k$-tuples of distinct rays spanning a cone of $\Sigma$.
In particular, $A^e(\Sigma)$ is spanned by such products over maximal cones, and $A^k(\Sigma)=0$ for $k>e$.
\item\label{fan:refine} Let $\Sigma'$ be a simplicial fan with $|\Sigma'|=|\Sigma|$ such that every cone of $\Sigma'$ lies in a cone of $\Sigma$.
Then $\Sigma'$ is pure of dimension $e$ and balanced with unit weights, every PL function on $\Sigma$ is PL on $\Sigma'$, and $\deg_{\Sigma'}(f_1\cdots f_e)=\deg_\Sigma(f_1\cdots f_e)$ for all PL functions $f_1,\dots,f_e$ on $\Sigma$.
\item\label{fan:product} If $\Sigma_1$ in $(W_1,\Lambda_1)$ and $\Sigma_2$ in $(W_2,\Lambda_2)$ are simplicial fans, pure of dimensions $e_1$ and $e_2$ and balanced with unit weights, then $\Sigma_1\times\Sigma_2$ in $(W_1\times W_2,\Lambda_1\times\Lambda_2)$ is simplicial, pure of dimension $e_1+e_2$, and balanced with unit weights.
\item\label{fan:iso} Let $\Sigma'$ be a simplicial fan in $(W',\Lambda')$, pure of dimension $e$ and balanced with unit weights, and let $\Phi\colon W'\to W$ be a linear isomorphism mapping the cones of $\Sigma'$ bijectively onto the cones of $\Sigma$.
Suppose there is a constant $C>0$ such that $[\covol(\Phi(\Lambda'_{\sigma'})):\covol(\Lambda_{\Phi(\sigma')})]=C$ on $\spn(\Phi(\sigma'))$ for every maximal cone $\sigma'\in\Sigma'$.
Then for all PL functions $f_1,\dots,f_e$ on $\Sigma$,
\begin{align*}
 \deg_{\Sigma'}\bigl((f_1\circ\Phi)\cdots(f_e\circ\Phi)\bigr)=C\,\deg_\Sigma(f_1\cdots f_e).
\end{align*}
\end{enumerate}
\end{lemma}

Two simplicial fans with the same support admit a common simplicial refinement.
Balancing also descends from a refinement, as the quotient lattices agree at a relative interior point of each original facet away from the lower-dimensional faces of the refinement.
Thus~\ref{fan:refine} defines a common degree $\deg_{|\Sigma|}$ for functions that are PL on some simplicial refinement of the support.
We also write $\deg_\Sigma$ for this degree.

\begin{proof}
We establish parts~\ref{fan:top}--\ref{fan:iso} in order, deferring only the refinement equality of degrees in~\ref{fan:refine} until after \Cref{lem:divisors} to avoid circularity.

For~\ref{fan:top}, $A^k(\Sigma)$ is spanned by products $x_{\rho_1}\cdots x_{\rho_k}$ whose rays lie in a common cone $\sigma$.
If such a product has a repeated ray, say $\rho_1=\rho_2$, simpliciality of $\sigma$ yields a linear functional $\ell$ on $W$ with $\ell(u_{\rho_1})=1$ and $\ell(u_\rho)=0$ for all rays $\rho\subseteq\sigma$ other than $\rho_1$.
Since $\ell=\sum_\rho\ell(u_\rho)x_\rho$ on $|\Sigma|$, modulo linear functionals we have
\begin{align*}
 x_{\rho_1}\cdots x_{\rho_k}\equiv -\sum_{\rho\not\subseteq\sigma}\ell(u_\rho)\,x_\rho\,x_{\rho_2}\cdots x_{\rho_k}.
\end{align*}
Every nonzero summand has its rays in a common cone and contains strictly more distinct rays than $x_{\rho_1}\cdots x_{\rho_k}$.
Iterating at most $k$ times expresses every class in $A^k(\Sigma)$ as a linear combination of products of $k$ distinct rays spanning a $k$-dimensional cone.
No cone has dimension greater than $e$, and $e$-dimensional cones are maximal.

For~\ref{fan:refine}, the cones of $\Sigma'$ inside each maximal cone of $\Sigma$ cover that cone, so $\Sigma'$ is pure of dimension $e$.
An $(e-1)$-dimensional cone $\tau'$ of $\Sigma'$ that meets the interior of a maximal cone $\sigma\in\Sigma$ separates two maximal cones of $\Sigma'$ within $\spn(\sigma)$, whose quotient generators can be chosen opposite to each other, so $\tau'$ is balanced.
An $(e-1)$-dimensional cone $\tau'$ of $\Sigma'$ contained in an $(e-1)$-dimensional cone $\tau\in\Sigma$ has $\spn(\tau')=\spn(\tau)$ and lies in a unique maximal cone $\sigma'\in\Sigma'$ inside each maximal cone $\sigma\supset\tau$ of $\Sigma$, with $\Lambda_{\sigma'}=\Lambda_\sigma$ and $\Lambda_{\tau'}=\Lambda_\tau$, so balancing at $\tau'$ inherits directly from $\tau$.
Linearity on cones of $\Sigma$ implies linearity on cones of $\Sigma'$. The equality of degrees is proved after \Cref{lem:divisors}.

For~\ref{fan:product}, an $(e_1+e_2-1)$-dimensional cone of $\Sigma_1\times\Sigma_2$ has the form $\tau_1\times\sigma_2$ or $\sigma_1\times\tau_2$, where $\sigma_i$ is maximal in $\Sigma_i$ and $\dim\tau_i=e_i-1$.
Choosing quotient vectors $(u_{\sigma_1'/\tau_1},0)$ for $\sigma_1'\supset\tau_1$ in the first case and $(0,u_{\sigma_2'/\tau_2})$ for $\sigma_2'\supset\tau_2$ in the second reduces balancing to $\Sigma_1$ and $\Sigma_2$.

For~\ref{fan:iso}, let $\sigma'$ be a maximal cone of $\Sigma'$ with rays $\rho'_1,\dots,\rho'_e$, and let $\sigma=\Phi(\sigma')$ have corresponding rays $\rho_1,\dots,\rho_e$, so $\Phi(u_{\rho'_i})=a_iu_{\rho_i}$ with $a_i>0$.
Then $x_{\rho_i}\circ\Phi=a_ix_{\rho'_i}$, giving
\begin{align*}
 \deg_{\Sigma'}\bigl((x_{\rho_1}\circ\Phi)\cdots(x_{\rho_e}\circ\Phi)\bigr)=\frac{\prod_{i=1}^e a_i}{\mult(\sigma')}.
\end{align*}
Fix any Lebesgue measure on $\spn(\sigma)$.
The sublattice generated by $\{\Phi(u_{\rho'_i})\}_{i=1}^e$ has covolume $\mult(\sigma')\,\covol(\Phi(\Lambda'_{\sigma'}))$ and also covolume $(\prod_{i=1}^e a_i)\mult(\sigma)\,\covol(\Lambda_\sigma)$.
Since $\covol(\Phi(\Lambda'_{\sigma'}))=C\,\covol(\Lambda_\sigma)$, dividing gives $(\prod_{i=1}^e a_i)/\mult(\sigma')=C/\mult(\sigma)$.
Because pullback by $\Phi$ preserves linear functionals and maps maximal cones bijectively, the claim follows from~\ref{fan:top}.
\end{proof}

\subsection{Divisors and positive cycles}\label{subsec:divisors}

To establish refinement invariance and degree monotonicity for convex support functions, we use the tropical divisors of Allermann and Rau~\cite{AR10}.
A \emph{weighted fan} $\Upsilon$ of dimension $e$ in $(W,\Lambda)$ is a rational polyhedral fan, pure of dimension $e$, equipped with real weights $\omega_\Upsilon(\sigma)$ on its $e$-dimensional cones $\sigma$.
It is \emph{positive} if $\omega_\Upsilon(\sigma)\ge0$ for all $\sigma$, and \emph{balanced} if for every $(e-1)$-dimensional cone $\tau\in\Upsilon$,
\begin{align*}
 \sum_{\sigma\supset\tau}\omega_\Upsilon(\sigma)\,u_{\sigma/\tau}\in\spn(\tau),
\end{align*}
with $u_{\sigma/\tau}\in\Lambda_\sigma$ as in \Cref{subsec:degrees}.
A \emph{refinement} of $\Upsilon$ is a weighted fan $\Upsilon'$ with $|\Upsilon'|=|\Upsilon|$ whose cones lie in cones of $\Upsilon$ and whose $e$-dimensional cones inherit the weight of the $e$-dimensional cone of $\Upsilon$ containing them.

For a PL function $f$ on $\Upsilon$ and a cone $\sigma\in\Upsilon$, let $f_\sigma\colon W\to\RR$ be a linear functional agreeing with $f$ on $\sigma$.
The \emph{divisor} $f\cdot\Upsilon$ consists of the cones of $\Upsilon$ of dimension at most $e-1$.
By definition~\cite[Definition~3.4]{AR10}, the weight at each $(e-1)$-dimensional cone $\tau$ is
\begin{align}\label{eq:divisor-weight}
 \omega_{f\cdot\Upsilon}(\tau)=\sum_{\sigma\supset\tau}\omega_\Upsilon(\sigma)\,f_\sigma(u_{\sigma/\tau})-f_\tau\Bigl(\sum_{\sigma\supset\tau}\omega_\Upsilon(\sigma)\,u_{\sigma/\tau}\Bigr).
\end{align}
When $e=1$ and $\tau=\{0\}$, we call $\omega_{f\cdot\Upsilon}(\{0\})$ the \emph{degree} of $f\cdot\Upsilon$.
Cones of weight $0$ may be omitted, and we let $f_1\cdots f_k\cdot\Upsilon$ denote $f_1\cdot(f_2\cdot(\cdots(f_k\cdot\Upsilon)\cdots))$.

\begin{lemma}\label{lem:divisors}
Let $\Upsilon$ be a balanced weighted fan of dimension $e\ge1$ in $(W,\Lambda)$, and let $f$ and $g$ be PL on $\Upsilon$.
\begin{enumerate}[label=(\alph*)]
\item\label{div:basic} The weights~\eqref{eq:divisor-weight} are independent of the choices of $f_\sigma$, $f_\tau$, and $u_{\sigma/\tau}$, and $f\cdot\Upsilon$ is balanced.
Moreover $(f+g)\cdot\Upsilon=f\cdot\Upsilon+g\cdot\Upsilon$ and $f\cdot\Upsilon=0$ whenever $f$ is linear on $W$.
For $e\ge2$ we have $f\cdot(g\cdot\Upsilon)=g\cdot(f\cdot\Upsilon)$.
If $\Upsilon'$ refines $\Upsilon$, then $f\cdot\Upsilon'$ refines $f\cdot\Upsilon$ after discarding cones with zero weight.
In particular, the weight is zero on each $(e-1)$-dimensional cone of $\Upsilon'$ that is not contained in an $(e-1)$-dimensional cone of $\Upsilon$.
\item\label{div:positive} If $\Upsilon$ is positive and $f$ is the restriction to $|\Upsilon|$ of a convex function on $W$, then $f\cdot\Upsilon$ is positive.
\item\label{div:curve} If $e=1$, then the degree of $f\cdot\Upsilon$ equals $\sum_\rho\omega_\Upsilon(\rho)\,f(u_\rho)$, summed over the rays $\rho$ of $\Upsilon$ with primitive generators $u_\rho$.
\item\label{div:degree} If $\Sigma'$ is a simplicial fan, pure of dimension $e$ and balanced with unit weights, then for all PL functions $f_1,\dots,f_e$ on $\Sigma'$, the Chow degree $\deg_{\Sigma'}(f_1\cdots f_e)$ equals the degree of $f_1\cdots f_e\cdot\Sigma'$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~\ref{div:basic} for integral weights and integral slopes is~\cite[Remarks~3.5--3.6 and Proposition~3.7]{AR10}. Clearing denominators gives the rational case by bilinearity of~\eqref{eq:divisor-weight}, and the real case follows because both the balancing equations and the PL compatibility equations have rational coefficients, so real solutions are $\RR$-linear combinations of rational ones.

For~\ref{div:positive}, extend $f$ to a finite convex function on $W$, fix an $(e-1)$-dimensional cone $\tau$, and pick $v$ in the relative interior of $\tau$.
Let $\ell(w)=f_\tau(w)+c$ be an affine supporting functional to $f$ at $v$, so $\ell\le f$ on $W$ and $\ell(v)=f(v)$.
Evaluating $\ell\le f$ at $0$ and $2v$ using $f(0)=0$ and $f(2v)=2f(v)$ gives $c\le 0$ and $2f_\tau(v)+c\le 2f_\tau(v)+2c$, whence $c=0$.
Thus $f-f_\tau\ge0$ on $W$ and $(f-f_\tau)(v)=0$. Since $f-f_\tau$ is linear on $\tau$ and $v$ lies in the relative interior of $\tau$, the functional $f_\tau$ agrees with $f$ on $\tau$.
By~\ref{div:basic}, we may add a large lattice vector in the relative interior of $\tau$ to each $u_{\sigma/\tau}$ so that $u_{\sigma/\tau}\in\sigma$, where $f_\sigma=f$.
Then~\eqref{eq:divisor-weight} becomes
\begin{align*}
 \omega_{f\cdot\Upsilon}(\tau)=\sum_{\sigma\supset\tau}\omega_\Upsilon(\sigma)\,(f-f_\tau)(u_{\sigma/\tau})\ge0.
\end{align*}
For~\ref{div:curve}, the unique $0$-dimensional cone is $\tau=\{0\}$, where choosing $f_\tau=0$ and $u_{\rho/\{0\}}=u_\rho$ in~\eqref{eq:divisor-weight} yields $\sum_\rho\omega_\Upsilon(\rho)f(u_\rho)$.

For~\ref{div:degree}, expand every PL function in the Courant functions.
By~\ref{div:basic}, the divisor product is multilinear, symmetric, and zero if one factor is linear.
It is also zero on a monomial whose rays lie in no common cone.
Indeed, when we multiply by $x_\rho$, a nonzero weight at $\tau$ requires a cone $\sigma\supset\tau$ of nonzero previous weight containing $\rho$, by~\eqref{eq:divisor-weight}.
Tracing back through these nested cones gives a cone containing all the rays.
Thus the reduction in \Cref{lem:fan-facts}\ref{fan:top} applies to both degrees, and it suffices to check a squarefree monomial for a maximal cone.

Let $\sigma_k$ be the cone on the first $k$ of its rays $\rho_1,\dots,\rho_e$.
In applying $x_{\rho_k}$ to compute the weight at $\sigma_{k-1}$, only $\sigma_k$ contributes, since $x_{\rho_k}$ vanishes on all other incident $k$-dimensional cones.
In a lattice basis for $\sigma_k$ extending one for $\sigma_{k-1}$ by an inward generator, the last coordinate of $u_{\rho_k}$ is $\mult(\sigma_k)/\mult(\sigma_{k-1})$, by expanding the determinant of the primitive ray generators along its last row.
Hence $x_{\rho_k}(u_{\sigma_k/\sigma_{k-1}})=\mult(\sigma_{k-1})/\mult(\sigma_k)$, where the quotient generator is chosen in $\sigma_k$.
Starting with unit weight at $\sigma_e$ and proceeding down to $\sigma_0=\{0\}$, these factors telescope to $1/\mult(\sigma_e)$, as in~\eqref{eq:degree}.
\end{proof}

\begin{proof}[Proof of degree invariance in \Cref{lem:fan-facts}\ref{fan:refine}]
Give both $\Sigma$ and its simplicial refinement $\Sigma'$ unit weights.
By \Cref{lem:divisors}\ref{div:degree}, $\deg_\Sigma(f_1\cdots f_e)$ and $\deg_{\Sigma'}(f_1\cdots f_e)$ equal the degrees of $f_1\cdots f_e\cdot\Sigma$ and $f_1\cdots f_e\cdot\Sigma'$.
Iterating \Cref{lem:divisors}\ref{div:basic} shows that the $0$-dimensional weighted fan $f_1\cdots f_e\cdot\Sigma'$ refines $f_1\cdots f_e\cdot\Sigma$, so both assign the same weight to $\{0\}$.
\end{proof}

\subsection{Bergman fans}\label{subsec:bergman}

For a finite set $E$, let $W_E=\RR^E/\RR\ind$ with quotient lattice $\ZZ^E/\ZZ\ind$, where $\ind$ is the all-ones vector, and for $A\subseteq E$ let $e_A\in W_E$ be the coset of the indicator vector of $A$.
Let $N$ be a nonempty loopless matroid on $E$.
Its (fine) \emph{Bergman fan} $\Sigma_N$ in $W_E$ consists of the cones $\cone\{e_{F_1},\dots,e_{F_k}\}$ indexed by chains $\varnothing\subsetneq F_1\subsetneq\cdots\subsetneq F_k\subsetneq E$ of nonempty proper flats of $N$~\cite{AK06}.
It is unimodular, pure of dimension $r(N)-1$, and balanced with unit weights~\cite[Definition~3.2 and Proposition~5.2]{AHK18}, with support equal to the \emph{tropical linear space}
\begin{align*}
 \Trop(N)=\Bigl\{z\in W_E:\min_{i\in C}z_i\text{ is attained at least twice for every circuit }C\text{ of }N\Bigr\}.
\end{align*}
Because the circuits of $N_1\oplus N_2$ are the circuits of $N_1$ and $N_2$ on their disjoint ground sets, $\Trop(N_1\oplus N_2)$ consists of the cosets whose restrictions lie in $\Trop(N_1)$ and $\Trop(N_2)$ (and we identify its Bergman fan structure below in \Cref{lem:lift}).

For each $i\in E$, the PL function $\alpha_i(z)=z_i-\min_{j\in E}z_j$ on $\Sigma_N$ satisfies $\alpha_i(e_F)=1$ if $i\in F$ and $0$ otherwise, so $\alpha_i=\sum_{F\ni i}x_{e_F}$.
Different elements $i,i'\in E$ give functions differing by the linear coordinate functional $z_i-z_{i'}$ on $W_E$. Let $\alpha_N\in A^1(\Sigma_N)$ denote their common Chow class.

\begin{lemma}\label{lem:alpha-degree}
For every nonempty loopless matroid $N$, we have $\deg_{\Sigma_N}\bigl(\alpha_N^{\,r(N)-1}\bigr)=1$.
\end{lemma}

\begin{proof}
Let $r=r(N)$.
If $r=1$, then $\Sigma_N=\{0\}$ and the empty product has degree $1$.
Suppose $r\ge2$.
For any chain $F_1\subsetneq\cdots\subsetneq F_k$ of nonempty proper flats and any element $i\in E\setminus F_k$, a flat containing $i$ forms a chain with $F_1,\dots,F_k$ only if it strictly contains $F_k$, so
\begin{align*}
 x_{e_{F_1}}\cdots x_{e_{F_k}}\alpha_i=\sum_{\substack{F\supsetneq F_k\\ i\in F}}x_{e_{F_1}}\cdots x_{e_{F_k}}x_{e_F}.
\end{align*}
Expanding $\alpha_N^{r-1}$ one factor at a time and choosing, in each surviving term $x_{e_{F_1}}\cdots x_{e_{F_k}}$, a representative $\alpha_{i_{k+1}}$ with $i_{k+1}\in E\setminus F_k$ yields a sum of maximal-cone monomials $x_{e_{F_1}}\cdots x_{e_{F_{r-1}}}$, each of degree $1$ by unimodularity.
Every surviving chain has $r_N(F_k)=k$ for $1\le k\le r-1$, which forces $F_k=\cl_N(F_{k-1}\cup\{i_k\})$ recursively from $F_0=\varnothing$.
Thus a single maximal cone survives, giving degree $1$.
\end{proof}

\subsection{The Cayley identity}\label{subsec:cayley}

\begin{lemma}\label{lem:cayley}
Let $\Sigma$ be a simplicial fan in $(W,\Lambda)$, pure of dimension $e$ and balanced with unit weights, and let $\varphi_1,\varphi_2$ be PL functions on $\Sigma$ taking rational values on $\Lambda\cap|\Sigma|$.
On $|\Sigma|\times\RR\subseteq W\times\RR$ with lattice $\Lambda\times\ZZ$, define $\zeta(w,t)=\max\{\varphi_1(w),\,\varphi_2(w)+t\}$.
\begin{enumerate}[label=(\alph*)]
\item\label{cayley:fan} There is a simplicial fan $\widehat\Sigma$ with support $|\Sigma|\times\RR$, pure of dimension $e+1$ and balanced with unit weights, on which $\zeta$ and all pullbacks of PL functions on $\Sigma$ are PL.
\item\label{cayley:degree} For $1\le q\le e+1$ and PL functions $f_1,\dots,f_{e+1-q}$ on $\Sigma$ pulled back along the projection $|\Sigma|\times\RR\to|\Sigma|$,
\begin{align*}
 \deg_{|\Sigma|\times\RR}\bigl(f_1\cdots f_{e+1-q}\,\zeta^q\bigr)=\deg_\Sigma\Bigl(f_1\cdots f_{e+1-q}\sum_{i+j=q-1}\varphi_1^i\varphi_2^j\Bigr).
\end{align*}
\item\label{cayley:zero} Every product of $e+1$ PL functions pulled back from $\Sigma$ has degree $0$ on $|\Sigma|\times\RR$.
\end{enumerate}
\end{lemma}

\begin{proof}
We construct $\widehat\Sigma$ by subdividing $|\Sigma|\times\RR$ along the graph of $\varphi_1-\varphi_2$, derive a quadratic relation for $\zeta$ in $A^*(\widehat\Sigma)$, and evaluate products with the upward vertical ray.
For each cone $\sigma\in\Sigma$, let $\widehat\sigma=\{(w,\varphi_1(w)-\varphi_2(w)):w\in\sigma\}$, which is rational because $\varphi_1-\varphi_2$ is rational on lattice points.
Setting $v_\pm=(0,\pm1)$, the cones $\widehat\sigma$, $\widehat\sigma+\RR_{\ge0}v_+$, and $\widehat\sigma+\RR_{\ge0}v_-$ for $\sigma\in\Sigma$ form a simplicial fan $\widehat\Sigma$, pure of dimension $e+1$, with support $|\Sigma|\times\RR$.
Since $|\Sigma|\times\RR$ is also the support of the product of $\Sigma$ with the one-dimensional fan $\{\{0\},\RR_{\ge0},\RR_{\le0}\}$, which is balanced with unit weights by \Cref{lem:fan-facts}\ref{fan:product}, $\widehat\Sigma$ is balanced with unit weights by \Cref{lem:fan-facts}\ref{fan:refine}.
Both $\zeta$ and all pullbacks from $\Sigma$ are linear on every cone of $\widehat\Sigma$, proving~\ref{cayley:fan}.

Let $x_\pm$ be the Courant functions of the rays $\RR_{\ge0}v_\pm$ in $\widehat\Sigma$.
Both $\zeta-\varphi_1$ and $\zeta-\varphi_2-t$ vanish on every ray of $\widehat\sigma$, while $(\zeta-\varphi_1)(v_+)=1$, $(\zeta-\varphi_1)(v_-)=0$, $(\zeta-\varphi_2-t)(v_+)=0$, and $(\zeta-\varphi_2-t)(v_-)=1$.
Hence $\zeta-\varphi_1=x_+$ and $\zeta-\varphi_2-t=x_-$.
Because $t$ is linear on $W\times\RR$ and $\RR_{\ge0}v_+$ and $\RR_{\ge0}v_-$ span no common cone, we obtain
\begin{align*}
 (\zeta-\varphi_1)(\zeta-\varphi_2)=x_+x_-=0\quad\text{in }A^*(\widehat\Sigma).
\end{align*}
Let $h_j=\sum_{i=0}^j\varphi_1^i\varphi_2^{j-i}$ for $j\ge0$ and $h_{-1}=0$.
Using $(\varphi_1+\varphi_2)h_{q-1}-\varphi_1\varphi_2h_{q-2}=h_q$, induction on $q\ge1$ gives $\zeta^q=h_{q-1}\zeta-\varphi_1\varphi_2h_{q-2}$ in $A^*(\widehat\Sigma)$.

We next show that $\deg_{\widehat\Sigma}(x_+c)=\deg_\Sigma(c)$ for every class $c\in A^e(\Sigma)$ pulled back to $\widehat\Sigma$.
By \Cref{lem:fan-facts}\ref{fan:top}, it suffices to take $c=x_{\rho_1}\cdots x_{\rho_e}$ for the rays of a maximal cone $\sigma\in\Sigma$.
Let $d_i\ge1$ be the least integer with $d_i(\varphi_1(u_{\rho_i})-\varphi_2(u_{\rho_i}))\in\ZZ$, so the primitive generator of the ray of $\widehat\sigma$ over $\rho_i$ is $\widehat u_i=d_i(u_{\rho_i},\varphi_1(u_{\rho_i})-\varphi_2(u_{\rho_i}))$.
The pullback of $x_{\rho_i}$ evaluates to $d_i$ on $\widehat u_i$ and to $0$ on all other rays of $\widehat\Sigma$, so it equals $d_i x_{\RR_{\ge0}\widehat u_i}$.
Meanwhile $\{\widehat u_1,\dots,\widehat u_e,v_+\}$ generates the same subgroup of $\Lambda_\sigma\times\ZZ$ as $\{(d_i u_{\rho_i},0)\}_{i=1}^e\cup\{v_+\}$, which has index $\mult(\sigma)\prod_{i=1}^e d_i$.
By~\eqref{eq:degree},
\begin{align*}
 \deg_{\widehat\Sigma}(x_+c)=\frac{\prod_{i=1}^e d_i}{\mult(\sigma)\prod_{i=1}^e d_i}=\frac1{\mult(\sigma)}=\deg_\Sigma(c).
\end{align*}
Finally, pullback along $|\Sigma|\times\RR\to|\Sigma|$ is a graded ring homomorphism $A^*(\Sigma)\to A^*(\widehat\Sigma)$, and $A^{e+1}(\Sigma)=0$ by \Cref{lem:fan-facts}\ref{fan:top}.
This proves~\ref{cayley:zero}, and for $\xi=f_1\cdots f_{e+1-q}$ it gives $\xi\varphi_1\varphi_2h_{q-2}=0$ and $\xi h_{q-1}\varphi_1=0$ in $A^{e+1}(\widehat\Sigma)$.
Substituting $\zeta=\varphi_1+x_+$ yields
\begin{align*}
 \xi\zeta^q=\xi h_{q-1}(\varphi_1+x_+)-\xi\varphi_1\varphi_2h_{q-2}=x_+\,\xi h_{q-1}\quad\text{in }A^{e+1}(\widehat\Sigma),
\end{align*}
whose degree on $\widehat\Sigma$ equals $\deg_\Sigma(\xi h_{q-1})$, proving~\ref{cayley:degree}.
\end{proof}

\section{Representing the Tutte value as one support degree}\label{sec:lifted}

Let $M$ be a loopless, coloopless matroid on a ground set $E$ of size $n\ge2$, with rank $r=r(M)$ and corank $s=n-r$ (so $1\le r,s\le n-1$).
In this section we express $y^{n-2}T_M(x,y)$ for any rational $x\in[0,1]$ and $y\in(0,1]$ as the top degree of a single rational polyhedral support function on the Bergman fan of $\widetilde M=U_{n,n}\oplus M^*\oplus M$.
The coefficients in the formula of Berget, Eur, Spink, and Tseng~\cite{BEST23} degenerate at $x=0$ and $x=1$.
We change coordinates so that the change in covolume cancels the singular factors, and then apply \Cref{lem:cayley} twice to combine the three support functions (\Cref{prop:one-degree}).
On passing to $\Sigma_{\widetilde M}$, the resulting function is bounded below by $y/(12n)$ on the entire unit sphere, uniformly in $x$ (\Cref{lem:lift,lem:radii}).
This gives the degree formula at both endpoints by continuity and supplies the bounds needed for the algorithm.

\subsection{From mixed degrees to one support degree}\label{subsec:mixed-to-one}

Identify $W_E=\RR^E/\RR\ind$ with the zero-sum hyperplane $\{u\in\RR^E:\sum_{i\in E}u_i=0\}$ via $v+\RR\ind\mapsto v-(\frac1n\sum_{j\in E}v_j)\ind$, carrying the projected lattice of $\ZZ^E/\ZZ\ind$.
On the unit-weight product cycle
\begin{align*}
 Y_0=W_E\times\Trop(M^*)\times\Trop(M),\qquad \dim Y_0=2n-3,
\end{align*}
with zero-sum coordinates $(u,w,z)$, define the three convex functions
\begin{align*}
 \beta(u,w,z)=\max_{i\in E}u_i,\qquad
 \delta(u,w,z)=-\min_{i\in E}(u_i+w_i),\qquad
 \epsilon(u,w,z)=-\min_{i\in E}(-u_i+z_i).
\end{align*}
Equipping $W_E$ with the braid fan $\Sigma_{U_{n,n}}$, we compute degrees on a common simplicial refinement of $Y_0$ on which $\beta$, $\delta$, and $\epsilon$ are PL.

\begin{lemma}\label{lem:mixed-degrees}
For all real $b,c,e>0$,
\begin{align}\label{eq:mixed-degrees}
 \sum_{i+p+q=2n-3}\deg_{Y_0}(\beta^i\delta^p\epsilon^q)\,b^ic^pe^q
 =c^{s-1}e^{r-1}\frac{(b+c)^r e^s}{b}\,T_M\Bigl(\frac b{b+c},\frac b e\Bigr).
\end{align}
\end{lemma}

\begin{proof}
We specialise the tautological class formula of Berget, Eur, Spink, and Tseng~\cite{BEST23}.
Let $X_E$ be the permutohedral variety and $S_M,Q_M$ the tautological subbundle and quotient bundle \emph{classes} of $M$.
Since $M$ is loopless and coloopless, \cite[Theorem~9.7]{BEST23} identifies the image of the unit-weight cycle $Y_0$ under the lattice automorphism
\begin{align*}
 (u,w,z)\longmapsto (u,u+w,-u+z)
\end{align*}
with the biprojective class $\mathcal P_M=[\mathbb P(Q_M^\vee)\times_{X_E}\mathbb P(S_M)]$ in the Chow ring of $X_E\times\mathbb P^{n-1}\times\mathbb P^{n-1}$.
The theorem uses a unimodular subdivision, where the unit weight evaluates each squarefree top-degree Courant monomial on a maximal cone of the cycle to $1$.
By \Cref{lem:fan-facts}\ref{fan:top} and~\ref{fan:refine}, this agrees with our degree.

In zero-sum coordinates, $\max_i u_i=\frac1n\sum_k(\max_i u_i-u_k)$ represents the Cremona divisor $\beta$.
The functions $\delta$ and $\epsilon$ are the pullbacks of the two hyperplane classes, represented by the negative minima of the corresponding coordinates.

By~\cite[Definition~9.1]{BEST23},
\begin{align*}
 \mathcal P_M=\sum_{k=0}^r\sum_{\ell=0}^s c_k(S_M^\vee)c_\ell(Q_M)\delta^{r-k}\epsilon^{s-\ell},
\end{align*}
where we also use $\delta,\epsilon$ for the hyperplane classes.
Each projective space has dimension $n-1$, so integrating against $\beta^i\delta^p\epsilon^q$ gives zero unless $r-k+p=n-1$ and $s-\ell+q=n-1$.
The projection formula therefore gives
\begin{align*}
 \deg_{Y_0}(\beta^i\delta^p\epsilon^q)=\deg_{X_E}\bigl(\beta^i c_{p-s+1}(S_M^\vee)c_{q-r+1}(Q_M)\bigr),
\end{align*}
with value $0$ if $p<s-1$ or $q<r-1$.
Setting $k=p-s+1\ge0$ and $\ell=q-r+1\ge0$ for the potentially nonzero terms, we have $i+k+\ell=(i+p+q)-(r+s)+2=(2n-3)-n+2=n-1$ and $c^pe^q=c^{s-1}e^{r-1}c^ke^\ell$.
Consequently, the left-hand side of~\eqref{eq:mixed-degrees} equals $c^{s-1}e^{r-1}\,t_M(0,b,c,e)$ in the notation of~\cite[Theorem~A]{BEST23}, which evaluates $t_M(0,b,c,e)$ to $\frac{(b+c)^re^s}{b}T_M(\frac{b}{b+c},\frac{b}{e})$.
\end{proof}

Now let $x\in[0,1]$ and $y\in(0,1]$ be rational.
On $Y_0$, define
\begin{align*}
 \psi_0(u,w,z)&=\max_{i\in E}(xy u_i-yw_i),\\
 \psi_1(u,w,z)&=\max_{i\in E}(-y(1-x)u_i-yw_i),\\
 \psi_2(u,w,z)&=\max_{i\in E}(xu_i-w_i-z_i).
\end{align*}
Because $\sum_{i\in E}u_i=\sum_{i\in E}w_i=\sum_{i\in E}z_i=0$, the $n$ linear forms inside each maximum sum to $0$, so $\psi_0,\psi_1,\psi_2\ge0$ everywhere on $Y_0$.
On $Y=Y_0\times\RR^2$ with the product lattice, define
\begin{align*}
 H(u,w,z,t_1,t_2)=\max\{\psi_0(u,w,z),\,\psi_1(u,w,z)+t_1,\,\psi_2(u,w,z)+t_2\}-\frac{t_1+t_2}{3}.
\end{align*}

\begin{proposition}\label{prop:one-degree}
For all rational $x\in(0,1)$ and $y\in(0,1]$,
\begin{align*}
 \deg_Y(H^{2n-1})=y^{n-2}T_M(x,y).
\end{align*}
\end{proposition}

\begin{proof}
We pull back~\eqref{eq:mixed-degrees} along a linear automorphism of $Y_0$ using \Cref{lem:fan-facts}\ref{fan:iso}, and then apply \Cref{lem:cayley} twice to fold the three supports into $H$.
Set $d_0=2n-3$ and $b=xy$, $c=y(1-x)$, $e=x$, all positive rationals since $x\in(0,1)$ and $y\in(0,1]$.
Consider the linear isomorphism $\Psi\colon W_E^3\to W_E^3$ defined by
\begin{align*}
 \Psi(u,w,z)=\Bigl(\frac{u}{y}-\frac{w}{xy},\,\frac{w}{xy(1-x)},\,\frac{z}{xy}\Bigr).
\end{align*}
Because the second and third components scale $\Trop(M^*)$ and $\Trop(M)$ by positive scalars, $\Psi$ maps $Y_0$ onto $Y_0$.
On the span of any maximal product cone $\sigma$ of $Y_0$, the matrix of $\Psi$ in a product lattice basis is block triangular with diagonal scalars $1/y$ (multiplicity $n-1$), $1/(xy(1-x))$ (multiplicity $s-1$), and $1/(xy)$ (multiplicity $r-1$).
Using $r+s=n$, every maximal cone $\sigma$ of a compatible simplicial refinement therefore has constant covolume ratio
\begin{align*}
 C&=[\covol(\Psi(\Lambda_\sigma)):\covol(\Lambda_{\Psi(\sigma)})]\\
 &=y^{-(n-1)}\bigl(xy(1-x)\bigr)^{-(s-1)}(xy)^{-(r-1)}
 =y^{-d_0}x^{-(n-2)}(1-x)^{-(s-1)}.
\end{align*}
Direct substitution into $\beta$, $\delta$, and $\epsilon$ gives $\Psi_u+\Psi_w=\frac{u}{y}+\frac{w}{y(1-x)}$ and $-\Psi_u+\Psi_z=-\frac{u}{y}+\frac{w+z}{xy}$. Multiplying by $yb=xy^2$, $yc=y^2(1-x)$, and $ye=xy$ yields
\begin{align*}
 (\psi_0,\psi_1,\psi_2)=y\,\bigl((b\beta)\circ\Psi,\,(c\delta)\circ\Psi,\,(e\epsilon)\circ\Psi\bigr).
\end{align*}
Since $\frac{b}{b+c}=x$, $\frac{b}{e}=y$, and
\begin{align*}
 c^{s-1}e^{r-1}\frac{(b+c)^r e^s}{b}=\bigl(y(1-x)\bigr)^{s-1}x^{r-1}\frac{y^r x^s}{xy}=x^{n-2}y^{n-2}(1-x)^{s-1},
\end{align*}
combining \Cref{lem:fan-facts}\ref{fan:iso} with \Cref{lem:mixed-degrees} cancels all negative powers of $x$ and $1-x$, giving
\begin{align*}
 \sum_{i+p+q=d_0}\deg_{Y_0}(\psi_0^i\psi_1^p\psi_2^q)
 =y^{d_0}C\,x^{n-2}y^{n-2}(1-x)^{s-1}T_M(x,y)
 =y^{n-2}T_M(x,y).
\end{align*}
Finally, subtracting the linear functional $(t_1+t_2)/3$ does not alter the Chow class of $H$.
Letting $\zeta(u,w,z,t_1)=\max\{\psi_0(u,w,z),\psi_1(u,w,z)+t_1\}$ on $Y_0\times\RR$ and applying \Cref{lem:cayley}\ref{cayley:degree} and~\ref{cayley:zero} twice (the $q=d_0+1$ term vanishing by~\ref{cayley:zero}) gives
\begin{equation*}
 \deg_Y(H^{d_0+2})
 =\sum_{q=0}^{d_0}\deg_{Y_0\times\RR}\bigl(\psi_2^q\zeta^{d_0+1-q}\bigr)
 =\sum_{i+p+q=d_0}\deg_{Y_0}(\psi_0^i\psi_1^p\psi_2^q)
 =y^{n-2}T_M(x,y).\qedhere
\end{equation*}
\end{proof}

\subsection{The lifted Bergman fan and endpoint coercivity}\label{subsec:lifted-matroid}

Let $E_0,E_1,E_2$ be three disjoint copies of $E$, let $i_k\in E_k$ denote the copy of $i\in E$, and consider the direct sum
\begin{align*}
 \widetilde M=U_{n,n}\oplus M^*\oplus M
\end{align*}
on $\widetilde E=E_0\sqcup E_1\sqcup E_2$.
Then $\widetilde M$ is loopless on $3n$ elements of rank $2n$, so its Bergman fan $\Sigma=\Sigma_{\widetilde M}$ has dimension $2n-1$.
For $A\subseteq\widetilde E$ with block intersections $A_k\subseteq E$, the rank function of $\widetilde M$ is
\begin{align}\label{eq:lifted-rank}
 r_{\widetilde M}(A)=|A_0|+|A_1|+r_M(E\setminus A_1)-r(M)+r_M(A_2).
\end{align}

Represent $W_{\widetilde E}=\RR^{\widetilde E}/\RR\ind$ by the zero-sum hyperplane $\{\xi\in\RR^{\widetilde E}:\sum_{j\in\widetilde E}\xi_j=0\}$ with Euclidean norm $\|\xi\|$.
Letting $\mu_k(\xi)=\frac1n\sum_{i\in E}\xi_{i_k}$ for the three block means (so $\mu_0+\mu_1+\mu_2=0$), define the linear isomorphism $\Phi\colon W_{\widetilde E}\to W_E^3\times\RR^2$ by
\begin{align*}
 \Phi(\xi)&=(u,w,z,t_1,t_2),\\
 u_i&=\xi_{i_0}-\mu_0,\quad w_i=\xi_{i_1}-\mu_1,\quad z_i=\xi_{i_2}-\mu_2,\quad
 t_1=\mu_0-\mu_1,\quad t_2=\mu_0-\mu_2.
\end{align*}
Its inverse sends $(u,w,z,t_1,t_2)$ to the zero-sum representative of $(u,w-t_1\ind,z-t_2\ind)$, and the circuit characterisation of $\Trop(\widetilde M)$ shows that $\Phi(|\Sigma|)=Y$.

\begin{lemma}\label{lem:lift}
Pullback along $\Phi$ preserves degrees of products of $2n-1$ PL functions on $Y$.
\end{lemma}

\begin{proof}
We verify \Cref{lem:fan-facts}\ref{fan:iso} with $C=1$ on every maximal cone $\sigma$ of $\Sigma$.
The cone $\sigma$ corresponds to a complete flag of $2n-1$ nonempty proper flats of $\widetilde M$.
Every flat of $\widetilde M$ is a disjoint union of flats of $U_{n,n}$, $M^*$, and $M$, and the rank rises by $1$ at each step, so the flag induces complete flags of proper flats in the three summands.
Because $\Sigma$ is unimodular, the cosets $e_F$ of the $2n-1$ proper flats in the full flag form a $\ZZ$-basis of $\Lambda_\sigma$. Taking consecutive differences shows that $\Lambda_\sigma$ is generated by the layer indicators of the flag, whose sum is $\ind\equiv0$.
Within each block $E_k$, the layer indicators generate the same subgroup as the proper-flat indicators of the restricted flag together with $e_{E_k}$.
Since $e_{E_0}=-e_{E_1}-e_{E_2}$ in $W_{\widetilde E}$, the $(n-1)+(s-1)+(r-1)+2=2n-1$ vectors consisting of the proper-flat indicators $e_{F_0},e_{F_1},e_{F_2}$ in the three blocks together with $e_{E_1}$ and $e_{E_2}$ form a $\ZZ$-basis of $\Lambda_\sigma$.
Under $\Phi$, their images are
\begin{align*}
 \Phi(e_{F_0})&=\bigl(e_F,0,0,\tfrac{|F|}{n},\tfrac{|F|}{n}\bigr),&
 \Phi(e_{F_1})&=\bigl(0,e_F,0,-\tfrac{|F|}{n},0\bigr),&
 \Phi(e_{F_2})&=\bigl(0,0,e_F,0,-\tfrac{|F|}{n}\bigr),\\
 \Phi(e_{E_1})&=(0,0,0,-1,0),&
 \Phi(e_{E_2})&=(0,0,0,0,-1).&&
\end{align*}
By unimodularity of the Bergman fans of $U_{n,n}$, $M^*$, and $M$, the three sets of proper-flat cosets together with $(0,0,0,1,0)$ and $(0,0,0,0,1)$ form a $\ZZ$-basis of the product lattice in $\spn(\Phi(\sigma))$.
In this basis the displayed images form a triangular matrix with diagonal entries $\pm1$, so $[\covol(\Phi(\Lambda_\sigma)):\covol(\Lambda_{\Phi(\sigma)})]=1$.
Passing to a common simplicial refinement on which the given PL functions are linear preserves maximal-cone spans and tangent lattices, so \Cref{lem:fan-facts}\ref{fan:iso} and~\ref{fan:refine} yield the lemma.
\end{proof}

For real $x\in[0,1]$ and $y\in(0,1]$, let $K\defeq H\circ\Phi$ on $W_{\widetilde E}$.
To describe its linear forms, let
\begin{align*}
 v^{(0)}&\defeq y(xu-w),&
 v^{(1)}&\defeq -y((1-x)u+w),&
 v^{(2)}&\defeq xu-w-z.
\end{align*}
Each vector has coordinate sum zero.
For any representative $\xi$, write $\bar\mu\defeq(\mu_0+\mu_1+\mu_2)/3$ for its overall mean.
Since $(t_1+t_2)/3=\mu_0-\bar\mu$, we obtain
\begin{align}\label{eq:target-vertices}
 K(\xi)=\max_{\substack{0\le k\le2\\i\in E}}
     \bigl(v^{(k)}_i-\mu_k+\bar\mu\bigr).
\end{align}
These $3n$ linear forms are invariant under adding a constant to all coordinates.
For rational $x=x_n/x_d$ and $y=y_n/y_d$, they have common denominator $3nx_dy_d$, including at $x=0$ and $x=1$.

\begin{lemma}\label{lem:radii}
Let $x\in[0,1]$ and $y\in(0,1]$ be real numbers, and set $\ell_0=y/(12n)$.
For every $\xi\in W_{\widetilde E}$,
\begin{align*}
 \ell_0\|\xi\|\le K(\xi)\le3\|\xi\|.
\end{align*}
\end{lemma}

\begin{proof}
Each $v^{(k)}_i$ is a combination of at most three centred coordinates in distinct blocks, with coefficients of absolute value at most $1$.
Its coefficient vector has squared norm at most $3(1-1/n)$ and is orthogonal to that of $\bar\mu-\mu_k$, of squared norm $2/(3n)$.
Thus every linear form in~\eqref{eq:target-vertices} has norm at most $3$, proving the upper bound.

For the lower bound take the zero-sum representative of $\xi$, so $\bar\mu=0$.
Let $a\in\RR^{3n}$ be the concatenation of $v^{(k)}-\mu_k\ind$ for $k=0,1,2$.
Then $a$ has coordinate sum zero and $K(\xi)=\max_j a_j$.
As $K(\xi)\ind-a$ is nonnegative, we have
\begin{align*}
 \|a\|\le\|K(\xi)\ind-a\|\le\|K(\xi)\ind-a\|_1=3nK(\xi).
\end{align*}
To recover the centred coordinates, use
\begin{align*}
 yu=v^{(0)}-v^{(1)},\qquad
 yw=-(1-x)v^{(0)}-xv^{(1)},\qquad
 yz=v^{(0)}-yv^{(2)}.
\end{align*}
The squared norms of the coefficient rows on the right are at most $2$, $1$, and $2$, respectively.
By Cauchy--Schwarz and orthogonality to the block means,
\begin{align*}
 y^2\|\xi\|^2
 &=y^2\biggl(\|u\|^2+\|w\|^2+\|z\|^2+n\sum_k\mu_k^2\biggr)\\
 &\le 5\sum_k\|v^{(k)}\|^2+n\sum_k\mu_k^2
 \le 5\|a\|^2.
\end{align*}
Hence $y\|\xi\|\le3\sqrt5\,nK(\xi)\le12nK(\xi)$.
\end{proof}

\begin{corollary}\label{cor:endpoint-degree}
For all rational $x\in[0,1]$ and $y\in(0,1]$,
\begin{align}\label{eq:one-degree}
 \deg_{|\Sigma|}(K^{2n-1})=y^{n-2}T_M(x,y).
\end{align}
\end{corollary}

\begin{proof}
For $x\in(0,1)$, \eqref{eq:one-degree} follows from \Cref{prop:one-degree,lem:lift}.
To extend~\eqref{eq:one-degree} to $x_0\in\{0,1\}$ with $y\in(0,1]$ fixed, let $K_x$ display the dependence on $x$ and let $D=2n-1$.
First observe that if $f\le g$ pointwise are PL functions on a positive balanced fan and $h_1,\dots,h_{D-1}$ are convex PL functions, then $h_1\cdots h_{D-1}\cdot\Sigma$ is a positive $1$-dimensional weighted fan by \Cref{lem:divisors}\ref{div:positive}, so $\deg_{|\Sigma|}((g-f)h_1\cdots h_{D-1})\ge0$ by \Cref{lem:divisors}\ref{div:curve} and~\ref{div:degree}.
Summing $(g-f)g^jf^{D-1-j}$ over $0\le j\le D-1$ gives $\deg_{|\Sigma|}(f^D)\le\deg_{|\Sigma|}(g^D)$ whenever $f,g$ are convex PL with $f\le g$.

Changing $x_0$ to $x$ in~\eqref{eq:target-vertices} changes each linear form by either $y(x-x_0)u_i$ or $(x-x_0)u_i$.
Thus $|K_x(\xi)-K_{x_0}(\xi)|\le |x-x_0|\,\|\xi\|$.
Since $K_{x_0}(\xi)\ge\ell_0\|\xi\|$ with $\ell_0=y/(12n)>0$ by \Cref{lem:radii}, any rational $x\in(0,1)$ with $\delta=|x-x_0|<\ell_0$ satisfies $(1-\delta/\ell_0)K_{x_0}\le K_x\le(1+\delta/\ell_0)K_{x_0}$ and therefore
\begin{align*}
 (1-\delta/\ell_0)^D\deg_{|\Sigma|}(K_{x_0}^D)\le\deg_{|\Sigma|}(K_x^D)\le(1+\delta/\ell_0)^D\deg_{|\Sigma|}(K_{x_0}^D).
\end{align*}
Letting rational $x\in(0,1)$ tend to $x_0$ and using continuity of $x\mapsto y^{n-2}T_M(x,y)$ proves~\eqref{eq:one-degree} at $x=x_0$.
\end{proof}

For the estimator in \Cref{sec:degree-ratio}, fix an element $e_0\in\widetilde E$ as the root and identify $\RR^{\widetilde E}/\RR\ind$ with $\RR^{\widetilde E\setminus\{e_0\}}\cong\RR^{3n-1}$ by setting the $e_0$-coordinate to $0$. Under this identification, $\ZZ^{\widetilde E}/\ZZ\ind$ corresponds to $\ZZ^{3n-1}$ and the image of $\Sigma_{\widetilde M}$ is the rooted Bergman fan $\Sigma_{\widetilde M,e_0}\subset\RR^{3n-1}$.
Let $T\colon\RR^{3n-1}\to W_{\widetilde E}$ map $p\in\RR^{3n-1}$ to the zero-sum representative of $(0,p)$, namely $(0,p)-\frac{1}{3n}(\sum_{j=1}^{3n-1}p_j)\ind$, and set $K_{\mathrm{root}}=K\circ T$.

\begin{lemma}\label{lem:rooted-tutte-support}
Let $M$ be loopless and coloopless on $n\ge2$ elements, and let $x\in[0,1]$ and $y\in(0,1]$ be rational.
Then $K_{\mathrm{root}}$ is the maximum of $3n$ rational linear forms on $\RR^{3n-1}$ obtained by setting $\xi_{e_0}=0$ in~\eqref{eq:target-vertices}, each of Euclidean norm at most $3$, and satisfies
\begin{align*}
 \frac{y}{36n^2}\|p\|\le K_{\mathrm{root}}(p)\le 3\|p\|\quad\text{for all }p\in\RR^{3n-1},\qquad
 \deg_{\Sigma_{\widetilde M,e_0}}\bigl(K_{\mathrm{root}}^{2n-1}\bigr)=y^{n-2}T_M(x,y).
\end{align*}
\end{lemma}

\begin{proof}
Because every coefficient vector $v\in\RR^{\widetilde E}$ in~\eqref{eq:target-vertices} has coordinate sum $0$, we have $\langle v,Tp\rangle=\langle v,(0,p)\rangle$, which drops the $e_0$-coordinate of $v$ without increasing its norm.
By Cauchy--Schwarz,
\begin{align*}
 \frac1{3n}\|p\|^2
 \le \|Tp\|^2
 =\|p\|^2-\frac1{3n}\biggl(\sum_{j=1}^{3n-1}p_j\biggr)^2
 \le \|p\|^2.
\end{align*}
The asserted norm bounds now follow from \Cref{lem:radii} and $\sqrt{3n}\le 3n$.
Finally, $T$ maps $\ZZ^{3n-1}$ bijectively onto the projected lattice of $W_{\widetilde E}$, so every maximal cone $\sigma$ of $\Sigma_{\widetilde M,e_0}$ satisfies $[\covol(T(\Lambda_{\sigma,\mathrm{root}})):\covol(\Lambda_{T(\sigma)})]=1$. By \Cref{lem:fan-facts}\ref{fan:iso} and \Cref{cor:endpoint-degree}, we conclude that $\deg_{\Sigma_{\widetilde M,e_0}}(K_{\mathrm{root}}^{2n-1})=\deg_{|\Sigma|}(K^{2n-1})=y^{n-2}T_M(x,y)$.
\end{proof}

\section{Coordinates and smooth interpolation on a Bergman fan}\label{sec:degree-ratio}

We now give a general algorithm for estimating the ratio of two degrees on a Bergman fan (\Cref{thm:degree-ratio}).
A reference function of degree one will let us estimate a single degree (\Cref{lem:unit-reference}).
We describe coordinates on each cone, show how small perturbations affect the underlying flag, and replace the two polyhedral functions by smooth approximations.
In \Cref{sec:compact-degree,sec:compact-finite,sec:compact-comparison,sec:compact-estimator} we sample from distributions associated with the interpolation between these two approximations.

Let $M_0$ be a nonempty loopless matroid of rank $D+1$ on a ground set $E_0=\{0,1,\dots,g-1\}$ of size $g$, where $D\ge2$, and set $g_0=g-1\ge2$.
Fix element $0$ as the root, and identify $\RR^{E_0}/\RR\ind$ with $\RR^{g_0}$ (and $\ZZ^{E_0}/\ZZ\ind$ with $\ZZ^{g_0}$) by setting coordinate $0$ to $0$.
Let
\begin{align*}
 \Sigma_0=\Sigma_{M_0,0}\subset\RR^{g_0}
\end{align*}
denote the fine rooted Bergman fan of $M_0$, which is unimodular, pure of dimension $D$, and balanced with unit weights.
Each maximal cone $\sigma$ of $\Sigma_0$ is indexed by a complete flag $\varnothing=F_0\subsetneq F_1\subsetneq\cdots\subsetneq F_D\subsetneq E_0$ of proper flats of $M_0$.
Below we reserve $d=D-1\ge1$ for the dimension of a compact section of $\Sigma_0$.

Suppose we are given two lists of rational linear forms on $\RR^{g_0}$ defining support functions
\begin{align}\label{ss:support-input}
 K_j(x)=\max_{1\le i\le m_j}\ell_{j,i}(x)\qquad(j\in\{0,1\},\ m_j\le m),
\end{align}
together with rational numbers $R_0\ge1$ and $0<\ell\le1$ such that every coefficient vector of $\ell_{j,i}$ has Euclidean norm at most $R_0$ and, for both $j\in\{0,1\}$,
\begin{align}\label{ss:global-coercivity}
 \ell\|x\|\le K_j(x)\le R_0\|x\|\qquad\text{for all }x\in\RR^{g_0}.
\end{align}
Let $\mathcal D_j=\deg_{\Sigma_0}(K_j^D)$ for $j\in\{0,1\}$. \Cref{lem:unit-reference} below shows that $\mathcal D_j\ge\ell^D>0$.

\begin{theorem}\label{thm:degree-ratio}
Given a loopless matroid $M_0$ of rank $D+1$ ($D\ge2$) on $g$ elements by a rank oracle, two rational support lists~\eqref{ss:support-input} satisfying~\eqref{ss:global-coercivity} with rational bounds $R_0\ge1$ and $0<\ell\le1$, and a rational accuracy parameter $0<\eta\le1/8$, there is a randomised algorithm (\Cref{alg:degree-ratio}) that outputs a positive rational $\widehat R$ with the following guarantees.
\begin{enumerate}[label=(\alph*)]
\item\label{dr:acc} With probability at least $0.97$,
\begin{align}\label{gc:ratio-guarantee}
 \Bigl|\log\widehat R-\log\frac{\mathcal D_1}{\mathcal D_0}\Bigr|<\frac{\eta}{4}.
\end{align}
\item\label{dr:cost} On every outcome of its random bits, the numbers of rank queries, bit operations, and random coin flips used by the algorithm are bounded by a polynomial in $g$, $D$, $m$, $R_0$, $\ell^{-1}$, $\eta^{-1}$, and the input bit lengths.
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:small-dim}
The assumption $D\ge2$ covers every call made by \Cref{alg:square}, where $n\ge2$ gives $D=2n-1\ge3$.
For completeness, when $D=0$ the fan $\Sigma_0=\{0\}$ is a point and $\mathcal D_1/\mathcal D_0=1$, while when $D=1$ the loopless rank-$2$ matroid $M_0$ has at most $g$ rank-$1$ flats $F=\cl_{M_0}(\{e\})$, so $\mathcal D_j=\sum_F K_j(u_F)$ can be evaluated exactly in $O(g^2)$ rank queries by \Cref{lem:divisors}\ref{div:curve} and~\ref{div:degree}.
\end{remark}

\subsection{The unit-degree reference support}\label{subsec:unit-reference}

For $x=(x_1,\dots,x_{g_0})\in\RR^{g_0}$, set $x_0=0$ and define the polyhedral support function
\begin{align*}
 \gamma(x)=\frac1g\sum_{i=0}^{g-1}x_i-\min_{0\le i<g}x_i.
\end{align*}

\begin{lemma}\label{lem:unit-reference}
The function $\gamma$ is the maximum of $g$ rational linear forms on $\RR^{g_0}$, each of Euclidean norm at most $1$, and satisfies
\begin{align*}
 \frac{\|x\|}{g^2}\le\frac{\|x\|}{g\sqrt{g-1}}\le\gamma(x)\le\|x\|\quad\text{for all }x\in\RR^{g_0},\qquad
 \deg_{\Sigma_0}(\gamma^D)=1.
\end{align*}
In particular, any support $K_j$ satisfying~\eqref{ss:global-coercivity} obeys $\mathcal D_j=\deg_{\Sigma_0}(K_j^D)\ge\ell^D>0$.
\end{lemma}

\begin{proof}
Expressing $\gamma(x)$ as $\max_{0\le k<g}\bigl(\frac1g\sum_{i=1}^{g_0}x_i-x_k\bigr)$, the $k=0$ coefficient vector in $\RR^{g_0}$ has squared norm $g_0/g^2<1$, and each $k\ge1$ coefficient vector has squared norm $(1-1/g)^2+(g_0-1)/g^2=1-(g+1)/g^2<1$.
Thus every listed linear form has norm at most $1$ and $\gamma(x)\le\|x\|$.

For the lower bound, let $v_i\defeq x_i-\min_j x_j$ for $0\le i<g$.
Since $v_i\ge0$ and $\sum_i v_i=g\gamma(x)$, we have $|x_i|=|v_i-v_0|\le g\gamma(x)$.
This gives $\|x\|\le g\sqrt{g-1}\,\gamma(x)\le g^2\gamma(x)$.

Finally, $\gamma(x)$ differs from the rooted hyperplane representative $-\min_{0\le i<g}x_i$ by the linear functional $\frac1g\sum_{i=1}^{g_0}x_i$, so \Cref{lem:alpha-degree} and \Cref{lem:fan-facts}\ref{fan:iso} give $\deg_{\Sigma_0}(\gamma^D)=1$.
By~\eqref{ss:global-coercivity} and $\gamma(x)\le\|x\|$, we have $K_j\ge\ell\gamma$ pointwise on $\Sigma_0$, and repeated one-slot degree monotonicity (\Cref{lem:divisors}\ref{div:positive}--\ref{div:degree}) gives $\mathcal D_j\ge\ell^D\deg_{\Sigma_0}(\gamma^D)=\ell^D$.
\end{proof}

\subsection{Cone coordinates, greedy thresholds, and local flag completions}\label{subsec:cone-coords}

For a maximal cone $\sigma$ of $\Sigma_0$ indexed by $\varnothing=F_0\subsetneq F_1\subsetneq\cdots\subsetneq F_D\subsetneq E_0$, let $U_\sigma\in\{-1,0,1\}^{g_0\times D}$ be the matrix whose $i$-th column $U_{\sigma,i}$ is the rooted indicator of $F_i$, obtained from $\ind_{F_i}\in\{0,1\}^{E_0}$ by subtracting its $0$-coordinate from every entry and deleting coordinate $0$.

\begin{lemma}\label{lem:cone-coordinates}
The cone coordinates have the following properties.
\begin{enumerate}[label=(\alph*)]
\item\label{cc:basis} For every maximal cone $\sigma$, the columns of $U_\sigma$ form a $\ZZ$-basis of $\Lambda_\sigma=\ZZ^{g_0}\cap\spn(\sigma)$, every $x\in\sigma$ decomposes uniquely as
\begin{align*}
 x=U_\sigma\alpha,\qquad \alpha=(\alpha_1,\dots,\alpha_D)\in\RR_{\ge0}^D,
\end{align*}
and for every $\alpha\in\RR^D$,
\begin{align}\label{gc:coordinate-bounds}
 \|U_\sigma\|\le\sqrt{g_0D},\qquad \|\alpha\|\le 2\|U_\sigma\alpha\|\le\sqrt{2D}\,\|U_\sigma\alpha\|.
\end{align}
\item\label{cc:lipschitz} Extend each $x\in\Sigma_0$ to $\widetilde x=(0,x_1,\dots,x_{g_0})\in\RR^{E_0}$ and define the greedy thresholds
\begin{align*}
 \tau_j(x)=\max\Bigl\{\min_{e\in I}\widetilde x_e:I\subseteq E_0\text{ independent in }M_0,\,|I|=j\Bigr\}\qquad(1\le j\le D+1).
\end{align*}
If $x=U_\sigma\alpha$ with $\alpha\in\RR_{\ge0}^D$, then $\alpha_i=\tau_i(x)-\tau_{i+1}(x)$ for every $1\le i\le D$.
In particular, $\alpha(x)$ is independent of the maximal cone $\sigma$ containing $x$, and for all $x,x'\in\Sigma_0$,
\begin{align}\label{gc:global-coordinates}
 |\alpha_i(x)-\alpha_i(x')|\le 2\|x-x'\|_\infty\qquad(1\le i\le D).
\end{align}
\item\label{cc:flag-change} If $x\in\sigma$ and $x'\in\sigma'$ for maximal cones $\sigma,\sigma'$ whose rank-$i$ flats satisfy $F_i(\sigma)\ne F_i(\sigma')$, then
\begin{align*}
 \alpha_i(x)\le 2\|x-x'\|_\infty.
\end{align*}
\end{enumerate}
\end{lemma}

\begin{proof}
We prove the three parts in turn using the block partition $B_k=F_{k+1}\setminus F_k$ ($0\le k\le D$, with $F_{D+1}=E_0$), in which every block $B_k$ is nonempty because $r_{M_0}(F_{k+1})-r_{M_0}(F_k)=1$.

For~\ref{cc:basis}, any vector $z\in\ZZ^{g_0}\cap\spn(\sigma)$ extends with $z_0=0$ to an integer vector constant on each block $B_k$, which is an integer linear combination of $\ind_{F_1},\dots,\ind_{F_D},\ind_{E_0}$ and hence in rooted coordinates an integer combination of the columns of $U_\sigma$.
Each column $U_{\sigma,i}$ has entries in $\{-1,0,1\}$ and squared norm at most $g_0$, so $\|U_\sigma\|_{\mathrm{op}}\le\|U_\sigma\|_{\mathrm{F}}\le\sqrt{g_0D}$.
Now let $\alpha\in\RR^D$ and set $L_k=\sum_{i=k+1}^D\alpha_i$ for $0\le k\le D$ (with $L_D=0$).
Let $k_0\in\{0,\dots,D\}$ be the unique index with $0\in B_{k_0}$, and set $\widetilde L_k=L_k-L_{k_0}$.
For $x=U_\sigma\alpha$, every element $e\in B_k\setminus\{0\}$ has coordinate $x_e=\widetilde L_k$.
Because $\widetilde L_{k_0}=0$ and $|B_k\setminus\{0\}|=|B_k|\ge1$ for every $k\ne k_0$, we have $\sum_{k=0}^D\widetilde L_k^2\le\sum_{k\ne k_0}|B_k|\widetilde L_k^2=\|x\|^2$.
Taking successive differences recovers $\alpha_i=L_{i-1}-L_i=\widetilde L_{i-1}-\widetilde L_i$ and gives
\begin{align*}
 \|\alpha\|^2
 &=\sum_{i=1}^D(\widetilde L_{i-1}-\widetilde L_i)^2\\
 &\le 2\sum_{i=1}^D(\widetilde L_{i-1}^2+\widetilde L_i^2)\\
 &\le 4\sum_{k=0}^D\widetilde L_k^2
 \le 4\|x\|^2.
\end{align*}
This proves~\eqref{gc:coordinate-bounds} since $D\ge2$.

For~\ref{cc:lipschitz}, when $\alpha\in\RR_{\ge0}^D$ the levels $\widetilde L_0\ge\widetilde L_1\ge\cdots\ge\widetilde L_D$ are nonincreasing.
Since $r_{M_0}(F_j)=j$, the flat $F_j=\bigcup_{k=0}^{j-1}B_k$ contains an independent set $I_j$ of size $j$ on which $\widetilde x_e\ge\widetilde L_{j-1}$, so $\tau_j(x)\ge\widetilde L_{j-1}$.
Conversely, no independent set $I$ of size $j$ can be contained in $F_{j-1}$ because $r_{M_0}(F_{j-1})=j-1$, so $I$ meets some $B_k$ with $k\ge j-1$ and satisfies $\min_{e\in I}\widetilde x_e\le\widetilde L_{j-1}$.
Thus $\tau_j(x)=\widetilde L_{j-1}$ for $1\le j\le D+1$, and $\tau_i(x)-\tau_{i+1}(x)=\widetilde L_{i-1}-\widetilde L_i=\alpha_i$.
Because each $I\mapsto\min_{e\in I}\widetilde x_e$ is $1$-Lipschitz in $\ell_\infty$ and $\widetilde x_0=\widetilde x'_0=0$, we have $|\tau_j(x)-\tau_j(x')|\le\|x-x'\|_\infty$, giving~\eqref{gc:global-coordinates}.

For~\ref{cc:flag-change}, suppose to the contrary that $F_i(\sigma)\ne F_i(\sigma')$ while $\alpha_i(x)>2\|x-x'\|_\infty$.
For every $e\in F_i(\sigma)$ and $f\in E_0\setminus F_i(\sigma)$, part~\ref{cc:lipschitz} gives $\widetilde x_e\ge\tau_i(x)$ and $\widetilde x_f\le\tau_{i+1}(x)=\tau_i(x)-\alpha_i(x)$, so perturbing to $x'$ leaves
\begin{align*}
 \widetilde x'_e\ge\tau_i(x)-\|x-x'\|_\infty>\tau_i(x)-\alpha_i(x)+\|x-x'\|_\infty\ge\widetilde x'_f.
\end{align*}
Since $F_i(\sigma)$ and $F_i(\sigma')$ are distinct flats of the same rank $i$, neither contains the other, so there exist $e\in F_i(\sigma)\setminus F_i(\sigma')$ and $f\in F_i(\sigma')\setminus F_i(\sigma)$.
On $\sigma'$, however, $f\in F_i(\sigma')$ and $e\notin F_i(\sigma')$ imply $\widetilde x'_f\ge\tau_i(x')\ge\tau_{i+1}(x')\ge\widetilde x'_e$, contradicting $\widetilde x'_e>\widetilde x'_f$.
\end{proof}

\begin{lemma}\label{lem:flag-completions}
Let $\sigma$ be a complete flag of proper flats of $M_0$ and let $I\subseteq\{1,\dots,D\}$ satisfy $1\le|I|\le2$.
The set of complete flags of proper flats agreeing with $\sigma$ on $\{1,\dots,D\}\setminus I$ has cardinality at most $g^2$ and can be enumerated without duplicates in $O(g^3)$ rank queries.
\end{lemma}

\begin{proof}
Let $\sigma=(\varnothing=F_0\subsetneq F_1\subsetneq\cdots\subsetneq F_D\subsetneq F_{D+1}=E_0)$.
If $I=\{i\}$, a valid replacement $F'_i$ is a rank-$i$ flat strictly between $F_{i-1}$ and $F_{i+1}$, so $F'_i=\cl_{M_0}(F_{i-1}\cup\{e\})$ for some $e\in F_{i+1}\setminus F_{i-1}$. There are at most $g$ choices of $e$, each closure takes $g$ rank queries, and deduplicating in canonical element order yields at most $g$ completions in $O(g^2)$ rank queries.
If $I=\{i,j\}$ with $j\ge i+2$, the intervals $[F_{i-1},F_{i+1}]$ and $[F_{j-1},F_{j+1}]$ decouple because $F_{i+1}\subseteq F_{j-1}$ is retained. Their disjoint element differences $F_{i+1}\setminus F_{i-1}$ and $F_{j+1}\setminus F_{j-1}$ give at most $(g/2)^2<g^2$ product completions in $O(g^2)$ rank queries.
Finally, if $I=\{i,i+1\}$, every valid pair $F_{i-1}\subsetneq F'_i\subsetneq F'_{i+1}\subsetneq F_{i+2}$ has $F'_i=\cl_{M_0}(F_{i-1}\cup\{e_1\})$ for some $e_1\in F_{i+2}\setminus F_{i-1}$ and $F'_{i+1}=\cl_{M_0}(F'_i\cup\{e_2\})$ for some $e_2\in F_{i+2}\setminus F'_i$, giving at most $g(g-1)<g^2$ completions in $O(g^3)$ rank queries.
\end{proof}

\subsection{The smooth support homotopy}\label{subsec:smooth-path}

Fix the accuracy parameter $0<\eta\le1/8$ of \Cref{thm:degree-ratio} and define
\begin{align}\label{ss:parameters}
 p=2\Bigl\lceil\frac{128Dm}{\eta}\Bigr\rceil+6,\qquad
 \rho=\frac{\eta\ell}{256D},\qquad
 B=16p^2(m+1)^3(R_0+1)^3(\ell^{-1}+1)^2.
\end{align}
Then $p\ge6$ is an even integer with $p\ge 256Dm/\eta$, and $0<\rho<1$.
With $z_+=\max\{z,0\}$, define on $\RR^{g_0}$ the smoothed endpoint supports and their linear homotopy
\begin{align}\label{ss:smooth-supports}
 \widetilde K_j(x)=\Bigl(\sum_{i=1}^{m_j}\bigl(\ell_{j,i}(x)_+\bigr)^p\Bigr)^{1/p},\qquad
 h_j(x)=\widetilde K_j(x)+\rho\|x\|,\qquad
 h_t(x)=(1-t)h_0(x)+th_1(x)
\end{align}
for $j\in\{0,1\}$ and $t\in[0,1]$.
Let $\mathbb S^{g_0-1}=\{x\in\RR^{g_0}:\|x\|=1\}$, and for each maximal cone $\sigma$ of $\Sigma_0$ let $\mathbb S_\sigma=\spn(U_\sigma)\cap\mathbb S^{g_0-1}$.
For any $1$-homogeneous $C^2$ function $h$ on $\RR^{g_0}\setminus\{0\}$ and $\theta\in\mathbb S_\sigma$, define the spherical operator $H_\sigma h(\theta)=\operatorname{Hess}_{\mathbb S_\sigma}h(\theta)+h(\theta)I$ on $T_\theta\mathbb S_\sigma=\spn(U_\sigma)\cap\theta^\perp$.

\begin{lemma}\label{lem:smooth-path}
For all $j\in\{0,1\}$ and $t\in[0,1]$, the functions $\widetilde K_j$ and $h_t$ are convex, positively $1$-homogeneous, and $C^3$ on $\RR^{g_0}\setminus\{0\}$, and satisfy
\begin{align}\label{ss:endpoint-sandwich-fn}
 K_j(x)\le h_j(x)\le\Bigl(1+\frac{3\eta}{256D}\Bigr)K_j(x)\qquad\text{for all }x\in\RR^{g_0}.
\end{align}
Moreover, at every $\theta\in\mathbb S_\sigma$ we have $H_\sigma h_t(\theta)=(D^2h_t(\theta))|_{T_\theta\mathbb S_\sigma}$, and uniformly over $\theta\in\mathbb S^{g_0-1}$, maximal cones $\sigma$, and $t\in[0,1]$,
\begin{align}\label{ss:uniform-support-bounds}
 \rho\le h_t(\theta)\le B,\qquad
 \|\nabla h_t(\theta)\|\le B,\qquad
 \rho I\preceq H_\sigma h_t(\theta)\preceq BI,\qquad
 \|D^3h_t(\theta)\|\le B,
\end{align}
together with $|\partial_t h_t(\theta)|\le 2B$ and $\|\partial_t H_\sigma h_t(\theta)\|\le 2B$.
\end{lemma}

\begin{proof}
Because the $\ell_p$ norm is convex and coordinatewise nondecreasing on $\RR_{\ge0}^{m_j}$ and each $x\mapsto\ell_{j,i}(x)_+$ is nonnegative, convex, and $1$-homogeneous, $\widetilde K_j$ and $h_t$ are convex and $1$-homogeneous.
By~\eqref{ss:global-coercivity}, $\max_i\ell_{j,i}(x)_+=K_j(x)\ge\ell\|x\|>0$ for $x\ne0$, and since $p\ge6$ each map $z\mapsto(z_+)^p$ is $C^3$ on $\RR$, so $\widetilde K_j$ and $h_t$ are $C^3$ on $\RR^{g_0}\setminus\{0\}$.
For $x\in\RR^{g_0}$, we have $K_j(x)\le\widetilde K_j(x)\le m^{1/p}K_j(x)$.
Using $\log m\le m$ and $p\ge 256Dm/\eta$ gives $m^{1/p}\le e^{\eta/(256D)}\le1+\frac{\eta}{128D}$, while $\rho\|x\|\le\frac{\eta\ell}{256D}\cdot\frac{K_j(x)}{\ell}=\frac{\eta}{256D}K_j(x)$. Adding the two bounds proves~\eqref{ss:endpoint-sandwich-fn}.

Next, along any unit-speed geodesic $\gamma(\tau)=\cos(\tau)\theta+\sin(\tau)u$ in $\mathbb S_\sigma$ ($u\in T_\theta\mathbb S_\sigma$, $\|u\|=1$), differentiating a $1$-homogeneous $C^2$ function $h$ twice at $\tau=0$ and applying Euler's identity $\langle\nabla h(\theta),\theta\rangle=h(\theta)$ gives
\begin{align*}
 \operatorname{Hess}_{\mathbb S_\sigma}h(\theta)[u,u]=D^2h(\theta)[u,u]-\langle\nabla h(\theta),\theta\rangle=D^2h(\theta)[u,u]-h(\theta),
\end{align*}
which identifies $H_\sigma h(\theta)$ with $(D^2h(\theta))|_{T_\theta\mathbb S_\sigma}$.

To bound the derivatives of $\widetilde K_j$ on $\mathbb S^{g_0-1}$, fix $j$, let $\lambda_i$ be the coefficient vector of $\ell_{j,i}$, and let $z_i=\ell_{j,i}(x)_+$, $s_j=\sum_{i=1}^{m_j}z_i^p=\widetilde K_j(x)^p$, $v=\sum_{i=1}^{m_j}z_i^{p-1}\lambda_i$, and $W_{\mathrm{mom}}=\sum_{i=1}^{m_j}z_i^{p-2}\lambda_i\lambda_i^T$.
Differentiating $\widetilde K_j=s_j^{1/p}$ twice gives
\begin{align}\label{ss:power-derivatives}
 \nabla\widetilde K_j=\widetilde K_j\frac{v}{s_j},\qquad
 D^2\widetilde K_j=(p-1)\widetilde K_j\Bigl(\frac{W_{\mathrm{mom}}}{s_j}-\frac{vv^T}{s_j^2}\Bigr).
\end{align}
Here $D^2\widetilde K_j\succeq0$ by Cauchy--Schwarz.
On $\|x\|=1$, Hölder's inequality and $\|\lambda_i\|\le R_0$ give $\|v\|\le R_0m^{1/p}s_j^{1-1/p}$ and $\|W_{\mathrm{mom}}\|\le R_0^2m^{2/p}s_j^{1-2/p}$, so $\widetilde K_j(x)\ge\ell$ implies
\begin{align*}
 \|\nabla\widetilde K_j\|\le m^{1/p}R_0\le mR_0,\qquad
 \|D^2\widetilde K_j\|\le\frac{pm^{2/p}R_0^2}{\widetilde K_j}\le\frac{pm^2R_0^2}{\ell}.
\end{align*}
Differentiating~\eqref{ss:power-derivatives} once more expresses $D^3\widetilde K_j$ as $\widetilde K_j$ times a combination of the normalised third moment $s_j^{-1}\sum_i z_i^{p-3}\lambda_i^{\otimes3}$ (coefficient $(p-1)(p-2)<p^2$), the three transpositions of $(W_{\mathrm{mom}}/s_j)\otimes(v/s_j)$ (each with coefficient smaller than $p^2$ in magnitude), and $(v/s_j)^{\otimes3}$ (coefficient $(2p-1)(p-1)<2p^2$).
By Hölder's inequality, each normalised moment product has norm at most $m^{3/p}R_0^3/\widetilde K_j^3$ on $\|x\|=1$, whence
\begin{align*}
 \|D^3\widetilde K_j(x)\|\le\frac{6p^2m^{3/p}R_0^3}{\widetilde K_j(x)^2}\le\frac{6p^2m^3R_0^3}{\ell^2}\qquad(\|x\|=1).
\end{align*}
Meanwhile, on $\|x\|=1$ the Euclidean norm $r(x)=\|x\|$ satisfies $\nabla r(x)=x$, $D^2r(x)=I-xx^T$ (which equals $I$ on $T_x\mathbb S_\sigma$), and $\|D^3r(x)\|=\sup_{\|u\|=\|u'\|=\|u''\|=1}|-(u\cdot u')(x\cdot u'')-(u\cdot u'')(x\cdot u')-(u'\cdot u'')(x\cdot u)+3(x\cdot u)(x\cdot u')(x\cdot u'')|\le6$.
Combining these bounds with $0<\rho<1$ and the definition of $B$ in~\eqref{ss:parameters} yields~\eqref{ss:uniform-support-bounds}, and $\partial_th_t=h_1-h_0$ then gives $|\partial_th_t|\le 2B$ and $\|\partial_tH_\sigma h_t\|\le 2B$.
\end{proof}

\section{The compact degree distribution and its Poincar\'e inequality}\label{sec:compact-degree}

We express the degree of $h_t^D$ as an integral over the spherical Bergman fan.
The fan may branch along a facet, so integration by parts on its cones produces several boundary terms there.
Balancing cancels these terms for smooth functions.
For a piecewise linear function the remaining term is exactly its tropical divisor (\Cref{lem:spherical-degree}).
This identifies the integral with the Chow degree and lets us deduce a Poincar\'e inequality from the Hodge index inequality (\Cref{lem:angular-poincare}).
We then transfer the measure to an affine section of each cone, where a determinant formula gives the density (\Cref{lem:section-law}).

\subsection{Spherical degrees and the smooth Hodge index inequality}\label{gp:hodge-foundation}

For each maximal cone $\sigma$ of $\Sigma_0$, let
\begin{align*}
 c_\sigma=\covol(\Lambda_\sigma)=\sqrt{\det(U_\sigma^TU_\sigma)}.
\end{align*}
For $(D-1)\times(D-1)$ symmetric matrices $A_2,\dots,A_D$, let $\operatorname{MD}_{D-1}(A_2,\dots,A_D)$ denote their mixed discriminant, normalised so that $\operatorname{MD}_{D-1}(A,\dots,A)=\det A$.

\begin{lemma}\label{lem:spherical-degree}
The following statements hold for the rooted Bergman fan $\Sigma_0$.
\begin{enumerate}[label=(\alph*)]
\item\label{sd:balance} For every $(D-1)$-dimensional cone $\tau\in\Sigma_0$, letting $\nu_{\sigma,\tau}\in\spn(\sigma)$ denote the inward unit normal to $\tau$ in $\spn(\sigma)$ for each maximal cone $\sigma\supset\tau$, we have
\begin{align}\label{gc:physical-balancing}
 \sum_{\sigma\supset\tau}c_\sigma\,\nu_{\sigma,\tau}=0.
\end{align}
\item\label{sd:formula} The degree on rational polyhedral supports extends continuously to convex $1$-homogeneous functions for uniform convergence on the unit sphere.
If $k_1,\dots,k_D$ are such functions of class $C^2$ away from the origin, then
\begin{align}\label{gc:spherical-degree}
 \deg_{\Sigma_0}(k_1\cdots k_D)=(D-1)!\sum_\sigma c_\sigma\int_{\sigma\cap\mathbb S^{g_0-1}}k_1(\theta)\operatorname{MD}_{D-1}\bigl(H_\sigma k_2(\theta),\dots,H_\sigma k_D(\theta)\bigr)\,d\mathbb S(\theta).
\end{align}
In particular, the smoothed endpoints $h_0,h_1$ of~\eqref{ss:smooth-supports} satisfy
\begin{align}\label{ss:endpoint-sandwich}
 1\le\frac{\deg_{\Sigma_0}(h_j^D)}{\mathcal D_j}\le e^{3\eta/256}\qquad(j\in\{0,1\}).
\end{align}
\item\label{sd:hodge} If $k$ is $1$-homogeneous, convex, and $C^2$ on $\RR^{g_0}\setminus\{0\}$ and $v$ is $1$-homogeneous and $C^2$ on $\RR^{g_0}\setminus\{0\}$, then defining $\deg_{\Sigma_0}(v^2k^{D-2})$ and $\deg_{\Sigma_0}(vk^{D-1})$ by the right-hand side of~\eqref{gc:spherical-degree} yields
\begin{align}\label{gc:repeated-hodge}
 \deg_{\Sigma_0}(v^2k^{D-2})\,\deg_{\Sigma_0}(k^D)\le\deg_{\Sigma_0}(vk^{D-1})^2.
\end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
We first express balancing in Euclidean coordinates.
We then show that integration by parts on the sphere gives the tropical divisor formula.
This identifies the integral with the Chow degree and allows us to pass the Hodge inequality to the limit.

\runin{Balancing.}
For the induction below, let $\Upsilon$ be any positive balanced fan of dimension $e\ge1$ in $\RR^{g_0}$, with weights $\omega_\sigma$.
Let $c_\sigma$ be the covolume of $\ZZ^{g_0}\cap\spn(\sigma)$ for every cone $\sigma$.
If $\tau$ is a facet of a maximal cone $\sigma$, adjoining a primitive quotient generator $u_{\sigma/\tau}$ to a lattice basis for $\tau$ gives a lattice basis for $\sigma$.
Hence the orthogonal projection of $u_{\sigma/\tau}$ onto $\spn(\tau)^\perp$ is $(c_\sigma/c_\tau)\nu_{\sigma,\tau}$.
Projecting the balancing relation gives
\begin{align}\label{eq:weighted-balance}
  \sum_{\sigma\supset\tau}\omega_\sigma c_\sigma\nu_{\sigma,\tau}=0.
\end{align}
For $\Upsilon=\Sigma_0$ all maximal cones have weight one, so this gives~\eqref{gc:physical-balancing} in part~\ref{sd:balance}.

\runin{Symmetry of the integral.}
Let $S_\sigma\defeq\sigma\cap\mathbb S^{g_0-1}$ and $j\defeq e-1$.
For $1$-homogeneous functions of class $C^2$ away from the origin, let
\begin{align*}
 I_\Upsilon(f_1,\dots,f_e)
 \defeq j!\sum_\sigma\omega_\sigma c_\sigma\int_{S_\sigma}
 f_1\operatorname{MD}_j(H_\sigma f_2,\dots,H_\sigma f_e)\,d\mathbb S.
\end{align*}
Here and below the sum runs over maximal cones, and the empty determinant is $1$.
Refining the fan leaves this integral unchanged.
For $e=1$ it equals $\sum_\sigma\omega_\sigma f_1(u_\sigma)$, since $c_\sigma=\|u_\sigma\|$ on each ray.

Suppose $e\ge2$.
We first take smooth functions $f,g,h$ away from the origin and write $h$ in each of the last $e-2$ positions.
On $\mathbb S_\sigma$ let $C_\sigma\defeq\operatorname{cof}(H_\sigma h)$, and write $\nabla_\sigma$ for the spherical gradient.
Differentiating the determinant gives
\begin{align}\label{eq:spherical-pair}
 I_\Upsilon(f,g,h,\dots,h)
  =(j-1)!\sum_\sigma\omega_\sigma c_\sigma\int_{S_\sigma}
  f\tr(C_\sigma H_\sigma g)\,d\mathbb S .
\end{align}
The tensor $C_\sigma$ is divergence-free.
Indeed, $H_\sigma h$ is the restriction of the ambient Hessian to the spherical tangent space.
Its covariant derivative is the restriction of $D^3h$, since the normal terms from differentiating tangent vectors are radial and $D^2h(\theta)\theta=0$.
Thus this derivative is symmetric in all three indices.
In the alternating expansion of a cofactor, differentiating any factor and summing over the row index gives zero by antisymmetry in that index and the row of the differentiated factor.

The difference of the integrands in~\eqref{eq:spherical-pair} upon interchanging $f$ and $g$ is the divergence of $f C_\sigma\nabla_\sigma g-g C_\sigma\nabla_\sigma f$.
Using the inward normal $\nu\defeq\nu_{\sigma,\tau}$, the resulting boundary integrand along $S_\tau$ is
\begin{align}\label{eq:green-fan}
  g\langle C_\sigma\nu,\nabla_\sigma f\rangle
  -f\langle C_\sigma\nu,\nabla_\sigma g\rangle .
\end{align}
At $\theta\in S_\tau$ let $T\defeq\spn(\tau)\cap\theta^\perp$ and $A\defeq D^2h(\theta)|_T$.
Expanding the last column of the cofactor matrix in the splitting $T\oplus\RR\nu$ gives
\begin{align}\label{ss:cofactor-flux}
 C_\sigma\nu=(\det A)\nu-\operatorname{cof}(A)P_TD^2h(\theta)\nu,
\end{align}
where $P_T$ denotes orthogonal projection and the second term is zero if $T=\{0\}$.
The right-hand side is a linear function of $\nu$ independent of the incident cone.
Since $C_\sigma\nu$ is tangent to $\mathbb S_\sigma$, we may use ambient gradients in~\eqref{eq:green-fan}.
Consequently the weighted sum of the boundary terms vanishes by~\eqref{eq:weighted-balance}.
This proves symmetry in the first two arguments.
Polarising in $h$ and using symmetry of the mixed discriminant gives full symmetry, first for smooth functions and then for $C^2$ functions by smooth approximation in $C^2$ on the sphere.

\runin{Continuity and the divisor formula.}
For convex arguments, $I_\Upsilon$ is increasing in its first argument.
Indeed, mixed discriminants of positive semidefinite matrices are nonnegative, as one sees by decomposing the matrices into rank-one summands and expanding the determinant into squares.
By symmetry the same holds in every argument.
Let $p_0(x)\defeq\|x\|$.
If all arguments are convex and bounded in absolute value by $L$ on the sphere, changing one by at most $\delta$ there changes $I_\Upsilon$ by at most $\delta L^{e-1}I_\Upsilon(p_0,\dots,p_0)$.
To see this, compare each of the two functions with the other plus $\delta p_0$ and bound the remaining arguments above by $Lp_0$.
Thus $I_\Upsilon$ extends continuously to all convex $1$-homogeneous functions under uniform convergence on the sphere.
Smooth convex approximants are obtained by averaging over rotations against a smooth approximate identity.

For now let $g,h$ be smooth convex supports.
Take a rational polyhedral support $f$ and refine $\Upsilon$ so that $f$ is linear on each cone.
In~\eqref{eq:spherical-pair} the integral still represents the extension when $f$ is in the first position, by uniform approximation there.
Apply the same integration by parts on each cone.
The interior term after swapping $f$ and $g$ is now zero since $H_\sigma f=0$.
In~\eqref{eq:green-fan} the term involving $\nabla_\sigma g$ still cancels.
The tangential derivative along $S_\tau$ of $f$ is common to all incident cones, so the second term of~\eqref{ss:cofactor-flux} also cancels by~\eqref{eq:weighted-balance}.
Writing $f_\sigma$ and $f_\tau$ for linear extensions as in~\eqref{eq:divisor-weight}, we obtain
\begin{align*}
 \sum_{\sigma\supset\tau}\omega_\sigma c_\sigma
    \langle C_\sigma\nu_{\sigma,\tau},\nabla_\sigma f\rangle
 &= (\det A)\sum_{\sigma\supset\tau}\omega_\sigma c_\sigma
      (f_\sigma-f_\tau)(\nu_{\sigma,\tau})\\
 &= (\det A)c_\tau\sum_{\sigma\supset\tau}
       \omega_\sigma(f_\sigma-f_\tau)(u_{\sigma/\tau})\\
 &= (\det A)c_\tau\omega_{f\cdot\Upsilon}(\tau).
\end{align*}
The first equality uses balancing to subtract $f_\tau$ and the second uses the projected quotient generator.
Since $A=H_\tau h$, the factor $(j-1)!$ in~\eqref{eq:spherical-pair} is precisely the factorial in dimension $e-1$.
Polarisation and continuity therefore give
\begin{align*}
 I_\Upsilon(f,f_2,\dots,f_e)=I_{f\cdot\Upsilon}(f_2,\dots,f_e)
\end{align*}
for all remaining convex arguments.
The new fan is positive and balanced by \Cref{lem:divisors}.
Iteration down to rays identifies $I_{\Sigma_0}$ on rational polyhedral supports with their Chow degree by \Cref{lem:divisors}\ref{div:curve} and~\ref{div:degree}.
Every convex $1$-homogeneous function is the support function of a compact convex set, which can be approximated in Hausdorff distance by rational polytopes.
This proves~\eqref{gc:spherical-degree}.
Monotonicity and~\eqref{ss:endpoint-sandwich-fn} yield~\eqref{ss:endpoint-sandwich}, since $(1+3\eta/(256D))^D\le e^{3\eta/256}$.

\runin{The Hodge inequality.}
The fine Bergman fan of a loopless matroid is Lefschetz by Adiprasito, Huh, and Katz~\cite[Theorems~6.19 and~8.8]{AHK18}, including for disconnected matroids.
Choose a permutohedron whose normal fan is the braid fan in rooted coordinates.
Add it to the Minkowski sum of the polytopes of the given rational polyhedral supports.
Refine the resulting normal fan to a simplicial projective fan, for instance by successive stellar subdivisions.
Its subfan on $|\Sigma_0|$ refines $\Sigma_0$, since the original Bergman fan is a subfan of the permutohedral fan.
Both fans have nonempty ample cones by restriction of strictly convex support functions.
Hence the refinement is Lefschetz by Ardila, Denham, and Huh~\cite[Theorem~1.6]{ADH23}.
Convex supports on the refinement are limits of ample classes, by adding a vanishing positive multiple of a strictly convex support.
Thus~\cite[Theorem~5.29]{ADH23} gives~\eqref{gc:repeated-hodge} for polyhedral $k$ and every difference $v$ of two polyhedral supports, with the same degrees by \Cref{lem:fan-facts}\ref{fan:refine}.

For $v$ as in~\ref{sd:hodge}, choose $L$ so large that $v+Lp_0$ is positive on the unit sphere and its ambient Hessian is positive semidefinite there.
This is possible by compactness, since $D^2p_0$ is the identity on the tangent space and both Hessians annihilate the radial direction.
Then $v+Lp_0$ is convex, also on lines through the origin by positivity and homogeneity.
Approximate $v+Lp_0$, $Lp_0$, and $k$ uniformly on the sphere by rational polyhedral supports.
Expanding the difference $v=(v+Lp_0)-Lp_0$ by multilinearity and passing to the limit proves~\eqref{gc:repeated-hodge}.
\end{proof}

\subsection{The angular degree measure and its Poincar\'e inequality}\label{subsec:angular-poincare}

For $t\in[0,1]$, each maximal cone $\sigma$, and $\theta\in\sigma\cap\mathbb S^{g_0-1}$, define
\begin{align*}
 b_t(\sigma,\theta)=h_t(\theta)\det\bigl(H_\sigma h_t(\theta)\bigr),
\end{align*}
so that $\deg_{\Sigma_0}(h_t^D)=(D-1)!\sum_\sigma c_\sigma\int_{\sigma\cap\mathbb S^{g_0-1}}b_t(\sigma,\theta)\,d\mathbb S(\theta)$ by \Cref{lem:spherical-degree}\ref{sd:formula}.
Let $\nu_t$ denote the probability measure on $\Sigma_0\cap\mathbb S^{g_0-1}$ whose restriction to $\sigma\cap\mathbb S^{g_0-1}$ has density $(D-1)!\,c_\sigma b_t(\sigma,\theta)/\deg_{\Sigma_0}(h_t^D)$ with respect to $(D-1)$-dimensional spherical area.

\begin{lemma}\label{lem:angular-poincare}
For every $t\in[0,1]$ and every smooth function $f\colon\RR^{g_0}\to\RR$, we have
\begin{align}\label{gc:angular-poincare}
 \Var_{\nu_t}[f]\le\frac1{D-1}\E_{\nu_t}\Bigl[h_t\bigl\langle(H_\sigma h_t)^{-1}\nabla_{\mathbb S_\sigma}f,\nabla_{\mathbb S_\sigma}f\bigr\rangle\Bigr]\le\frac{B}{(D-1)\rho}\,\E_{\nu_t}\bigl[\|\nabla_{\mathbb S_\sigma}f\|^2\bigr].
\end{align}
\end{lemma}

\begin{proof}
Fix $t$ and let $h\defeq h_t$ and $d\defeq D-1$.
Extend $f$ from the sphere homogeneously of degree zero, and let $v\defeq hf$ and $w\defeq hf^2$.
The product rule on each sphere gives
\begin{align*}
 2v H_\sigma v
   = h H_\sigma w+w H_\sigma h
     -2h^2\nabla_{\mathbb S_\sigma}f\otimes\nabla_{\mathbb S_\sigma}f.
\end{align*}
Writing $H\defeq H_\sigma h$, take the trace against $\operatorname{cof}(H)=(\det H)H^{-1}$ and integrate as in~\eqref{eq:spherical-pair}.
The first two terms on the right give the same degree by symmetry.
Consequently
\begin{align*}
 \frac{\deg_{\Sigma_0}(v^2h^{D-2})}{\deg_{\Sigma_0}(h^D)}
 &=\frac{\deg_{\Sigma_0}(wh^{D-1})}{\deg_{\Sigma_0}(h^D)}
   -\frac1d\E_{\nu_t}\Bigl[h\bigl\langle H^{-1}\nabla_{\mathbb S_\sigma}f,\nabla_{\mathbb S_\sigma}f\bigr\rangle\Bigr]\\
 &=\E_{\nu_t}[f^2]
   -\frac1d\E_{\nu_t}\Bigl[h\bigl\langle H^{-1}\nabla_{\mathbb S_\sigma}f,\nabla_{\mathbb S_\sigma}f\bigr\rangle\Bigr].
\end{align*}
By~\eqref{gc:repeated-hodge} the left-hand side is at most
$(\deg_{\Sigma_0}(vh^{D-1})/\deg_{\Sigma_0}(h^D))^2=(\E_{\nu_t}[f])^2$.
Rearranging and using $h\le B$ and $H\succeq\rho I$ from~\eqref{ss:uniform-support-bounds} proves~\eqref{gc:angular-poincare}.
\end{proof}

\subsection{The compact section and its Poincar\'e inequality}\label{subsec:compact-section}

Define the range functional on $\RR^{g_0}$ by
\begin{align*}
 a(x)=\max\{0,x_1,\dots,x_{g_0}\}-\min\{0,x_1,\dots,x_{g_0}\},
\end{align*}
and define the compact section $\Omega=\{x\in\Sigma_0:a(x)=1\}$.
With $d=D-1$, let $\Delta_D=\{\alpha\in\RR_{\ge0}^D:\sum_{i=1}^D\alpha_i=1\}$ and let
\begin{align*}
 \Delta_\le^d=\{y\in\RR^d:0\le y_1\le\cdots\le y_d\le1\},
\end{align*}
where $y_i=\sum_{j=1}^i\alpha_j$ for $1\le i\le d$ and $\alpha_D=1-y_d$.
On each maximal cone $\sigma$, this unimodular triangular change of coordinates parameterises $\sigma\cap\Omega$ affinely by
\begin{align}\label{cp:affine-cone}
 x_\sigma(y)=U_{\sigma,D}+\sum_{i=1}^d y_i(U_{\sigma,i}-U_{\sigma,i+1})\qquad(y\in\Delta_\le^d).
\end{align}
Let $V_\sigma$ be the $g_0\times d$ matrix whose $i$th column is $U_{\sigma,i}-U_{\sigma,i+1}$.
For $y\in\Delta_\le^d$, write $x\defeq x_\sigma(y)$, $r_x\defeq\|x\|$, and $\theta\defeq x/r_x$.
We use the density
\begin{align}\label{cp:projective-density}
 w_{\sigma,t}(y)\defeq h_t(x)\det\bigl(V_\sigma^TD^2h_t(x)V_\sigma\bigr).
\end{align}

\begin{lemma}\label{lem:section-law}
The section $\Omega$ and the densities $w_{\sigma,t}$ have the following properties.
\begin{enumerate}[label=(\alph*)]
\item\label{sl:norm} Every $x\in\Sigma_0$ satisfies $a(x)=\sum_{i=1}^D\alpha_i(x)$, and every $x\in\Omega$ satisfies
\begin{align}\label{cp:section-norm}
 \frac1{\sqrt2}\le\|x\|\le\sqrt{g_0}.
\end{align}
\item\label{sl:normaliser} For each $t\in[0,1]$ the angular and section densities satisfy
\begin{align}\label{eq:angular-to-section}
 w_{\sigma,t}(y)=\frac{c_\sigma^2 b_t(\sigma,\theta)}{r_x^D}.
\end{align}
Consequently the normalising constant is
\begin{align}\label{cp:section-normaliser}
 Z_t\defeq\sum_\sigma\int_{\Delta_\le^d}w_{\sigma,t}(y)\,dy=\frac{\deg_{\Sigma_0}(h_t^D)}{(D-1)!},
\end{align}
and the normalised probability measure $\mu_t$ on $\Omega$ is the pushforward of $\nu_t$ under $\theta\mapsto\theta/a(\theta)$.
\item\label{sl:poincare} Every smooth function $f\colon\RR^{g_0}\to\RR$ satisfies
\begin{align}\label{cp:projective-poincare}
 \Var_{\mu_t}[f]\le C_{\mathrm{sec}}\,\E_{\mu_t}\bigl[\|\nabla f\|^2\bigr],\qquad C_{\mathrm{sec}}=\frac{9g_0^2B}{(D-1)\rho}.
\end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{sl:norm}, in the notation of \Cref{lem:cone-coordinates}\ref{cc:lipschitz}, the coordinates of $\widetilde x=(0,x)$ are the block levels $\widetilde L_0\ge\cdots\ge\widetilde L_D$ (every block $B_k$ being nonempty), so $a(x)=\widetilde L_0-\widetilde L_D=\sum_{i=1}^D(\widetilde L_{i-1}-\widetilde L_i)=\sum_{i=1}^D\alpha_i(x)$.
If $a(x)=1$, the extreme values of these coordinates differ by $1$ and their interval contains $0$.
Thus $|x_i|\le1$ for every $i$, while the sum of the squares of the two extreme values is at least $1/2$.

For~\ref{sl:normaliser}, choose orthonormal coordinates in $\spn(\sigma)$ with first vector $\theta$.
Let $R$ be the $d\times d$ matrix of the last $d$ rows of $V_\sigma$ in these coordinates.
The columns of $[x,V_\sigma]$ are obtained from $U_\sigma$ by taking successive differences, retaining $U_{\sigma,D}$, and adding a linear combination of the differences to this last column.
These operations and a column permutation preserve the absolute determinant.
Expanding along $x=r_x\theta$ gives
\begin{align*}
 r_x|\det R|=|\det[x,V_\sigma]|=c_\sigma.
\end{align*}
By homogeneity, $D^2h_t(x)$ annihilates $\theta$ and restricts to $r_x^{-1}H_\sigma h_t(\theta)$ on the orthogonal complement of $\theta$ in $\spn(\sigma)$.
Hence
\begin{align*}
 w_{\sigma,t}(y)
 &=r_x h_t(\theta)\det\bigl(r_x^{-1}R^T(H_\sigma h_t(\theta))R\bigr)\\
 &=r_x^{1-d}(\det R)^2 b_t(\sigma,\theta)
 =\frac{c_\sigma^2 b_t(\sigma,\theta)}{r_x^D}.
\end{align*}
By~\eqref{cp:affine-cone}, the derivative of $y\mapsto\theta$ is $r_x^{-1}(I-\theta\theta^T)V_\sigma$, so its spherical Jacobian is $r_x^{-d}|\det R|=c_\sigma/r_x^D$.
Thus $w_{\sigma,t}(y)\,dy=c_\sigma b_t(\sigma,\theta)\,d\mathbb S(\theta)$.
Since $x=\theta/a(\theta)$, the pushforward statement and~\eqref{cp:section-normaliser} follow from~\eqref{gc:spherical-degree}.

For~\ref{sl:poincare}, because $a$ is not $C^1$ at coordinate ties, we mollify $a$ on $\RR^{g_0}$.
For every $\theta\in\mathbb S^{g_0-1}$, we have $a(\theta)\ge\max_{1\le i\le g_0}|\theta_i|\ge 1/\sqrt{g_0}$.
Moreover $a$ is convex and $2$-Lipschitz in Euclidean norm (since both $\max$ and $\min$ are $1$-Lipschitz).
Convolving $a$ with a smooth, nonnegative, radially symmetric mollifier of integral $1$ supported in $B(0,\epsilon)$ yields smooth convex functions $a_\epsilon\ge a$ (by Jensen's inequality) converging uniformly to $a$ on compact sets with $\|\nabla a_\epsilon\|\le2$.
Since $a_\epsilon(x)>0$ everywhere, the map $\kappa_\epsilon(x)\defeq x/a_\epsilon(x)$ is smooth and for every $\theta\in\mathbb S^{g_0-1}$ satisfies
\begin{align*}
 \|D\kappa_\epsilon(\theta)\|\le\frac1{a_\epsilon(\theta)}+\frac{\|\nabla a_\epsilon(\theta)\|}{a_\epsilon(\theta)^2}\le\sqrt{g_0}+2g_0\le 3g_0.
\end{align*}
Applying~\eqref{gc:angular-poincare} to the smooth test function $f\circ\kappa_\epsilon$ gives $\Var_{\nu_t}[f\circ\kappa_\epsilon]\le\frac{9g_0^2B}{(D-1)\rho}\E_{\nu_t}[\|\nabla f(\kappa_\epsilon(\theta))\|^2]$.
Letting $\epsilon\downarrow0$ and using uniform convergence $\kappa_\epsilon(\theta)\to\theta/a(\theta)$ on $\mathbb S^{g_0-1}$ together with \ref{sl:normaliser} proves~\eqref{cp:projective-poincare}.
\end{proof}

\subsection{Regularity and uniform bounds for the section density}\label{subsec:density-bounds}

\begin{lemma}\label{lem:density-bounds}
Set
\begin{align}
 L_{\mathrm{sp}}&=1+8g_0D(B/\rho+1),\label{cp:spatial-derivative}\\
 L_{\mathrm{time}}&=1+2DB/\rho,\label{ss:time-derivative}\\
 w_-&=(\rho/g_0)^D,\qquad w_+=(2g_0DB)^D.\notag
\end{align}
For every maximal cone $\sigma$, all $y\in\Delta_\le^d$, all $1\le i\le d$, and all $t\in[0,1]$, the density $w_{\sigma,t}$ is $C^1$ up to the boundary of $\Delta_\le^d$ and satisfies
\begin{align*}
 |\partial_{y_i}\log w_{\sigma,t}(y)|\le L_{\mathrm{sp}},\qquad
 |\partial_t\log w_{\sigma,t}(y)|\le L_{\mathrm{time}},\qquad
 w_-\le w_{\sigma,t}(y)\le w_+.
\end{align*}
\end{lemma}

\begin{proof}
Fix $\theta\in\mathbb S_\sigma$ and a unit vector $u\in T_\theta\mathbb S_\sigma$, let $\gamma(\tau)$ be the geodesic in $\mathbb S_\sigma$ with $\gamma(0)=\theta$ and $\gamma'(0)=u$, and let $e_1(\tau),\dots,e_d(\tau)$ be an orthonormal frame of $T_{\gamma(\tau)}\mathbb S_\sigma$ parallel-transported along $\gamma$.
By the Gauss formula, $e'_j(0)=-\langle u,e_j(0)\rangle\theta$ is purely radial, so Euler's identity $D^2h_t(\theta)\theta=0$ gives
\begin{align*}
 \frac{d}{d\tau}\Big|_{\tau=0}D^2h_t(\gamma(\tau))\bigl[e_j(\tau),e_k(\tau)\bigr]=D^3h_t(\theta)\bigl[u,e_j(0),e_k(0)\bigr].
\end{align*}
Using $(H_\sigma h_t)^{-1}\preceq\rho^{-1}I$ and~\eqref{ss:uniform-support-bounds} gives
\begin{align*}
 \|\nabla_{\mathbb S_\sigma}\log b_t(\sigma,\theta)\|\le\frac{\|\nabla_{\mathbb S_\sigma}h_t(\theta)\|+(D-1)\|D^3h_t(\theta)\|}{\rho}\le\frac{DB}{\rho}.
\end{align*}
By~\eqref{eq:angular-to-section}, since $\|D(x/r_x)\|=1/r_x$ and $\|\nabla_x(D\log r_x)\|=D/r_x$, the Euclidean gradient of $\log w_{\sigma,t}$ on $\spn(U_\sigma)$ has norm at most $(DB/\rho+D)/r_x$.
By~\eqref{cp:affine-cone} and~\eqref{cp:section-norm}, we have $\|\partial_{y_i}x_\sigma(y)\|=\|U_{\sigma,i}-U_{\sigma,i+1}\|\le 2\sqrt{g_0}$ and $1/r_x\le\sqrt2$, so $|\partial_{y_i}\log w_{\sigma,t}(y)|\le 2\sqrt{2g_0}\,D(B/\rho+1)<L_{\mathrm{sp}}$.
Similarly, $r_x$ does not depend on $t$, and differentiating $\log b_t$ in $t$ using $|\partial_th_t|\le 2B$ and $\|\partial_tH_\sigma h_t\|\le 2B$ from \Cref{lem:smooth-path} gives $|\partial_t\log w_{\sigma,t}(y)|=|\frac{\partial_th_t}{h_t}+\tr((H_\sigma h_t)^{-1}\partial_tH_\sigma h_t)|\le\frac{2DB}{\rho}<L_{\mathrm{time}}$.

Finally, $U_\sigma$ is an integral matrix of full column rank $D$ whose columns have squared norm at most $g_0$, so $1\le c_\sigma^2=\det(U_\sigma^TU_\sigma)\le g_0^D\le(g_0D)^D$.
Combining $\rho^D\le b_t(\sigma,\theta)\le B^D$ from~\eqref{ss:uniform-support-bounds} with $g_0^{-D/2}\le r_x^{-D}\le 2^{D/2}$ from~\eqref{cp:section-norm} gives $(\rho/g_0)^D\le\rho^Dg_0^{-D/2}\le w_{\sigma,t}(y)\le(g_0D)^DB^D2^{D/2}\le(2g_0DB)^D$.
\end{proof}

\section{A finite Markov chain on the section}\label{sec:compact-finite}

We partition each cone section into cells and approximate the density by a rational constant on each cell.
The resulting measure still satisfies a Poincar\'e inequality (\Cref{lem:rational-evaluator,lem:cell-poincare}).
To sample the cells, we combine a Metropolis step within a cone with an update of one or two flats of the flag.
Folding and sorting a walk on a discrete torus accounts for unequal cell volumes (\Cref{lem:torus-cone-step}).
The flag update lets us couple nearby points unless at least three gaps are small (\Cref{lem:local-overlap}).
The probability that a proposal enters this exceptional region is bounded by a constant times the cube of the gap threshold (\Cref{lem:collar-bound}).

\subsection{Certified rational evaluation of the section density}\label{subsec:rational-evaluator}

At a rational point $x\in\sigma\cap\Omega$ and rational time $t\in[0,1]$, the density $w_{\sigma,t}(y)$ in~\eqref{cp:projective-density} involves $p$-th roots and the Euclidean norm $r_x=\|x\|$.
Set
\begin{align}\label{cp:cell-tolerance}
 \gamma_{\mathrm{c}}=\frac{\eta}{10^4(D+3)},\qquad
 \epsilon_{\mathrm{ev}}=\frac{\gamma_{\mathrm{c}}}{256D}.
\end{align}

\begin{lemma}\label{lem:rational-evaluator}
There is a deterministic algorithm which, given a maximal cone $\sigma$, a rational vector $y\in\Delta_\le^d$, and a rational $t\in[0,1]$, outputs a positive rational $v_t(\sigma,y)$ satisfying
\begin{align}\label{ss:evaluator-error}
 |\log v_t(\sigma,y)-\log w_{\sigma,t}(y)|\le\frac{\gamma_{\mathrm{c}}}{32},
\end{align}
using a number of bit operations polynomial in $g$, $D$, $m$, $R_0$, $\ell^{-1}$, $\eta^{-1}$, and the bit lengths of the inputs, $y$, and $t$.
\end{lemma}

\begin{proof}
Let $x\defeq x_\sigma(y)$ and $s_x\defeq x^Tx$.
Using the moments $s_j,v,W_{\mathrm{mom}}$ in~\eqref{ss:power-derivatives} for each endpoint $j$, compute the rational matrices
\begin{align*}
 C_j\defeq(p-1)\biggl(\frac{W_{\mathrm{mom}}}{s_j}-\frac{vv^T}{s_j^2}\biggr),
 \qquad
 C_{\mathrm{norm}}\defeq \frac{I}{s_x}-\frac{xx^T}{s_x^2}.
\end{align*}
They are positive semidefinite and satisfy $D^2\widetilde K_j(x)=s_j^{1/p}C_j$ and $D^2\|x\|=\sqrt{s_x}C_{\mathrm{norm}}$.
Thus we need only approximate the three scalars $s_0^{1/p},s_1^{1/p},\sqrt{s_x}$.

By~\eqref{ss:global-coercivity}, \eqref{ss:uniform-support-bounds}, and~\eqref{cp:section-norm}, these lie in $[\ell/2,Bg_0]$.
Bisect this interval for each scalar, comparing rational $p$th powers or squares exactly, until the width is at most $\epsilon_{\mathrm{ev}}\ell/4$.
This takes $O(\log(Bg_0/(\epsilon_{\mathrm{ev}}\ell)))$ steps and gives rational midpoints $\widetilde F_0,\widetilde F_1,\widetilde r_x$ of relative error at most $\epsilon_{\mathrm{ev}}$.
Let
\begin{align*}
 \widetilde h&\defeq(1-t)\widetilde F_0+t\widetilde F_1+\rho\widetilde r_x,\\
 \widetilde T&\defeq(1-t)\widetilde F_0 C_0+t\widetilde F_1 C_1+\rho\widetilde r_x C_{\mathrm{norm}},
\end{align*}
and output $v_t(\sigma,y)\defeq\widetilde h\det(V_\sigma^T\widetilde T V_\sigma)$.

All coefficients are nonnegative, so termwise comparison gives
\begin{align*}
 (1-\epsilon_{\mathrm{ev}})h_t(x)&\le\widetilde h\le(1+\epsilon_{\mathrm{ev}})h_t(x),\\
 (1-\epsilon_{\mathrm{ev}})D^2h_t(x)&\preceq\widetilde T\preceq(1+\epsilon_{\mathrm{ev}})D^2h_t(x).
\end{align*}
The latter inequalities still hold after multiplying on the left by $V_\sigma^T$ and on the right by $V_\sigma$.
The resulting $d\times d$ matrices are positive definite, since $C_{\mathrm{norm}}$ has kernel $\RR x$ and $[x,V_\sigma]$ has full column rank.
Monotonicity of the determinant on positive definite matrices and~\eqref{cp:projective-density} therefore give
\begin{align*}
 (1-\epsilon_{\mathrm{ev}})^D\le\frac{v_t(\sigma,y)}{w_{\sigma,t}(y)}
 \le(1+\epsilon_{\mathrm{ev}})^D
\end{align*}
as $d+1=D$.
Taking logarithms proves~\eqref{ss:evaluator-error}, since $2D\epsilon_{\mathrm{ev}}=\gamma_{\mathrm{c}}/128$.
All moment calculations and bisection comparisons use rational powers of degree at most $p$ and hence polynomial bit length.
The determinant can be computed in polynomial time by fraction-free elimination after clearing denominators.
\end{proof}

For real $t\in[0,1]$ we define $v_t$ by the same formula with $t$ exact.
Only rational values of $t$ occur in the algorithm.

\subsection{Ordered-bin cells and the discretised Poincar\'e inequality}\label{subsec:cell-poincare}

Let $q\ge1$ be an integer (fixed explicitly in~\eqref{cp:mesh-parameters} below) satisfying $q\ge 2L_{\mathrm{sp}}D/\gamma_{\mathrm{c}}$, and set $\Delta_{\mathrm{bin}}=1/q$.
For each sorted bin tuple $b=(b_1,\dots,b_d)\in\ZZ^d$ with $0\le b_1\le\cdots\le b_d<q$, define the ordered-bin cell
\begin{align*}
 \Delta_\le(b)=\bigl\{y\in\Delta_\le^d:\lfloor qy_i\rfloor=b_i\text{ for }1\le i\le d\bigr\},
\end{align*}
with the convention that $y_i=1$ is placed in bin $q-1$, so the cells $\Delta_\le(b)$ partition $\Delta_\le^d$ up to measure-zero boundaries.
Let $y_b=\bigl((b_1+\frac12)\Delta_{\mathrm{bin}},\dots,(b_d+\frac12)\Delta_{\mathrm{bin}}\bigr)\in\Delta_\le^d$ be the cell's midpoint representative, and set $v_t(\sigma,b)=v_t(\sigma,y_b)$.
On the finite state space of pairs $(\sigma,b)$, define the target distribution
\begin{align}\label{cp:finite-target}
 \widehat\pi_t(\sigma,b)=\frac{\operatorname{vol}(\Delta_\le(b))\,v_t(\sigma,b)}{\widehat Z_t},\qquad
 \widehat Z_t=\sum_{\sigma,b}\operatorname{vol}(\Delta_\le(b))\,v_t(\sigma,b),
\end{align}
and let $\widehat\mu_t$ be the probability measure on $\Omega$ obtained by distributing the mass $\widehat\pi_t(\sigma,b)$ uniformly over $x_\sigma(\Delta_\le(b))$ on each maximal cone $\sigma$.

\begin{lemma}\label{lem:cell-poincare}
Let $q\ge 2L_{\mathrm{sp}}D/\gamma_{\mathrm{c}}$, and for each sorted tuple $b$ let $n_j=|\{i:b_i=j\}|$ denote the multiplicity of bin $j\in\{0,\dots,q-1\}$.
The following properties hold.
\begin{enumerate}[label=(\alph*)]
\item\label{cp:vol} $\operatorname{vol}(\Delta_\le(b))=\Delta_{\mathrm{bin}}^d/\prod_{j=0}^{q-1}n_j!$.
\item\label{cp:comp} For every maximal cone $\sigma$, every $b$, and every $y\in\Delta_\le(b)$, we have $e^{-\gamma_{\mathrm{c}}}w_{\sigma,t}(y)\le v_t(\sigma,b)\le e^{\gamma_{\mathrm{c}}}w_{\sigma,t}(y)$, and hence
\begin{align}\label{gc:lifted-measure-comparison}
 |\log\widehat Z_t-\log Z_t|\le\gamma_{\mathrm{c}},\qquad
 e^{-2\gamma_{\mathrm{c}}}\mu_t\le\widehat\mu_t\le e^{2\gamma_{\mathrm{c}}}\mu_t.
\end{align}
\item\label{cp:poinc} Every smooth function $f\colon\RR^{g_0}\to\RR$ satisfies
\begin{align}\label{cp:lifted-poincare}
 \Var_{\widehat\mu_t}[f]\le C_{\mathrm{cell}}\,\E_{\widehat\mu_t}\bigl[\|\nabla f\|^2\bigr],\qquad C_{\mathrm{cell}}=\frac{32g_0^2B}{\rho}.
\end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{cp:vol}, coordinates in distinct bins already appear in strictly increasing order, while the $n_j$ coordinates falling in $[j\Delta_{\mathrm{bin}},(j+1)\Delta_{\mathrm{bin}})$ occupy the ordered simplex of volume $\Delta_{\mathrm{bin}}^{n_j}/n_j!$.

For~\ref{cp:comp}, every $y\in\Delta_\le(b)$ satisfies $|y_i-(y_b)_i|\le\Delta_{\mathrm{bin}}/2=1/(2q)$ for $1\le i\le d$, and the segment between $y_b$ and $y$ lies in the convex polytope $\Delta_\le^d$.
Integrating \Cref{lem:density-bounds} along that segment and adding~\eqref{ss:evaluator-error} gives
\begin{align*}
 |\log v_t(\sigma,b)-\log w_{\sigma,t}(y)|\le\frac{dL_{\mathrm{sp}}}{2q}+\frac{\gamma_{\mathrm{c}}}{32}\le\frac{\gamma_{\mathrm{c}}}{4}+\frac{\gamma_{\mathrm{c}}}{32}<\gamma_{\mathrm{c}}.
\end{align*}
Summing the integrals over all cells gives $e^{-\gamma_{\mathrm{c}}}Z_t\le\widehat Z_t\le e^{\gamma_{\mathrm{c}}}Z_t$, and dividing yields~\eqref{gc:lifted-measure-comparison}.

For~\ref{cp:poinc}, using $\E_{\mu_t}[f]$ as a test constant in $\Var_{\widehat\mu_t}[f]=\inf_{c\in\RR}\E_{\widehat\mu_t}[(f-c)^2]$ and applying~\eqref{gc:lifted-measure-comparison} and \Cref{lem:section-law}\ref{sl:poincare} gives
\begin{align*}
 \Var_{\widehat\mu_t}[f]\le\E_{\widehat\mu_t}\bigl[(f-\E_{\mu_t}[f])^2\bigr]\le e^{2\gamma_{\mathrm{c}}}\Var_{\mu_t}[f]\le e^{4\gamma_{\mathrm{c}}}C_{\mathrm{sec}}\,\E_{\widehat\mu_t}\bigl[\|\nabla f\|^2\bigr].
\end{align*}
Since $\gamma_{\mathrm{c}}<1/8$ and $D\ge2$, we have $e^{4\gamma_{\mathrm{c}}}C_{\mathrm{sec}}\le e^{1/2}\cdot\frac{9g_0^2B}{\rho}<C_{\mathrm{cell}}$.
\end{proof}

\subsection{A Metropolis step within one cone}\label{subsec:torus-step}

The cell volumes in~\eqref{cp:finite-target} can differ by a factor of $d!$.
We account for this factor by folding and sorting the coordinates of a walk on a discrete torus.
The acceptance probability will then depend only on the density estimates.

Let
\begin{align}\label{cp:cube-width}
 h\defeq\frac{1}{128D L_{\mathrm{sp}}}
 \quad\text{and}\quad
 k\defeq\lfloor hq\rfloor,
\end{align}
where $q\ge 2/h$.
Let $\mathbb T_q\defeq(\ZZ/(2q)\ZZ)^d$.
For $z\in\mathbb T_q$, take the representatives $0,\ldots,2q-1$, replace each coordinate $j$ by $\min\{j,2q-1-j\}$, and sort the resulting tuple in nondecreasing order.
Let $b(z)$ be this tuple.

From $(\sigma,b)$, the transition $\widehat M_t$ draws $z'$ uniformly from the cube $b+\{-k,\ldots,k\}^d$ in $\mathbb T_q$.
Let $b'\defeq b(z')$.
Move to $(\sigma,b')$ with probability
\begin{align}\label{eq:metropolis-bin}
 \min\left\{1,\frac{v_t(\sigma,b')}{v_t(\sigma,b)}\right\},
\end{align}
and otherwise stay at $(\sigma,b)$.
For the analysis we also use the following transition $M_t$ on $\Omega$.
From $x=x_\sigma(y)$ in cell $(\sigma,b)$, make the same proposal and acceptance decision.
On acceptance, draw $y'$ uniformly in $\Delta_\le(b')$ and move to $x_\sigma(y')$.
On rejection, keep $x$.
Throughout the analysis we may omit the cell boundaries, which have measure zero.

\begin{lemma}\label{lem:torus-cone-step}
The kernels $\widehat M_t$ and $M_t$ are reversible with respect to $\widehat\pi_t$ and $\widehat\mu_t$, respectively.
Every proposal has acceptance probability at least $1/2$.
\end{lemma}

\begin{proof}
On $\mathbb T_q$, the uniform cube proposal centred at the current point is symmetric.
The Metropolis step with acceptance probability~\eqref{eq:metropolis-bin} thus preserves detailed balance for weights $v_t(\sigma,b(z))$.
Permuting the coordinates or reflecting any one of them by $j\mapsto -1-j$ preserves the proposal and these weights.
The points with a given tuple $b$ form one orbit under these symmetries, so the law of the next tuple depends only on $b$.
In particular, we can start at the representative $z=b$.
By \Cref{lem:cell-poincare}\ref{cp:vol}, the size of this orbit is
\begin{align*}
 \frac{2^d d!}{\prod_j n_j!}
 =2^d d!\,q^d\operatorname{vol}(\Delta_\le(b)).
\end{align*}
Indeed, the $d!/\prod_j n_j!$ distinct arrangements each have two possible preimages per coordinate.
Summing detailed balance over pairs of orbits gives reversibility for $\widehat\pi_t$.
The accepted moves are separately reversible, so distributing their destinations uniformly within the new cell and keeping the rejected points fixed gives reversibility for $\widehat\mu_t$.

Folding the interval midpoints is $1$-Lipschitz for the distance on the circle $\RR/2\ZZ$.
Sorting is $1$-Lipschitz in the maximum norm.
Thus $\|y_b-y_{b'}\|_\infty\le k/q\le h$.
By \Cref{lem:density-bounds} and~\eqref{ss:evaluator-error},
\begin{align}
 |\log v_t(\sigma,b)-\log v_t(\sigma,b')|
 &\le dL_{\mathrm{sp}}\|y_b-y_{b'}\|_\infty+\gamma_{\mathrm c}/16
 \notag\\
 &\le dL_{\mathrm{sp}}h+\gamma_{\mathrm c}/16 <1/32. \label{eq:bin-shift}
\end{align}
The same estimate holds for any two tuples whose midpoints are at distance at most $h$ in the maximum norm.
In particular, \eqref{eq:metropolis-bin} is at least $e^{-1/32}>1/2$.
\end{proof}

\subsection{Changing the flag}\label{subsec:local-overlap}

The step within a cone preserves the flag.
To move between cones we choose uniformly a set $I\subseteq\{1,\ldots,D\}$ of one or two ranks.
There are $N_{\mathrm{blk}}\defeq D(D+1)/2$ choices.
Keeping $b$ and all flats outside $I$ fixed, draw a completion $\sigma'$ with probability proportional to $v_t(\sigma',b)$.
By \Cref{lem:flag-completions} the list has at most $g^2$ entries.
Let $\widehat F_t$ be this transition and $F_t$ its lift to $\Omega$, keeping $y$ fixed.
For each chosen set of ranks this resamples from the conditional distribution, since the cell volume in~\eqref{cp:finite-target} is independent of the flag.
Both transitions are therefore reversible for their respective measures.

Choose the order of the two steps uniformly and make the resulting chain lazy.
More precisely, let
\begin{align*}
 Q_t\defeq\tfrac12(F_tM_t+M_tF_t)
 \quad\text{and}\quad
 P_t\defeq\tfrac12(\mathrm{Id}+Q_t),
\end{align*}
and define $\widehat Q_t,\widehat P_t$ analogously with the finite kernels.
The two orders are adjoints of one another, so $Q_t,P_t$ are reversible for $\widehat\mu_t$, and $\widehat Q_t,\widehat P_t$ for $\widehat\pi_t$.
The former transitions project onto the latter since all cell choices depend only on the current cell.

Recall that $\alpha_i(x)$ is the $i$th gap between consecutive levels of $x$.
For $\delta>0$, let
\begin{align}\label{gc:bad-collar}
 \mathcal B_\delta
 &\defeq\{x\in\Omega:|\{i:\alpha_i(x)\le2\delta\}|\ge3\},
 &
 \delta_0&\defeq\frac{h}{128D^2}.
\end{align}
We call $\mathcal B_\delta$ the collar.
The next bound only requires one point outside it.

\begin{lemma}\label{lem:local-overlap}
Suppose $0<\delta\le\delta_0$ and $q\ge\max\{2/h,16D/\delta\}$.
For $x\in\Omega\setminus\mathcal B_\delta$ and $x'\in\Omega$ with $\|x-x'\|\le\delta$,
\begin{align}\label{gc:local-overlap}
 \dtv\bigl(Q_t(x,\cdot),Q_t(x',\cdot)\bigr)\le1-\omega
 \quad\text{where}\quad
 \omega\defeq\frac{1}{8N_{\mathrm{blk}}}.
\end{align}
\end{lemma}

\begin{proof}
Let $x=x_\sigma(y)$ and $x'=x_{\sigma'}(y')$, with tuples $b,b'$.
By \Cref{lem:cone-coordinates}\ref{cc:flag-change}, at any rank $i$ where the flags differ we have $\alpha_i(x)\le2\delta$.
There are at most two such ranks.
Choose $I$ to be this set, or $\{1\}$ if the flags agree.
Use the same order and the same set of ranks for both chains.
With probability $1/(2N_{\mathrm{blk}})$ they first update the flags at $I$, in which case the lists of completions agree.

Since $y_i$ is the sum of the first $i$ gaps, \eqref{gc:global-coordinates} gives
\begin{align*}
 \|y_b-y_{b'}\|_\infty
 &\le\|y-y'\|_\infty+1/q\\
 &\le 2D\delta+1/q\le 3D\delta\le h.
\end{align*}
By \eqref{eq:bin-shift}, the two normalised probabilities of each completion differ by a factor at most $e^{1/16}$.
We can thus couple the choices to agree with probability at least $e^{-1/16}>3/4$.

Given a common flag, the two cube proposals can be coupled to agree with probability at least $3/4$.
Indeed, the fraction of either cube outside the other is bounded by
\begin{align*}
 \sum_{i=1}^d \frac{|b_i-b'_i|}{2k+1}
 \le \frac{3D^2q\delta}{hq}\le\frac{3}{128},
\end{align*}
since $2k+1\ge hq$.
With a common proposal, use the same uniform random variable for both acceptance decisions.
By \Cref{lem:torus-cone-step} both chains accept with probability at least $1/2$, and we then draw the same point within the cell.
The probability of agreement is at least $(3/4)^2/(4N_{\mathrm{blk}})\ge\omega$.
\end{proof}

\subsection{The probability of entering the collar}\label{subsec:collar-bound}

\begin{lemma}\label{lem:collar-bound}
Let $C_{\mathrm{col}}\defeq 2^{16}D^9h^{-3}$.
If $q\ge2/h$ and $0<\delta\le\delta_0$, then for every $x\in\Omega$,
\begin{align*}
 Q_t(x,\mathcal B_\delta)
 \le C_{\mathrm{col}}\delta^3+\tfrac12\ind\{x\in\mathcal B_\delta\}.
\end{align*}
\end{lemma}

\begin{proof}
Consider the proposal of $M_t$ before the acceptance decision, including a uniform draw in the proposed cell.
We can generate it by drawing independent uniform variables in the intervals
$[z'_i/q,(z'_i+1)/q)$, folding about $1$, and sorting.
Indeed, conditionally on $z'$ the folded variables are uniform in their respective bins, and sorting makes the resulting tuple uniform in the cell.
Averaging over $z'$, each coordinate before folding is uniform on an arc of length $(2k+1)/q\ge h$ on $\RR/2\ZZ$.
The folded variables are therefore independent with densities bounded by $2/h$.

Join the folded variables in increasing order along a path with endpoints $0$ and $1$.
The lengths of its $D$ edges are the gaps of the proposed point.
If $D\le3$ the collar is empty since $6\delta<1$.
For $D\ge4$, any three edges form a forest in which no component contains both fixed endpoints.
There are at most $(D+1)^6$ possible triples of edges on the labelled variables and the two endpoints.
For any such forest, root each component at its fixed endpoint if it has one, and at any vertex otherwise.
Ignoring all order constraints, integrate out leaves other than the roots.
For a fixed value of its parent, a leaf must lie in an interval of length at most $4\delta$ for its edge to have length at most $2\delta$.
This costs a factor at most $8\delta/h$.
Integrating three times and taking a union bound gives proposal probability at most
\begin{align*}
 (D+1)^6(8\delta/h)^3\le C_{\mathrm{col}}\delta^3.
\end{align*}
Rejection contributes at most $\tfrac12\ind\{x\in\mathcal B_\delta\}$ by \Cref{lem:torus-cone-step}.
The flag update preserves all gaps, so the bound holds in either order of the two steps.
\end{proof}

\section{Conductance and mixing of the finite chain}\label{sec:compact-comparison}

The Poincar\'e inequality for the lifted measure bounds the mass separating two sets at distance $\delta$.
To use it for a cut, we remove points with large probability of crossing the cut in one step.
The key is that \Cref{lem:local-overlap} requires only one of the two starting points to lie outside $\mathcal B_\delta$.
We can therefore discard the collar on the smaller side alone.
By reversibility, its cost is bounded by the flow across the cut plus a term of order $\delta^3$ times the mass of that side.
This is smaller than the separation bound, which is quadratic in $\delta$.

Recall $C_{\mathrm{cell}}$ from~\eqref{cp:lifted-poincare}, $\delta_0$ from~\eqref{gc:bad-collar}, $\omega$ from~\eqref{gc:local-overlap}, and $C_{\mathrm{col}}$ from \Cref{lem:collar-bound}.
Let
\begin{align}
 A_*&\defeq\Bigl\lceil\max\bigl\{\delta_0^{-1},128C_{\mathrm{cell}}C_{\mathrm{col}}\bigr\}\Bigr\rceil
   \quad\text{and}\quad \delta\defeq A_*^{-1},\label{gc:strong-comparison-parameter}\\
 q&\defeq\Bigl\lceil\max\Bigl\{\frac{4L_{\mathrm{sp}}D}{\gamma_{\mathrm{c}}},\frac{16D}{\delta},\frac2h\Bigr\}\Bigr\rceil
   \quad\text{and}\quad k\defeq\lfloor hq\rfloor.\label{cp:mesh-parameters}
\end{align}
These choices satisfy the hypotheses of \Cref{lem:cell-poincare,lem:torus-cone-step,lem:local-overlap,lem:collar-bound}.
Both $A_*$ and $q$ are polynomially bounded in $g$, $D$, $m$, $R_0$, $\ell^{-1}$, and $\eta^{-1}$.

\begin{lemma}\label{lem:cell-conductance}
For every $t\in[0,1]$, the conductance of $\widehat P_t$ is at least
\begin{align*}
 \Phi\defeq\frac{\omega\delta^2}{1280C_{\mathrm{cell}}}.
\end{align*}
\end{lemma}

\begin{proof}
Let $A$ be the union of the cells corresponding to one side of a cut of the finite chain, and write $\mu\defeq\widehat\mu_t$.
Suppose $0<\mu(A)\le1/2$.
Let
\begin{align*}
 \varphi\defeq\int_A Q_t(x,A^{\mathrm c})\,d\mu(x)
   =\int_{A^{\mathrm c}} Q_t(x,A)\,d\mu(x),
\end{align*}
where the equality follows from reversibility.
As $P_t=(I+Q_t)/2$ projects onto $\widehat P_t$, its stationary flow across this cut is $\varphi/2$.

Let $U$ consist of points $x\in A\setminus\mathcal B_\delta$ with $Q_t(x,A^{\mathrm c})\le\omega/4$, and let $V$ consist of points $x'\in A^{\mathrm c}$ with $Q_t(x',A)\le\omega/4$.
We can omit cell boundaries of measure zero.
Let $W\defeq\Omega\setminus(U\cup V)$.
By reversibility and \Cref{lem:collar-bound},
\begin{align*}
 \mu(A\cap\mathcal B_\delta)
 &\le\varphi+\int_{A\cap\mathcal B_\delta}Q_t(x,A)\,d\mu(x)\\
 &=\varphi+\int_A Q_t(x,A\cap\mathcal B_\delta)\,d\mu(x)\\
 &\le\varphi+C_{\mathrm{col}}\delta^3\mu(A)+\tfrac12\mu(A\cap\mathcal B_\delta).
\end{align*}
On each side the points with crossing probability greater than $\omega/4$ have mass at most $4\varphi/\omega$.
Moving the last term to the left and adding the bounds for the two sides gives
\begin{align}\label{eq:cell-upper}
 \mu(W)\le(2+8/\omega)\varphi+2C_{\mathrm{col}}\delta^3\mu(A).
\end{align}

We claim that
\begin{align}\label{eq:cell-lower}
 \mu(W)\ge\frac{\delta^2}{32C_{\mathrm{cell}}}\mu(A).
\end{align}
If $\mu(W)\ge\mu(A)/2$ this holds since $\delta\le1$ and $C_{\mathrm{cell}}\ge1$.
Otherwise $\mu(U)\ge\mu(A)/2$ and $\mu(V)\ge1/4$.
For $x\in U$ and $x'\in V$, the probabilities assigned to $A$ by the two rows differ by at least $1-\omega/2$.
Since $x\notin\mathcal B_\delta$, \Cref{lem:local-overlap} implies $\|x-x'\|>\delta$.

Take the function of the ambient Euclidean distance to $U$ which equals $0$ up to $\delta/4$, increases linearly from $0$ to $1$ on $[\delta/4,3\delta/4]$, and equals $1$ thereafter.
Convolving with a smooth probability density supported on the ball of radius $\delta/8$ gives a smooth function $f$ which is constant on neighbourhoods of $U$ and $V$, with respective values $0$ and $1$, and has $\|\nabla f\|\le2/\delta$.
By the independent-copy formula for variance and~\eqref{cp:lifted-poincare},
\begin{align*}
 \frac{\mu(A)}{8}
 \le\mu(U)\mu(V)
 \le\Var_\mu[f]
 \le C_{\mathrm{cell}}\E_\mu[\|\nabla f\|^2]
 \le\frac{4C_{\mathrm{cell}}}{\delta^2}\mu(W).
\end{align*}
This proves~\eqref{eq:cell-lower}.
By~\eqref{gc:strong-comparison-parameter}, $2C_{\mathrm{col}}\delta^3\le\delta^2/(64C_{\mathrm{cell}})$.
Combining~\eqref{eq:cell-upper} and~\eqref{eq:cell-lower} and using $2+8/\omega\le10/\omega$ gives $\varphi/(2\mu(A))\ge\Phi$.
\end{proof}

\begin{proposition}\label{prop:finite-mixing}
Let
\begin{align}\label{gc:strong-gap-coefficient}
 K_*\defeq\Bigl\lceil\frac2{\Phi^2}\Bigr\rceil
 \quad\text{and}\quad
 S_*\defeq\Bigl\lceil 2+g^2+Dq+\frac{2g_0^2D^2B}{\rho}\Bigr\rceil.
\end{align}
For every $t\in[0,1]$ the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{fm:gap} The spectral gap of $\widehat P_t$ is at least $1/K_*$.
\item\label{fm:start} Every state $z$ satisfies $\log(1/\widehat\pi_t(z))\le S_*$.
A deterministic starting state $z_*=(\sigma_*,b_*)$ with $b_*=(0,1,\dots,d-1)$ can be constructed using $O(g^2)$ rank queries.
\item\label{fm:tv} For $0<\tau\le1$, let $T_*\defeq K_*(S_*+\lceil\log_2(4/\tau^2)\rceil)$.
Every initial state $z$ satisfies
\begin{align*}
 \dtv\bigl(\delta_z\widehat P_t^{\,T_*},\widehat\pi_t\bigr)\le\frac\tau4.
\end{align*}
\end{enumerate}
\end{proposition}

\begin{proof}
For~\ref{fm:gap} we apply the Cheeger inequality to \Cref{lem:cell-conductance}.
For completeness, take a stationary step $(X,Y)$ of $\widehat P_t$.
If $u\ge0$ is supported on a set of stationary mass at most $1/2$, integrating the flow bound over the level sets $\{u^2>s\}$ gives
\begin{align*}
 2\Phi\E[u(X)^2]
 &\le\E[|u(X)^2-u(Y)^2|]\\
 &\le 2\sqrt{\E[u(X)^2]\E[(u(X)-u(Y))^2]}.
\end{align*}
The second line uses Cauchy--Schwarz and stationarity.
Apply this inequality to $u=(f-a)_+$ and $u=(a-f)_+$, where $a$ is a median of $f(X)$.
The sum of their squared differences is at most $(f(X)-f(Y))^2$, while the sum of their second moments is at least $\Var[f(X)]$.
Thus $\frac12\E[(f(X)-f(Y))^2]\ge(\Phi^2/2)\Var[f(X)]$, proving~\ref{fm:gap}.

For~\ref{fm:start}, each complete flag arises from the prefix closures of some ordered basis, so there are at most $g^{D+1}\le e^{g^2}$ flags.
Each cell has volume at least $q^{-d}/d!$ and each cone slice has volume $1/d!$.
By \Cref{lem:density-bounds,lem:cell-poincare},
\begin{align*}
 \widehat\pi_t(\sigma,b)
 &\ge e^{-2\gamma_{\mathrm{c}}-g^2}q^{-d}\frac{w_-}{w_+},\\
 \log(1/\widehat\pi_t(\sigma,b))
 &\le 2\gamma_{\mathrm{c}}+g^2+d\log q+D\log(2g_0^2DB/\rho)
 \le S_* .
\end{align*}
Here we used $\log u\le u$ for $u>0$.
Since $q>D$, the tuple $b_*$ is valid.
The prefix closures of a greedy ordered basis give $\sigma_*$ in $O(g^2)$ rank queries.

For~\ref{fm:tv}, laziness and reversibility place the spectrum in $[0,1]$.
On the subspace of functions of expectation zero the operator norm is at most $1-K_*^{-1}$ by~\ref{fm:gap}.
Using $\|\delta_z/\widehat\pi_t-1\|_{L^2(\widehat\pi_t)}^2=\widehat\pi_t(z)^{-1}-1$ gives
\begin{align*}
 \dtv\bigl(\delta_z\widehat P_t^{\,T_*},\widehat\pi_t\bigr)
 &\le \tfrac12(1-K_*^{-1})^{T_*}\sqrt{\widehat\pi_t(z)^{-1}-1}\\
 &\le \tfrac12\exp\bigl((S_*-T_*/K_*)/2\bigr)
 \le\tfrac\tau4.\qedhere
\end{align*}
\end{proof}

\section{Estimating the ratio of the two degrees}\label{sec:compact-estimator}

To prove \Cref{thm:degree-ratio}, we estimate a product of ratios of consecutive normalising constants.
By \Cref{prop:finite-mixing} every sample can start at the same deterministic state.
We round the probabilities of the individual choices within each transition, so the number of random bits is bounded in advance.

Let
\begin{align}\label{gc:annealing-schedule}
 L\defeq\lceil128L_{\mathrm{time}}\rceil
 \quad\text{and}\quad
 u_j\defeq j/L\quad(0\le j\le L),
\end{align}
where $L_{\mathrm{time}}$ is given in~\eqref{ss:time-derivative}.
We use the same cells at all times.
For a state $z=(\sigma,b)$ and $0\le j<L$, let
\begin{align*}
 Y_j(z)\defeq\frac{v_{u_{j+1}}(\sigma,b)}{v_{u_j}(\sigma,b)}.
\end{align*}

\begin{lemma}\label{lem:ideal-annealing}
For every $0\le j<L$,
\begin{align*}
 \tfrac12\le Y_j(z)\le2
 \quad\text{and}\quad
 \E_{\widehat\pi_{u_j}}[Y_j]=\frac{\widehat Z_{u_{j+1}}}{\widehat Z_{u_j}}.
\end{align*}
\end{lemma}

\begin{proof}
Applying \Cref{lem:density-bounds} at the midpoint $y_b$ and using~\eqref{ss:evaluator-error} for both evaluations gives
\begin{align*}
 |\log Y_j(z)|\le L_{\mathrm{time}}/L+\gamma_{\mathrm c}/16<\log 2.
\end{align*}
The expectation follows from~\eqref{cp:finite-target}, since multiplying the unnormalised weight of a cell by $Y_j$ changes its density estimate from $v_{u_j}$ to $v_{u_{j+1}}$ and leaves its volume unchanged.
\end{proof}

Let
\begin{align}\label{gc:particle-parameters}
 \tau\defeq\frac{\eta}{1000L}
 \quad\text{and}\quad
 N\defeq\left\lceil 10^6L^3\eta^{-2}\right\rceil.
\end{align}
Take $T_*$ from \Cref{prop:finite-mixing}\ref{fm:tv} with this $\tau$.
Apart from two fair coins for laziness and the order of the steps, one transition makes at most $D+2$ choices.
These are the set of ranks, a flag completion, $d=D-1$ independent displacements in the cube, and the Metropolis decision.
Each choice has at most $H\defeq\max\{g^2,2k+1\}$ possible outcomes.
Let
\begin{align}\label{eq:cell-bits}
 B_{\mathrm{draw}}\defeq
 \left\lceil\log_2\frac{4T_*(D+2)H}{\tau}\right\rceil.
\end{align}
For each such choice, round the cumulative probabilities down to multiples of $2^{-B_{\mathrm{draw}}}$ and use $B_{\mathrm{draw}}$ fresh bits to sample from the resulting distribution.
Let $\widetilde P_t$ be this implementation of $\widehat P_t$.

\begin{algorithm}[t]
\caption{Estimating the degree ratio $\mathcal D_1/\mathcal D_0$}\label{alg:degree-ratio}
\begin{algorithmic}[1]
\Require A rank oracle for $M_0$, the support lists $K_0,K_1$, bounds $m,R_0,\ell$ as in \Cref{thm:degree-ratio}, and $0<\eta\le 1/8$.
\State Compute the smoothing and density bounds using~\eqref{ss:parameters}, \eqref{cp:spatial-derivative}, \eqref{ss:time-derivative}, and~\eqref{cp:cell-tolerance}.
\State Compute the mesh and step sizes using~\eqref{cp:cube-width}, \eqref{gc:strong-comparison-parameter}, and~\eqref{cp:mesh-parameters}.
\State Construct $z_*$ and compute $T_*$ as in \Cref{prop:finite-mixing} with $L,\tau,N$ from~\eqref{gc:annealing-schedule} and~\eqref{gc:particle-parameters}.
\State Compute $B_{\mathrm{draw}}$ from~\eqref{eq:cell-bits}.
\For{$j=0,\ldots,L-1$}
 \State Draw $z_1,\ldots,z_N$ independently by running $\widetilde P_{u_j}$ for $T_*$ steps from $z_*$ each time.
 \State $\overline Y_j\gets N^{-1}\sum_{r=1}^N Y_j(z_r)$ using \Cref{lem:rational-evaluator}.
\EndFor
\State \Return $\widehat R\gets\prod_{j=0}^{L-1}\overline Y_j$
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of \Cref{thm:degree-ratio}]
Each rounded choice changes the conditional distribution in total variation by at most $H2^{-B_{\mathrm{draw}}}$.
Coupling the exact and rounded choices up to the first disagreement shows that after $T_*$ steps the rounding error is at most
\begin{align*}
 T_*(D+2)H2^{-B_{\mathrm{draw}}}\le\tau/4.
\end{align*}
By \Cref{prop:finite-mixing}\ref{fm:tv}, the law of each sample in phase $j$ of \Cref{alg:degree-ratio} is therefore within $\tau/2$ in total variation of $\widehat\pi_{u_j}$.

By \Cref{lem:ideal-annealing}, each $Y_j$ takes values in an interval of length $3/2$.
The bias of $\overline Y_j$ as an estimate of $\widehat Z_{u_{j+1}}/\widehat Z_{u_j}$ is thus at most $3\tau/4$.
Independence gives $\Var[\overline Y_j]\le 1/N$, so Chebyshev's inequality yields
\begin{align*}
 \Pr\left[|\overline Y_j-\E[\overline Y_j]|>\frac{\eta}{100L}\right]
 \le\frac{10^4L^2}{N\eta^2}\le\frac{1}{100L}.
\end{align*}
With probability at least $0.99$, every estimated ratio has additive error at most $\eta/(100L)+3\tau/4\le\eta/(80L)$.
The true ratios are at least $1/2$, so each relative error is at most $\eta/(40L)$.
On this event, using $|\log(1+x)|\le 2|x|$ for $|x|\le1/2$ gives
\begin{align*}
 \left|\log\widehat R-\log\frac{\widehat Z_1}{\widehat Z_0}\right|
 &\le\sum_{j=0}^{L-1}\left|\log\frac{\overline Y_j\widehat Z_{u_j}}{\widehat Z_{u_{j+1}}}\right|
 \le\frac{\eta}{20}.
\end{align*}
By \Cref{lem:cell-poincare}\ref{cp:comp} the logarithms of $\widehat Z_t$ and $Z_t$ differ by at most $\gamma_{\mathrm c}$ at either endpoint.
By \eqref{cp:section-normaliser}, $Z_t=\deg_{\Sigma_0}(h_t^D)/(D-1)!$.
The factorial cancels in the ratio, so~\eqref{ss:endpoint-sandwich} gives
\begin{align*}
 \left|\log\widehat R-\log\frac{\mathcal D_1}{\mathcal D_0}\right|
 \le\frac{\eta}{20}+2\gamma_{\mathrm c}+\frac{6\eta}{256}<\frac{\eta}{4}.
\end{align*}
This proves~\ref{dr:acc}.

For~\ref{dr:cost}, substitute the bounds on $K_*$ and $S_*$ from~\eqref{gc:strong-gap-coefficient} into the definition of $T_*$ in \Cref{prop:finite-mixing}\ref{fm:tv}. The parameters $q$, $k$, $L$, $N$, $T_*$, and $B_{\mathrm{draw}}$ are then bounded by polynomials in $g$, $D$, $m$, $R_0$, $\ell^{-1}$, $\eta^{-1}$, and the input bit lengths.
There are $LNT_*$ transitions.
Each enumerates at most one list of flag completions, using $O(g^3)$ rank queries by \Cref{lem:flag-completions}.
It requires at most $g^2+2$ evaluations of $v_t$ by \Cref{lem:rational-evaluator}.
We draw the coordinates of the cube independently, so we never enumerate the cube.
All the cumulative probabilities, the averages of the ratios, and their product are computed from polynomially many rational numbers of polynomial bit length.
Their bit lengths remain polynomial by using products of denominators as common denominators.
Thus both the work and the number of random bits are polynomial on every run.
\end{proof}

\clearpage
\part{The sign on the boundary of the square}\label{part:boundary}

\section{The sign when one coordinate is minus one}\label{sec:signature}

The points $(-1,c)$ and $(c,-1)$ lie on $H_1$ when $c=1/2$.
For $0<c<1/2$, \Cref{thm:planar-hardness}\ref{item:hard-boundary} gives hardness even on planar graphs.
We now determine the sign for the remaining open interval $1/2<c<1$.

\begin{theorem}\label{thm:sign-boundary}
Let $1/2<c<1$ be rational.
There is a polynomial-time algorithm which, given a graph $G$, determines the signs of $T_G(c,-1)$ and of $T_G(-1,c)$.
\end{theorem}

The constant in the running time depends on $c$ and grows as $c$ approaches $1/2$.
Throughout this part fix $c$ and let
\begin{align*}
a\defeq2c-1\in(0,1),\qquad q\defeq1-a=2(1-c),\qquad \alpha\defeq1+a=2c.
\end{align*}
The point $(c,-1)$ lies on $H_q$ and corresponds to the edge weight $v=-2$.
By duality~\ref{T:dual}, $T_G(-1,c)=T_{M(G)^*}(c,-1)$, so both values are evaluations at $(c,-1)$ of a graphic or a cographic matroid, and we treat the two cases together.

\subsection{The normalised value}

For a matroid $M$ of rank $r$ let
\begin{align}\label{eq:F-def}
F_M\defeq2^{r}\,T_M(c,-1)=(-1)^{r}\sum_{A\subseteq E(M)}q^{\,r-r(A)}(-2)^{|A|}.
\end{align}
The second equality follows by substituting $c-1=-q/2$ into the definition of $T_M$.
For a connected graph $G$ with $n$ vertices, $F_{M(G)}=2^{n-1}T_G(c,-1)=(-1)^{n-1}Z_G(q,-2)/q$, by~\eqref{eq:rc-tutte}.
We record four simple facts.
\begin{enumerate}[label=(F\arabic*)]
\item\label{F:sum} $F$ is multiplicative over direct sums, by~\ref{T:sum}. A loop has $F=-1$ and a coloop has $F=2c=\alpha$.
\item\label{F:dc} If $e$ is neither a loop nor a coloop, then $F_M=F_{M\setminus e}+2F_{M/e}$, by~\ref{T:dc}.
\item\label{F:parity} Let $P$ be a parallel class of a loopless matroid $M$, with $|P|\ge2$.
If $|P|$ is odd, then $F_M=F_{M\setminus(P\setminus\{e\})}$ for every $e\in P$.
If $|P|$ is even, then $F_M=(-q)^{\Delta}F_{M\setminus P}$, where $\Delta=r(M)-r(M\setminus P)\in\{0,1\}$.
\item\label{F:zero} $F_M(0)=(-1)^{r+|E(M)|}$, where $F_M(0)$ is the value at $a=0$.
\end{enumerate}
For~\ref{F:parity}, the rank of a set depends only on which parallel classes it meets, and the sum of $(-2)^{|S|}$ over the nonempty subsets $S$ of $P$ is $(-1)^{|P|}-1$, so an odd class behaves as a single element and an even class can be deleted from the sum in~\eqref{eq:F-def}, which leaves the factor $(-1)^{\Delta}q^{\Delta}$ from the rank change.
For~\ref{F:zero}, at $a=0$ the point $(c,-1)=(1/2,-1)$ lies on $H_1$, where $T_M(x,y)=(x-1)^{r}y^{|E(M)|}$ (as $Z$ reduces to $(1+v)^{|E(M)|}$ when $q=1$).

By~\ref{F:sum} and~\ref{F:parity}, the sign of $F_M$ for an arbitrary graphic or cographic matroid reduces to the signs of $F_N$ for its simple connected minors $N$.
The heart of the proof is the following theorem.
Recall that a matroid $M$ is \emph{simple} if it has no loops and no parallel pairs, and \emph{graphic} or \emph{cographic} if it is $M(G)$ or $M(G)^*$ for a graph $G$. Both classes are closed under taking minors.

\begin{theorem}\label{thm:kernel}
Let $0<a<1$ be rational, and let $\mathcal K$ be the class of graphic or the class of cographic matroids.
Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{kernel:lower} Every simple connected matroid $M\in\mathcal K$ satisfies $F_M>-1$.
\item\label{kernel:finite} There is an integer $R(a)$, computable from $a$, such that every simple connected matroid $M\in\mathcal K$ with $r(M)>R(a)$ satisfies $F_M>0$.
\end{enumerate}
\end{theorem}

Since a simple binary matroid of rank $r$ has at most $2^r-1$ elements, part~\ref{kernel:finite} says that, up to isomorphism, only finitely many simple connected matroids in $\mathcal K$ have $F_M\le0$.
The bound must depend on $a$.
At $a=0$, every simple connected matroid with $r+|E(M)|$ odd has $F_M=-1$ by~\ref{F:zero}.
Cycles have this parity and unbounded rank, so continuity gives arbitrarily large examples for sufficiently small positive $a$.

\begin{proof}[Proof of \cref{thm:sign-boundary}, given \cref{thm:kernel}]
Let $G$ be a graph, and let $M$ be $M(G)$ or $M(G)^*$. In both cases the rank function of $M$ can be evaluated in polynomial time, as $r_{M(G)^*}(A)=|A|+r(E\setminus A)-r(E)$.
We compute the sign of $F_M=2^{r(M)}T_M(c,-1)$, which is the sign of $T_G(c,-1)$ or $T_G(-1,c)$.
Using pairwise rank computations, find the loops and the parallel classes of $M$.
By~\ref{F:sum} each loop contributes the factor $-1$.
Apply~\ref{F:parity} to each parallel class of the remaining loopless matroid in turn. Replace each odd class by one element and delete each even class, taking out a factor $(-q)^\Delta$ whose sign $(-1)^\Delta$ we compute.
The parallel classes do not interact, so the result is a simple matroid $N$ in the same class, with $F_M=\pm q^{k}F_N$ for an integer $k\ge0$ and a computed sign.
Next compute the connected components of $N$.
If $D$ is the set of deleted elements, then $N=M(G-D)$ in the graphic case and $N=M(G)^*\setminus D=M(G/D)^*$ in the cographic case.
A matroid and its dual have the same components, and the components of the cycle matroid of a graph are the edge sets of its blocks, with each loop forming a component of its own~\cite[Chapter~4]{Oxl11}, so the components of $N$ are found by computing the blocks of $G-D$ or of $G/D$.
Each component is simple and connected. A coloop alone has $F=\alpha>0$.
For each component $N_i$ with $r(N_i)>R(a)$ we have $F_{N_i}>0$ by \cref{thm:kernel}.
Each other component has rank at most $R(a)$ and hence at most $2^{R(a)}-1$ elements, so we compute $F_{N_i}$ exactly from~\eqref{eq:F-def} in time bounded by a constant depending only on $a$.
By~\ref{F:sum}, $F_N$ is the product of the $F_{N_i}$, so its sign, and hence the sign of $F_M$, follows.
\end{proof}

The proof of \cref{thm:kernel} is organised as follows.
We work with pointed matroids, which play the role of two-terminal networks, and their \emph{signatures} (\cref{subsec:pointed}).
\Cref{sec:structure} proves the structural result that in a $3$-connected matroid of the class, some element can be contracted without destroying connectivity, after cancelling parallel pairs, apart from a few explicit exceptions.
\Cref{sec:cone} shows that the effective weight of every pointed matroid lies in a fixed interval, and \cref{sec:lower} proves \cref{thm:kernel}.

\subsection{Pointed matroids and signatures}\label{subsec:pointed}

All matroids from now on are binary.
A \emph{pointed matroid} $(M,p)$ is a connected matroid $M$ with at least two elements together with an element $p$, its \emph{port}, such that $M\setminus p$ has no loops and no two parallel elements.
The other elements are \emph{ordinary}. At most one ordinary element is parallel to $p$, and $p$ is neither a loop nor a coloop.
The pointed matroid consisting of $p$ and one element parallel to it is the \emph{base}. All others are \emph{proper}.
For a graph, a pointed matroid $(M(G),p)$ with $p=st$ is the network $G-p$ with terminals $s$ and $t$, and $M(G)\setminus p$ is simple exactly when $G-p$ is simple.

The \emph{signature} of $(M,p)$ is the pair $V(M,p)=(\mathcal S,\mathcal C)$, where, with $r=r(M)$ and $A$ ranging over the subsets of $E(M)\setminus\{p\}$,
\begin{align*}
\mathcal S=(-1)^{r-1}\sum_{A:\ p\notin\cl(A)}q^{\,r-1-r(A)}(-2)^{|A|},\qquad
\mathcal C=(-1)^{r}\sum_{A:\ p\in\cl(A)}q^{\,r-r(A)}(-2)^{|A|}.
\end{align*}
We also write $\mathcal P=2\mathcal S-\mathcal C$ and, if $\mathcal S\ne0$, $y=1-\mathcal C/\mathcal S$.
The base has $V=(1,2)$ and $y=-1$.
For a connected graph $G$ let $D$ and $C$ denote the two sums in the proof of \Cref{prop:flow} for $G-p$ at edge weight $-2$.
If $\nu$ is the number of nonterminal vertices, then $\mathcal S=(-1)^\nu D$ and $\mathcal C=(-1)^{\nu+1}C$.
Thus for $\mathcal S\ne0$, $y=1+C/D$ is the second coordinate implemented by the network.

The formulas defining $\mathcal S$ and $\mathcal C$ make sense for every matroid $M$ and element $p$, and we use the notation $V(M,p)=(\mathcal S,\mathcal C)$ in this generality. This is needed for contractions $M/e$ which have parallel pairs.

\begin{lemma}\label{lem:signature}
Let $(M,p)$ be a pointed matroid with signature $(\mathcal S,\mathcal C)$.
Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{sig:values} $F_M=(1+a)\mathcal S-\mathcal C$, $F_{M/p}=\mathcal S-\mathcal C$ and $F_{M\setminus p}=\mathcal C-q\mathcal S$. If $\mathcal S\ne0$, these are $\mathcal S(a+y)$, $\mathcal Sy$ and $\mathcal S(a-y)$.
\item\label{sig:toggle} Adding an ordinary element parallel to $p$, if there is none, changes the signature to $(\mathcal S,\mathcal P)$, so it changes $y$ to $-y$.
\item\label{sig:dc} If $f\ne p$ is neither a loop nor a coloop of $M$, then $V(M,p)=V(M\setminus f,p)+2V(M/f,p)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{sig:values}, split the sum~\eqref{eq:F-def} according to whether $p\in A$.
For $A\subseteq E(M)\setminus\{p\}$ with $p\notin\cl(A)$, the terms of $A$ and $A\cup\{p\}$ add up to $q^{r-1-r(A)}(-2)^{|A|}(q-2)$, and if $p\in\cl(A)$, they add up to $-q^{r-r(A)}(-2)^{|A|}$.
Thus $F_M=(-1)^r(q-2)(-1)^{r-1}\mathcal S-\mathcal C=(1+a)\mathcal S-\mathcal C$.
The matroid $M/p$ has rank $r-1$ and $r_{M/p}(A)=r(A\cup\{p\})-1$, and the same splitting gives $F_{M/p}=\mathcal S-\mathcal C$.
For $M\setminus p$, which has rank $r$ as $p$ is not a coloop, the terms with $p\notin\cl(A)$ give $(-1)^rq(-1)^{r-1}\mathcal S$ and the others give $\mathcal C$.
For~\ref{sig:toggle}, let $p'$ be the new element.
A set containing $p'$ spans $p$, so $\mathcal S$ is unchanged.
The sets $A\cup\{p'\}$ with $p\notin\cl(A)$ contribute $2\mathcal S$ to the new $\mathcal C$, as their rank is $r(A)+1$ and they carry the extra factor $-2$. The sets $A\cup\{p'\}$ with $p\in\cl(A)$ contribute $-2\mathcal C$, and the sets avoiding $p'$ contribute $\mathcal C$.
For~\ref{sig:dc}, split both sums according to whether $f\in A$, so the sets avoiding $f$ give $V(M\setminus f,p)$, as $r(M\setminus f)=r(M)$. For the sets containing $f$, $r(A)=r_{M/f}(A\setminus\{f\})+1$ and $r(M/f)=r(M)-1$, so the change of sign and the factor $-2$ give $2V(M/f,p)$.
\end{proof}

The proofs of~\ref{sig:toggle} and~\ref{sig:dc} use only the definitions of $\mathcal S$ and $\mathcal C$, so both statements hold for every matroid $M$ and element $p$, with an arbitrary element added in parallel to $p$ in~\ref{sig:toggle}.

\subsection{Connections}\label{subsec:connections}

Let $(M_1,p)$ and $(M_2,p)$ be pointed matroids whose ground sets meet only in $p$.
We use the \emph{parallel connection} $P(M_1,M_2)$, the \emph{series connection} $S(M_1,M_2)$, both with ground set $E(M_1)\cup E(M_2)$, and the \emph{$2$-sum} $M_1\oplus_2M_2=P(M_1,M_2)\setminus p$~\cite[Section~7.1]{Oxl11}.
For binary matroids they can be described by representations.
If $M_i$ is represented by vectors in a space $W_i$ over $\mathrm{GF}(2)$, with $p$ represented by $p_i$, then $P(M_1,M_2)$ is represented in the quotient of $W_1\oplus W_2$ by the line spanned by $p_1+p_2$, with $p$ represented by the common image of $p_1$ and $p_2$, and $S(M_1,M_2)$ is represented in $W_1\oplus W_2$, with $p$ represented by $p_1+p_2$.
For graphs, if $M_i=M(G_i)$ with $p$ an edge $s_it_i$, then $P(M_1,M_2)$ is the cycle matroid of the graph obtained by identifying $s_1$ with $s_2$, $t_1$ with $t_2$, and the two copies of $p$, and $S(M_1,M_2)$ is obtained by gluing the networks $G_1-p$ and $G_2-p$ in series and adding $p$ between the two ends. The $2$-sum is the parallel composition of the networks $G_1-p$ and $G_2-p$.

Linear algebra gives the ranks.
Let $A_i\subseteq E(M_i)\setminus\{p\}$ and $A=A_1\cup A_2$.
In $P(M_1,M_2)$, we have $r(A)=r_1(A_1)+r_2(A_2)-[p\in\cl_1(A_1)\text{ and }p\in\cl_2(A_2)]$, and $p\in\cl(A)$ if and only if $p\in\cl_1(A_1)$ or $p\in\cl_2(A_2)$. Also $r(P(M_1,M_2))=r(M_1)+r(M_2)-1$.
In $S(M_1,M_2)$, we have $r(A)=r_1(A_1)+r_2(A_2)$, and $p\in\cl(A)$ if and only if $p\in\cl_1(A_1)$ and $p\in\cl_2(A_2)$. Also $r(S(M_1,M_2))=r(M_1)+r(M_2)$.

\begin{lemma}\label{lem:connections}
Let $(M_1,p)$ and $(M_2,p)$ be pointed matroids with signatures $(\mathcal S_i,\mathcal C_i)$ and ratios $y_i$.
Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{conn:par} The signature of $(P(M_1,M_2),p)$ is $\bigl(\mathcal S_1\mathcal S_2,\ \mathcal C_1\mathcal S_2+\mathcal S_1\mathcal C_2-\mathcal C_1\mathcal C_2\bigr)$, so that $y=y_1y_2$. If $P(M_1,M_2)\setminus p$ has no parallel pair, then $(P(M_1,M_2),p)$ is a pointed matroid.
\item\label{conn:ser} $(S(M_1,M_2),p)$ is a pointed matroid with signature $\bigl(\mathcal C_1\mathcal S_2+\mathcal S_1\mathcal C_2-q\mathcal S_1\mathcal S_2,\ \mathcal C_1\mathcal C_2\bigr)$.
\item\label{conn:sum} $F_{M_1\oplus_2M_2}=a\mathcal S_1\mathcal S_2-(\mathcal S_1-\mathcal C_1)(\mathcal S_2-\mathcal C_2)$, which equals $\mathcal S_1\mathcal S_2(a-y_1y_2)$ and also $\bigl(a\,\mathcal C_1\mathcal C_2-F_{M_1\setminus p}F_{M_2\setminus p}\bigr)/q$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $r_i=r(M_i)$, and split the sums defining the signatures according to whether $p\in\cl_1(A_1)$ and whether $p\in\cl_2(A_2)$.
For~\ref{conn:par}, the rank of $P=P(M_1,M_2)$ is $r_1+r_2-1$.
The sets with $p\notin\cl(A)$ are those with $p\notin\cl_i(A_i)$ for both $i$. For them $r_P-1-r(A)=(r_1-1-r_1(A_1))+(r_2-1-r_2(A_2))$, so they give $\mathcal S_1\mathcal S_2$.
The sets with $p\in\cl_1(A_1)$ and $p\notin\cl_2(A_2)$ give $\mathcal C_1\mathcal S_2$, those with the roles exchanged give $\mathcal S_1\mathcal C_2$, and those with $p$ in both closures have $r(A)=r_1(A_1)+r_2(A_2)-1$ and give $-\mathcal C_1\mathcal C_2$. The signs are checked in the same way.
For~\ref{conn:ser}, the rank is $r_1+r_2$, and $p\in\cl(A)$ only when $p$ lies in both closures. These sets give $\mathcal C_1\mathcal C_2$.
Among the others, those with $p$ in neither closure give $-q\mathcal S_1\mathcal S_2$, because $r_1+r_2-1-r(A)$ exceeds the sum of the two exponents in $\mathcal S_1$ and $\mathcal S_2$ by one, and the mixed ones give $\mathcal C_1\mathcal S_2+\mathcal S_1\mathcal C_2$.
In both cases the result is connected and $p$ is neither a loop nor a coloop. The ordinary elements of $S(M_1,M_2)$ form a simple matroid, as a parallel pair in $S(M_1,M_2)\setminus p$ would be a dependent set of size two in $W_1\oplus W_2$ meeting both sides, and so do those of $P(M_1,M_2)$ under the hypothesis of~\ref{conn:par}.
For~\ref{conn:sum}, $M_1\oplus_2M_2=P\setminus p$ and $p$ is not a coloop of $P$, so \cref{lem:signature}\ref{sig:values} and~\ref{conn:par} give $F_{P\setminus p}=\mathcal C_P-q\mathcal S_P=\mathcal C_1\mathcal S_2+\mathcal S_1\mathcal C_2-\mathcal C_1\mathcal C_2-q\mathcal S_1\mathcal S_2$, which is the first expression. The second follows by substituting $\mathcal C_i=\mathcal S_i(1-y_i)$, and the third by substituting $\mathcal S_i=(\mathcal C_i-F_{M_i\setminus p})/q$ and $\mathcal S_i-\mathcal C_i=(a\mathcal C_i-F_{M_i\setminus p})/q$.
\end{proof}

The last expression in~\ref{conn:sum} extends to longer cycles.
If $M_1\setminus p$ is the direct sum of $X_1,\dots,X_k$, then $(M_1,p)$ is the series connection of the pointed matroids $(X_i+p_i,p_i)$ obtained by projecting $p$ to the summands, so by~\ref{conn:ser} its $\mathcal C$ is the product of their $\mathcal C$'s, while $F_{M_1\setminus p}=\prod_iF_{X_i}$ by~\ref{F:sum}.
Doing the same on the other side, we get the \emph{cycle formula}
\begin{align}\label{eq:cycle}
F_{M_1\oplus_2M_2}=\frac1q\Bigl(a\prod_{i}\mathcal C_i-\prod_iF_{X_i}\Bigr),
\end{align}
where $i$ runs over the connected components $X_i$ of $M_1\setminus p$ and of $M_2\setminus p$, and $\mathcal C_i$ is the second entry of the signature of $(X_i+p_i,p_i)$.
A component consisting of a single coloop has $(X_i+p_i,p_i)$ equal to the base, so $\mathcal C_i=2$ and $F_{X_i}=\alpha$.

Finally we need a replacement identity.
Let $(A_1,p)$ be a pointed matroid and $f\ne p$ an ordinary element of $A_1$ which is not a coloop, such that $A_0=A_1\setminus f$ is connected, and let $(B,f)$ be a pointed matroid whose ground set meets $E(A_1)$ only in $f$.

\begin{lemma}\label{lem:replacement}
In this situation $V(A_1\oplus_2B,\,p)=\tfrac12\mathcal C_B\,V(A_1,p)+\tfrac12\mathcal P_B\,V(A_0,p)$, where $(\mathcal S_B,\mathcal C_B)$ is the signature of $(B,f)$ and $\mathcal P_B=2\mathcal S_B-\mathcal C_B$.
\end{lemma}

\begin{proof}
Let $M=A_1\oplus_2B$, with rank $r(A_1)+r(B)-1$, and let $X\subseteq E(A_1)\setminus\{p,f\}$ and $Y\subseteq E(B)\setminus\{f\}$.
If $f\notin\cl_B(Y)$, then $r_M(X\cup Y)=r_{A_1}(X)+r_B(Y)$ and $p\in\cl_M(X\cup Y)$ if and only if $p\in\cl_{A_1}(X)$.
If $f\in\cl_B(Y)$, then $r_M(X\cup Y)=r_{A_1}(X\cup\{f\})+r_B(Y)-1$ and $p\in\cl_M(X\cup Y)$ if and only if $p\in\cl_{A_1}(X\cup\{f\})$.
These follow from the rank formula for $P(A_1,B)$.
In the sums defining $V(M,p)$, the first kind of $Y$ contributes $\mathcal S_B\,V(A_0,p)$, using $r(A_0)=r(A_1)$, and the second kind contributes $\mathcal C_B$ times one half of the contribution of the sets containing $f$ to $V(A_1,p)$, which is $\tfrac12\mathcal C_B(V(A_1,p)-V(A_0,p))$. The factor $\tfrac12$ arises because $f$ carries the weight $-2$ in $V(A_1,p)$ and the sign of the normalisation changes by one, exactly as in the proof of \cref{lem:signature}\ref{sig:dc}.
Adding up gives the claim.
\end{proof}

\subsection{Good elements}\label{subsec:good}

Let $M$ be a simple binary matroid and $e$ an element of $M$.
Every parallel class of $M/e$ has at most two elements, since if $f,g,h$ were pairwise parallel in $M/e$, then $\{e,f,g\}$ and $\{e,f,h\}$ would be circuits of $M$, so $g$ and $h$ would be represented by the same vector.
The \emph{parity contraction} $M\oslash e$ is obtained from $M/e$ by deleting both elements of every parallel pair.
We call $e$ \emph{good} if $M\oslash e$ is connected and $r(M\oslash e)=r(M)-1$.
For a pointed matroid $(M,p)$ and an ordinary element $e$, the \emph{pointed parity contraction} $M\oslash_pe$ is obtained from $M/e$ by deleting both elements of every parallel pair of ordinary elements, and deleting the ordinary element parallel to $p$, if there is one. We call $e$ \emph{pointed-good} if $M\oslash_pe$ is connected and has rank $r(M)-1$.
By the cancellation in~\ref{F:parity}, and its analogue for signatures (the sum of $(-2)^{|S|}$ over the nonempty subsets of a pair vanishes), we have
\begin{align}\label{eq:good-contraction}
F_M=a\,\mathcal S(M,e)+F_{M\oslash e}\quad\text{if $e$ is good},
\end{align}
by \cref{lem:signature}\ref{sig:values} applied to the pointed matroid $(M,e)$, and $V(M/e,p)$ equals $V(M\oslash_pe,p)$, or its toggle if exactly one ordinary element of $M/e$ is parallel to $p$, if $e$ is pointed-good.

For a graph $G$ and an edge $e=uw$, the matroid $M(G)\oslash e$ is the cycle matroid of the graph obtained by contracting $e$ and deleting both edges of every pair of parallel edges so created. The vertex set is kept, so if $G$ is connected and has at least four vertices, then $e$ is good exactly when this graph is $2$-connected (\cref{lem:struct-graphic}).
For a cographic matroid $M(G)^*$, contraction of $e$ is deletion of $e$ from $G$, and parallel pairs of $M(G)^*/e$ are pairs of edges in series in $G-e$, which are cancelled by contracting both.

The following structural results are proved in \cref{sec:structure}.
A matroid with at least four elements is \emph{$3$-connected} if it has no $1$- or $2$-separation. For $M=M(G)$ with $G$ without isolated vertices this means that $G$ is simple and $3$-connected~\cite[Chapter~8]{Oxl11}.
As a matroid is $3$-connected exactly when its dual is, the $3$-connected cographic matroids are the matroids $M(G)^*$ with $G$ simple and $3$-connected.
The \emph{triangular prism} is the graph consisting of two disjoint triangles joined by a perfect matching. We have $M(\mathrm{prism})^*=M(K_5-e)$, where $K_5-e$ is the complete graph on five vertices with one edge removed.

\begin{theorem}\label{thm:good-graphic}
Let $G$ be a simple $3$-connected graph.
Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{good-graphic:pointed} If $G$ is not complete, then for every edge $p$ there is an edge $e\ne p$ which is pointed-good in $(M(G),p)$.
\item\label{good-graphic:unpointed} If $G$ is neither $K_n$ nor $K_n$ minus an edge, then $M(G)$ has at least two good elements.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:good-cographic}
Let $G$ be a simple $3$-connected graph which is neither $K_4$ nor the triangular prism.
Then $M(G)^*$ has at least two good elements.
In particular, for every element $p$ there is a good element $e\ne p$, and it is pointed-good in $(M(G)^*,p)$.
\end{theorem}

The last sentence follows from the first by distinguishing two cases. If $p$ has a parallel element $h$ in $M(G)^*/e$, the pointed parity contraction is $(M(G)^*\oslash e)$ with $p$ added, which is connected and of the same rank because $p$ is spanned by the connected matroid $M(G)^*\oslash e$. Otherwise the two parity contractions coincide.

\section{An invariant cone}\label{sec:cone}

The signature identity $F_M=\mathcal S(a+y)$ in \Cref{lem:signature}\ref{sig:values} suggests controlling the ratio $y$.
We prove that $\mathcal S$ is positive and bound $|y|$ by a constant $b$ independent of the rank.
These bounds are linear in $(\mathcal S,\mathcal C)$ and hence are preserved under positive linear combinations, as required by deletion and contraction.

For $0<a<1$ let
\begin{align*}
r_0\defeq\frac q{3+a},\qquad b\defeq\max\{a,r_0\},\qquad \ell\defeq1-b,\qquad u\defeq1+b.
\end{align*}
The two choices of $b$ agree when $a^2+4a-1=0$, that is, at $a_0=\sqrt5-2$, the point $c=(\sqrt5-1)/2$, so $b=r_0$ for $a\le a_0$ and $b=a$ for $a\ge a_0$.

\begin{theorem}\label{thm:cone}
Let $\mathcal K$ be the class of graphic or the class of cographic matroids, and let $(M,p)$ be a proper pointed matroid with $M\in\mathcal K$.
Then $\mathcal S(M,p)>0$ and $|y|\le b$, that is, $\ell\,\mathcal S\le\mathcal C\le u\,\mathcal S$.
If $a>a_0$, then $|y|<a$.
\end{theorem}

\begin{corollary}\label{cor:golden}
If $a>a_0$, that is $(\sqrt5-1)/2<c<1$, then $F_M>0$ for every simple connected matroid $M\in\mathcal K$ with at least two elements.
In particular $T_G(c,-1)>0$ for every simple graph $G$, and $T_G(-1,c)>0$ for every graph $G$ whose cographic matroid is simple, that is, every bridgeless graph without $2$-edge cuts.
\end{corollary}

\begin{proof}
Such an $M$ has at least three elements, so $(M,e)$ is a proper pointed matroid for every element $e$, and $F_M=\mathcal S(M,e)(a+y)>0$ by \cref{lem:signature}\ref{sig:values} and \cref{thm:cone}.
For the second sentence apply~\ref{F:sum} to the components. The matroid $M(G)$, respectively $M(G)^*$, has no loops, and each of its components is a coloop, with $F=\alpha=2c>0$, or a simple connected matroid in $\mathcal K$ with at least two elements.
\end{proof}

The bound $(\sqrt5-1)/2$ is best possible, since $T_{K_3}(c,-1)=c^2+c-1$.
The rest of this section proves \cref{thm:cone}.

\subsection{Scalar facts}

We have
\begin{align}\label{eq:cone-scalars}
0<\ell\le q<1<u<2,\qquad 2\ell>q,\qquad b\ge r_0,\qquad 3b^2+(q-2)b+q-1\le0.
\end{align}
If $b=a$, then $\ell=q$ and $3a^2+(q-2)a+q-1=2a(a-1)\le0$.
If $b=r_0$, then $\ell\le q$ is equivalent to $r_0\ge a$, we have $\ell=2\alpha/(3+a)>q/2$, as $4(1+a)-(1-a)(3+a)=1+6a+a^2>0$, and
\begin{align*}
3r_0^2+(q-2)r_0+q-1=\frac{3(1-a)^2-(1-a^2)(3+a)-a(3+a)^2}{(3+a)^2}=-\frac{16a}{(3+a)^2}.
\end{align*}

The set of pairs $(\mathcal S,\mathcal C)$ with $\mathcal S>0$ and $\ell\mathcal S\le\mathcal C\le u\mathcal S$ is a convex cone, closed under sums and positive multiples, and it is invariant under the toggle $(\mathcal S,\mathcal C)\mapsto(\mathcal S,2\mathcal S-\mathcal C)$, as $\ell+u=2$.
We say that a pointed matroid, or more generally a pair $(M,p)$ of a matroid and an element, is \emph{in the cone} if its signature is.
For proper pointed matroids we write $t=\mathcal C/\mathcal S=1-y$, so being in the cone means $\mathcal S>0$ and $\ell\le t\le u$.

\begin{lemma}\label{lem:cone-ops}
The following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{cone-ops:par} A parallel connection of two proper pointed matroids in the cone is in the cone, and a parallel connection with the base toggles the signature.
\item\label{cone-ops:ser} A series connection of two pointed matroids each of which is in the cone or is the base is in the cone.
\item\label{cone-ops:rep} In \cref{lem:replacement}, if $(A_1,p)$, $(A_0,p)$ and $(B,f)$ are proper and in the cone, so is $(A_1\oplus_2B,p)$.
\item\label{cone-ops:dc} In \cref{lem:signature}\ref{sig:dc}, if $(M\setminus f,p)$ and $(M/f,p)$ are in the cone, so is $(M,p)$.
\end{enumerate}
The same holds with all inequalities strict, that is with $\ell<t<u$, if $a>a_0$.
\end{lemma}

\begin{proof}
For~\ref{cone-ops:par}, \cref{lem:connections}\ref{conn:par} gives $\mathcal S=\mathcal S_1\mathcal S_2>0$ and $|y|=|y_1y_2|\le b^2\le b$. The base has $y=-1$.
For~\ref{cone-ops:ser}, let $t_i=\mathcal C_i/\mathcal S_i$. The base has $\mathcal S=1$ and $t=2$.
By \cref{lem:connections}\ref{conn:ser}, $\mathcal S=\mathcal S_1\mathcal S_2(t_1+t_2-q)$ and $t=g(t_1,t_2)=t_1t_2/(t_1+t_2-q)$.
If both inputs are in the cone, then $t_1+t_2-q\ge2\ell-q>0$, so $\mathcal S>0$.
As $\partial g/\partial t_1=t_2(t_2-q)/(t_1+t_2-q)^2$, the function $g$ is monotone in $t_1$ for fixed $t_2$, and vice versa, so on $[\ell,u]^2$ it attains its extreme values at the corners.
The value $g(\ell,\ell)=\ell^2/(2\ell-q)$ lies in $[\ell,u]$ as $\ell\le q$ and by the last inequality in~\eqref{eq:cone-scalars}. The value $g(u,u)=u^2/(2u-q)$ is at most $u$ as $u\ge q$ and at least $\ell$ as $u^2-\ell(2u-q)=(u-\ell)^2+\ell(q-\ell)\ge0$. Finally $g(\ell,u)=\ell u/(2-q)$ lies in $[\ell,u]$ as $u=2-\ell\ge2-q$ and $\ell\le1<2-q$.
If one input is the base, the result is $t=2t_1/(2+t_1-q)$ with $\mathcal S=\mathcal S_1(2+t_1-q)>0$. This is increasing in $t_1$ and maps $\ell$ to at least $\ell$ and $u$ to at most $u$, by $\ell\le q\le u$.
If both inputs are the base, the result is $(\mathcal S,\mathcal C)=(4-q,4)$, with $y=-q/(4-q)=-r_0$, and $r_0\le b$.
For~\ref{cone-ops:rep} and~\ref{cone-ops:dc}, the coefficients $\tfrac12\mathcal C_B$, $\tfrac12\mathcal P_B$ and $1,2$ are positive, as $B$ is in the cone and $\ell>0$, $u<2$, so the claims follow from convexity.

If $a>a_0$, then $b=a$ and $\ell=q$.
In~\ref{cone-ops:ser}, for $t_2>q$ the function $g$ is strictly increasing in $t_1$, and vice versa, so on $(\ell,u)^2$ it takes values strictly between $g(\ell,\ell)=\ell$ and $g(u,u)\le u$. With one base input, $t\mapsto2t/(2+t-q)$ is strictly increasing and fixes $q=\ell$, and two bases give $|y|=r_0<a$.
In~\ref{cone-ops:par}, $|y_1y_2|<a^2<a$, and toggling does not change $|y|$. In~\ref{cone-ops:rep} and~\ref{cone-ops:dc}, a combination with positive coefficients of signatures with $\ell<t<u$ again has $\ell<t<u$.
\end{proof}

\subsection{The base cases}

The base cases of the induction are complete graphs, and, in the cographic case, the prism.
For complete graphs we use the colouring expansion of the Potts model.

\begin{lemma}\label{lem:complete-cone}
For $n\ge3$ and every edge $p$ of $K_n$, the pointed matroid $(M(K_n),p)$ is in the cone, with $|y|\le r_0$.
If $a>a_0$, then $|y|<a$.
\end{lemma}

\begin{proof}
Let $p=st$ and $k=n-2$, and let $h(z)=\cos z-\sin z$.
We first show that
\begin{align}\label{eq:complete-sig}
\mathcal S=k!\,[z^k]\bigl(2h^{q-2}-h^q\bigr),\qquad \mathcal C=k!\,[z^k]\bigl(2h^{q-2}-2h^{q}\bigr),
\end{align}
where $[z^k]$ denotes the coefficient of $z^k$ in the Taylor expansion at $0$.
Both sides are polynomials in $q$, so it suffices to prove~\eqref{eq:complete-sig} for integers $q\ge2$.
For such $q$ and a graph $H$ with terminals $s,t$, the Fortuin--Kasteleyn identity $\sum_{\sigma}\prod_{xy\in E(H)}\bigl(1+v\,[\sigma_x=\sigma_y]\bigr)=Z_H(q,v)$, over the maps $\sigma\colon V(H)\to\{1,\dots,q\}$~\cite{Sok05}, separates the two cases of terminal colours. The maps with $\sigma_s\ne\sigma_t$ give $(q-1)/q$ times the sum of $q^{k(A)}v^{|A|}$ over the sets $A$ not connecting $s$ and $t$, and the maps with $\sigma_s=\sigma_t$ give the sum over the sets connecting them plus $1/q$ times the sum over the others.
Take $H=K_n-p$ and $v=-2$, so that every edge contributes $-1$ if its ends have the same colour.
A colour class of $j$ vertices then contributes $(-1)^{\binom j2}$, and the exponential generating function of these numbers is $\varphi(z)=\cos z+\sin z$.
A class containing exactly one of $s,t$ and $j$ other vertices contributes $(-1)^{\binom{j+1}2}$, with generating function $\varphi'$. A class containing $s$, $t$ and $j$ other vertices contributes $(-1)^{\binom{j+2}2-1}$, as $st$ is not an edge, with generating function $-\varphi''=\varphi$.
Thus the maps with $\sigma_s\ne\sigma_t$ contribute $q(q-1)\,k![z^k]\varphi'^2\varphi^{q-2}$, and those with $\sigma_s=\sigma_t$ contribute $q\,k![z^k]\varphi^{q}$.
Let $D'$ and $C'$ be the sums of $q^{k(A)}(-2)^{|A|}$ over the edge sets $A$ of $H$ that separate and that connect $s$ and $t$, respectively.
Then $D'=q^2\,k![z^k]\varphi'^2\varphi^{q-2}$ and $C'=q\,k![z^k]\varphi^q-D'/q=q\,k![z^k]\bigl(\varphi^q-\varphi'^2\varphi^{q-2}\bigr)$.
As $r=n-1$ and $r(A)=n-k(A)$, the definitions give $\mathcal S=(-1)^kD'/q^2$ and $\mathcal C=(-1)^{k+1}C'/q$.
Using $\varphi'^2=2-\varphi^2$, and replacing $z$ by $-z$, which turns $\varphi$ into $h$ and $[z^k]$ into $(-1)^k[z^k]$, we obtain~\eqref{eq:complete-sig}.

Let $X(z)=h^{q-2}=h^{-\alpha}$, $B(z)=h^q$, and let $X_k$ and $B_k$ be $k!$ times their $k$-th Taylor coefficients, so that $\mathcal S=2X_k-B_k$, $\mathcal C=2X_k-2B_k$ and $y=B_k/(2X_k-B_k)$.
Let $\tau(z)=(\cos z+\sin z)/(\cos z-\sin z)=\tan(z+\pi/4)$. It satisfies $\tau'=1+\tau^2$ and $\tau(0)=1$, so all its Taylor coefficients are nonnegative.
As $h'=-\tau h$, we have $X'=\alpha\tau X$, so $X_k\ge0$ for all $k$, $X_0=1$, $X_1=\alpha$ and $X_2=\alpha(\alpha+2)$. Moreover $X''=\alpha X+\alpha(\alpha+1)\tau^2X$, and since $\tau^2-1$ has nonnegative coefficients,
\begin{align*}
X_{k+2}\ge\alpha(\alpha+2)X_k\qquad(k\ge0).
\end{align*}
From $h''=-h$ and $h'^2=2-h^2$ we get $B''=-q^2B+2q(q-1)X$, that is $B_{k+2}=-q^2B_k-2aqX_k$, with $B_1=-q$ and $B_2=-q\alpha$.
We claim that
\begin{align*}
-\frac q\alpha X_k\le B_k\le\frac q2X_k\qquad(k\ge1).
\end{align*}
This holds for $k=1,2$.
If it holds for $k$, then $B_{k+2}\le q(q^2/\alpha-2a)X_k\le\frac q2\alpha(\alpha+2)X_k\le\frac q2X_{k+2}$, as $q^2/\alpha<1<\alpha(\alpha+2)/2$, and $B_{k+2}\ge-q(q^2/2+2a)X_k\ge-\frac q\alpha\,\alpha(\alpha+2)X_k\ge-\frac q\alpha X_{k+2}$, as $q^2/2+2a<3<\alpha+2$.
Now $\mathcal S=2X_k-B_k\ge(2-q/2)X_k>0$.
If $B_k\ge0$, then $y\le\frac{(q/2)X_k}{(2-q/2)X_k}=\frac q{4-q}$. If $B_k<0$, then $|y|\le\frac{(q/\alpha)X_k}{(2+q/\alpha)X_k}=\frac q{2\alpha+q}=\frac q{4-q}$.
As $4-q=3+a$, we get $|y|\le r_0$, and $r_0<a$ when $a>a_0$.
\end{proof}

For the cographic class we also need the prism.
Its cographic matroid is $M(K_5-g)$ for an edge $g$ of $K_5$, which has two orbits of elements under automorphisms, namely the matching edges of the prism, which are the edges of $K_5-g$ disjoint from $g$, and the triangle edges, which are the edges of $K_5-g$ meeting $g$.
We compute the signatures with~\eqref{eq:complete-sig}, in the notation of the proof of \cref{lem:complete-cone}.
For $K_4$ we have $k=2$, $X_2=\alpha(\alpha+2)$ and $B_2=-q\alpha$.
For $K_5$ we have $k=3$. Differentiating $X'=\alpha\tau X$ twice, with $\tau(0)=1$ and $\tau'(0)=2$, gives $X_3=\alpha(\alpha^2+6\alpha+4)$, and $B_3=-q^2B_1-2aqX_1=q^3-2aq\alpha$, so that
\begin{align*}
V(M(K_5),p)=\bigl(a^3+15a^2+43a+21,\ 4(3a^2+12a+5)\bigr).
\end{align*}
For an edge $p\ne g$ of $K_5$, \cref{lem:signature}\ref{sig:dc} gives $V(M(K_5-g),p)=V(M(K_5),p)-2V(M(K_5/g),p)$.
In $K_5/g$ the new vertex is joined to each of the other three vertices by a pair of parallel edges.
If $p$ is disjoint from $g$, these three pairs cancel as in~\ref{F:parity}, where the same computation gives the factor $(-q)^\Delta$ for $\mathcal S$ and $\mathcal C$. Here $\Delta=1$, as deleting the pairs isolates the new vertex.
Thus $V(M(K_5/g),p)=-q\,V(M(K_3),p)=-q(3+a,4)$.
If $p$ meets $g$, then $p$ belongs to one of the pairs. The other edge of this pair toggles the signature, by \cref{lem:signature}\ref{sig:toggle}, and the two other pairs cancel without changing the rank.
What remains is a triangle together with the edge $p$, which is a coloop, so its signature is $(F_{M(K_3)},0)$, and $V(M(K_5/g),p)=(a^2+4a-1)(1,2)$.
This gives the following signatures, which we have also checked by computer by summing over all subsets.
\begin{align*}
\begin{array}{lll}
(M(K_4),p): & \mathcal S=(1+a)(7+a), & y=-\dfrac{q}{7+a},\\[1ex]
(M(\mathrm{prism})^*,\text{matching edge}): & \mathcal S=(1+a)(3+a)(9+a), & y=-\dfrac{q(1+a)}{(3+a)(9+a)},\\[1ex]
(M(\mathrm{prism})^*,\text{triangle edge}): & \mathcal S=(1+a)(a^2+12a+23), & y=\dfrac{a^2+4a-1}{a^2+12a+23}.
\end{array}
\end{align*}
All three are in the cone since the first two have $-r_0\le y\le0$, and the third has $y<a$, as $a(a^2+12a+23)-(a^2+4a-1)=a^3+11a^2+19a+1>0$, and $y>-r_0$, as $(a^2+4a-1)(3+a)+q(a^2+12a+23)=20-4a^2>0$.
All three satisfy $|y|<a$ when $a>a_0$.

\subsection{Decomposing along \texorpdfstring{$2$}{2}-separations}

\begin{lemma}\label{lem:two-sep}
Let $(M,p)$ be a proper pointed matroid, where $M$ is simple and $M\setminus p$ is connected, and suppose that $M$ has a $2$-separation.
Then one of the following holds.
\begin{enumerate}[label=(\alph*)]
\item\label{two-sep:par} $(M,p)$ is the parallel connection of two pointed matroids $(M_1,p)$ and $(M_2,p)$, each with fewer elements than $M$.
\item\label{two-sep:rep} $M=A_1\oplus_2B$ as in \cref{lem:replacement}, where $(A_1,p)$ and $(A_0,p)=(A_1\setminus f,p)$ are pointed matroids with $A_0$ simple and connected, $(B,f)$ is a proper pointed matroid, and each of $A_1$, $A_0$ and $B$ has fewer elements than $M$.
\end{enumerate}
All the matroids in~\ref{two-sep:par} and~\ref{two-sep:rep} are minors of $M$, apart from $B$, which is a minor of $M$ with possibly one element added in parallel to its port.
\end{lemma}

\begin{proof}
Represent $M$ over $\mathrm{GF}(2)$.
For a $2$-separation $E=X\cup Y$, with $|X|,|Y|\ge2$ and $r(X)+r(Y)=r(M)+1$, the spans of $X$ and $Y$ meet in a line, spanned by a vector $z$, and $M=(M|X+z)\oplus_2(M|Y+z)$, where $M|X+z$ is $M|X$ with an element represented by $z$ added.
Both summands are minors of $M$ up to renaming $z$ because if $I$ is a basis of $Y$ and $y_0\in I$ occurs in the expansion of $z$ in $I$, then $(M/(I\setminus\{y_0\}))|(X\cup\{y_0\})$ is $M|X+z$ with $y_0$ in the role of $z$, as the span of $X$ meets the span of $I\setminus\{y_0\}$ only in $0$.
Both summands are connected, since if $M|X+z$ had a separation $(S,T)$ with $z\in T$, then the span of $S$ would meet the span of $(X\setminus S)\cup Y$ only in $0$, as the span of $Y$ meets that of $X$ in the span of $z$, so $(S,E\setminus S)$ would be a separation of $M$.

Choose such a separation with $p\in X$, and decompose $M|X$ into its connected components $K_1,\dots,K_j$, whose spans form a direct sum.
Write $z=z_1+\dots+z_j$ accordingly. Every $z_i$ is nonzero, as otherwise $K_i$ would be a direct summand of $M$.
Let $K=K_1$ be the component containing $p$, and move all the other components to the side of $Y$ because the spans of $K$ and of the rest meet in the line spanned by $z_1$, and
\begin{align}\label{eq:port-component}
M=(K+f)\oplus_2B',\qquad f=z_1,
\end{align}
where $K$ and $B'$ are connected, $p\in K$, and $B'\setminus f$ has at least two elements.
Here $K\ne\{p\}$ since otherwise $z_1$ would be $p$, so $z$ would not lie in the span of $X\setminus\{p\}$, the spans of the nonempty set $X\setminus\{p\}$ and of $Y$ would meet only in $0$, and $M\setminus p$ would be disconnected.
As $K$ is a simple connected restriction of $M$ with at least two elements, it has at least three.
Among all decompositions~\eqref{eq:port-component} with these properties and with $K\ne\{p\}$, choose one with $|K|$ minimal.

If $f$ is parallel to $p$ in $K+f$, then~\eqref{eq:port-component} is the parallel connection of $(K,p)$ and $(B',f)$, with $f$ renamed $p$. This is case~\ref{two-sep:par}.
If $f$ is parallel to no element of $K$, then case~\ref{two-sep:rep} holds with $A_1=K+f$, $A_0=K$ and $B=B'$.
Otherwise $f$ is parallel to an ordinary element $g$ of $K$.
We claim that $K\setminus g$ is connected.
Otherwise decompose $K\setminus g$ into components. The vector of $g$ has a nonzero part in each of them, as $K$ is connected.
Let $L$ be the component containing $p$, and move the other components, $g$, and $B'$ to the other side. This gives a decomposition~\eqref{eq:port-component} with $L$ in place of $K$.
If $L=\{p\}$, then some other component of $K\setminus g$ would be a direct summand of $M\setminus p$, contradicting the connectivity of $M\setminus p$. Otherwise $|L|<|K|$ contradicts the minimality of $K$.
Thus $K\setminus g$ is connected.
Now move $g$ to the other side, where it becomes an ordinary element parallel to the port $f$. Call the result $B''=B'+g$.
Then $M$ is obtained from $A_1=K$ by replacing $g$ with $(B'',g)$, and $A_0=K\setminus g$ is simple and connected. This is case~\ref{two-sep:rep}, with $B''$ in the role of $B$.
The matroid $B'$ has no ordinary element parallel to $f$, since such an element would be parallel to $g$ in $M$, so $(B'',g)$ is a pointed matroid, and it is proper, as $B'\setminus f$ has at least two elements.

In all cases the factors have fewer elements than $M$. In the last case $|B''|=|B'\setminus f|+2<|B'\setminus f|+|K|=|M|$, as $|K|\ge3$.
In case~\ref{two-sep:rep}, the matroid $A_0$ is simple and connected with at least two elements, so it has at least three, and $(A_0,p)$ and $(A_1,p)$ are proper.
Adding an element in parallel to the port $f$ preserves the class since if $B'=M(H)$ for a graph $H$, it adds an edge parallel to $f$ in $H$, and if $B'=M(H)^*$, it subdivides the edge $f$ of $H$.
\end{proof}

If $M\setminus p$ is disconnected, with components $X_1,\dots,X_k$, $k\ge2$, then, as in the derivation of~\eqref{eq:cycle}, $(M,p)$ is the series connection of the pointed matroids $(X_i+p_i,p_i)$, each a minor of $M$ with fewer elements.

\subsection{Proof of \cref{thm:cone}}

We use induction on $|E(M)|$.
If an ordinary element $h$ of $M$ is parallel to $p$, then $(M\setminus h,p)$ is a proper pointed matroid in $\mathcal K$, and $V(M,p)$ is its toggle, so the claim follows from the induction hypothesis.
Indeed, exchanging $h$ and $p$ maps circuits of $M$ to circuits, and $\{h,p\}$ is the only circuit containing both, so any two elements of $M\setminus h$ lie in a common circuit of $M$ avoiding $h$, and $M\setminus h$ is connected.
It is not the base, since the ordinary element of the base would be parallel to $p$, and hence to $h$, in the simple matroid $M\setminus p$.
We may therefore assume that $M$ is simple.
If $M\setminus p$ is disconnected, then $(M,p)$ is a series connection of smaller pointed matroids, and \cref{lem:cone-ops}\ref{cone-ops:ser} applies. In particular this covers the case $|E(M)|=3$, in which $M$ is a triangle.
If $M\setminus p$ is connected and $M$ has a $2$-separation, \cref{lem:two-sep} together with \cref{lem:cone-ops}\ref{cone-ops:par} and~\ref{cone-ops:rep} applies. In case~\ref{two-sep:par} of \cref{lem:two-sep}, neither factor is the base, since $M$ is simple.

It remains that $M$ is $3$-connected, with at least four elements.
If $M$ is the cycle matroid of a complete graph, \cref{lem:complete-cone} applies, and if $\mathcal K$ is cographic and $M=M(\mathrm{prism})^*$, the table above applies.
Otherwise, by \cref{thm:good-graphic}\ref{good-graphic:pointed} or \cref{thm:good-cographic}, there is a pointed-good element $e\ne p$.
The matroid $M\setminus e$ is connected, as $M$ is $3$-connected, and simple, so $(M\setminus e,p)$ is a proper pointed matroid. The pair $(M\oslash_pe,p)$ is a pointed matroid with fewer elements, and it is proper, as it is connected of rank $r(M)-1\ge2$. Here $r(M)\ge3$, since a simple binary matroid of rank two has at most three elements.
By \cref{lem:signature}\ref{sig:dc}, $V(M,p)=V(M\setminus e,p)+2V(M/e,p)$, and $V(M/e,p)$ is $V(M\oslash_pe,p)$ or its toggle.
By induction both are in the cone, so \cref{lem:cone-ops}\ref{cone-ops:dc} completes the proof, including the strict version for $a>a_0$.
\qed

\section{The lower bound and the finite kernel}\label{sec:lower}

For $a>a_0$, \Cref{cor:golden} proves both parts of \Cref{thm:kernel} with $R(a)=0$, since a single coloop has $F=\alpha>0$.
It remains to consider $0<a\le a_0=\sqrt5-2$.
Here $b=r_0=q/(3+a)$, $\ell=2\alpha/(3+a)\ge2/3$, and $u=4/(3+a)$.
As $b\ge a$, the bound $|y|\le b$ alone does not imply $F_M>0$.
We first prove the uniform lower bound $F_M>-1$.
We then show that if $F_M\le0$, the signatures arising in the decomposition of $M$ are bounded in terms of $a$.
An exponential lower bound on $\mathcal S$ in terms of the rank (\Cref{lem:growth}) will therefore bound the rank.

\subsection{Complete graphs}

Let $F_n=F_{M(K_n)}$ and $F^-_n=F_{M(K_n-e)}$, where $K_n-e$ is $K_n$ with one edge removed. We view them as polynomials in $a$.
By~\ref{F:zero}, their constant terms are $\pm1$.
We write $s_n$ for the coefficient of $a$ in $F_n$.

\begin{lemma}\label{lem:complete-family}
For every $n\ge1$, all coefficients of $F_n$ except the constant term are nonnegative, and if the constant term is $-1$, then $s_n\ge4$.
The same holds for $F^-_n$, $n\ge3$, and for $n\ge4$ its coefficient of $a$ is at least $s_n$.
Moreover $s_3=4$ and $s_n\ge3\cdot2^{(n-2)/2}$ for $n\ge4$.
Consequently $F_n>-1$ and $F^-_n>-1$ for $a>0$, and both are positive if $3a\cdot2^{(n-2)/2}>1$ and $n\ge4$.
\end{lemma}

\begin{proof}
For integers $q\ge1$, the colouring expansion used in the proof of \cref{lem:complete-cone} gives
\begin{align*}
\sum_{n\ge0}Z_{K_n}(q,-2)\frac{w^n}{n!}=\varphi(w)^q,\qquad\text{where }\varphi=\cos+\sin.
\end{align*}
As $F_n=(-1)^{n-1}Z_{K_n}(q,-2)/q$, differentiating and substituting $w=-z$ gives the identity of formal power series
\begin{align*}
\Phi_a(z)=\sum_{n\ge1}F_n\,\frac{z^{n-1}}{(n-1)!}=-g'(z)\,g(z)^{-a},\qquad g(z)=\cos z-\sin z,
\end{align*}
which extends to all $a$ because both sides are polynomial in $a$ coefficientwise.
Using $g''=-g$ and $g'^2=2-g^2$, we get $\Phi_a'=(1-a)g^{1-a}+2ag^{-a-1}$ and $\Phi_a''=-(1-a)^2\Phi_a+2a(a+1)\Phi_{a+2}$.
Comparing coefficients,
\begin{align}\label{eq:complete-rec}
F_{n+2}=\mathcal DF_n,\qquad(\mathcal Dp)(a)=2a(a+1)\,p(a+2)-(a-1)^2\,p(a),
\end{align}
with $F_1=1$ and $F_2=1+a$.
By deletion and contraction~\ref{F:dc} of the edge $e$ and~\ref{F:parity}, as contracting an edge of $K_n$ creates $n-2$ parallel pairs whose cancellation isolates the new vertex and lowers the rank by one,
\begin{align}\label{eq:complete-minus}
F^-_n=F_n+2qF_{n-2}=\mathcal EF_{n-2},\qquad(\mathcal Ep)(a)=2a(a+1)\,p(a+2)+(1-a^2)\,p(a).
\end{align}

For $k\ge1$, the polynomial $\mathcal D(a^k)$ has zero constant term and nonnegative coefficients.
Indeed, expanding $2a(a+1)(a+2)^k$ shows that its coefficients of $a^{k+2}$, $a^{k+1}$ and $a^k$ are $2$, $4k+2$ and $4k^2$, and all its coefficients are nonnegative. Subtracting $(a-1)^2a^k=a^{k+2}-2a^{k+1}+a^k$ leaves $1$, $4k+4$ and $4k^2-1$.
Also $\mathcal D1=-1+4a+a^2$.
We prove by induction on $n$, separately for odd and even $n$, that every nonconstant coefficient of $F_n$ is nonnegative, and that the coefficient of $a$ is at least $4$ when the constant term is $-1$.
This holds for $F_1,F_2$.
If $F_n$ has constant term $+1$, then $\mathcal DF_n=\mathcal D1+\mathcal D(F_n-1)$ has constant term $-1$ and coefficient of $a$ at least $4$.
If $F_n=-1+sa+h(a)$, with $s\ge4$ and $h$ having nonnegative coefficients and no terms of degree less than two, then
\begin{align*}
\mathcal DF_n=1+(3s-4)a+(8s-1)a^2+sa^3+\mathcal Dh,
\end{align*}
using $\mathcal Da=3a+8a^2+a^3$, and all coefficients except the constant are nonnegative.
For~\eqref{eq:complete-minus}, $\mathcal E(a^k)$ has nonnegative coefficients for every $k\ge0$, as the only negative contribution $-a^{k+2}$ is dominated by the coefficient $2$ of $a^{k+2}$ in $2a(a+1)(a+2)^k$. With $\mathcal E1=1+2a+a^2$ and $\mathcal Ea=5a+6a^2+a^3$, the same argument shows that $F^-_n$ has nonnegative nonconstant coefficients, and by~\eqref{eq:complete-minus} its coefficient of $a$ is $s_n+2(s_{n-2}-F_{n-2}(0))$, which is at least $s_n$ for $n\ge4$, because $s_m\ge4$ when $F_m(0)=-1$, and $s_m\ge1$ when $F_m(0)=1$ and $m\ge2$ (by the induction, or as $F_2=1+a$).

For the slopes, differentiating~\eqref{eq:complete-rec} at $a=0$ gives $s_{n+2}=2F_n(2)+2F_n(0)-s_n$.
As the nonconstant coefficients of $F_n$ are nonnegative, $F_n(2)\ge F_n(0)+2s_n$, so $s_{n+2}\ge3s_n+4F_n(0)\ge3s_n-4$.
By~\eqref{eq:complete-rec}, $F_3=-1+4a+a^2$, $F_4=-1+7a+9a^2+a^3$ and $F_5=1+16a+46a^2+16a^3+a^4$, so $s_3=4$, $s_4=7$ and $s_5=16$. As $3s_n-4\ge2s_n$ when $s_n\ge4$, we get $s_{n+2}\ge2s_n$ for $n\ge3$, and hence $s_n\ge3\cdot2^{(n-2)/2}$ for $n\ge4$.
Finally, for $a>0$ the value $F_n$ is at least $1$ if its constant term is $1$, and at least $-1+as_n$ otherwise, and similarly for $F^-_n$.
\end{proof}

\subsection{Growth}

Let
\begin{align*}
d_0=2\ell-q=\frac{1+6a+a^2}{3+a},\qquad\gamma=\min\bigl\{\sqrt{3d_0},\,\sqrt2\bigr\}.
\end{align*}
Then $\gamma>1$, as $3(1+6a+a^2)>3+a$, and $\gamma<2$.

\begin{lemma}\label{lem:growth}
Every proper pointed matroid $(M,p)$ with $M\in\mathcal K$ satisfies $\mathcal S(M,p)\ge3\gamma^{r(M)-2}$.
In particular $\mathcal S\ge3$, $\mathcal C\ge2$ and $\mathcal P\ge2$.
\end{lemma}

\begin{proof}
The last sentence follows from the first, as $r(M)\ge2$ for a proper pointed matroid, and $\mathcal C,\mathcal P\ge\ell\mathcal S\ge2$ by \cref{thm:cone}.
We prove the first claim by the induction of the proof of \cref{thm:cone}, following the same cases.
Toggling changes neither the rank nor $\mathcal S$.
For a series connection of two proper pointed matroids, $r=r_1+r_2$ and $\mathcal S=\mathcal S_1\mathcal S_2(t_1+t_2-q)\ge d_0\mathcal S_1\mathcal S_2\ge9d_0\gamma^{r-4}\ge3\gamma^{r-2}$, as $\gamma^2\le3d_0$.
For a series connection with the base, $r=r_1+1$ and $\mathcal S=\mathcal S_1(2+t_1-q)\ge(2+\ell-q)\mathcal S_1$, and $2+\ell-q=\alpha(5+a)/(3+a)\ge\gamma$, as $(1+a)^2(5+a)^2-3(1+6a+a^2)(3+a)=a^4+9a^3+19a^2+3a+16>0$.
Two bases in series give $\mathcal S=3+a$ and $r=2$.
For a parallel connection of two proper pointed matroids, $r=r_1+r_2-1$ and $\mathcal S=\mathcal S_1\mathcal S_2\ge9\gamma^{r-3}\ge3\gamma^{r-2}$, as $\gamma<3$.
In \cref{lem:replacement}, the matroids $A_1$ and $A_0$ have the same rank, $r(A_1\oplus_2B)=r(A_1)+r(B)-1$, and $\mathcal S=\frac12\mathcal C_B\mathcal S(A_1)+\frac12\mathcal P_B\mathcal S(A_0)\ge\mathcal S_B\min\{\mathcal S(A_1),\mathcal S(A_0)\}$, so the same estimate as for parallel connections applies.
In the $3$-connected case, $\mathcal S(M,p)\ge\mathcal S(M\setminus e,p)$, as $\mathcal S(M/e,p)=\mathcal S(M\oslash_pe,p)>0$ by \cref{thm:cone}, and $r(M\setminus e)=r(M)$.
For the base cases, complete graphs have $\mathcal S(M(K_3),p)=3+a$ and, for $n\ge4$,
\begin{align*}
\mathcal S(M(K_n),p)=\frac{F_n+F^-_n}{2a}\ge s_n\ge3\cdot2^{(n-2)/2}\ge3\gamma^{n-3},
\end{align*}
because \cref{lem:signature}\ref{sig:values} gives $F_{M(K_n)}=\mathcal S(a+y)$ and $F_{M(K_n)\setminus p}=\mathcal S(a-y)$, that is $F_n+F^-_n=2a\mathcal S$, and by \cref{lem:complete-family} the polynomial $F_n+F^-_n$ has zero constant term, by~\ref{F:zero}, nonnegative coefficients, and coefficient of $a$ at least $2s_n$.
Finally $M(\mathrm{prism})^*$ has rank $4$ and $\mathcal S\ge23\ge3\gamma^2$.
\end{proof}

\subsection{Two inequalities}

Let
\begin{align*}
U_0=\frac{4a}{\alpha^2},\qquad V_0=\frac q{\alpha^2}.
\end{align*}

\begin{lemma}\label{lem:two-ratios}
Let $\mathcal S_1,\mathcal S_2>0$ and $0<z_1,z_2\le b$ with $z_1z_2\ge a$ and $\mathcal S_i(z_i-a)<1$ for $i=1,2$.
Then $\mathcal S_1\mathcal S_2(z_1z_2-a)<1$.
\end{lemma}

\begin{proof}
As $z_j\le b<1$, we have $z_i\ge a/z_j>a$.
Also $2b<1+a$, so $(z_1-a)(z_2-a)-(z_1z_2-a)=a(1+a-z_1-z_2)>0$.
Hence $0\le\mathcal S_1\mathcal S_2(z_1z_2-a)<\mathcal S_1(z_1-a)\cdot\mathcal S_2(z_2-a)<1$.
\end{proof}

\begin{lemma}\label{lem:cycle}
Let $k\ge0$ and $d_1,\dots,d_k\ge2$.
Then $\prod_{i=1}^k(U_0d_i+V_0)<4a\prod_{i=1}^kd_i+q$.
Consequently, if $F=\frac1q\bigl(a\prod_{i\in I}\mathcal C_i-\prod_{i\in I}F_i\bigr)$ for a finite set $I$, where every $\mathcal C_i\ge2$, every $F_i<0$ satisfies $F_i>-1$, every $F_i>0$ satisfies $F_i\le U_0\mathcal C_i+V_0$, and at least two $F_i$ are negative, then $F>-1$.
\end{lemma}

\begin{proof}
For $k=0$ the difference is $3a>0$.
For $k\ge1$, divide by $\prod_id_i$ and put $t_i=1/d_i\in(0,1/2]$. The claim becomes $\prod_i(U_0+V_0t_i)<4a+q\prod_it_i$.
The difference of the two sides is affine in each $t_i$, so it suffices to check the corners of $[0,1/2]^k$.
Let $R=U_0+V_0/2=(1+7a)/(2\alpha^2)$. Then $1/2<R<1$ and $U_0<4a$.
At a corner with some $t_i=0$, the left side is at most $U_0<4a$, as every factor is at most $R<1$.
At the corner with all $t_i=1/2$, the claim is $(2R)^k<4a2^k+q$, that is $\phi_k=4a2^k+q-(2R)^k>0$.
We have $\phi_0=3a>0$ and $\phi_1=(1+7a)(1-\alpha^{-2})>0$.
For $k\ge1$, as $R<1$,
\begin{align*}
\phi_{k+1}-\phi_k=4a2^k-(2R-1)(2R)^k=(2R)^k\bigl(4aR^{-k}-2R+1\bigr)\ge(2R)^k\bigl(4a/R-2R+1\bigr),
\end{align*}
and $4a/R-2R+1>0$ is equivalent to $8a>2R(2R-1)$, which holds because $\frac{\alpha^4}{a}\bigl(8a-2R(2R-1)\bigr)=3-2a+55a^2+32a^3+8a^4>0$.
Thus $\phi_k>0$ for all $k$.

For the second claim, if $\prod F_i\le0$ then $F\ge0$.
Otherwise the number of negative $F_i$ is even and at least two. Their $\mathcal C_i$ multiply to at least $4$ and their $|F_i|$ to less than $1$.
With $J$ the set of positive $F_i$, we get $qF>4a\prod_{J}\mathcal C_i-\prod_J(U_0\mathcal C_i+V_0)>-q$.
\end{proof}

\subsection{Proof of \cref{thm:kernel}\ref{kernel:lower}}

\begin{lemma}\label{lem:leaf}
Let $M$ be a simple connected binary matroid with a $2$-separation, and choose a $2$-separation $E(M)=X\cup Y$ with $|X|$ minimum.
Then $M=L\oplus_2B$, where $L=M|X+p$ and $B=M|Y+p$ are connected and $p$ represents the line in which the spans of $X$ and $Y$ meet.
The matroid $L$ is simple, and it is a triangle if $|X|=2$ and $3$-connected if $|X|\ge3$.
Moreover $(L,p)$ and $(B,p)$ are pointed matroids, both $L$ and $B$ are minors of $M$, and at most one element of $Y$ is parallel to $p$ in $B$.
\end{lemma}

\begin{proof}
The first two sentences are the description of $2$-separations used in the proof of \cref{lem:two-sep}.
Suppose that $x\in X$ is parallel to $p$ in $L$.
Then $x\in\cl(Y)$. If $r(X\setminus\{x\})=r(X)-1$, then $(X\setminus\{x\},Y\cup\{x\})$ would be a $1$-separation, or $X=\{x\}$. Otherwise $(X\setminus\{x\},Y\cup\{x\})$ is a $2$-separation with a smaller side if $|X|\ge3$, and if $|X|=2$, then the connected three-element binary matroid $L$ would contain the parallel pair $\{x,p\}$ and be a set of three parallel elements, contradicting the simplicity of $X$.
Thus $L$ is simple.
If $|X|=2$, then $L$ is a connected simple binary matroid on three elements, a triangle.
If $|X|\ge3$ and $L$ has a $2$-separation $(C,D)$ with $p\in D$, then $C\subsetneq X$ has at least two elements, and the connectivity functions satisfy $r_M(C)+r_M(E\setminus C)-r(M)=r_L(C)+r_L(D)-r(L)=1$, because the spans of $Y$ and of $(X\setminus C)\cup\{p\}$ meet exactly in the line of $p$, so $(C,E\setminus C)$ would be a $2$-separation of $M$ with a smaller side.
Hence $L$ is $3$-connected.
Two elements of $Y$ parallel to $p$ would be parallel to each other.
\end{proof}

\begin{proof}[Proof of \cref{thm:kernel}\ref{kernel:lower}]
We use induction on $|E(M)|$.
A single coloop has $F=\alpha$, and a triangle has $F=-1+4a+a^2$. These are the simple connected matroids with at most three elements.
Let $|E(M)|\ge4$.

Suppose first that $M$ is $3$-connected.
If $M$ has a good element $e$, then $M\oslash e$ is a simple connected matroid in $\mathcal K$ with fewer elements, and~\eqref{eq:good-contraction} and \cref{thm:cone} give $F_M=a\mathcal S(M,e)+F_{M\oslash e}>F_{M\oslash e}>-1$.
Otherwise, by \cref{thm:good-graphic}\ref{good-graphic:unpointed} or \cref{thm:good-cographic}, $M$ is the cycle matroid of $K_n$ or of $K_n-e$ (in the cographic case, of $K_4$ or of $K_5-e=\mathrm{prism}^*$), and $F_M>-1$ by \cref{lem:complete-family}.

Now suppose that $M$ has a $2$-separation, and let $M=L\oplus_2B$ be as in \cref{lem:leaf}.
If an element $h\in Y$ is parallel to $p$ in $B$, we move it to the other side. Let $L^*$ be $L$ with an element $h$ added in parallel to $p$, and $B^*=B\setminus h$. Otherwise let $L^*=L$ and $B^*=B$.
Then $M=L^*\oplus_2B^*$, both $(L^*,p)$ and $(B^*,p)$ are proper pointed matroids in $\mathcal K$, and $B^*$ is simple.
Indeed, $L^*$ is $L$, possibly with an element added in parallel to its port, which preserves the class as in the proof of \cref{lem:two-sep}.
If $h$ exists, then $B^*=B\setminus h$ is connected, as in the proof of \cref{thm:cone}, and $Y\setminus\{h\}$ has at least two elements, since a single element of $Y\setminus\{h\}$ would be parallel to $p$ in the connected matroid $B$, and hence to $h$.
Let $y_1,y_2$ be the ratios of $(L^*,p)$ and $(B^*,p)$, respectively, and let $\mathcal S_1,\mathcal S_2$ be the corresponding first coordinates of their signatures.
By \cref{lem:connections}\ref{conn:sum},
\begin{align*}
F_M=\mathcal S_1\mathcal S_2(a-y_1y_2),
\end{align*}
with $\mathcal S_i>0$ and $|y_i|\le b$ by \cref{thm:cone}.
If $y_1y_2<a$, then $F_M>0$, so assume $y_1y_2\ge a$, and hence that $y_1,y_2$ are nonzero and of the same sign.

\emph{Both ratios negative.}
Let $z_i=-y_i\in(0,b]$.
By \cref{lem:signature}\ref{sig:values}, $\mathcal S_2(a-z_2)=F_{B^*}$, which is greater than $-1$ by induction, as $B^*$ is simple and connected with fewer elements than $M$.
Similarly $\mathcal S_1(a-z_1)=F_{L^*}$.
If $L^*=L$, then $L$ is simple and connected with fewer elements than $M$.
If $L^*\ne L$, then $\{p,h\}$ is a parallel pair of $L^*$, and~\ref{F:parity} gives $F_{L^*}=F_{M|X}$, with no factor as $r(X)=r(L)$, and $M|X$ is either connected, if $L$ is $3$-connected, or consists of two coloops, if $L$ is a triangle.
In all cases $F_{L^*}>-1$, and \cref{lem:two-ratios} gives $F_M=-\mathcal S_1\mathcal S_2(z_1z_2-a)>-1$.

\emph{Both ratios positive.}
Then $y_i>a$, as $y_iy_j\ge a$ and $y_j\le b<1$, so $F_{L^*\setminus p}=\mathcal S_1(a-y_1)<0$ and $F_{B^*\setminus p}=\mathcal S_2(a-y_2)<0$.
We use the cycle formula~\eqref{eq:cycle} for $M=L^*\oplus_2B^*$.
The ratio of $(L,p)$ is negative if $L$ is a triangle, as it is $-r_0$, so either $L^*=L$ is $3$-connected, and $L^*\setminus p=M|X$ is connected, or $L^*\ne L$, and $L^*\setminus p$ is isomorphic to $L$, hence connected.
Thus the side of $L^*$ contributes a single component $W$, with $F_W<0$ and, by induction, $F_W>-1$, as $|W|\le|X|+1<|E(M)|$.
The components $X_1,\dots,X_k$ of $B^*\setminus p$ have $\prod_iF_{X_i}=F_{B^*\setminus p}<0$, so at least one of them is negative.
Each $X_i$ is a coloop, with $\mathcal C_i=2$ and $F_{X_i}=\alpha<2U_0+V_0$, or a simple connected matroid in $\mathcal K$ with fewer elements than $M$, so that $F_{X_i}>-1$ by induction, and $\mathcal C_i\ge2$ by \cref{lem:growth}. Also $\mathcal C_W\ge2$.
If $F_{X_i}>0$, consider the $2$-sum $N_i$ of $(X_i+p_i,p_i)$ with a triangle $(T,p)$ along their ports.
It is simple, since the ordinary elements of a triangle are not parallel to its port, and connected.
To see that it belongs to $\mathcal K$, suppose first that $X_i+p_i=M(H)$ for a graph $H$. Then $N_i$ is the cycle matroid of $H$ with the edge $p_i$ replaced by a path of length two, and if $X_i+p_i=M(H)^*$, then $N_i$ is the cographic matroid of $H$ with $p_i$ replaced by two parallel edges.
It has $|X_i|+2<|E(M)|$ elements, as the side of $L^*$ has at least three elements.
The triangle has $\mathcal C_T=4$ and $F_{T\setminus p}=\alpha^2$, so by induction and \cref{lem:connections}\ref{conn:sum},
\begin{align*}
-1<F_{N_i}=\frac{4a\,\mathcal C_i-\alpha^2F_{X_i}}q,\qquad\text{that is}\qquad F_{X_i}<U_0\mathcal C_i+V_0.
\end{align*}
Now \cref{lem:cycle}, applied to $W,X_1,\dots,X_k$, gives $F_M>-1$.
\end{proof}

\subsection{Proof of \cref{thm:kernel}\ref{kernel:finite}}

Let $M$ be a simple connected matroid in $\mathcal K$ with $F_M\le0$. We bound $r(M)$ in terms of $a$, following the cases of the previous proof.
For $x>0$ let $\Lambda(x)$ be the least integer $j\ge2$ with $3\gamma^{j-2}>x$. By \cref{lem:growth}, every proper pointed matroid $(N,p)$ with $\mathcal S(N,p)\le x$ has $r(N)<\Lambda(x)$.
These integers can be computed exactly from $a$, since $\gamma^2$ is rational.
If $M$ has at most three elements, it is a coloop or a triangle, so $r(M)\le2<\Lambda(1/a)$, as $1/a>3$.

If $M$ is $3$-connected and has a good element $e$, then $0\ge F_M>a\mathcal S(M,e)-1$, so $\mathcal S(M,e)<1/a$ and $r(M)<\Lambda(1/a)$.
If $M$ is $3$-connected without a good element, then $M$ is the cycle matroid of $K_n$ or $K_n-e$, and \cref{lem:complete-family} shows that $3a\cdot2^{(n-2)/2}\le1$, so $r(M)=n-1\le1+2\log_2(1/(3a))$.

Suppose that $M$ has a $2$-separation, with notation as in the previous proof.
Then $y_1y_2\ge a$.
If both ratios are negative, let $z_i\defeq-y_i$ for $i=1,2$.
Since $z_1z_2\ge a$ and $z_i\le b$, both $z_i$ are at least $a/b$.
In the negative case of the preceding proof we showed $F_{L^*},F_{B^*}>-1$, using the parallel-pair rule when $L^*\ne L$.
Since the two values are $\mathcal S_i(a-z_i)$, we obtain
\begin{align*}
 \mathcal S_i\,\frac{a(1-b)}b
 \le\mathcal S_i(z_i-a)<1.
\end{align*}
Hence $r(L^*),r(B^*)<\Lambda(b/(a(1-b)))$, and $r(M)=r(L^*)+r(B^*)-1$.

If both ratios are positive, consider the components $W,X_1,\dots,X_k$ and let $\mathcal C_W,\mathcal C_1,\dots,\mathcal C_k$ be as before.
By~\eqref{eq:cycle}, $F_M\le0$ means $\prod F\ge a\prod\mathcal C$, so the ratios $\rho_i=|F_{X_i}|/\mathcal C_i$ and $\rho_W$ satisfy $\rho_W\prod_i\rho_i\ge a$.
Every ratio is at most $\alpha/2<1$. Indeed, a negative component has $|F|<1$ and $\mathcal C\ge2$. A positive proper one has $F/\mathcal C=1-q\mathcal S/\mathcal C\le1-q/u<1-q/2$, by \cref{lem:signature}\ref{sig:values} and $\mathcal C\le u\mathcal S$. A coloop has ratio $\alpha/2$.
Thus $k+1<1+\log(1/a)/\log(2/\alpha)$.
As all ratios are less than $1$, each of them is at least $a$.
A negative component has ratio less than $1/\mathcal C$, so its $\mathcal C$ is less than $1/a$.
For a positive component $X_j$, the two negative components (at least) have ratios less than $1/2$, so $F_{X_j}/\mathcal C_j\ge4a$. With $F_{X_j}<U_0\mathcal C_j+V_0$ this gives $(4a-U_0)\mathcal C_j<V_0$, and $4a-U_0=4a(\alpha^2-1)/\alpha^2>0$, so $\mathcal C_j<V_0/(4a-U_0)$.
In all cases $\mathcal S\le\mathcal C/\ell$ is bounded by $D_*/\ell$, where $D_*=\max\{1/a,\,V_0/(4a-U_0),\,2\}$, so every component has rank less than $\Lambda(D_*/\ell)$.
As ranks add up in series connections, $r(B^*)=\sum_ir(X_i)$, and $r(L^*)=r(W)$, so $r(M)<(k+1)\Lambda(D_*/\ell)$.

To compute an integer $R(a)$, take the largest of the rank bounds above, replacing $k+1$ by its upper bound.
An integer upper bound on $\log_2(1/(3a))$ is the least $j\ge0$ with $2^j\ge1/(3a)$.
Likewise, the least $j\ge0$ with $(2/\alpha)^j\ge1/a$ bounds $\log(1/a)/\log(2/\alpha)$.
Both tests use only rational arithmetic and terminate because $2/\alpha>1$.
This proves \Cref{thm:kernel}\ref{kernel:finite}.
\qed

\section{Good edges}\label{sec:structure}

We prove \Cref{thm:good-graphic,thm:good-cographic} and show why both exceptions in the cographic case are necessary (\Cref{rem:struct-cographic-sharp}).
\Cref{subsec:struct-translation} translates the notions of \cref{subsec:good} into graph language.
For a simple $3$-connected graph $G$, an edge $e$ is good in $M(G)$ exactly when a graph $G\oslash e$ with $|V(G)|-1$ vertices, obtained by contracting $e$ and cancelling the parallel pairs so created, is $2$-connected.
An edge $e$ is good in $M(G)^*$ exactly when the set $C_e$ of edges which lie in an edge cut of size three together with $e$ is a forest, and contracting $C_e$ in $G-e$ leaves a loopless $2$-connected graph.

In \Cref{subsec:struct-graphic-tools} we find two good edges by induction unless $G$ is complete or lacks just one edge.
We can therefore avoid any prescribed port, and we treat the graph with one missing edge directly.
\Cref{thm:good-cographic} is proved in \cref{subsec:struct-cuts,subsec:struct-cographic}, by induction along edge cuts of size three.
Such cuts do not cross, and a cut with a smallest side splits off a piece in which every edge cut of size three consists of the edges at one vertex. In such a piece good edges can be found directly.
The only piece that needs more care is a triangle of vertices of degree three, and this is where the two exceptional graphs arise.

\subsection{Conventions and basic facts}\label{subsec:struct-conventions}

In this section graphs may have parallel edges and loops. A graph is \emph{simple} if it has neither.
For a graph $G$, a set $S$ of vertices and a set $F$ of edges, the graphs $G-S$ and $G-F$ are obtained by deleting $S$ and $F$, respectively. We write $G-w$ and $G-f$ for a single vertex $w$ and a single edge $f$, and $G[S]$ for the subgraph induced by $S$.
For a simple graph $G$ and a vertex $x$, we write $N(x)$ for the set of neighbours of $x$, $N[x]=N(x)\cup\{x\}$, and $\deg(x)=|N(x)|$. When the graph is not clear from the context, we add it as a subscript.
For $Z\subseteq V(G)$, let $\partial(Z)=\partial_G(Z)$ be the set of edges with exactly one end in $Z$, and let $\partial(w)=\partial(\{w\})$ for a vertex $w$.
If $\varnothing\ne Z\ne V(G)$, then the set $\partial(Z)=\partial(V(G)\setminus Z)$ is an \emph{edge cut}, and it is a \emph{$3$-edge cut} if it has exactly three edges.

The \emph{classes} of a set $F$ of edges of $G$ are the vertex sets of the connected components of the spanning subgraph $(V(G),F)$.
The graph $G/F$ has the classes of $F$ as its vertices and the edges in $E(G)\setminus F$ as its edges, each edge joining the classes which contain its ends. An edge whose two ends lie in the same class becomes a loop.
This is the graph obtained by contracting the edges of $F$ one at a time, where contracting an edge which has become a loop means deleting it, so $M(G/F)=M(G)/F$.
We identify a class $\{w\}$ consisting of a single vertex with the vertex $w$.
If no edge of $F$ is incident with the vertex $w$, then $\{w\}$ is a class of $F$ and $(G-w)/F=(G/F)-w$.
We write $G/e$ for $G/\{e\}$.

A graph $K$ is \emph{$2$-connected} if it is loopless and connected, has at least two edges, and $K-w$ is connected for every vertex $w$.
For a simple graph this means that it is connected, has at least three vertices and has no cut vertex. A $2$-connected graph with two vertices consists of at least two parallel edges.
A simple graph $G$ is \emph{$3$-connected} if it has at least four vertices and $G-S$ is connected for every set $S$ of at most two vertices. It is \emph{$4$-connected} if it has at least five vertices and $G-S$ is connected for every set $S$ of at most three vertices.
We use the following standard fact~\cite[Chapter~4]{Oxl11}, which is immediate for graphs with two vertices.
\begin{enumerate}[label=(M)]
\item\label{struct-fact:M} A loopless graph $K$ without isolated vertices and with at least two edges is $2$-connected if and only if $M(K)$ is connected.
\end{enumerate}

We also collect some elementary facts.

\begin{lemma}\label{lem:struct-basic}
Let $J$ be a graph and $G$ a simple $3$-connected graph.
Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{struct-basic:contract} For every set $F$ of edges of $J$, the graphs $J/F$ and $J$ have the same number of connected components.
\item\label{struct-basic:two} If $J$ is $2$-connected, then $J-g$ is connected for every edge $g$ of $J$. If $J$ is moreover simple, then every vertex of $J$ has at least two neighbours.
\item\label{struct-basic:three} Every vertex of $G$ has degree at least three, every edge cut of $G$ has at least three edges, and $G-f$ is $2$-connected for every edge $f$ of $G$.
\item\label{struct-basic:simplicial} If $G$ has at least five vertices and $v_0$ is a vertex of degree three whose three neighbours are pairwise adjacent, then $G-v_0$ is $3$-connected.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{struct-basic:contract}, every class of $F$ lies in a connected component of $J$, and every edge of $J/F$ joins two classes which lie in the same component of $J$.
Conversely, if two classes lie in the same component of $J$, choose a vertex in each of them and a path in $J$ between these vertices. The edges of this path which are not in $F$ form a walk in $J/F$ between the two classes, because both ends of an edge of $F$ lie in the same class.
So, for each component of $J$, the classes contained in it form a component of $J/F$, and this is a bijection between the components of $J$ and those of $J/F$.

For~\ref{struct-basic:two}, let $g$ be an edge of $J$ with ends $x$ and $y$, and suppose that $J-g$ is disconnected.
As $J$ is connected, $J-g$ has exactly two components, a component $A$ containing $x$ and a component $A'$ containing $y$, and $g$ is the only edge of $J$ between $A$ and $A'$.
If $A$ had a vertex other than $x$, then $J-x$ would have no edge between the nonempty sets $A\setminus\{x\}$ and $A'$, so $J-x$ would be disconnected.
Hence $A=\{x\}$, and in the same way $A'=\{y\}$, so $V(J)=\{x,y\}$.
As $J$ is loopless and has at least two edges, some edge $g'\ne g$ joins $x$ and $y$, and then $J-g$ is connected, a contradiction.
If $J$ is simple, then it has at least three vertices.
A vertex without neighbours would contradict the connectivity of $J$, and if a vertex $w$ had a single neighbour $w'$, then $J-w'$ would consist of the isolated vertex $w$ and at least one further vertex, so it would be disconnected.

For~\ref{struct-basic:three}, if a vertex $w$ had at most two neighbours, then $G-N(w)$ would contain the vertex $w$ without neighbours and at least one further vertex, as $|V(G)|\ge4$, so it would be disconnected.
Next let $\partial(Z)$ be an edge cut.
If $|Z|=1$, then $|\partial(Z)|$ is the degree of the vertex in $Z$, which is at least three.
If $|Z|=2$, then each of the two vertices of $Z$ has at least three neighbours, at most one of which lies in $Z$, so $|\partial(Z)|\ge4$.
The same holds with $V(G)\setminus Z$ in place of $Z$.
Suppose that $|Z|\ge3$ and $|V(G)\setminus Z|\ge3$, and that $|\partial(Z)|\le2$.
Let $S$ be the set of ends in $Z$ of the edges of $\partial(Z)$.
Then $|S|\le2<|Z|$, and $G-S$ has no edge between the nonempty sets $Z\setminus S$ and $V(G)\setminus Z$, so it is disconnected, a contradiction.
Finally, let $f$ be an edge with ends $x$ and $y$.
The graph $G-f$ is simple, has at least four vertices and is connected, as no edge cut of $G$ consists of $f$ alone.
Let $w$ be a vertex.
If $w\in\{x,y\}$, then $(G-f)-w=G-w$ is connected.
Otherwise $G-\{w,x\}$ is connected and contains $y$, and $x$ has a neighbour other than $w$ and $y$, as $\deg(x)\ge3$. This neighbour lies in $G-\{w,x\}$, so $(G-f)-w$ is connected.
Hence $G-f$ is $2$-connected.

For~\ref{struct-basic:simplicial}, the graph $G-v_0$ has at least four vertices.
Let $S$ be a set of at most two vertices of $G-v_0$.
The graph $G-S$ is connected, it contains $v_0$ and at least one neighbour of $v_0$, and the neighbours of $v_0$ in $G-S$ are pairwise adjacent.
Let $w$ and $w'$ be vertices of $G-S-v_0$ and take a path between them in $G-S$.
If the path passes through $v_0$, then the two vertices before and after $v_0$ on the path are neighbours of $v_0$, hence adjacent, and replacing the segment through $v_0$ by the edge between them gives a walk from $w$ to $w'$ in $G-S-v_0$.
Thus $G-S-v_0$ is connected, and $G-v_0$ is $3$-connected.
\end{proof}

\subsection{Good elements in graph language}\label{subsec:struct-translation}

\emph{Graphic matroids.}
Let $G$ be a simple graph and $e=xy$ an edge of $G$, and denote by $z$ the vertex of $G/e$ which replaces $x$ and $y$, that is, the class $\{x,y\}$.
As $G$ is simple, $G/e$ has no loops, and two of its edges are parallel exactly when they are the edges $xw$ and $yw$ for a common neighbour $w$ of $x$ and $y$. In particular, no three edges of $G/e$ are pairwise parallel.
Let $G\oslash e$ be the graph obtained from $G/e$ by deleting both edges of every pair of parallel edges.
Let $p\ne e$ be a further edge of $G$, which we call the \emph{port}.
The graph $G\oslash_pe$ is obtained from $G/e$ in the same way, except that if $p$ is one of two parallel edges, then $p$ is kept and only the other edge of the pair is deleted.
We also allow the port to be absent, and then $G\oslash_pe$ stands for $G\oslash e$.
Let
\begin{align*}
N_e=\bigl(N(x)\setminus\{y\}\bigr)\triangle\bigl(N(y)\setminus\{x\}\bigr)=N[x]\triangle N[y]
\end{align*}
be the set of vertices other than $x$ and $y$ which are adjacent to exactly one of $x$ and $y$.
Let $N^p_e=N_e\cup\{w\}$ if $p$ is $xw$ or $yw$ for a common neighbour $w$ of $x$ and $y$, and $N^p_e=N_e$ otherwise, in particular if the port is absent.
The following lemma describes $G\oslash_pe$ and translates goodness in $M(G)$ into a property of this graph.

\begin{lemma}\label{lem:struct-graphic}
Let $G$ be a simple graph, let $e=xy$ be an edge of $G$, and let $p\ne e$ be an edge of $G$ or absent.
Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{struct-graphic:apex} The graph $G\oslash_pe$ is simple, and it is obtained from $G-\{x,y\}$ by adding the vertex $z$ and joining it to every vertex of $N^p_e$.
\item\label{struct-graphic:good} If $G$ is connected and has at least four vertices, then $M(G)\oslash e=M(G\oslash e)$, and $e$ is a good element of $M(G)$ if and only if $G\oslash e$ is $2$-connected.
\item\label{struct-graphic:pointed} If $G$ is $2$-connected and has at least four vertices, and $p$ is an edge, then $(M(G),p)$ is a pointed matroid, $M(G)\oslash_pe=M(G\oslash_pe)$, and $e$ is pointed-good in $(M(G),p)$ if and only if $G\oslash_pe$ is $2$-connected.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{struct-graphic:apex}, the edges of $G/e$ which are not incident with $z$ are the edges of $G-\{x,y\}$. None of them is parallel to another edge, so all of them are kept.
For $w\in N_e$, there is exactly one edge between $z$ and $w$ in $G/e$, and it is kept.
For a common neighbour $w$ of $x$ and $y$, the two edges $xw$ and $yw$ join $z$ and $w$ in $G/e$. Both are deleted unless $p$ is one of them, and in that case exactly $p$ is kept.
Thus the neighbours of $z$ in $G\oslash_pe$ are the vertices of $N^p_e$, each joined to $z$ by a single edge, and $G\oslash_pe$ is simple.

For~\ref{struct-graphic:good} and~\ref{struct-graphic:pointed}, recall that $M(G)/e=M(G/e)$, and that the parallel pairs of the cycle matroid of the loopless graph $G/e$ are its pairs of parallel edges.
Thus the elements deleted from $M(G)/e$ in the definition of $M(G)\oslash e$ in \cref{subsec:good} are the edges deleted from $G/e$ in the definition of $G\oslash e$, and $M(G)\oslash e=M(G\oslash e)$.
In the same way, the ordinary element parallel to $p$ in $M(G)/e$, if there is one, is the edge parallel to $p$ in $G/e$, so $M(G)\oslash_pe=M(G\oslash_pe)$.
In~\ref{struct-graphic:pointed}, the matroid $M(G)$ is connected by~\ref{struct-fact:M} and has at least three elements, and $M(G)\setminus p=M(G-p)$ has no loops and no parallel pairs, as $G-p$ is simple, so $(M(G),p)$ is a pointed matroid.

Now let $H$ be $G\oslash e$ or $G\oslash_pe$. It is a simple graph with $|V(G)|-1\ge3$ vertices.
Let $k(H)$ be the number of connected components of $H$.
As $G$ is connected, $r(M(G))=|V(G)|-1$, while $r(M(H))=|V(H)|-k(H)=|V(G)|-1-k(H)$.
Thus $r(M(H))=r(M(G))-1$ if and only if $H$ is connected.
If $H$ is connected then, being simple with at least three vertices, it has no isolated vertices and at least two edges, so by~\ref{struct-fact:M} the matroid $M(H)$ is connected if and only if $H$ is $2$-connected.
Hence $M(H)$ is connected and has rank $r(M(G))-1$ if and only if $H$ is $2$-connected, which proves the remaining claims.
\end{proof}

\emph{Cographic matroids.}
Let $G$ be a simple $3$-connected graph and $e$ an edge of $G$.
Let $C_e$ be the set of edges $f\ne e$ of $G$ for which some $3$-edge cut of $G$ contains both $e$ and $f$, and let
\begin{align*}
K_e=(G-e)/C_e.
\end{align*}
When several graphs are involved, we write $C^G_e$ and $K^G_e$.
We call $e$ \emph{cographically good} in $G$ if $e$ is a good element of $M(G)^*$.
Recall that two edges of a graph $D$ are \emph{in series} if they form a cocircuit of $M(D)$, that is, a parallel pair of $M(D)^*$. The \emph{series classes} of $D$ are the parallel classes of $M(D)^*$.
For a connected graph $D$, the cocircuits of $M(D)$ are the minimal sets of edges whose deletion disconnects $D$~\cite[Chapter~2]{Oxl11}.
The next lemma is the analogue of \cref{lem:struct-graphic} for $M(G)^*$.

\begin{lemma}\label{lem:struct-cographic}
Let $G$ be a simple $3$-connected graph and $e$ an edge of $G$.
Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{struct-cographic:simple} The matroid $M(G)^*$ is simple, and $G-e$ is connected and has no bridge.
\item\label{struct-cographic:pairs} Two edges $f\ne g$ of $G-e$ form a parallel pair of $M(G)^*/e$ if and only if $\{e,f,g\}$ is a $3$-edge cut of $G$.
Every edge of $G-e$ lies in at most one such pair, and the union of these pairs is $C_e$.
In other words, the series classes of $G-e$ have at most two elements, and $C_e$ is the union of those with two elements.
\item\label{struct-cographic:rank} We have $M(G)^*\oslash e=M(K_e)^*$ and $r(M(G)^*\oslash e)=r(M(G)^*)-1-\bigl(|C_e|-r_{M(G)}(C_e)\bigr)$.
\item\label{struct-cographic:good} The edge $e$ is cographically good in $G$ if and only if $C_e$ is a forest and $K_e$ is $2$-connected.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{struct-cographic:simple}, recall from \cref{lem:struct-basic}\ref{struct-basic:three} that every edge cut of $G$ has at least three edges.
The loops of $M(G)^*$ are the coloops of $M(G)$, which are the bridges of $G$, and a parallel pair of $M(G)^*$ is a cocircuit of $M(G)$ with two elements, which is a set of two edges whose deletion disconnects $G$.
Neither exists, since deleting at most two edges of $G$ cannot disconnect it, since if $G-F$ is disconnected and $Z$ is the vertex set of one of its components, then $\partial(Z)\subseteq F$.
Thus $M(G)^*$ is simple.
For the same reason $G-e$ is connected, and if $f$ were a bridge of $G-e$, then $G-\{e,f\}$ would be disconnected, which is impossible.

For~\ref{struct-cographic:pairs}, let $D=G-e$, so that $M(G)^*/e=(M(G)\setminus e)^*=M(D)^*$.
A set $\{f,g\}$ is a parallel pair of $M(D)^*$ if and only if it is a cocircuit of $M(D)$, that is, if and only if $D-\{f,g\}$ is disconnected while $D-f$ and $D-g$ are connected. By~\ref{struct-cographic:simple}, this holds if and only if $D-\{f,g\}$ is disconnected.
If $D-\{f,g\}$ is disconnected and $Z$ is the vertex set of one of its components, then $\partial_G(Z)\subseteq\{e,f,g\}$, so $\partial_G(Z)=\{e,f,g\}$, as every edge cut of $G$ has at least three edges.
Conversely, if $\partial_G(Z)=\{e,f,g\}$, then $D-\{f,g\}$ has no edge between $Z$ and $V(G)\setminus Z$, so it is disconnected.
This proves the first sentence, and it shows that the union of the parallel pairs of $M(G)^*/e$ is $C_e$.
As $M(G)^*$ is simple and binary, the parallel classes of $M(G)^*/e$ have at most two elements (\cref{subsec:good}), so every edge lies in at most one parallel pair.

For~\ref{struct-cographic:rank}, by~\ref{struct-cographic:pairs} the matroid $M(G)^*\oslash e$ is obtained from $M(D)^*$ by deleting $C_e$, so
\begin{align*}
M(G)^*\oslash e=M(D)^*\setminus C_e=\bigl(M(D)/C_e\bigr)^*=M(D/C_e)^*=M(K_e)^*.
\end{align*}
Its rank is $|E(K_e)|-r(M(K_e))$.
Here $|E(K_e)|=|E(G)|-1-|C_e|$, and, as $D$ is connected, $r(M(K_e))=r(M(D)/C_e)=r(M(D))-r_{M(D)}(C_e)=|V(G)|-1-r_{M(G)}(C_e)$.
Since $r(M(G)^*)=|E(G)|-|V(G)|+1$, the rank formula follows.

For~\ref{struct-cographic:good}, note that $|C_e|-r_{M(G)}(C_e)\ge0$, with equality if and only if $C_e$ is a forest.
So, by~\ref{struct-cographic:rank}, the condition $r(M(G)^*\oslash e)=r(M(G)^*)-1$ holds if and only if $C_e$ is a forest.
Suppose that $C_e$ is a forest.
Every vertex of $G$ has degree at least three, so $|E(G)|\ge3|V(G)|/2$ and $r(M(G)^*)\ge|V(G)|/2+1\ge3$. Hence $M(K_e)^*$ has rank at least two, and $K_e$ has at least two edges.
A matroid is connected if and only if its dual is connected~\cite[Chapter~4]{Oxl11}, so it remains to show that $M(K_e)$ is connected if and only if $K_e$ is $2$-connected.
If $K_e$ has a loop, then this loop is a loop of $M(K_e)$, which forms a component of $M(K_e)$ on its own. As $M(K_e)$ has at least two elements, it is disconnected, and $K_e$ is not $2$-connected.
If $K_e$ is loopless, then it is connected by \cref{lem:struct-basic}\ref{struct-basic:contract}, as $D$ is connected, and it has an edge, so it has at least two vertices and no isolated vertices. Hence~\ref{struct-fact:M} applies.
\end{proof}

\subsection{Good edges in a graphic matroid}\label{subsec:struct-graphic-tools}

We call an edge of $G$ good if it is good in $M(G)$.
By \Cref{lem:struct-graphic}, an edge $e=xy$ is good if $G-\{x,y\}$ is $2$-connected and $|N_e|\ge2$.
Indeed, adding a vertex with at least two neighbours preserves $2$-connectivity, since at least one neighbour survives any single vertex deletion.
We also need a criterion that applies when $G-\{x,y\}$ has a cut vertex.

\begin{lemma}\label{lem:struct-triangles}
Let $G$ be a simple $3$-connected graph.
An edge is good if it lies in no triangle or in just one triangle whose third vertex has degree at least four.
\end{lemma}

\begin{proof}
Suppose that $e=xy$ is not good.
Deleting the merged vertex from $G\oslash e$ leaves the connected graph $G-\{x,y\}$.
Thus some vertex $w\notin\{x,y\}$ has the property that a component $A$ of $G-\{x,y,w\}$ misses $N_e$, since otherwise $G\oslash e$ would remain connected after any vertex deletion.
As $G-w$ is connected, $A$ contains a neighbour of $x$ or $y$, necessarily a common neighbour $v$.
Suppose that $xyv$ is the only triangle containing $e$.
Then $v$ is the only vertex of $A$ adjacent to $x$ or $y$.
Now $A=\{v\}$, since otherwise deleting $w$ and $v$ separates the rest of $A$ from $x$ and $y$.
Hence $v$ has at most three neighbours, namely $x$, $y$, and $w$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:good-graphic}]
We first show by induction on $n=|V(G)|$ that if $G$ lacks at least two edges of $K_n$, then it has at least two good edges.
Necessarily $n\ge5$, since the only simple $3$-connected graph on four vertices is $K_4$.

Suppose first that a vertex $v$ has degree three, with neighbours $a,b,c$.
Let $W\defeq \{v,a,b,c\}$.
We apply \Cref{lem:struct-triangles} according to the edges among $a,b,c$.
If there are none, all three edges at $v$ are good.
If they form the path $abc$, then $\deg(b)\ge4$, since otherwise deleting $a$ and $c$ separates $\{v,b\}$ from $V(G)\setminus W$.
Thus $va$ and $vc$ are good.

If $ab$ is the only edge among $a,b,c$, then $vc$ is good.
If one of $a,b$ has degree at least four, then the edge from $v$ to the other is also good.
Otherwise both $a$ and $b$ have degree three, each with a unique neighbour outside $W$.
These neighbours are distinct, since deleting a shared neighbour and $v$ would separate $\{a,b\}$ from $c$.
Hence the edge from $a$ to its neighbour outside $W$ lies in no triangle and is good.

Finally, suppose that $a,b,c$ form a triangle.
Then $G-v$ is $3$-connected by \Cref{lem:struct-basic}\ref{struct-basic:simplicial}.
Each of $a,b,c$ therefore has a neighbour outside $W$.
If $a$ has at least two such neighbours, then $va$ is good, since these neighbours form $N_{va}$ and $G-\{v,a\}$ is $2$-connected.
The same holds for $b$ and $c$, so we may assume that $a$ and $b$ each have a unique neighbour outside $W$.
If they share this neighbour $w$, then deleting $w$ and $c$ separates $\{v,a,b\}$ from all remaining vertices.
Thus $V(G)=W\cup\{w\}$, forcing $G=K_5-vw$, contrary to our assumption.
Thus the two edges from $a$ and $b$ to their respective neighbours outside $W$ each lie in at most one triangle, whose third vertex can only be $c$.
Since $\deg(c)\ge4$, both edges are good.

Now suppose that $G$ has minimum degree at least four.
By a theorem of Ando, Enomoto, and Saito~\cite{AES87}, at least $\lceil n/2\rceil$ edges $e=xy$ have the property that contracting $e$ and replacing each parallel pair by a single edge gives a $3$-connected graph.
For each such edge, deleting the merged vertex gives a $2$-connected graph $G-\{x,y\}$, so $e$ is good if $|N_e|\ge2$.
We may thus assume that some such edge satisfies $|N_e|\le1$.
Exchanging $x$ and $y$ if necessary, we have
\begin{align*}
  N[x]\subseteq N[y],\qquad |N[y]\setminus N[x]|\le1.
\end{align*}
Consequently the simplified contraction is isomorphic to $G-x$, which is therefore $3$-connected.

Every good edge $f$ of $G-x$ is good in $G$.
Indeed, $(G\oslash f)-x=(G-x)\oslash f$ is $2$-connected, and at least two neighbours of $x$ survive since only the ends of $f$ can be lost.
Induction now gives the two good edges unless $G-x$ lacks at most one edge of $K_{n-1}$.

If $G-x$ is complete, then $N[y]=V(G)$, so $x$ misses at most one neighbour, a contradiction.
Suppose that $G-x$ lacks just one edge $uw$.
Since $N[y]$ omits at most one vertex and $|N[y]\setminus N[x]|\le1$, the vertex $x$ misses at most two neighbours.
Thus the complement $\bar G$ has two or three edges and maximum degree at most two.

We claim that $G$ is $4$-connected.
Indeed, $n\ge6$ by the minimum degree and the missing edges.
If $n=6$, then $\bar G$ has maximum degree one, so any three remaining vertices induce a connected graph in $G$.
If $n\ge7$, a separation after deleting at most three vertices would leave at least four vertices in two nonempty sets with all edges between them in $\bar G$.
Both sets would have size at most two, requiring at least four edges in $\bar G$.

It now suffices to find two edges $e$ with $|N_e|\ge2$.
If $\bar G$ has a vertex of degree two, then $n\ge7$ and at most five vertices are incident with edges of $\bar G$.
Joining the degree-two vertex to any two isolated vertices of $\bar G$ gives the required edges of $G$.
Otherwise the missing edges form a matching, and the four edges of $G$ between the ends of two missing edges all qualify.
This completes the induction and proves part~\ref{good-graphic:unpointed}.

For part~\ref{good-graphic:pointed}, choose a good edge $e\ne p$ whenever $G$ lacks at least two edges.
It is pointed-good since $G\oslash_p e$ contains $G\oslash e$ as a spanning subgraph.
It remains to consider $G=K_n-uv$, where $n\ge5$.
Name the endpoints so that $p$ avoids $v$.
If $p=uw$, choose $e=uz$ with $z\notin\{u,v,w\}$.
Otherwise write $p=wz$ and choose $e=uw$.
In either case $N_e=\{v\}$, and keeping $p$ gives the merged vertex a second neighbour in the remaining clique on $n-2$ vertices.
Thus $G\oslash_p e$ is $2$-connected, as required.
\end{proof}

The exceptions are necessary.
In a complete graph $N_e$ is empty for every $e$, so even retaining the port gives the merged vertex degree at most one.
In $K_n-uv$ every $N_e$ has size at most one, so there is no good edge.

\subsection{Three-edge cuts}\label{subsec:struct-cuts}

In this subsection and the next, $G$ is a simple $3$-connected graph.
An edge has exactly one end in $Z\triangle W$ if and only if it lies in exactly one of $\partial(Z)$ and $\partial(W)$.
Hence if $\partial(Z)=\partial(W)$, then no edge has exactly one end in $Z\triangle W$, and $Z\triangle W$ is $\varnothing$ or $V(G)$, as $G$ is connected. Hence an edge cut $\partial(Z)$ determines the pair $\{Z,V(G)\setminus Z\}$.
A $3$-edge cut $\partial(Z)$ is \emph{trivial} if $|Z|=1$ or $|V(G)\setminus Z|=1$, that is, if it is the set $\partial(w)$ of edges at a vertex $w$ of degree three. Otherwise it is \emph{nontrivial}.
We need the following properties of $3$-edge cuts. Part~\ref{struct-cuts:cross} says that two $3$-edge cuts do not cross.

\begin{lemma}\label{lem:struct-cuts}
Let $\partial(Z)$ be a $3$-edge cut of $G$.
Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{struct-cuts:conn} The graph $G[Z]$ is connected.
\item\label{struct-cuts:big} If $|Z|\ge2$, then $|Z|\ge3$, the three edges of $\partial(Z)$ have three distinct ends in $Z$, and $G[Z]-w$ is connected for every $w\in Z$.
\item\label{struct-cuts:cross} If $\partial(Z')$ is a $3$-edge cut of $G$, then at least one of the sets $Z\cap Z'$, $Z\setminus Z'$, $Z'\setminus Z$ and $V(G)\setminus(Z\cup Z')$ is empty.
\item\label{struct-cuts:inside} If $f$ is an edge with both ends in $Z$, then every $3$-edge cut of $G$ which contains $f$ is equal to $\partial(Z')$ for a nonempty set $Z'\subsetneq Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
Recall from \cref{lem:struct-basic}\ref{struct-basic:three} that every edge cut of $G$ has at least three edges.
For~\ref{struct-cuts:conn}, suppose that $Z$ is the union of two disjoint nonempty sets $Z_1$ and $Z_2$ with no edge between them.
Then $\partial(Z)$ is the disjoint union of the edge cuts $\partial(Z_1)$ and $\partial(Z_2)$, so it has at least six edges, a contradiction.

For~\ref{struct-cuts:big}, recall from the proof of \cref{lem:struct-basic}\ref{struct-basic:three} that $|\partial(Z)|\ge4$ if $|Z|=2$, so $|Z|\ge3$.
Let $S$ be the set of ends in $Z$ of the edges of $\partial(Z)$.
If $|S|\le2$, then $G-S$ has no edge between the nonempty sets $Z\setminus S$ and $V(G)\setminus Z$, so it is disconnected, a contradiction.
Thus $S$ consists of three distinct vertices $x_1,x_2,x_3$.
Now let $w\in Z$, and suppose that $G[Z]-w$ is disconnected.
It has at least two components, and at most three of the vertices $x_1,x_2,x_3$ lie in it, so some component $A$ contains at most one of them.
All neighbours of the vertices of $A$ lie in $A\cup\{w\}$, except that $x_i$, if it lies in $A$, has one further neighbour, outside $Z$.
If $A$ contains none of $x_1,x_2,x_3$, then in $G-w$ no edge leaves $A$, which is disjoint from the nonempty set $V(G)\setminus Z$, so $G-w$ is disconnected.
If $A=\{x_i\}$ for some $i$, then $x_i$ has at most two neighbours, which contradicts \cref{lem:struct-basic}\ref{struct-basic:three}.
If $A$ contains exactly one of the three vertices, say $x_i$, and $A\ne\{x_i\}$, then in $G-\{w,x_i\}$ no edge leaves the nonempty set $A\setminus\{x_i\}$, which is disjoint from $V(G)\setminus Z$, so $G-\{w,x_i\}$ is disconnected.
Each case contradicts the $3$-connectivity of $G$.

For~\ref{struct-cuts:cross}, we count the edges between the four corners of the two cuts.
Suppose that the sets $Z_1=Z\cap Z'$, $Z_2=Z\setminus Z'$, $Z_3=Z'\setminus Z$ and $Z_4=V(G)\setminus(Z\cup Z')$ are all nonempty, and let $m_{ij}$ be the number of edges between $Z_i$ and $Z_j$.
Then
\begin{align*}
|\partial(Z)|&=m_{13}+m_{14}+m_{23}+m_{24}=3,&|\partial(Z')|&=m_{12}+m_{14}+m_{23}+m_{34}=3,\\
|\partial(Z_1)|&=m_{12}+m_{13}+m_{14},&|\partial(Z_4)|&=m_{14}+m_{24}+m_{34},\\
|\partial(Z_2)|&=m_{12}+m_{23}+m_{24},&|\partial(Z_3)|&=m_{13}+m_{23}+m_{34}.
\end{align*}
Comparing these expressions, we get $|\partial(Z_1)|+|\partial(Z_4)|=6-2m_{23}$ and $|\partial(Z_2)|+|\partial(Z_3)|=6-2m_{14}$.
The four sets $\partial(Z_i)$ are edge cuts, so each has at least three edges. Hence $m_{23}=m_{14}=0$ and $|\partial(Z_i)|=3$ for all $i$.
Then $|\partial(Z_1)|=m_{12}+m_{13}=3$ and $|\partial(Z_2)|=m_{12}+m_{24}=3$, so $m_{13}=m_{24}$, and $|\partial(Z)|=m_{13}+m_{24}=2m_{13}$ is even, a contradiction.

For~\ref{struct-cuts:inside}, let $\partial(Z'')$ be a $3$-edge cut containing $f$.
Exactly one end of $f$ lies in $Z''$, and both ends lie in $Z$, so the sets $Z''\cap Z$ and $Z\setminus Z''$ are nonempty.
By~\ref{struct-cuts:cross}, $Z''\setminus Z$ or $V(G)\setminus(Z\cup Z'')$ is empty.
In the first case let $Z'=Z''$, and in the second case let $Z'=V(G)\setminus Z''$.
In both cases $\partial(Z')=\partial(Z'')$ and $Z'\subseteq Z$, and $Z'\ne Z$ and $Z'\ne\varnothing$, as exactly one end of $f$ lies in $Z'$.
\end{proof}

Let $\partial(X)$ be a nontrivial $3$-edge cut of $G$, and let $Y=V(G)\setminus X$.
By \cref{lem:struct-cuts}\ref{struct-cuts:big}, applied to $X$ and to $Y$, we have $|X|,|Y|\ge3$, and the edges of $\partial(X)$ can be written as $x_1y_1$, $x_2y_2$, $x_3y_3$, with distinct vertices $x_1,x_2,x_3\in X$ and distinct vertices $y_1,y_2,y_3\in Y$.
The \emph{torso} $G_X$ is the graph obtained from $G[X]$ by adding a new vertex $t_X$ and joining it to $x_1$, $x_2$ and $x_3$.
As $G[Y]$ is connected by \cref{lem:struct-cuts}\ref{struct-cuts:conn}, the graph $G/E(G[Y])$ has the vertex set $X\cup\{Y\}$, and it is $G_X$, with the class $Y$ in the role of $t_X$ and the edge $x_iy_i$ in the role of $x_it_X$.
We write $\phi_X$ for this correspondence, which is a bijection from $E(G[X])\cup\partial(X)$ onto $E(G_X)$ which fixes the edges of $G[X]$ and maps $x_iy_i$ to $x_it_X$.
Exchanging the roles of $X$ and $Y$ defines the torso $G_Y$, with the new vertex $t_Y$, and the bijection $\phi_Y$.
The torso inherits $3$-connectivity and the $3$-edge cuts on its side from $G$.

\begin{lemma}\label{lem:struct-torso}
Let $\partial(X)$ be a nontrivial $3$-edge cut of $G$, with torso $G_X$.
Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{struct-torso:conn} The graph $G_X$ is simple and $3$-connected, $t_X$ has degree three in $G_X$, and every vertex of $X$ has the same degree in $G_X$ as in $G$.
\item\label{struct-torso:cuts} For every nonempty $Z\subseteq X$ we have $\partial_{G_X}(Z)=\phi_X(\partial_G(Z))$, and every edge cut of $G_X$ is of this form.
\item\label{struct-torso:C} For every edge $e$ of $G[X]$ we have $C^G_e=\phi_X^{-1}(C^{G_X}_e)$.
\item\label{struct-torso:min} If $|X|$ is minimum among all sets $Z$ for which $\partial(Z)$ is a nontrivial $3$-edge cut of $G$, then every $3$-edge cut of $G_X$ is trivial.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\ref{struct-torso:conn}, $G_X$ is simple, since $G[X]$ is simple and $x_1,x_2,x_3$ are distinct. The vertex $t_X$ has the three neighbours $x_1,x_2,x_3$, and every vertex of $X$ keeps its degree, as its edges to $Y$ are among the edges $x_iy_i$, each of which is replaced by $x_it_X$, and $G_X$ has $|X|+1\ge4$ vertices.
Let $S$ be a set of at most two vertices of $G_X$.
If $t_X\notin S$, then $S\subseteq X$, the graph $G-S$ is connected, and $G_X-S=(G-S)/E(G[Y])$ is connected by \cref{lem:struct-basic}\ref{struct-basic:contract}.
If $t_X\in S$, then $G_X-S=G[X]-(S\setminus\{t_X\})$, which is connected by \cref{lem:struct-cuts}\ref{struct-cuts:conn} and~\ref{struct-cuts:big}.
Thus $G_X$ is $3$-connected.

For~\ref{struct-torso:cuts}, let $\varnothing\ne Z\subseteq X$.
No edge of $G[Y]$ lies in $\partial_G(Z)$, so $\partial_G(Z)$ lies in the domain of $\phi_X$.
An edge of $G[X]$ has the same ends in $G$ and in $G_X$, and, as neither $t_X$ nor $y_i$ lies in $Z$, we have $x_it_X\in\partial_{G_X}(Z)$ if and only if $x_i\in Z$, if and only if $x_iy_i\in\partial_G(Z)$.
Thus $\partial_{G_X}(Z)=\phi_X(\partial_G(Z))$.
Every edge cut of $G_X$ is $\partial_{G_X}(Z)$ for the one of its two sides which does not contain $t_X$, and this side is a nonempty subset $Z$ of $X$.

For~\ref{struct-torso:C}, let $e$ be an edge of $G[X]$.
By \cref{lem:struct-cuts}\ref{struct-cuts:inside}, every $3$-edge cut of $G$ which contains $e$ is $\partial_G(Z)$ for a nonempty $Z\subsetneq X$, and then $\phi_X(\partial_G(Z))=\partial_{G_X}(Z)$ is a $3$-edge cut of $G_X$ which contains $\phi_X(e)=e$.
Conversely, by~\ref{struct-torso:cuts}, every $3$-edge cut of $G_X$ which contains $e$ is $\partial_{G_X}(Z)=\phi_X(\partial_G(Z))$ for a nonempty $Z\subseteq X$, and then $\partial_G(Z)$ is a $3$-edge cut of $G$ which contains $e$.
Thus $\phi_X$ maps the $3$-edge cuts of $G$ which contain $e$ bijectively onto the $3$-edge cuts of $G_X$ which contain $e$, and the claim follows from the definition of $C_e$.

For~\ref{struct-torso:min}, suppose that $G_X$ has a nontrivial $3$-edge cut. By~\ref{struct-torso:cuts} it is $\partial_{G_X}(Z)$ for a nonempty $Z\subseteq X$.
As the cut is nontrivial, $|Z|\ge2$ and $|V(G_X)\setminus Z|\ge2$. The latter gives $Z\ne X$, since $V(G_X)\setminus X=\{t_X\}$.
By~\ref{struct-torso:cuts}, $\partial_G(Z)$ is a $3$-edge cut of $G$, and it is nontrivial, as $|Z|\ge2$ and $|V(G)\setminus Z|>|Y|\ge3$.
Since $|Z|<|X|$, this contradicts the choice of $X$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:good-cographic}}{the cographic theorem}}\label{subsec:struct-cographic}

We call a vertex of a $3$-connected graph \emph{low} if it has degree three and \emph{high} if it has degree at least four.
We first find cographically good edges in graphs whose $3$-edge cuts are all trivial.

\begin{lemma}\label{lem:struct-internal}
Let $H$ be a simple $3$-connected graph other than $K_4$ in which every $3$-edge cut is trivial.
Then the following hold.
\begin{enumerate}[label=(\alph*)]
\item\label{struct-internal:C} For every edge $e$ of $H$, the set $C^H_e$ consists of the edges other than $e$ which are incident with a low end of $e$.
\item\label{struct-internal:port} If $t$ is a low vertex and $e$ is an edge not incident with $t$, then at most one edge of $C^H_e$ is incident with $t$.
\item\label{struct-internal:two} $H$ has at least two cographically good edges.
If $t$ is a low vertex of $H$, then at least two cographically good edges of $H$ are not incident with $t$.
\end{enumerate}
\end{lemma}

\begin{proof}
As $H\ne K_4$, it has at least five vertices.
For~\ref{struct-internal:C}, the $3$-edge cuts of $H$ are the sets $\partial(w)$ for the low vertices $w$, and $\partial(w)$ contains $e$ if and only if $w$ is an end of $e$.

For~\ref{struct-internal:port}, by~\ref{struct-internal:C} every edge of $C^H_e$ incident with $t$ joins $t$ to a low end of $e$.
If there were two such edges, then $t$ and the two ends of $e$ would be three pairwise adjacent low vertices.
The set $T$ of these three vertices has $|\partial(T)|=3\cdot3-2\cdot3=3$, and $|V(H)\setminus T|\ge2$, so $\partial(T)$ would be a nontrivial $3$-edge cut, a contradiction.
The same argument shows that $H$ has no triangle consisting of three low vertices.

For~\ref{struct-internal:two}, by~\ref{struct-internal:C} the set $C^H_e$ consists of at most four edges at the ends of $e$, and we verify the conditions of \cref{lem:struct-cographic}\ref{struct-cographic:good} directly for suitable edges.
We first prove four claims.

\emph{Claim 1. Every edge joining two high vertices is cographically good.}
For such an edge $e$, the set $C^H_e$ is empty by~\ref{struct-internal:C}, and $K^H_e=H-e$ is $2$-connected by \cref{lem:struct-basic}\ref{struct-basic:three}.

\emph{Claim 2. If $v$ is a low vertex with neighbours $h,w_1,w_2$, where $h$ is high and $w_1$ and $w_2$ are not adjacent, then $vh$ is cographically good.}
Let $e=vh$.
By~\ref{struct-internal:C}, $C^H_e=\{vw_1,vw_2\}$, which is a path and hence a forest.
Its classes are $Z=\{v,w_1,w_2\}$ and the single vertices outside $Z$.
No edge of $H-e$ outside $C^H_e$ has both ends in $Z$, as $w_1w_2$ is not an edge, so $K^H_e$ is loopless.
It is connected by \cref{lem:struct-basic}\ref{struct-basic:contract}, as $H-e$ is connected, and it has at least two edges.
The graph $K^H_e-Z$ is $H-Z$.
The graph $H-\{w_1,w_2\}$ is connected, and in it $v$ has the single neighbour $h$. Deleting a vertex with a single neighbour from a connected graph leaves it connected, so $H-Z$ is connected.
For a vertex $w\notin Z$, no edge of $C^H_e$ is incident with $w$, so $K^H_e-w=\bigl((H-e)-w\bigr)/C^H_e$. Here $(H-e)-w$ is connected, since $H-e$ is $2$-connected by \cref{lem:struct-basic}\ref{struct-basic:three}, so $K^H_e-w$ is connected by \cref{lem:struct-basic}\ref{struct-basic:contract}.
Hence $K^H_e$ is $2$-connected, and $e$ is cographically good.

\emph{Claim 3. If every vertex of $H$ is low, then every edge of $H$ is cographically good.}
As every vertex is low, $H$ has no triangle, by the proof of~\ref{struct-internal:port}.
Let $e=v_1v_2$, with $N(v_1)=\{v_2,w_1,w_2\}$ and $N(v_2)=\{v_1,w_3,w_4\}$.
As $H$ has no triangle, $w_1,w_2,w_3,w_4$ are distinct, and $w_1w_2$ and $w_3w_4$ are not edges.
By~\ref{struct-internal:C}, $C^H_e=\{v_1w_1,v_1w_2,v_2w_3,v_2w_4\}$, which consists of two disjoint paths and is a forest.
Its classes are $Z_1=\{v_1,w_1,w_2\}$, $Z_2=\{v_2,w_3,w_4\}$ and the single vertices outside $Z_1\cup Z_2$.
No edge of $H-e$ outside $C^H_e$ has both ends in $Z_1$ or both ends in $Z_2$, so $K^H_e$ is loopless. It is connected and has at least two edges.
The graph $K^H_e-Z_1$ is $(H-Z_1)/\{v_2w_3,v_2w_4\}$.
The graph $H-\{w_1,w_2\}$ is connected and $v_1$ has the single neighbour $v_2$ in it, so $H-Z_1$ is connected, and hence so is $K^H_e-Z_1$. The same argument applies to $Z_2$.
For a vertex $w\notin Z_1\cup Z_2$, the graph $K^H_e-w=\bigl((H-e)-w\bigr)/C^H_e$ is connected as in Claim~2.
Hence $K^H_e$ is $2$-connected, and $e$ is cographically good.

\emph{Claim 4. Let $v$ be a low vertex with a high neighbour $h$, such that the two other neighbours of $v$ are not two adjacent high vertices.
Then $v$ is incident with a cographically good edge whose other end is high.}
Let $w_1$ and $w_2$ be the two other neighbours of $v$.
If $w_1$ and $w_2$ are not adjacent, then Claim~2 applies to $vh$.
It remains to consider the case where $w_1$ and $w_2$ are adjacent.
By assumption they are not both high, and they are not both low, as $H$ has no triangle consisting of three low vertices.
Exactly one of them is high and the other is low. Call them $h'$ and $w$, respectively, and let $N(w)=\{v,h',w'\}$.
If $w'=h$, then in $H-\{h,h'\}$ the vertices $v$ and $w$ have no neighbours outside $\{v,w\}$, while this graph has a further vertex, as $|V(H)|\ge5$, so it would be disconnected, a contradiction.
Hence $w$ is not adjacent to $h$.
Now $v$ is a low vertex with the high neighbour $h'$, and its two other neighbours $h$ and $w$ are not adjacent, so Claim~2 shows that $vh'$ is cographically good.

We now prove~\ref{struct-internal:two}.
If $H$ has no low vertex, then every edge of $H$ is cographically good by Claim~1, and $H$ has at least two edges. This is the first statement, and the second one is void.
Now let $t$ be a low vertex. It suffices to find two cographically good edges not incident with $t$.
If every vertex is low, then every edge is cographically good by Claim~3. As $H$ is $3$-regular, it has an even number of vertices, so at least six, and at least nine edges, at most three of which are incident with $t$.
Suppose next that $H$ has a high vertex.
If at least two edges join two high vertices, they are cographically good by Claim~1, and they are not incident with the low vertex $t$.
If exactly one edge $hh'$ joins two high vertices, then all neighbours of $h$ other than $h'$ are low, so $h$ has at least three low neighbours, and at least two of them, $v_1$ and $v_2$, differ from $t$.
For $i=1,2$, the two neighbours of $v_i$ other than $h$ are not two adjacent high vertices, since the only edge joining two high vertices is incident with $h$.
By Claim~4, $v_i$ is incident with a cographically good edge $e_i$ whose other end is high.
The edges $e_1$ and $e_2$ are distinct, as $v_i$ is the only low end of $e_i$, and they are not incident with $t$, as $v_i\ne t$ and $t$ is low.
If no edge joins two high vertices, let $h$ be a high vertex.
All its at least four neighbours are low, at least three of them differ from $t$, and the hypothesis of Claim~4 holds for each of them. As before, Claim~4 gives at least three distinct cographically good edges not incident with $t$.
\end{proof}

The next lemma lifts a cographically good edge from a torso to $G$.
Below, $Q$ always denotes a $2$-connected graph, so $Q-U$ is connected for every vertex $U$ of $Q$ and, by \cref{lem:struct-basic}\ref{struct-basic:two}, $Q-g$ is connected for every edge $g$ of $Q$.

\begin{lemma}\label{lem:struct-lift-cut}
Let $\partial(X)$ be a nontrivial $3$-edge cut of $G$, let $Y=V(G)\setminus X$, let $H=G_X$ and $t=t_X$, and let $x_iy_i$, for $i=1,2,3$, be the edges of $\partial(X)$, as above.
Let $e$ be an edge of $G[X]$ which is cographically good in $H$, and suppose that at most one edge of $C^H_e$ is incident with $t$.
Then $e$ is cographically good in $G$.
\end{lemma}

\begin{proof}
The idea is that $K^G_e$ arises from $K^H_e$ by replacing $t$, or the class containing $t$, by the connected graph $G[Y]$.
Let $C=C^H_e$ and $Q=K^H_e$. By \cref{lem:struct-cographic}\ref{struct-cographic:good}, $C$ is a forest and $Q$ is $2$-connected.
By \cref{lem:struct-torso}\ref{struct-torso:C}, $C'=C^G_e$ equals $\phi_X^{-1}(C)$.
Recall that $G[Y]$ is connected, that $G[Y]-w$ is connected for every $w\in Y$, and that $|Y|\ge3$, by \cref{lem:struct-cuts}\ref{struct-cuts:conn} and~\ref{struct-cuts:big}.
By \cref{lem:struct-cographic}\ref{struct-cographic:good}, it suffices to show that $C'$ is a forest and that $K^G_e$ is $2$-connected.

We first describe $C'$ and its classes.
If no edge of $C$ is incident with $t$, then $C'=C$ consists of edges of $G[X]$, so it is a forest.
Its classes are the classes of $C$ other than $\{t\}$, which are subsets of $X$, and the single vertices of $Y$.
Otherwise exactly one edge of $C$ is incident with $t$. Renumbering, it is $x_1t$, and $C'=(C\setminus\{x_1t\})\cup\{x_1y_1\}$.
A cycle in $C'$ cannot pass through a vertex of $Y$, as $y_1$ is incident with only one edge of $C'$ and the other vertices of $Y$ with none, so it would be a cycle in $C$, which is impossible, and $C'$ is a forest.
Let $U_0$ be the class of $C$ containing $t$.
The edges of $C$ inside $U_0$ form a tree in which $t$ is a leaf, so the edges of $C\setminus\{x_1t\}$ inside $U_0$ connect $U_0\setminus\{t\}$, and the edge $x_1y_1$ attaches $y_1$.
Hence the classes of $C'$ are the classes of $C$ other than $U_0$, which are subsets of $X$, the set $U_0'=(U_0\setminus\{t\})\cup\{y_1\}$, and the single vertices of $Y\setminus\{y_1\}$.
In both cases each class of $C'$ contains at most one vertex of $Y$, and the classes of $C'$ which are contained in $X$ are exactly the classes of $C$ which do not contain $t$.

Contracting $E(G[Y])$ in $G-e$ gives $H-e$, with the edges renamed by $\phi_X$, and contracting $\phi_X(C')=C$ in $H-e$ gives $Q$.
As contracting a set of edges amounts to contracting its edges one at a time in any order, we get
\begin{align*}
K^G_e/E(G[Y])=(G-e)/\bigl(C'\cup E(G[Y])\bigr)=Q,
\end{align*}
where the vertex of $Q$ which contains $t$ corresponds to the union of $Y$ and the classes of $C'$ which meet $Y$.
In particular $K^G_e$ is connected, by \cref{lem:struct-basic}\ref{struct-basic:contract}, and it has at least two edges.
An edge of $G[Y]$ is not a loop of $K^G_e$, since its ends are distinct vertices of $Y$ and lie in distinct classes of $C'$. Any other loop of $K^G_e$ would remain a loop after contracting $E(G[Y])$, and $Q$ has no loops.
Thus $K^G_e$ is loopless.

It remains to show that $K^G_e-U$ is connected for every class $U$ of $C'$.
If $U\subseteq X$, then $U$ is a class of $C$ not containing $t$, hence a vertex of $Q$, and no edge of $G[Y]$ is incident with $U$, so $(K^G_e-U)/E(G[Y])=Q-U$, which is connected, and $K^G_e-U$ is connected by \cref{lem:struct-basic}\ref{struct-basic:contract}.
The other classes meet $Y$, and we distinguish the two cases above.

Suppose that no edge of $C$ is incident with $t$, and let $U=\{y\}$ with $y\in Y$.
The classes of $C'$ contained in $X$, with the edges of $K^G_e$ between them, form the graph $Q-t$, which is connected.
The graph $G[Y]-y$ is connected and nonempty, and at least two of the edges $x_iy_i$ join it to $Q-t$ in $K^G_e-y$.
Thus $K^G_e-y$ is connected.

Suppose that $x_1t$ is the edge of $C$ incident with $t$.
For $U=U_0'$, the classes of $C'$ contained in $X$, with the edges between them, form the graph $Q-U_0$, which is connected, and $G[Y]-y_1$ is connected and nonempty.
The vertex $x_2$ does not lie in $U_0$, since otherwise the edge $x_2t$ of $Q$, which is not in $C$, would be a loop of $Q$.
Thus the edge $x_2y_2$ joins the class of $x_2$, which belongs to $Q-U_0$, to the vertex $y_2$ of $G[Y]-y_1$, and $K^G_e-U_0'$ is connected.
For $U=\{y\}$ with $y\in Y\setminus\{y_1\}$, the graph $G[Y]-y$ is connected and contains $y_1$.
Contracting its edges in $K^G_e-y$ merges $U_0'$ and the vertices of $Y\setminus\{y,y_1\}$ into a single vertex, and, by the description of $K^G_e/E(G[Y])$ above, the result is $Q$ with the edge $x_it$ deleted if $y=y_i$ for some $i\in\{2,3\}$, and $Q$ itself otherwise.
This graph is connected, so $K^G_e-y$ is connected by \cref{lem:struct-basic}\ref{struct-basic:contract}.
Hence $K^G_e$ is $2$-connected.
\end{proof}

When the torso is $K_4$, the side $X$ is a triangle of low vertices, and we work on the other side.

\begin{lemma}\label{lem:struct-triangle-side}
Suppose that $G\ne K_4$, and that $X=\{x_1,x_2,x_3\}$ is the vertex set of a triangle of $G$ whose three vertices are low.
For $i=1,2,3$, let $y_i$ be the neighbour of $x_i$ outside $X$, let $Y=V(G)\setminus X$, and let $R=G_Y$ and $t=t_Y$.
Then $\partial(X)$ is a nontrivial $3$-edge cut, the vertices $y_1,y_2,y_3$ are distinct, $R$ is a simple $3$-connected graph, and $N_R(t)=\{y_1,y_2,y_3\}$.
Moreover, the following hold, where $\{i,j,k\}=\{1,2,3\}$.
\begin{enumerate}[label=(\alph*)]
\item\label{struct-triangle:direct} If $y_i$ and $y_j$ are not adjacent, then $x_ix_j$ is cographically good in $G$.
\item\label{struct-triangle:bad} If $y_j$ and $y_k$ are adjacent, then $ty_i$ is not cographically good in $R$.
\item\label{struct-triangle:lift} Every edge of $R$ which is not incident with $t$ and is cographically good in $R$ is cographically good in $G$.
\end{enumerate}
\end{lemma}

\begin{proof}
The set $\partial(X)$ consists of the three edges $x_iy_i$, and $|Y|\ge2$, as $G\ne K_4$ has at least five vertices, so $\partial(X)$ is a nontrivial $3$-edge cut.
The other statements of the first paragraph follow from \cref{lem:struct-cuts}\ref{struct-cuts:big} and \cref{lem:struct-torso}\ref{struct-torso:conn}, applied to the side $Y$.

For~\ref{struct-triangle:direct}, let $e=x_ix_j$.
By \cref{lem:struct-cuts}\ref{struct-cuts:inside}, every $3$-edge cut containing $e$ is $\partial(Z)$ for a nonempty $Z\subsetneq X$, and $|Z|\ne2$ by \cref{lem:struct-cuts}\ref{struct-cuts:big}, so it is $\partial(x_i)$ or $\partial(x_j)$.
Hence $C_e=\{x_ix_k,x_iy_i,x_jx_k,x_jy_j\}$, which is the path $y_ix_ix_kx_jy_j$ and so a forest.
Its classes are $Z_0=\{y_i,x_i,x_k,x_j,y_j\}$ and the single vertices of $Y\setminus\{y_i,y_j\}$, and the edges of $K_e$ are $x_ky_k$ and the edges of $G[Y]$.
An edge of $G[Y]$ with both ends in $Z_0$ would be $y_iy_j$, which is not an edge, so $K_e$ is loopless.
It is connected and has at least two edges.
The graph $K_e-Z_0$ is $G[Y]-\{y_i,y_j\}=R-\{t,y_i,y_j\}$.
As $R$ is $3$-connected, $R-\{y_i,y_j\}$ is connected, and $t$ has the single neighbour $y_k$ in it, so $R-\{t,y_i,y_j\}$ is connected.
For $w\in Y\setminus\{y_i,y_j\}$, we have $K_e-w=\bigl((G-e)-w\bigr)/C_e$, where $(G-e)-w$ is connected because $G-e$ is $2$-connected by \cref{lem:struct-basic}\ref{struct-basic:three}, so $K_e-w$ is connected.
Hence $K_e$ is $2$-connected, and $e$ is cographically good by \cref{lem:struct-cographic}\ref{struct-cographic:good}.

For~\ref{struct-triangle:bad}, let $f=ty_i$.
The set $\partial_R(t)=\{ty_1,ty_2,ty_3\}$ is a $3$-edge cut of $R$ containing $f$, so $ty_j,ty_k\in C^R_f$.
If $y_jy_k\in C^R_f$, then $C^R_f$ contains the triangle $ty_jy_k$ and is not a forest.
Otherwise $y_jy_k$ is an edge of $R-f$ which is not in $C^R_f$, and both its ends lie in the class of $C^R_f$ containing $t$, so it is a loop of $K^R_f$, and $K^R_f$ is not $2$-connected.
In both cases $f$ is not cographically good in $R$, by \cref{lem:struct-cographic}\ref{struct-cographic:good}.

For~\ref{struct-triangle:lift}, the idea is that $K^G_f$ arises from $K^R_f$ by replacing the class containing $t$ with a triangle.
Let $f$ be an edge of $R$ which is not incident with $t$ and is cographically good in $R$, so that $f$ is an edge of $G[Y]$.
Let $C=C^R_f$ and $Q=K^R_f$. By \cref{lem:struct-cographic}\ref{struct-cographic:good}, $C$ is a forest and $Q$ is $2$-connected.
Let $\psi=\phi_Y^{-1}$, which maps $ty_i$ to $x_iy_i$ and fixes the edges of $G[Y]$.
By \cref{lem:struct-torso}\ref{struct-torso:C}, applied to the side $Y$, we have $C'=C^G_f=\psi(C)$. In particular, no edge of the triangle on $X$ lies in $C'$.
Each $x_i$ is incident with at most one edge of $C'$, namely $x_iy_i$, so a cycle in $C'$ cannot pass through $X$. It would be a cycle in $C$, which is impossible.
Thus $C'$ is a forest.

Let $U_0$ be the class of $C$ containing $t$, and let $I$ be the set of indices $i$ with $ty_i\in C$.
The edges of $C$ inside $U_0$ form a tree. Deleting $t$ splits it into $|I|$ trees, one containing $y_i$ for each $i\in I$, and we let $U_i$ be the vertex set of this tree.
The edges of $C'$ are the edges of $C$ not incident with $t$ and the edges $x_iy_i$ with $i\in I$.
Hence the classes of $C'$ are the classes of $C$ other than $U_0$, the sets $W_i=\{x_i\}\cup U_i$ for $i\in I$, and the sets $W_i=\{x_i\}$ for $i\notin I$.
The three edges of the triangle on $X$ are edges of $K^G_f$ joining $W_1$, $W_2$ and $W_3$ pairwise.
Contracting $E(G[X])$ in $G-f$ gives $R-f$, with the edges renamed by $\phi_Y$, and contracting $C$ in $R-f$ gives $Q$, so, as in the proof of \cref{lem:struct-lift-cut},
\begin{align*}
K^G_f/E(G[X])=(G-f)/\bigl(C'\cup E(G[X])\bigr)=Q,
\end{align*}
where the vertex $U_0$ of $Q$ corresponds to $W_1\cup W_2\cup W_3$.
In particular $K^G_f$ is connected and has at least two edges.
The edges of the triangle join distinct classes, and any other loop of $K^G_f$ would remain a loop of $Q$, so $K^G_f$ is loopless.

We claim that each $W_i$ is joined by an edge of $K^G_f$ to a class of $C'$ other than $W_1$, $W_2$ and $W_3$, that is, to a class of $C$ other than $U_0$.
If $i\notin I$, then $ty_i$ is an edge of $Q$, as $ty_i\notin C$ and $ty_i\ne f$.
It is not a loop of $Q$, so $y_i\notin U_0$, and the edge $x_iy_i$ joins $W_i=\{x_i\}$ to the class of $y_i$, which is a class of $C$ other than $U_0$.
If $i\in I$, consider the tree on $U_i\cup\{t\}$ formed by the edges of $C$ inside $U_i$ and the edge $ty_i$.
It has at least two vertices, so it has a leaf $v\ne t$.
All edges of $C$ at $v$ lie in this tree, so $v$ is incident with exactly one edge of $C$.
As $\deg_R(v)\ge3$ by \cref{lem:struct-basic}\ref{struct-basic:three}, $v$ is incident with at least two edges of $R$ outside $C$, and at least one of them, $g$, differs from $f$.
Then $g$ is an edge of $Q$ incident with $U_0$, and as $Q$ has no loops, its other end lies in a class $U\ne U_0$ of $C$.
In particular $g$ is not incident with $t$, so $g$ is an edge of $G$, and it joins $W_i$, which contains $v$, to $U$.
This proves the claim.

Now let $U$ be a class of $C'$.
If $U$ is not one of $W_1,W_2,W_3$, then no edge of $G[X]$ is incident with $U$, so $(K^G_f-U)/E(G[X])=Q-U$, which is connected. Hence $K^G_f-U$ is connected by \cref{lem:struct-basic}\ref{struct-basic:contract}.
If $U=W_i$, let $j$ and $k$ be the other two indices.
The classes of $C'$ other than $W_1,W_2,W_3$, with the edges between them, form the graph $Q-U_0$, which is connected and nonempty.
In $K^G_f-W_i$, the classes $W_j$ and $W_k$ are joined by the edge $x_jx_k$, and by the claim $W_j$ is joined to $Q-U_0$, so $K^G_f-W_i$ is connected.
Hence $K^G_f$ is $2$-connected, and $f$ is cographically good in $G$ by \cref{lem:struct-cographic}\ref{struct-cographic:good}.
\end{proof}

\begin{proof}[Proof of \cref{thm:good-cographic}]
The last sentence of \cref{thm:good-cographic} was derived from the first one in \cref{subsec:good}.
We show by induction on $|V(G)|$ that every simple $3$-connected graph $G$ which is neither $K_4$ nor the triangular prism has at least two cographically good edges.
If $G$ has a nontrivial $3$-edge cut, we take one with a smallest side $X$. If the torso $G_X$ is not $K_4$, we lift two good edges from it, and otherwise $X$ is a triangle of low vertices and we lift good edges from the torso on the other side, which has fewer vertices.
Let $G$ be such a graph, and assume that the statement holds for all graphs with fewer vertices.

If every $3$-edge cut of $G$ is trivial, then \cref{lem:struct-internal}\ref{struct-internal:two}, applied to $H=G$, gives two cographically good edges.
Otherwise, choose a set $X$ of minimum size such that $\partial(X)$ is a nontrivial $3$-edge cut, let $Y=V(G)\setminus X$, let $x_iy_i$, for $i=1,2,3$, be the edges of $\partial(X)$, and let $H=G_X$.
By \cref{lem:struct-torso}\ref{struct-torso:conn} and~\ref{struct-torso:min}, $H$ is a simple $3$-connected graph in which every $3$-edge cut is trivial, and $t_X$ is a low vertex of $H$.

\emph{Case 1 ($H\ne K_4$).}
By \cref{lem:struct-internal}\ref{struct-internal:two}, $H$ has two cographically good edges $e_1$ and $e_2$ which are not incident with $t_X$, that is, edges of $G[X]$.
By \cref{lem:struct-internal}\ref{struct-internal:port}, at most one edge of $C^H_{e_i}$ is incident with $t_X$.
Thus $e_1$ and $e_2$ are cographically good in $G$, by \cref{lem:struct-lift-cut}.

\emph{Case 2 ($H=K_4$).}
Then $|X|=3$, the graph $G[X]=H-t_X$ is a triangle, and its three vertices are low in $G$, by \cref{lem:struct-torso}\ref{struct-torso:conn}.
As $|Y|\ge3$, we have $G\ne K_4$, so \cref{lem:struct-triangle-side} applies. Let $R=G_Y$, which has $|V(G)|-2$ vertices, and $t=t_Y$.
We distinguish the number of non-adjacent pairs among $y_1,y_2,y_3$.

If at least two of the pairs are non-adjacent, then \cref{lem:struct-triangle-side}\ref{struct-triangle:direct} gives two cographically good edges of the triangle on $X$.

Suppose that exactly one pair is non-adjacent, say $y_1y_2$ is not an edge while $y_1y_3$ and $y_2y_3$ are edges.
By \cref{lem:struct-triangle-side}\ref{struct-triangle:direct}, $x_1x_2$ is cographically good in $G$.
The neighbours of $t$ in $R$ induce exactly two edges.
Thus $R$ is not $K_4$, in which the neighbours of every vertex are pairwise adjacent, and $R$ is not the triangular prism, in which the neighbours of every vertex induce exactly one edge.
By the induction hypothesis, $R$ has two cographically good edges.
By \cref{lem:struct-triangle-side}\ref{struct-triangle:bad}, $ty_1$ and $ty_2$ are not cographically good in $R$, as $y_2y_3$ and $y_1y_3$ are edges, so at most one of the two edges is incident with $t$, and the other one, $f$, is cographically good in $G$ by \cref{lem:struct-triangle-side}\ref{struct-triangle:lift}.
As $f$ is an edge of $G[Y]$, it differs from $x_1x_2$.

Suppose finally that $y_1,y_2,y_3$ are pairwise adjacent.
By \cref{lem:struct-triangle-side}\ref{struct-triangle:bad}, no edge incident with $t$ is cographically good in $R$.
If $R=K_4$, then $Y=\{y_1,y_2,y_3\}$, and $G$ consists of the triangles on $X$ and on $Y$ and the matching $x_1y_1,x_2y_2,x_3y_3$, so $G$ is the triangular prism, which is excluded.
The graph $R$ is not the triangular prism either, as the neighbours of $t$ in $R$ induce three edges.
By the induction hypothesis, $R$ has two cographically good edges, neither of them incident with $t$, and both are cographically good in $G$ by \cref{lem:struct-triangle-side}\ref{struct-triangle:lift}.
This completes the induction.
\end{proof}

\begin{remark}\label{rem:struct-cographic-sharp}
The two exceptions in \cref{thm:good-cographic} have no cographically good edge.
In $K_4$, both ends of an edge $e$ are low, so $C_e$ contains the four edges other than $e$ at the ends of $e$, and they form a cycle.
In the triangular prism, with triangles $x_1x_2x_3$ and $y_1y_2y_3$ and edges $x_iy_i$, every vertex is low, and by symmetry it suffices to consider the edges $x_1x_2$ and $x_1y_1$.
For $e=x_1x_2$, the cuts $\partial(x_1)$ and $\partial(x_2)$ give $x_1x_3,x_1y_1,x_2x_3,x_2y_2\in C_e$. If also $y_1y_2\in C_e$, then $C_e$ contains the cycle $x_1x_3x_2y_2y_1$, and otherwise $y_1y_2$ is a loop of $K_e$.
For $e=x_1y_1$, the cuts $\partial(x_1)$, $\partial(y_1)$ and $\partial(\{x_1,x_2,x_3\})$ show that $C_e$ contains the cycle $x_1x_2y_2y_1y_3x_3$.
\end{remark}

\bibliographystyle{alpha}
\bibliography{refs}
\end{document}